\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\IfFileExists{stix2.sty}{\usepackage{stix2}}{\usepackage{amssymb,mathptmx,courier}}
\usepackage[margin=1in]{geometry}
\usepackage{mathtools,mathrsfs,enumitem,booktabs,array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=magenta,urlcolor=blue]{hyperref}
\usepackage[capitalise]{cleveref}
\crefname{appendix}{Appendix}{Appendices}
\Crefname{appendix}{Appendix}{Appendices}
\crefformat{equation}{(#2#1#3)}
\usepackage{upref}
\setlist[enumerate]{label=\textup{\roman*.},leftmargin=*}
\allowdisplaybreaks
\newcommand{\ud}{\,\mathrm{d}}
\newcommand{\mmd}{\mathrm{MMD}}
\newcommand{\Pp}{\mathcal P}
\newcommand{\ext}{\mathcal E^{\mathrm{ext}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ep}{\varepsilon}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\grad}{\nabla}

\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\tr}{\operatorname{tr}}

\providecommand{\ud}{\,\mathrm{d}}
\providecommand{\Pp}{\mathcal P}
\providecommand{\ext}{\mathcal E^{\mathrm{ext}}}
\providecommand{\Sph}{\mathbb S}
\providecommand{\supp}{\operatorname{supp}}
\providecommand{\ep}{\varepsilon}
\providecommand{\Id}{\mathrm{Id}}
\providecommand{\id}{\mathrm{Id}}
\providecommand{\Lip}{\operatorname{Lip}}
\providecommand{\Div}{\operatorname{div}}
\providecommand{\grad}{\nabla}

\providecommand{\Rea}{\operatorname{Re}}
\providecommand{\Ima}{\operatorname{Im}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\dm}{|\nabla|}

\newcommand{\vep}{\varepsilon}
\newtheorem*{remark*}{Remark}
\DeclareMathOperator{\Real}{Re}
\providecommand{\paragraph}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\renewcommand\arraystretch{1.17}
\title[Convergence to the target for energy kernels]{On convergence to the target for Wasserstein gradient flows of Maximum Mean Discrepancy with energy kernels}
\author{Matthew Rosenzweig}
\address{Matthew Rosenzweig, Department of Mathematical Sciences, Carnegie Mellon University, 7127 Wean Hall, 5000 Forbes Avenue, Pittsburgh, PA 15213, USA}
\email{mrosenz2@andrew.cmu.edu}
\thanks{The author is supported by NSF grants DMS-2342349 and DMS-2441170.}
\date{December 14, 2026}
\hypersetup{pdfauthor={Matthew Rosenzweig},
  pdftitle={On convergence to the target for Wasserstein gradient flows of Maximum Mean Discrepancy with energy kernels},pdfsubject={Wasserstein gradient flows of energy MMD}}
\begin{document}
\raggedbottom

\begin{abstract}
We continue our study of the Wasserstein gradient flow of the squared Maximum Mean Discrepancy (MMD) associated to the energy kernels $K(x)=-|x|^q$, $0<q<2$. We address the question of whether the solution converges to the target as $t\to\infty$. We show that, in general, it does not. For $d+q>5-\delta$, where $\delta>0$ is a universal constant, we construct initial data and targets for which the flow dissipates an arbitrarily small fraction of the initial energy over $[0,\infty)$. In each dimension $d\ge3$, one may fix the target independently of $q$ and take the initial datum arbitrarily close to it in the Schwartz topology. Both densities may be strictly positive and real analytic on $\R^d$.

For general initial data and targets in the subcritical $L^p$ class with finite second moments, we prove relative compactness of the orbit in energy MMD. We deduce convergence to the target for $2<d+q\le3$ and a necessary condition on the concentration of the solution for convergence to fail when $3<d+q\le4$. In particular, for the energy distance, we obtain convergence in dimensions one and two and counterexamples in every dimension at least four.

For Gaussian-type targets we give sufficient conditions for convergence with a rate and describe a basin of attraction in terms of the energy. For general targets we study the restrictions imposed on the support of a limiting measure by the dynamics. In particular, in the plane, for $1<q<2$ and initial datum of full support, any limit along the full time axis distinct from the target has disconnected support.
\end{abstract}
\maketitle

\setcounter{tocdepth}{2}
\begingroup
\small
\vspace{-12pt}\renewcommand{\baselinestretch}{0.87}\selectfont
\tableofcontents
\endgroup
\clearpage
\section{Introduction}\label{intro}
In \cite{RSW}, we studied the Wasserstein gradient flow of the squared Maximum Mean Discrepancy (MMD) associated to the Euclidean energy kernels $K(x)=-|x|^q$, $0<q<2$. Given a target probability measure $\mu$ on $\R^d$ and an initial datum $\rho_0$, the equation for the continuum flow is
\begin{equation}\label{eq:flow}
 \partial_t\rho_t=-\nabla\cdot(\rho_t v_t),\qquad
 v_t=-\nabla K*(\rho_t-\mu),\qquad
 \rho_t|_{t=0}=\rho_0.
\end{equation}
The purpose of the present paper is to address a question left open in \cite[Section~8]{RSW}. Under the hypotheses which ensure global well-posedness of \eqref{eq:flow}, does $\rho_t$ converge to $\mu$ as $t\to\infty$?

Let us recall how this question arises. With the normalization of \cite{RSW}, the energy is given by
\begin{equation}\label{eq:energy}
 \mmd_q^2(\rho,\mu)=\mathcal E_K(\rho-\mu)
 \coloneqq\frac12\iint_{(\R^d)^2} K(x-y)\ud(\rho-\mu)(x)\ud(\rho-\mu)(y)
\end{equation}
for $\rho,\mu\in\Pp_q(\R^d)$, where $\Pp_r(\R^d)$ denotes the space of probability measures with finite $r$th moment. The unique minimizer of \eqref{eq:energy} is $\mu$. On the other hand, by the energy dissipation identity \cite[Proposition~3.8]{RSW},
\begin{equation}\label{intro:diss}
 \mmd_q^2(\rho_t,\mu)+\int_0^t\int_{\R^d}|\nabla K*(\rho_u-\mu)|^2\ud\rho_u\ud u
 =\mmd_q^2(\rho_0,\mu).
\end{equation}
Thus, provided we can pass to the limit in the dissipation along a suitable sequence of times tending to infinity, the condition we obtain on a limiting measure $\sigma$ is
\begin{equation}\label{eq:lag-intro}
 \nabla K*(\sigma-\mu)=0\qquad \sigma\text{-a.e.}
\end{equation}
Following \cite[Definition~4.3]{RSW}, we call a measure satisfying \eqref{eq:lag-intro} a \emph{Lagrangian critical point}.

For $1\le q<2$, we showed in \cite[Theorem~5.21]{RSW} that every sequence of times tending to infinity admits a subsequence along which the solution converges narrowly to a Lagrangian critical point. For $0<q<1$, we obtained the same conclusion under additional uniform-in-time moment and $L^p$ bounds. In the setting of the present paper, with finite initial and target second moments, the additional bound
\begin{equation}\label{intro:uniform}
 \sup_{t\ge0}\left(\int_{\R^d}|x|^2\ud\rho_t(x)+\|\rho_t\|_{L^p}\right)<\infty
\end{equation}
suffices to conclude that $\rho_t$ converges to $\mu$ for all the exponents in the well-posedness theory \cite[Corollary~5.22]{RSW}. Indeed, \eqref{intro:uniform} ensures that the limiting measures are absolutely continuous with finite second moment, so that the rigidity results of \cite[Theorem~5.2]{RSW} apply.

There is a substantial difference between propagating absolute continuity on every bounded time interval and proving absolute continuity of an $\omega$-limit point. In fact, we show below that the existence of even one absolutely continuous $\omega$-limit point suffices for convergence to the target, without any moment assumption on this limit (see \Cref{ac}). Can it happen that a solution starting from a smooth density has no absolutely continuous $\omega$-limit point?

Our main result is that this is indeed possible. For instance, for the energy distance ($q=1$) in dimension $d\ge4$, there exist strictly positive, real analytic Schwartz densities $\rho_0,\mu$ for which
\begin{equation}
 \lim_{t\to\infty}\mmd_1^2(\rho_t,\mu)>0.
\end{equation}
In particular, the uniform bound \eqref{intro:uniform} cannot hold in general. In dimensions one and two we prove convergence to the target for this kernel, leaving open the case $d=3$.

It is instructive to compare this result with the obstruction to a uniform rate of convergence in \cite[Proposition~1.11]{vone}. There, for a fixed target, one translates the initial datum sufficiently far away that only a small fraction of the energy is dissipated over a \emph{prescribed finite time interval}. The size of the translation depends on the length of the interval. Here we construct a single initial datum for which only a small fraction of the energy is dissipated over the \emph{entire half-line}. Moreover, we may take this initial datum arbitrarily close to a fixed target. We make the distinction between these assertions precise after \Cref{fixed}.

\subsection{Main results}
Unless otherwise specified, we assume that\footnote{We use the same notation for an absolutely continuous measure and its density with respect to Lebesgue measure.}
\begin{equation}\label{hyp:data}
 d+q>2,\qquad 0<q<2,\qquad
 \rho_0,\mu\in\Pp_2(\R^d)\cap L^p(\R^d),\qquad p>p_c\coloneqq\frac{d}{d+q-2}.
\end{equation}
We also consider $d=q=1$, in which case we take $p=\infty$. We denote by $(\rho_t)_{t\ge0}$ the global characteristic solution of \eqref{eq:flow} (see \cite[Theorem~1.2]{RSW}). We set $F(x)\coloneqq-\nabla K(x)=qx|x|^{q-2}$ for $x\ne0$ and $F(0)\coloneqq0$.

We first address the relation between the two modes of convergence
\begin{equation}\label{goal}
 \rho_t\rightharpoonup\mu \quad\text{narrowly}\qquad\text{and}\qquad
 \lim_{t\to\infty}\mmd_q^2(\rho_t,\mu)=0.
\end{equation}
The second implies the first. In the opposite direction, the issue is the growth of $K$ at infinity. We show in \Cref{thm:tail} that the orbit is relatively compact for the extension of the energy MMD recalled in \Cref{dynamic}. Consequently, the two assertions in \eqref{goal} are equivalent. In fact, it suffices that $\mu$ be an $\omega$-limit point, since the energy is nonincreasing.

\begin{theorem}[Convergence to the target]\label[theorem]{positive}
Suppose that \eqref{hyp:data} holds. If $2<d+q\le3$, then \eqref{goal} holds. If $3<d+q\le4$, then \eqref{goal} holds provided that at least one of the following conditions is satisfied.
\begin{equation}\label{growth}
 \int_1^\infty\frac{\ud t}{H(t)^2}=\infty
 \qquad\text{or}\qquad
 \int_0^\infty\|v_t\|_{L^2(\rho_t)}\ud t<\infty,
 \qquad H(t)\coloneqq1+\int_{\R^d}\rho_t\log^+\rho_t\ud x.
\end{equation}
Whenever \eqref{goal} holds, we have, for every $0<r<q/2$,
\begin{equation}
 \lim_{t\to\infty}\inf_{\pi\in\Pi(\rho_t,\mu)}\int_{(\R^d)^2}|x-y|^r\ud\pi(x,y)=0.
\end{equation}
For $d=q=1$ and $\rho_0,\mu\in\Pp_2(\R)\cap L^\infty(\R)$, we have convergence in $W_2$.
\end{theorem}

In the range $2<d+q\le3$, \Cref{positive} removes the uniform-in-time hypothesis \eqref{intro:uniform} from the convergence criterion of \cite[Corollary~5.22]{RSW}. For $d=2$ and $q=1$, one has convergence in $W_r$ for every $1\le r<2$ (see \Cref{sec:distance}). For $d=1$ and $0<q<1$, the hypotheses of \eqref{hyp:data} are never satisfied. We discuss this case separately in \Cref{one}.

There is a different way of obtaining convergence when the logarithmic derivative of $\mu$ has a suitable form. The evolution of the entropy relative to $\mu$ then gives a bound on the second moment and an estimate on the time integral of a power of the MMD. We give two results in \Cref{sec:gaussian-targets}. In the first, the estimate holds for every initial datum. In the second, it holds once the MMD is sufficiently small. In particular, an estimate for small initial energy alone leaves open the question of entry into the basin.

The first condition in \eqref{growth} allows, for instance, growth of $\int\rho_t\log^+\rho_t$ of order $\sqrt{t\log(2+t)}$. The same growth bound on $\log^+\|\rho_t\|_{L^r}$ for some $r>1$ suffices by Jensen's inequality applied to $\log(1+\rho_t^{r-1})$ with respect to $\rho_t$. The second condition asks that the curve have finite length in $W_2$. We do not know if either condition holds for general data in the indicated range. We also obtain a result uniform as $d+q\downarrow3$, in which the limit as $t\to\infty$ is taken first (see \Cref{thm:rough}).

We now turn to the failure of convergence. We can arrange for the amount of energy dissipated along the flow to be arbitrarily small relative to the initial energy and, simultaneously, for almost all of the mass of the solution to remain separated from that of the target in the following sense.

\begin{theorem}[Failure of convergence to the target]\label[theorem]{thm:main}
There exists $\delta\in(0,1/2)$ such that, for $0<q<2$ and $d+q>5-\delta$, the following holds. For every $\theta\in(0,1)$, there exist probability densities $\rho_0,\mu$ satisfying \eqref{hyp:data} and a function $\psi\in C_c^\infty(\R^d)$, $0\le\psi\le1$, such that
\begin{align}
 \lim_{t\to\infty}\mmd_q^2(\rho_t,\mu)
 &=\inf_{t\ge0}\mmd_q^2(\rho_t,\mu)
 \ge(1-\theta)\mmd_q^2(\rho_0,\mu)>0,\label{eq:conclusion}\\
 \inf_{t\ge0}\int_{\R^d}\psi\ud(\rho_t-\mu)&>1-\theta.\label{eq:separate}
\end{align}
Moreover, we may take $\rho_0$ and $\mu$ each to have trivial Euclidean symmetry group and to satisfy any one of the following properties.
\begin{enumerate}
\item Both densities are strictly positive real analytic Schwartz functions on $\R^d$, and the ratios of the two densities to $\pi^{-d/2}e^{-|x|^2}$ have the same strictly positive limit as $|x|\to\infty$.
\item Both densities are $C^\infty$, supported on the closure of a prescribed ball, and strictly positive in its interior.
\item Both densities vanish outside a prescribed ball and are bounded from above and below by positive constants a.e.\ in the ball.
\end{enumerate}
\end{theorem}

In all three cases, $\rho_t$ is absolutely continuous for every $t<\infty$ and no sequence $t_j\to\infty$ satisfies $\rho_{t_j}\rightharpoonup\mu$. In the first case, $\rho_t$ is also strictly positive for every $t<\infty$. If we only require the initial datum and target to be $C^\infty$ in this case, we may take them to agree with the same multiple of a Gaussian outside a compact set.

In \Cref{thm:main}, both the initial datum and the target depend on $\theta$ and $q$. In view of \eqref{eq:separate}, the two measures are necessarily far apart in total variation for small $\theta$. It is then natural to ask whether, for a \emph{fixed} target $\mu$, convergence holds for all $\rho_0$ in a sufficiently small neighborhood of $\mu$. The following result answers this question in the negative.

\begin{theorem}[Failure of convergence for a fixed target]\label[theorem]{fixed}
Let $d\ge3$ and let $\delta$ be as in \Cref{thm:main}. There exists a strictly positive Schwartz probability density $\mu$ on $\R^d$, extending to an entire function on $\mathbb C^d$, with the following property. For every
\begin{equation}
 q\in\mathcal Q\coloneqq\{q\in(0,2):d+q>5-\delta\},
\end{equation}
there exists a sequence $(\rho_0^j)_j$ of strictly positive Schwartz probability densities with entire extensions such that $\rho_0^j\to\mu$ in the Schwartz topology,
\begin{equation}
 \lim_{j\to\infty}\left(W_\infty(\rho_0^j,\mu)
 +\int_{\R^d}\rho_0^j\log\frac{\rho_0^j}{\mu}\ud x
 +\int_{\R^d}\mu\log\frac{\mu}{\rho_0^j}\ud x\right)=0,
\end{equation}
and the corresponding solutions satisfy
\begin{equation}
 \mmd_q^2(\rho_0^j,\mu)>0,\qquad
 \lim_{j\to\infty}\inf_{t\ge0}
 \frac{\mmd_q^2(\rho_t^j,\mu)}{\mmd_q^2(\rho_0^j,\mu)}=1.
\end{equation}
For each $j$, there exists $\psi_j\in C_c^\infty(\R^d)$ such that
$\inf_{t\ge0}\int\psi_j\ud(\rho_t^j-\mu)>0$.
We may take $\mu$ and each $\rho_0^j$ to have trivial Euclidean symmetry group.
\end{theorem}

We emphasize that the same $\mu$ works for all $q\in\mathcal Q$. The lower bound in the last assertion is allowed to depend on $j$. In the $C^\infty$ setting, we prove an analogous result for a dense $G_\delta$ set of targets, both on $\R^d$ and on a fixed ball. In this case we may take $\rho_0^j-\mu$ to be supported in a ball of radius tending to zero (see \Cref{sec:implant}).

To make the comparison precise, suppose $d+q>2$ and let $\mathcal A$ denote the class of initial data satisfying \eqref{hyp:data} for a fixed $p$. Set
\begin{equation}
 R_t(\rho_0,\mu)\coloneqq\frac{\mmd_q^2(\rho_t,\mu)}{\mmd_q^2(\rho_0,\mu)}
 \qquad(\rho_0\ne\mu).
\end{equation}
The translation argument in the proof of \cite[Proposition~1.11]{vone} yields, for each admissible $\mu$,
\begin{equation}
 \inf_{t\ge0}\sup_{\rho_0\in\mathcal A\setminus\{\mu\}}R_t(\rho_0,\mu)=1.
\end{equation}
To see this directly, let $\rho_0$ be a translate of a fixed smooth, compactly supported probability density by $Le_1$. Then $\mmd_q(\rho_0,\mu)$ tends to infinity as $L\to\infty$ by \cite[Lemma~6.1]{vone}. Denoting by $X_t$ the characteristic map, we have
\begin{align}
 \mmd_q(\rho_t,\rho_0)
 &\le \int_{\R^d}\mmd_q(\delta_{X_t(x)},\delta_x)\ud\rho_0(x)
 =\int_{\R^d}|X_t(x)-x|^{q/2}\ud\rho_0(x)\notag\\
 &\le\left(t\int_0^t\int_{\R^d}|v_u|^2\ud\rho_u\ud u\right)^{q/4}
 \le t^{q/4}\mmd_q(\rho_0,\mu)^{q/2},
\end{align}
where the first inequality follows from Minkowski's inequality in the Fourier representation \eqref{eq:fourier}. Since $q/2<1$, the triangle inequality gives $R_t(\rho_0,\mu)\to1$ for every fixed $t$.
This argument also gives the obstruction under the weaker moment assumption of \cite[Theorem~1.2]{RSW}. Indeed, for a target with a finite moment of order $r\ge1$, the Fourier norm of $\mu-\delta_0$ is bounded by $\int|x|^{q/2}\ud\mu$. The triangle inequality applied to the translated datum, the unit mass at $Le_1$, and $\delta_0$ then gives $\mmd_q(\rho_0,\mu)=L^{q/2}+O(1)$. The bound on displacement above uses only the dissipation identity.

For the target of \Cref{fixed}, for every $q\in\mathcal Q$ and every Schwartz neighborhood $\mathcal U$ of $\mu$, we have
\begin{equation}
 \sup_{\substack{\rho_0\in\mathcal A\cap\mathcal U\\ \rho_0\ne\mu}}
 \inf_{t\ge0}R_t(\rho_0,\mu)=1.
\end{equation}
Indeed, the upper bound follows from \eqref{intro:diss} and the lower bound follows by taking $\rho_0=\rho_0^j$ and letting $j\to\infty$. For $2<d+q\le3$, on the other hand, \Cref{positive} gives $\inf_{t\ge0}R_t(\rho_0,\mu)=0$ for every $\rho_0\ne\mu$ in $\mathcal A$.

We summarize the ranges of $q$ in \Cref{tab:range}. The distinction between the last two columns concerns the proof of a planar auxiliary result. For $d+q>5$ our proof is entirely analytic. For $5-\delta<d+q\le5$ we use a finite computation in rational arithmetic in \Cref{cub:main}. We do not give a quantitative lower bound on $\delta$.
\begin{table}[htb]
\centering
\caption{Convergence to the target for the initial data and targets of \Cref{positive}. Entries denote ranges of $q$.}\label{tab:range}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
 & & & \multicolumn{2}{c}{Counterexamples}\\
\cmidrule(l){4-5}
$d$ & Convergence & Open & Computer-assisted proof & Analytic proof\\
\midrule
$1$ & $[1,2)$ & --- & --- & ---\\
$2$ & $(0,1]$ & $(1,2)$ & --- & ---\\
$3$ & --- & $(0,2-\delta]$ & $(2-\delta,2)$ & ---\\
$4$ & --- & $(0,1-\delta]$ & $(1-\delta,1]$ & $(1,2)$\\
$\ge5$ & --- & --- & --- & $(0,2)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Which critical points can occur as limits?}
Our counterexamples leave open the question of identifying the limiting measure, or even of showing that there is a unique such measure. There are two issues. What restrictions does the critical point equation by itself impose on a probability measure? What further restrictions follow from the fact that the measure is approached by a solution starting from a density? We give two examples of the difference.

Suppose $d\ge2$, $1<q<2$, and $\mu\in\Pp_2(\R^d)$. Let $\sigma$ be a Lagrangian critical point of finite extended energy. Writing $\bar\mu=\int x\ud\mu(x)$, we proved in \cite[Theorem~6.3]{RSW} that
\begin{equation}\label{eq:intro-first}
 \int |x-\bar\mu|\ud\sigma(x)
 \le C_{d,q}\left(\int |x-\bar\mu|^2\ud\mu(x)\right)^{1/2}.
\end{equation}
This estimate is sharp. Even for a strictly positive real analytic Schwartz target, a critical point of finite energy may have no moment of order larger than one. On the other hand, finiteness of the moment of order $(1+q)/2$ implies finiteness of the second moment \cite[Theorems~6.5 and~6.9]{RSW}. We show in \Cref{exclude} why, in dimension at least three, the examples establishing sharpness cannot themselves be limits of the density flow along the full time axis.

Now assume \eqref{hyp:data}, $\supp\rho_0=\R^d$, and suppose that $\rho_t$ converges narrowly to $\sigma\ne\mu$ as $t\to\infty$. In the plane, for $1<q<2$, the support of $\sigma$ is disconnected. It has at least three connected components if it is unbounded, if the barycenters agree, or if the first moments along the trajectory are uniformly integrable (see \Cref{new-two}). For $d=3$ and $q=1$, the boundary of each component of $\R^3\setminus\supp\sigma$ charged by $\mu$ meets at least two components of $\supp\sigma$ (see \Cref{ch4-thm:main,ch4-thm:unbounded}). Here the assumption of convergence along the full time axis is important. A sequence of times at which the velocity is small gives no control on the transport between these times.

\subsection{Discussion of the proofs}
Let us briefly explain the main ideas underlying the proofs of \Cref{positive,thm:main,fixed}. Writing
\begin{equation}
 E(t)\coloneqq\mmd_q^2(\rho_t,\mu),\qquad
 D(t)\coloneqq\int_{\R^d}|v_t|^2\ud\rho_t,\qquad
 E_\infty\coloneqq\lim_{t\to\infty}E(t),
\end{equation}
we have $E'(t)=-D(t)$. In particular, there exists a sequence of times tending to infinity along which $D(t)$ tends to zero. There are two difficulties in using this observation. First, even if $\rho_t$ converges narrowly along this sequence, we need to pass to the limit in both the energy and the velocity field. Second, we need a criterion for identifying the resulting Lagrangian critical point with $\mu$.

For the first difficulty, the key estimate is
\begin{equation}
 \sum_{j\in\mathbb Z}2^{jq}\left(\sup_{t\ge0}\rho_t(\{2^j\le|x|<2^{j+1}\})\right)^2<\infty.
\end{equation}
The placement of the supremum inside the sum is important. In order to obtain this estimate, we relate the largest mass attained by each annulus to the dissipation in an enlargement of the annulus. This allows us to retain the entire energy in the limit. Passing to the limit in the velocity field requires, in addition, estimates at short distances when $q\le1$.

For the second difficulty, we use that $\rho_t$ is transported by $v_t$. Indeed, setting $s=2-q$, we have
\begin{equation}
 \frac{\mathrm{d}}{\mathrm{d}t}\int_{\R^d}\rho_t\log\rho_t\ud x
 =-\int_{\R^d}\nabla\cdot v_t\ud\rho_t
 =-q(d-s)\int_{\R^d}\big(|\cdot|^{-s}*(\rho_t-\mu)\big)\ud\rho_t.
\end{equation}
It follows that we may find an $\omega$-limit point $\sigma$ with finite Riesz $s$-energy. When $d+q\le3$, we have $s\ge d-1$, so that $\sigma$ does not charge the exceptional sets on which we cannot differentiate \eqref{eq:lag-intro} in all directions. We can then conclude that $\sigma=\mu$. Since every $\omega$-limit point has energy $E_\infty$, the argument only requires one such $\sigma$.

When $3<d+q\le4$, we instead show that, if $\sigma\ne\mu$, then $\nabla\cdot v_\sigma>0$ on a set of positive $\sigma$-measure, where $v_\sigma=-\nabla K*(\sigma-\mu)$. The integral of the divergence against $\sigma$ may nevertheless be negative. We therefore follow only the characteristics originating in a region of positive divergence. If the solution moves very little over a long time interval, a definite amount of mass must remain in this region while the volume it occupies grows exponentially. The resulting lower bound on the concentration at the beginning of the interval yields \eqref{growth} by contraposition.

For the construction of counterexamples, we look for a singular Lagrangian critical point $\sigma$ supported on a finite union of smooth compact submanifolds along which the potential $K*(\sigma-\mu_*)$ has positive definite Hessian in the normal directions. Here $\mu_*$ is an auxiliary target. The associated velocity field points strictly inwards on the boundary of sufficiently small tubular neighborhoods of the submanifolds. The difficulty is that, on replacing $\sigma$ by a smooth approximation, the velocity field itself evolves. We use the energy identity and the quadratic growth of the potential in the normal directions to control this change for all time. The argument allows the addition of a common density to the initial datum and target which is small near the submanifolds but may have arbitrarily large mass away from them. This last point is crucial for \Cref{fixed}.

It remains to construct $\sigma$ and $\mu_*$. Averaging $K$ over $n$-dimensional spheres reduces the problem to one in two variables, the axial coordinate and the radius. The first nonsmooth term of the averaged kernel has order $p=n+q$, with a logarithmic correction at $p=4$. For $3<p<4$ we use a finite collection of points in the parameter plane. The argument requires third derivatives of the kernel and breaks down at $p=3$. We overcome this difficulty by replacing the points by curves, since the singularity $|x|^{p-3}$ is locally integrable along a regular curve for $p>2$. Obtaining the required sign of the second normal derivative is a separate issue. It is this last step which restricts our result below $p=3$ to a neighborhood of $3$.

\subsection{Organization of the paper}
In \Cref{dynamic} we prove compactness of the orbit and identify the equation satisfied by its limit points. In \Cref{rigidity} we use this equation and the evolution of the entropy to prove \Cref{positive}. We also consider the dependence of the limiting energy on the exponent. In \Cref{sec:gaussian-targets} we study the entropy relative to a Gaussian-type target. The proofs of \Cref{thm:main,fixed} occupy \Cref{sec:trap,construct}. We first give a sufficient condition for failure of convergence in terms of the potential of a critical point, then construct a critical point with this property. Finally, in \Cref{full} we study the geometry of the limit set and of the support of a limiting measure.

\subsection*{Acknowledgments}
The author thanks Dejan Slep\v{c}ev and Lihan Wang for a number of helpful discussions related to this work.

\subsection*{Use of AI}
We used OpenAI's ChatGPT in the course of this work to explore the convergence question, develop constructions of counterexamples, formulate and test mathematical arguments, and draft and revise portions of the paper and its supplement. We also used ChatGPT to assist with the implementation and checking of the finite computation in \Cref{cub:laurent}, the identification of relevant references, and the preparation of the \LaTeX{} source. The rational inequalities used in the computer-assisted part of the proof are specified in \Cref{cub:laurent} and can be checked independently using the accompanying program.

\section{Compactness of the orbit and asymptotic criticality}\label{dynamic}
We first show that passage to a limit along the flow preserves the energy. We then prove that every limit point is Lagrangian critical. We recall from \cite[Theorem~1.2 and Proposition~3.8]{RSW} that the characteristic maps are bi-Lipschitz on bounded time intervals, that the $L^p$ norm and second moment of $\rho_t$ are locally bounded in time, and that
\begin{equation}\label{eq:dis}
 E(t)+\int_0^t D(u)\ud u=E(0),\qquad
 D(t)=\int_{\R^d}|v_t|^2\ud\rho_t .
\end{equation}
Given a probability measure $\nu$, we write $v_\nu\coloneqq F*(\nu-\mu)$, whenever the convolution is well defined. In particular, $v_t=v_{\rho_t}$.

\subsection{The extended energy MMD}
For $\nu,\tau\in\Pp_2(\R^d)$, we have the Fourier representation
\begin{equation}\label{eq:fourier}
 \mmd_q^2(\nu,\tau)=c_{d,q}
    \int_{\R^d}\frac{|\widehat\nu(\xi)-\widehat\tau(\xi)|^2}
                          {|\xi|^{d+q}}\ud\xi,\qquad c_{d,q}>0 .
\end{equation}
Except in the discussion of Gaussian targets, we use the Fourier phase $e^{-ix\cdot\xi}$, absorbing the corresponding powers of $2\pi$ into the constants. Indeed, by rotation invariance and homogeneity,
\begin{equation}
 \int_{\R^d}\frac{1-\cos(x\cdot\xi)}{|\xi|^{d+q}}\ud\xi
 =|x|^q\int_{\R^d}\frac{1-\cos(\xi_1)}{|\xi|^{d+q}}\ud\xi.
\end{equation}
Denote the last integral by $A_{d,q}$. Since $1-\cos u\le\min\{u^2/2,2\}$,
\begin{equation}
 0<A_{d,q}\le C_d\left(\int_0^1r^{1-q}\ud r+\int_1^\infty r^{-1-q}\ud r\right)<\infty.
\end{equation}
Set $\eta=\nu-\tau$. Applying the preceding identity with $x$ replaced by $x-y$ and integrating against $|\eta|^{\otimes2}$ gives
\begin{equation}
 \iiint\frac{1-\cos((x-y)\cdot\xi)}{|\xi|^{d+q}}\ud\xi\ud|\eta|(x)\ud|\eta|(y)
 =A_{d,q}\iint |x-y|^q\ud|\eta|(x)\ud|\eta|(y)<\infty.
\end{equation}
Consequently, by Fubini's theorem and $\eta(\R^d)=0$,
\begin{align}
 2A_{d,q}\mathcal E_K(\eta)
 &=\int_{\R^d}\frac{\iint\cos((x-y)\cdot\xi)\ud\eta(x)\ud\eta(y)-\eta(\R^d)^2}
 {|\xi|^{d+q}}\ud\xi
 =\int_{\R^d}\frac{|\widehat\eta(\xi)|^2}{|\xi|^{d+q}}\ud\xi.
\end{align}
This proves \eqref{eq:fourier} with $c_{d,q}=(2A_{d,q})^{-1}$.

For arbitrary probability measures $\nu,\tau$, we denote the right-hand side of \eqref{eq:fourier} by $\ext_q(\nu\mid\tau)$ and continue to write $\mmd_q$ for its square root. The extended energy is narrowly lower semicontinuous by Fatou's lemma. The triangle inequality and separation of measures follow from \eqref{eq:fourier}. We will also use this formula for finite nonnegative measures of equal mass.

If $\mmd_q(\nu_j,\tau)\to0$, then, for $f\in C_c^\infty(\R^d)$, Fourier inversion and the Cauchy--Schwarz inequality yield
\begin{equation}
 \left|\int_{\R^d}f\ud(\nu_j-\tau)\right|
 \le C_{d,q}\mmd_q(\nu_j,\tau)
 \left(\int_{\R^d}|\xi|^{d+q}|\widehat f(\xi)|^2\ud\xi\right)^{1/2}.
\end{equation}
Since $\tau$ has mass one, testing against compactly supported cutoffs increasing to one gives tightness and hence narrow convergence. Conversely, for measures supported in a fixed compact set, narrow convergence implies convergence in $\mmd_q$ by continuity of the kernel and narrow convergence of the product measures.

\subsection{Relative compactness in energy MMD}
In order to remove the common compact support assumption along the flow, we prove the following estimate on the mass of dyadic annuli.
\begin{theorem}\label[theorem]{thm:tail}
For $j\in\mathbb Z$, let $A_j=\{2^j\le |x|<2^{j+1}\}$. Then
\begin{equation}\label{eq:tail}
 \sum_{j\in\mathbb Z}2^{jq}\left(\sup_{t\ge0}\rho_t(A_j)\right)^2
 \le C_{d,q}\,E(0)+C_{d,q,p,\mu}<\infty.
\end{equation}
For $1\le q<2$ one can take
$C_{d,q,p,\mu}=C_{d,q}\int|x|^q\ud\mu(x)$.
Every sequence in $(\rho_t)_{t\ge0}$ has a subsequence converging narrowly and in $\mmd_q$ to a probability measure $\sigma$.
In particular, whenever $t_i\to\infty$ and $\rho_{t_i}\rightharpoonup\sigma$,
\begin{equation}
 \ext_q(\rho_{t_i}\mid\sigma)\to0,\qquad
 \ext_q(\sigma\mid\mu)=\lim_{t\to\infty}E(t).
\end{equation}
\end{theorem}
We defer the proof to \Cref{tails}. We point out that the times at which the suprema in \eqref{eq:tail} are approached may depend on $j$. In particular, for $0<r<q/2$, we have
\begin{equation}
 \sup_{t\ge0}\int_{|x|\ge2^J}|x|^r\ud\rho_t(x)
 \le 2^r\left(\sum_{j\ge J}2^{j(2r-q)}\right)^{1/2}
 \left(\sum_{j\ge J}2^{jq}\sup_{t\ge0}\rho_t(A_j)^2\right)^{1/2}
 \xrightarrow[J\to\infty]{}0.
\end{equation}
The transport assertion of \Cref{positive} now follows by realizing a narrowly converging sequence on a common probability space with almost sure convergence and using uniform integrability. The argument in \Cref{tails} includes $d=1$ for $q\ge1$.

\subsection{\texorpdfstring{Lagrangian criticality of the $\omega$-limit points}{Lagrangian criticality of the ω-limit points}}
For the remainder of this section, we assume $d+q>2$. We introduce the notation
\begin{equation}
 s=2-q,\quad \alpha=d-s,\quad
 N\nu=|\cdot|^{-s}*\nu,\quad
 I_b(\nu)=\iint |x-y|^{-b}\ud\nu(x)\ud\nu(y).
\end{equation}
The strict inequality on $p$ makes $N\mu$ bounded and continuous,
by H\"older's inequality near zero and truncation. In distributions
$\Div v_\nu=q\alpha N(\nu-\mu)$ by excising a ball of radius $r$,
with boundary term $O(r^\alpha)$. We always use the integral
representative of this divergence on singular measures.

We summarize the consequences for the flow.
\begin{proposition}[Asymptotic criticality]\label[proposition]{asymptotic}
Under \eqref{hyp:data}, the dissipation $D(t)$ tends to zero. The set of narrow limit points as $t\to\infty$ is nonempty and compact in the extended MMD. Its elements are Lagrangian critical points of extended energy $E_\infty$. Each of them assigns zero mass to every Borel set of Hausdorff dimension strictly less than $2-q$.
\end{proposition}
\begin{proof}
Our next objective is to justify passage to the limit in $F*(\rho_t-\mu)$. In view of \Cref{thm:tail}, the issue is the behavior of the convolution near the diagonal. We distinguish the cases $q>1$, $q=1$, and $q<1$.

For $q\ge1$, we exploit the convexity of $|\cdot|^q$. When $q>1$, we obtain a differential inequality for the Riesz potential along each characteristic. At $q=1$, the radial eigenvalue of the Hessian vanishes, and we instead estimate the evolution of the average pairwise distance of a portion of the mass. For related results on the attraction-repulsion equation with power kernels, see \cite{FHS}. We set $L=\Lip(F*\mu)$.

\smallskip\noindent\emph{The case $1<q<2$.} We claim that
\begin{equation}\label{strongpot}
                \sup_{t\ge0}\|N\rho_t\|_\infty<\infty .
\end{equation}
Let $X_t$ denote the characteristic map with $X_0=\Id$. Fix $a\ne b$ and write $x=X_t(a)$, $y=X_t(b)$, and $r=|x-y|$. Since
\begin{equation}
 \nabla F(w)=q|w|^{-s}\left(\Id-s\frac{w\otimes w}{|w|^2}\right)
 \ge q(q-1)|w|^{-s}\Id,\qquad w\ne0,
\end{equation}
we have, for every $z\in\R^d$,
\begin{align}
 (x-y)\cdot(F(x-z)-F(y-z))
 &\ge q(q-1)r^2\int_0^1|x-z-\theta(x-y)|^{-s}\ud\theta\notag\\
 &\ge q(q-1)r^2(|x-z|+r)^{-s}.
\end{align}
The first inequality holds also when $z$ belongs to the segment $[x,y]$, since $s<1$. Inserting this bound and the Lipschitz estimate for $F*\mu$ into
\begin{equation}
 \frac{\mathrm d}{\mathrm dt}r^{-s}
 =-sr^{-s-2}(x-y)\cdot(v_t(x)-v_t(y))
\end{equation}
gives
\begin{equation}
 \frac{\mathrm{d}}{\mathrm{d}t}r^{-s}\le sLr^{-s}
   -s q(q-1) r^{-s}\int (r+|x-z|)^{-s}\ud\rho_t(z).
\end{equation}
Set $P(t)=(N\rho_t)(X_t(a))$. We integrate the preceding inequality with respect to $\rho_0(b)$. By the pushforward identity, the integral in the negative term, up to its prefactor, is bounded from below by
\begin{align}
 &\iint\frac{\ud\rho_t(y)\ud\rho_t(z)}
 {|x-y|^s(|x-y|+|x-z|)^s}\notag\\
 &\qquad\ge 2^{-s}\iint_{|x-y|\le|x-z|}
 \frac{\ud\rho_t(y)\ud\rho_t(z)}{|x-y|^s|x-z|^s}
 \ge 2^{-1-s}P(t)^2.
\end{align}
In the last step we used the symmetry in $y,z$. It follows that
\begin{equation}
 P'\le sLP-2^{-1-s} s q(q-1)P^2.
\end{equation}
To justify the differentiation, fix $T<\infty$ and observe that, for $0\le t\le T$,
\begin{equation}
 \left|\frac{\mathrm d}{\mathrm dt}|X_t(a)-X_t(b)|^{-s}\right|
 \le s\Lip(v_t)|X_t(a)-X_t(b)|^{-s}\le C_T|a-b|^{-s}.
\end{equation}
The right-hand side is integrable in $b$ uniformly in $a$ by \eqref{hyp:data}. By scalar comparison and the surjectivity of $X_t$,
\begin{equation}
 \|N\rho_t\|_\infty\le
 \max\left\{\|N\rho_0\|_\infty,\frac{2^{1+s}L}{q(q-1)}\right\},
\end{equation}
which proves \eqref{strongpot}.

\smallskip\noindent\emph{The case $q=1$.}
Fix $t\ge1$, $x\in\R^d$, and $r>0$. We follow backwards the portion of the mass which at time $t$ lies in $B_r(x)$. More precisely, for $t-1\le u\le t$ set
\begin{equation}
 \zeta_u=(X_u\circ X_t^{-1})_\#(\mathbf1_{B_r(x)}\rho_t),
 \qquad m=\rho_t(B_r(x)),\qquad
 J(u)=\frac12\iint|y-z|\ud\zeta_u(y)\ud\zeta_u(z).
\end{equation}
In particular $0\le\zeta_u\le\rho_u$ and $\zeta_u(\R^d)=m$. Differentiating along the characteristics, we obtain
\begin{align}
 J'(u)&=\frac12\iint F(y-z)\cdot(v_u(y)-v_u(z))\ud\zeta_u(y)\ud\zeta_u(z)\notag\\
 &\ge -LJ(u)+\frac12\iiint F(y-z)\cdot(F(y-w)-F(z-w))\ud\zeta_u^{\otimes3}(y,z,w).
\end{align}
Indeed, the contribution of $\rho_u-\zeta_u$ is nonnegative since, for $y\ne z$,
\begin{equation}
 F(y-z)\cdot(F(y-w)-F(z-w))
 =\frac{(y-z)\cdot(F(y-w)-F(z-w))}{|y-z|}\ge0
\end{equation}
by convexity. Coincidences of the variables form a null set.

Denote the angles of the triangle with vertices $y,z,w$ by $A_y,A_z,A_w$, respectively. The integrand in the triple integral is $\cos A_y+\cos A_z$. Averaging over the three cyclic permutations, we find
\begin{align}
 J'(u)+LJ(u)
 &\ge\frac13\iiint(\cos A_y+\cos A_z+\cos A_w)\ud\zeta_u^{\otimes3}\notag\\
 &=\frac13\iiint\left(1+4\sin\frac{A_y}2\sin\frac{A_z}2\sin\frac{A_w}2\right)
 \ud\zeta_u^{\otimes3}\ge\frac{m^3}3.
\end{align}
Since $\zeta_t$ is supported in $\overline{B_r(x)}$, we conclude that
\begin{equation}
 rm^2\ge J(t)\ge e^{-L}J(t-1)+\frac{m^3}3\int_0^1 e^{-Lu}\ud u\ge\frac{e^{-L}}3m^3.
\end{equation}
Thus $m\le 3e^L r$. For $0\le t\le1$ and $r\le1$, H\"older's inequality gives $\rho_t(B_r(x))\le C r^{d(1-1/p)}\le Cr$. For $q>1$, we have $\rho_t(B_r(x))\le r^s N\rho_t(x)$ by definition. Combining the two cases yields
\begin{equation}\label{massball}
 \sup_{x,t}\rho_t(B_r(x))\le C r^s\qquad(1\le q<2).
\end{equation}
Consequently, for $0<b<s$, the layer cake representation gives
\begin{equation}
 I_b(\rho_t)=b\int_0^\infty\int \rho_t(B_r(x))\ud\rho_t(x)\frac{\ud r}{r^{1+b}}
 \le Cb\int_0^1r^{s-b-1}\ud r+b\int_1^\infty r^{-1-b}\ud r
 =\frac{Cb}{s-b}+1.
\end{equation}

\smallskip\noindent\emph{The case $0<q<1$.} We fix $2s-2<b<s$. Since $d\ge2$, the hypotheses
of \Cref{lem:coercivityB} hold on each finite interval by the
same H\"older estimate, also for $\rho_t$. We claim
\begin{equation}\label{eq:inverse}
 \sup_{t\ge0}I_b(\rho_t)\le
 \max\left(I_b(\rho_0),
 \left(\frac{\Lip(F*\mu)}{2q c_{d,b,s}}\right)^{b/s}\right).
\end{equation}
As in the proof of \eqref{strongpot}, we may differentiate the pair kernel along the flow. Using $F=q B_s$ in the notation of \Cref{lem:coercivityB}, we obtain
\begin{align}
 \frac{\mathrm d}{\mathrm dt} I_b(\rho_t)
 &=-b\iint\frac{(x-y)\cdot(v_t(x)-v_t(y))}{|x-y|^{b+2}}\ud\rho_t(x)\ud\rho_t(y)\notag\\
 &=-2bqJ_b(\rho_t)
 +b\iint\frac{(x-y)\cdot((F*\mu)(x)-(F*\mu)(y))}{|x-y|^{b+2}}\ud\rho_t(x)\ud\rho_t(y).
\end{align}
Hence, by \Cref{lem:coercivityB},
\begin{equation}
 \frac{\mathrm{d}}{\mathrm{d}t}I_b(\rho_t)
 \le b\Lip(F*\mu) I_b(\rho_t)-2bq J_b(\rho_t)
 \le b\Lip(F*\mu) I_b(\rho_t)-2bq c_{d,b,s}I_b(\rho_t)^{1+s/b}.
\end{equation}
Scalar comparison gives \eqref{eq:inverse}.

It follows, by decreasing $b$ if necessary and using $|x-y|^{-\beta}\le 1+|x-y|^{-b}$ for $0<\beta<b$, that $\sup_t I_\beta(\rho_t)<\infty$ for every $0<\beta<s$ in all three cases. By lower semicontinuity this bound holds at every limit point $\sigma$. In particular, $\sigma$ vanishes on Borel sets of Hausdorff dimension less than $s$. Indeed, if $\dim_{\mathcal H} A<\beta<s$, restrict $\sigma$ to the part of $A$ where $\int |x-y|^{-\beta}\ud\sigma(y)\le n$. Each ball of radius $r$ centered there has mass at most $nr^\beta$. A cover with arbitrarily small sum of the $\beta$th powers of the radii shows that this part is null. Let $n\to\infty$ and use $I_\beta(\sigma)<\infty$.

\smallskip\noindent\emph{Passage to the limit in the velocity.}
Fix $\max\{0,2s-2\}<b<s$ and let $M_b=\max\{I_b(\mu),\sup_{t\ge0}I_b(\rho_t)\}$. The preceding estimates and the boundedness of $N\mu$ give $M_b<\infty$. Let $\nu$ be $\mu$ or any measure in the narrow closure of the orbit. By lower semicontinuity, for every $x\in\R^d$ and $r>0$,
\begin{equation}
 M_b\ge I_b(\nu)\ge\iint_{B_r(x)^2}|y-z|^{-b}\ud\nu(y)\ud\nu(z)
 \ge (2r)^{-b}\nu(B_r(x))^2.
\end{equation}
The same bound holds for closed balls. Consequently,
\begin{align}
 \int_{|x-y|\le r}|F(x-y)|\ud\nu(y)
 &\le C_q\sum_{j\ge0}(2^{-j}r)^{q-1}\nu(\overline B_{2^{-j}r}(x))\notag\\
 &\le C_{b,q}M_b^{1/2}r^{b/2+q-1}\sum_{j\ge0}2^{-j(b/2+q-1)}.
\end{align}
The choice $b>2s-2$ ensures that $b/2+q-1>0$. We have thus shown that
\begin{equation}
 \nu(B_r(x))\le M_b^{1/2}(2r)^{b/2},\qquad
 \int_{|x-y|\le r}|F(x-y)|\ud\nu(y)
       \le C M_b^{1/2}r^{b/2+q-1}.
\end{equation}
For later use, we record that $I_b(\sigma*g)\le I_b(\sigma)$ for any probability mollifier $g$. Indeed, Gaussian Fourier inversion and Tonelli's theorem give
\begin{align}
 I_b(\sigma)
 &=\frac1{\Gamma(b/2)}\int_0^\infty t^{b/2-1}
 \iint e^{-t|x-y|^2}\ud\sigma(x)\ud\sigma(y)\ud t\notag\\
 &=\frac1{(4\pi)^{d/2}\Gamma(b/2)}\int_0^\infty t^{(b-d)/2-1}
 \int e^{-|\xi|^2/(4t)}|\widehat\sigma(\xi)|^2\ud\xi\ud t .
\end{align}
The assertion follows from $|\widehat g|\le1$. The same formula gives convexity of $I_b$ on probability measures.

Let $\nu_j=\rho_{t_j}\rightharpoonup\sigma$. Write $d_{\rm BL}$ for the bounded Lipschitz distance and fix $R>0$. For $q\le1$, we take a smooth cutoff $\chi$ with $0\le\chi\le1$, vanishing on $B_1$ and equal to one outside $B_2$. Writing $F_\delta(z)=\chi(z/\delta)F(z)$, we have
\begin{align}
 \sup_{B_R}|v_{\nu_j}-v_\sigma|
 &\le C\delta^{b/2+q-1}+\sup_{x\in B_R}
 \left|\int F_\delta(x-y)\ud(\nu_j-\sigma)(y)\right|\notag\\
 &\le C\delta^{b/2+q-1}
 +C_d(\|F_\delta\|_\infty+\Lip(F_\delta))d_{\rm BL}(\nu_j,\sigma).
\end{align}
We first let $j\to\infty$, then $\delta\downarrow0$. The near-field bound with $r=1$ and the boundedness of $F$ outside $B_1$ also give a uniform bound on the velocities on $\R^d$.

For $q>1$, choose $q-1<\gamma<q/2$. Since $\nu_j$ and $\sigma$ have the same mass,
\begin{equation}
 v_{\nu_j}(x)-v_\sigma(x)=\int(F(x-y)-F(x))\ud(\nu_j-\sigma)(y).
\end{equation}
For $|x|>2|y|$ the mean value theorem gives $|F(x-y)-F(x)|\le C|x|^{q-2}|y|\le C|y|^{q-1}$. The same estimate follows from the triangle inequality if $|x|\le2|y|$. Thus, for $M\ge1$,
\begin{align}
 \sup_{x\in\R^d}\int_{|y|>M}|F(x-y)-F(x)|\ud(\nu_j+\sigma)(y)
 &\le CM^{q-1-\gamma}\int|y|^\gamma\ud(\nu_j+\sigma)(y)\notag\\
 &\le C'M^{q-1-\gamma},
\end{align}
by \Cref{thm:tail}. After multiplication by a continuous cutoff in $y$ supported in $\overline B_{2M}$ and equal to one on $B_M$, the integrands indexed by $x\in\overline B_R$ form a compact family in the uniform norm. Narrow convergence on a finite $\varepsilon$-net gives uniform convergence of the integrals. Letting $M\to\infty$ proves local uniform convergence. Replacing $\sigma$ by $\mu$ in the cancellation and integrating $C|y|^{q-1}$ gives the asserted uniform bound on $v_{\nu_j}$.

Let $t_j\to\infty$ be such that $\rho_{t_j}\rightharpoonup\sigma$. By \eqref{eq:dis}, we may choose $u_j\in[t_j,t_j+1]$ such that $D(u_j)\to0$. Transporting by the characteristics and using the Cauchy--Schwarz inequality, we obtain
\begin{equation}
 d_{\rm BL}(\rho_{t_j},\rho_{u_j})\le\int_{t_j}^{u_j}\sqrt{D(u)}\ud u
 \le\left(\int_{t_j}^{t_j+1}D(u)\ud u\right)^{1/2}\longrightarrow0,
\end{equation}
whence $\rho_{u_j}\rightharpoonup\sigma$ as well. Combining the preceding estimates with \Cref{thm:tail}, we conclude that the $\omega$-limit set is nonempty and narrowly compact and that every $\omega$-limit point satisfies
\begin{equation}\label{conditions}
  \ext_q(\sigma\mid\mu)=E_\infty<\infty,\qquad
  F*(\sigma-\mu)=0\quad\sigma\text{-a.e.}
\end{equation}
To see this, let $\nu_j$ denote either $\rho_{u_j}$ or $\rho_{t_j}$, and let $C$ be a common uniform bound for the velocities. For every $R>0$,
\begin{align}
 \left|\int|v_{\nu_j}|^2\ud\nu_j-\int|v_\sigma|^2\ud\sigma\right|
 &\le 2C\sup_{B_R}|v_{\nu_j}-v_\sigma|+2C^2\nu_j(B_R^c)
 +\left|\int|v_\sigma|^2\ud(\nu_j-\sigma)\right|.
\end{align}
The first and third terms tend to zero since $v_{\nu_j}\to v_\sigma$ locally uniformly and $v_\sigma$ is bounded and continuous. Taking the upper limit as $j\to\infty$, then letting $R\to\infty$ and using tightness, we conclude that
\begin{equation}
 \lim_{j\to\infty}D(t_j)=\int|v_\sigma|^2\ud\sigma=\lim_{j\to\infty}D(u_j)=0.
\end{equation}
Every sequence of times tending to infinity admits such a subsequence. Hence $D(t)\to0$. Finally, the limit set is the intersection of the nested compact closures of the tails of the orbit. The two topologies agree on the orbit closure by \Cref{thm:tail} and the fact that convergence in MMD implies narrow convergence.
\end{proof}

\subsection{Dissipation and the second moment}
We write $\mathcal M_b(\nu)=\int |x|^b\ud\nu(x)$. We record two consequences of the characteristic representation. In the first the sign of the Hessian is essential. The second uses only homogeneity.

Let $1\le q<2$ and $d+q>2$. Write $G=-K$ and $B=D^2G$. Off the origin,
\begin{equation}
 B(z)=q|z|^{q-2}\left(\Id-(2-q)\frac{z\otimes z}{|z|^2}\right)\ge0,
 \qquad\tr B(z)=q(d+q-2)|z|^{q-2}.
\end{equation}
This formula holds distributionally, since the boundary term at radius $\varepsilon$ is $O(\varepsilon^{d+q-2})$. In particular,
\begin{equation}
 0<L_\mu\coloneqq\|B*\mu\|_{L^\infty(\mathrm{op})}
 \le q\|N\mu\|_\infty<\infty.
\end{equation}
The strict inequality follows by taking the trace. The convolution $B*\mu$ is continuous by the same truncation argument as for $N\mu$.

Let $X_t$ be the characteristic map starting at time zero. To differentiate $v_t(X_t(a))$, first write
\begin{equation}
 v_t(X_t(a))=\int F(X_t(a)-X_t(b))\ud\rho_0(b)-(F*\mu)(X_t(a)).
\end{equation}
For $a\ne b$ the two characteristics never meet. For $0\le t\le T$, writing $x=X_t(a)$, $y=X_t(b)$, we have
\begin{align}
 \left|\frac{\mathrm d}{\mathrm dt}F(X_t(a)-X_t(b))\right|
 &\le q|x-y|^{q-2}|v_t(x)-v_t(y)|\notag\\
 &\le C_T |x-y|^{q-1}\le C'_T(1+|a|^{q-1}+|b|^{q-1}).
\end{align}
For $q=1$ the bound is simply $C_T$. Here we used the spatial Lipschitz estimate on $[0,T]$ and Gronwall's inequality. The majorant is integrable in $b$. It follows that
\begin{equation}
 \frac{\mathrm d}{\mathrm dt}v_t(X_t(a))
 =\int B(x-y)(v_t(x)-v_t(y))\ud\rho_t(y)-(B*\mu)(x)v_t(x).
\end{equation}
Since $v_t$ is bounded uniformly on $[0,T]\times\R^d$, the same bounds justify differentiation of $D(t)=\int|v_t(X_t(a))|^2\ud\rho_0(a)$. Using the evenness of $B$ to symmetrize the double integral, we obtain
\begin{align}
 D'(t)&=2\iint v_t(x)\cdot B(x-y)(v_t(x)-v_t(y))\ud\rho_t(x)\ud\rho_t(y)
       -2\int v_t\cdot(B*\mu)v_t\ud\rho_t\notag\\
 &=\iint (v_t(x)-v_t(y))\cdot B(x-y)(v_t(x)-v_t(y))\ud\rho_t(x)\ud\rho_t(y)\notag\\
 &\quad-2\int v_t\cdot(B*\mu)v_t\ud\rho_t\ge-2L_\mu D(t).
 \label{eq:dissipation-lower-derivative}
\end{align}
Hence $D(u)\ge e^{-2L_\mu(u-t)}D(t)$ for $u\ge t$. Integrating in $u$ gives
\begin{equation}
 E(t)-E_\infty=\int_t^\infty D(u)\ud u
 \ge D(t)\int_t^\infty e^{-2L_\mu(u-t)}\ud u=\frac{D(t)}{2L_\mu}.
\end{equation}
In particular,
\begin{equation}\label{eq:energy-distance-dissipation-bound}
 D(t)\le2L_\mu\bigl(E(t)-E_\infty\bigr).
\end{equation}
At $q=1$, the proof applies in the first-moment solution class, since $|v_t|\le2$.

Return now to $0<q<2$, assume $d\ge2$, and translate so that $\int x\ud\mu=0$. Put $J_\mu(y)=\int x\cdot F(x-y)\ud\mu(x)$ as in \cite[(B.5)]{RSW}. For every limit point, \cite[Lemma~B.2]{RSW} and \eqref{conditions} give
\begin{equation}
 qE_\infty=\int J_\mu\ud(\sigma-\mu).
\end{equation}
Indeed, the moment needed to apply the lemma follows from $\max\{0,q-1\}<q/2$ and \Cref{thm:tail}. For the weak stationary equation in that lemma, take $\psi\in C_c^\infty(\R^d;\R^d)$. By \eqref{conditions} and the oddness of $F$,
\begin{align}
 0&=\int\psi(x)\cdot v_\sigma(x)\ud\sigma(x)\notag\\
 &=\tfrac12\iint(\psi(x)-\psi(y))\cdot F(x-y)\ud\sigma(x)\ud\sigma(y)
 -\iint\psi(x)\cdot F(x-y)\ud\sigma(x)\ud\mu(y).
\end{align}
The same moment bound justifies both integrations at infinity, and the small-ball estimate in the preceding subsection justifies them at the diagonal. At finite times the corresponding identity reads
\begin{equation}\label{eq:temporal-virial}
 \frac{\ud}{\ud t}\mathcal M_2(\rho_t)
 =-2qE(t)+2\int J_\mu\ud(\rho_t-\mu).
\end{equation}
Indeed, writing $\eta_t=\rho_t-\mu$, we obtain by oddness of $F$ and homogeneity that
\begin{align}
 \frac12\frac{\mathrm d}{\mathrm dt}\mathcal M_2(\rho_t)
 &=\int x\cdot v_t(x)\ud\eta_t(x)+\int x\cdot v_t(x)\ud\mu(x)\notag\\
 &=\frac12\iint(x-y)\cdot F(x-y)\ud\eta_t(x)\ud\eta_t(y)
 +\int J_\mu(y)\ud\eta_t(y)\notag\\
 &=\frac q2\iint|x-y|^q\ud\eta_t(x)\ud\eta_t(y)+\int J_\mu\ud\eta_t
 =-qE(t)+\int J_\mu\ud\eta_t .
\end{align}
Second moments and the finite-time density bound justify the cross terms and differentiation of the moment by smooth cutoff approximation. The formula centered at any target mean follows by translation.
Finite total action implies $\mathcal M_2(\rho_t)=o(t)$: for $t\ge T$,
\begin{equation}
 \sqrt{\mathcal M_2(\rho_t)}\le\sqrt{\mathcal M_2(\rho_T)}
 +\left((t-T)\int_T^\infty D(a)\ud a\right)^{1/2}.
\end{equation}
Divide by $\sqrt t$, then let $t\to\infty$ and $T\to\infty$.

\subsection{Transport compactness below order two}\label{sec:distance}
Write $\omega(\rho_0)$ for the set of narrow limit points as $t\to\infty$.
For energy distance, the direction of the force permits an estimate on the mass outside a ball without any symmetry assumption. For other exponents, angular averaging gives a corresponding estimate for radial solutions. Both estimates control every moment strictly below order two, which is enough to pass the energy to narrow limits.

\begin{theorem}[Subquadratic transport compactness]\label[theorem]{thm:subquadratic-transport-compactness}\label[theorem]{thm:energy-distance-compactness}
Assume \eqref{hyp:data} and $d\ge2$. Suppose either that $q=1$, or that $\rho_0$ and $\mu$ are radial about a common center. For every $0<b<2$ and every $a\in\R^d$,
\begin{equation}\label{eq:subquadratic-uniform-tails}
\lim_{R\to\infty}\sup_{t\ge0}\int_{|x-a|>R}|x-a|^b\ud\rho_t(x)=0.
\end{equation} In particular the orbit is relatively compact in $W_b$ for every $1\le b<2$.
Every $\sigma\in\omega(\rho_0)$ belongs to $\mathcal P_b(\R^d)$ for every $0<b<2$, is Lagrangian critical, and satisfies
\begin{equation}\label{eq:compact-omega-energy-level}
 \mmd_q^2(\sigma,\mu)=E_\infty.
\end{equation}
The narrow and $W_b$ topologies agree on the orbit closure for every $1\le b<2$.
\end{theorem}

We first record the stronger quantitative estimate at $q=1$.

\begin{proposition}[Uniform tails for energy distance]\label[proposition]{prop:energy-distance-tails}
Assume \eqref{hyp:data}, $d\ge2$, and $q=1$, and set
\begin{equation}\label{eq:energy-distance-tail-constant}
c:=1-\frac1{\sqrt2},
\qquad
A:=\max\left\{\frac{\mathcal M_2(\rho_0)}4,\frac{2\mathcal M_2(\mu)}c\right\}.
\end{equation}
Then, for every $t\ge0$ and $R>0$,
\begin{align}
\int_{\R^d}(|x|-R)_+\ud\rho_t(x)&\le\frac AR,\label{eq:energy-distance-tail-barrier}\\
\rho_t(\{|x|>R\})&\le\frac{4A}{R^2},\label{eq:energy-distance-tail-mass}\\
\int_{|x|>R}|x|\ud\rho_t(x)&\le\frac{5A}R.\label{eq:energy-distance-tail-first-moment}
\end{align}
In particular, for every $0<a<2$,
\begin{equation}\label{eq:energy-distance-uniform-moments}
\sup_{t\ge0}\mathcal M_a(\rho_t)
\le\frac2{2-a}(4A)^{a/2}.
\end{equation}
The second moment satisfies the weaker bound
\begin{equation}\label{eq:energy-distance-second-moment-growth}
\mathcal M_2(\rho_t)\le1+8A\log(1+4t)+4\mathcal M_2(\rho_0).
\end{equation}
\end{proposition}

\begin{proof}
For $R>0$, put
\begin{equation}
Q(R,t):=\int_{\R^d}(|x|-R)_+\ud\rho_t(x),
\qquad m(R,t):=\rho_t(\{|x|>R\}).
\end{equation}
We first justify the identities
\begin{equation}\label{eq:energy-distance-tail-derivatives}
Q_R=-m,
\qquad
Q_t=\int_{|x|>R}\frac{x}{|x|}\cdot v_t(x)\ud\rho_t(x).
\end{equation}
On each bounded time interval, the characteristic representation and the solution class of \cite[Theorem~1.2]{RSW} give strong $L^1$ continuity of $\rho_t$.  For finite $p$, this also follows by using strong $L^p$ continuity on a ball and the finite-time moment bound outside it.  Since $|v_t|\le2$ and
\begin{equation}
\|v_t-v_s\|_{L^\infty}\le\|\rho_t-\rho_s\|_{L^1},
\end{equation}
the flux $\rho_t v_t$ is strongly continuous in $L^1$.  Every sphere has zero $\rho_t$-mass.  Differentiation in $R$ and the characteristic formula therefore give \eqref{eq:energy-distance-tail-derivatives}, initially almost everywhere in time.  Their right-hand sides are jointly continuous in $(R,t)$, by strong $L^1$ continuity and dominated convergence as $R$ varies.  Hence $Q$ is $C^1$ for $R>0$, with one-sided time derivatives at the endpoints of a bounded interval.

Fix $(R,t)$, write $S:=\{|x|>R\}$ and $e_x:=x/|x|$, and abbreviate $m=m(R,t)$.  For $x\ne0$,
\begin{equation}
0\le1-e_x\cdot\frac{x-y}{|x-y|}\le\frac{2|y|^2}{|x|^2},
\end{equation}
with the zero representative at $x=y$.  For $x\ne y$, this follows from
$|e_x-(x-y)/|x-y||\le2|y|/|x|$ and the identity for the squared distance between two unit vectors; the case $x=y$ is immediate.  Thus the target contribution obeys
\begin{equation}\label{eq:energy-distance-tail-target}
-\int_S e_x\cdot(\nabla K*\mu)(x)\ud\rho_t(x)
\ge m\left(1-\frac{2\mathcal M_2(\mu)}{R^2}\right).
\end{equation}
For the source contribution, the integral over $S\times S^c$ is at most $m(1-m)$.  On $S\times S$, oddness of $\nabla K$ and Cauchy--Schwarz give
\begin{align}
-\iint_{S\times S}e_x\cdot\nabla K(x-y)\ud\rho_t(x)\ud\rho_t(y)
&=-\frac12\iint_{S\times S}(e_x-e_y)\cdot\nabla K(x-y)\ud\rho_t(x)\ud\rho_t(y)\notag\\
&\le\frac m2\left(2m^2-2\left|\int_S e_x\ud\rho_t(x)\right|^2\right)^{1/2}
\le\frac{m^2}{\sqrt2}.
\end{align}
Combining these bounds with \eqref{eq:energy-distance-tail-derivatives} yields
\begin{equation}\label{eq:energy-distance-tail-differential}
Q_t\le-cm^2+\frac{2\mathcal M_2(\mu)}{R^2}m
=-cQ_R^2-\frac{2\mathcal M_2(\mu)}{R^2}Q_R.
\end{equation}

Initially, $(r-R)_+\le r^2/(4R)$ gives $Q(R,0)\le A/R$.  On $[0,T]$, compare $Q$ with $A/R+\vep(1+t)$, where $\vep>0$.  Their difference is negative near $R=0$, uniformly in $t$, by the finite-time first-moment bound.  It is also negative for sufficiently large $R$: the speed bound and the characteristic representation imply
\begin{equation}
\sup_{0\le t\le T}Q(R,t)
\le\int_{\R^d}(|x|+2T-R)_+\ud\rho_0(x)\longrightarrow0.
\end{equation}
A positive maximum of the difference would therefore occur at $R>0$ and $t>0$, where
$Q_R=-A/R^2$ and $Q_t\ge\vep$.  This contradicts \eqref{eq:energy-distance-tail-differential}, since
\begin{equation}
Q_t\le\frac{A(2\mathcal M_2(\mu)-cA)}{R^4}\le0.
\end{equation}
Letting $\vep\downarrow0$ and then allowing arbitrary $T$ proves \eqref{eq:energy-distance-tail-barrier}.  Since
\begin{equation}
\frac R2m(R,t)\le Q(R/2,t),
\qquad
\int_{|x|>R}|x|\ud\rho_t=Rm(R,t)+Q(R,t),
\end{equation}
the other two tail estimates follow.

Integrating the bound $m(R,t)\le\min\{1,4A/R^2\}$ by layer cake, split at $R=2\sqrt A$, proves \eqref{eq:energy-distance-uniform-moments}.  Finally, bounded speed gives
\begin{equation}
\rho_t(\{|x|>R\})\le\rho_0(\{|x|>R/2\})\qquad\text{for }R\ge4t.
\end{equation}
Splitting the layer-cake formula for $\mathcal M_2(\rho_t)$ at $1$ and $1+4t$, the three resulting contributions are at most $1$, $8A\log(1+4t)$, and $4\mathcal M_2(\rho_0)$, respectively.  This proves \eqref{eq:energy-distance-second-moment-growth}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:subquadratic-transport-compactness}]
At $q=1$, \Cref{prop:energy-distance-tails} bounds every moment of order less than two. Choosing an exponent strictly between $b$ and two gives uniform integrability of the $b$th moments. We prove the analogous bound for radial data at every $0<q<2$.

Translate the common center to zero and write $s=2-q$, $\alpha=d+q-2>0$. Let $\upsilon_{d-1}$ be the uniform probability on the unit sphere and set
\begin{equation}
 g_q(r,a)=q\int_{\mathbb S^{d-1}}(r-a\omega\cdot e)|re-a\omega|^{q-2}\ud\upsilon_{d-1}(\omega),
 \qquad P_r(y)=\int_{B_r}|x-y|^{-s}\ud x,
\end{equation}
where $e$ is any unit vector, $r>0$, and $a\ge0$. The angular singularity is integrable, since $d+q>2$. The distributional identity
$\operatorname{div}(q x|x|^{q-2})=q\alpha|x|^{-s}$ and radial symmetry give
\begin{equation}\label{eq:radial-force-ball-potential}
 g_q(r,a)=\frac{q\alpha}{|\mathbb S^{d-1}|r^{d-1}}P_r(ae),
 \qquad \frac{g_q(r,a)}{q r^{q-1}}=\frac{P_r(ae)}{P_r(0)}.
\end{equation}
Indeed, integrate the radial divergence equation from zero to $r$. Its flux at zero vanishes, including when $a=0$, because $\alpha>0$; continuity then gives the formula at every positive radius. This also justifies the formula on the source sphere without assuming differentiability there.

The function $P_r$ is radial and nonincreasing in $|y|$: layer cake writes it as a positive integral of intersection volumes of two balls, each nonincreasing in the separation of their centers. Thus $0\le g_q(r,a)\le q r^{q-1}$. Put
\begin{equation}
 c_0=\frac12\int|e-\omega|^q\ud\upsilon_{d-1}(\omega).
\end{equation}
Symmetry and homogeneity of the averaged distance potential give
$g_q(r,r)=q c_0r^{q-1}$. Jensen's inequality gives
$0<c_0\le2^{q/2-1}<1$. Consequently, if
$h_q(r,a)=g_q(r,a)/(q r^{q-1})$, then
\begin{equation}\label{eq:radial-normalized-pair-gap}
 0\le h_q\le1,\qquad
 a\ge r\Longrightarrow h_q(r,a)\le c_0,\qquad
 h_q(r,a)+h_q(a,r)\le1+c_0.
\end{equation}

We also need a second-order estimate on the target contribution. For $|y|\le r/2$, differentiation of the translated ball gives
\begin{equation}
 \|D^2P_r(y)\|_{\mathrm{op}}
 \le s2^{s+1}|\mathbb S^{d-1}|r^{d-s-2}.
\end{equation}
The derivatives are boundary integrals, where the kernel is smooth; hence its singularity inside the ball causes no difficulty. Since $\nabla P_r(0)=0$ and $P_r(0)=|\mathbb S^{d-1}|r^\alpha/\alpha$, Taylor's formula, followed by the bound $0\le P_r(y)\le P_r(0)$ when $|y|>r/2$, gives
\begin{equation}\label{eq:radial-target-error}
 g_q(r,a)\ge q r^{q-1}\left(1-C_{d,q}\frac{a^2}{r^2}\right),
 \qquad C_{d,q}=\max\{4,s\alpha2^s\}.
\end{equation}

Uniqueness preserves radiality. Denote the radial laws of $\rho_t$ and $\mu$ by $\nu_t$ and $\vartheta$. Their radial velocity is
$v_r(r,t)=\int g_q(r,a)\ud(\nu_t-\vartheta)(a)$. For $R>0$ define
\begin{equation}
 Q(R,t)=\int\frac{(r^{2-q}-R^{2-q})_+}{2-q}\ud\nu_t(r),
 \qquad m(R,t)=\nu_t((R,\infty)).
\end{equation}
The weighted hinge is chosen so that its derivative contains the normalized force in \eqref{eq:radial-normalized-pair-gap}. Since $|r^{1-q}v_r|\le q$, it is $q$-Lipschitz along characteristics. Every sphere has zero mass at finite time. Differentiation under the integral, or smooth approximation of the hinge, therefore gives
\begin{equation}
 Q_R=-R^{1-q}m,\qquad
 Q_t=\int_{r>R}r^{1-q}v_r(r,t)\ud\nu_t(r).
\end{equation}
The right sides are continuous for $R>0$, using the characteristic representation and sphere-nullness. Thus the derivatives hold pointwise, with one-sided time derivatives at endpoints of bounded intervals.

The source contribution with one radius at most $R$ is at most $qm(1-m)$. Symmetrization and \eqref{eq:radial-normalized-pair-gap} bound the contribution with both radii above $R$ by $q(1+c_0)m^2/2$. The target estimate \eqref{eq:radial-target-error} yields
\begin{equation}\label{eq:radial-hinge-inequality}
 Q_t\le qm\left(-c m+C_{d,q}\mathcal M_2(\mu)R^{-2}\right),
 \qquad c=(1-c_0)/2>0.
\end{equation}
Set
\begin{equation}
 A=\max\left\{\frac1q\left(\frac q2\right)^{2/(2-q)}\mathcal M_2(\rho_0),
                  \frac{C_{d,q}\mathcal M_2(\mu)}{cq}\right\}.
\end{equation}
Maximizing $(u^{2-q}-1)/((2-q)u^2)$ for $u\ge1$ gives
$Q(R,0)\le AR^{-q}$. Compare $Q$ on $[0,T]$ with
$AR^{-q}+\varepsilon(1+t)$. At an interior first contact,
$Q_R=-qAR^{-q-1}$, so $m=qA/R^2$, and \eqref{eq:radial-hinge-inequality} gives $Q_t\le0$, whereas contact requires $Q_t\ge\varepsilon$. Near zero the barrier dominates the uniformly bounded finite-time moment of order $2-q$; at infinity the finite-time second-moment bound makes $Q\to0$ uniformly. The comparison may therefore be made on a compact interval of radii and then exhausted. Letting $\varepsilon\downarrow0$ gives
\begin{equation}\label{eq:radial-uniform-tail-bounds}
 Q(R,t)\le AR^{-q},\qquad
 m(R,t)\le BR^{-2},\qquad
 \int_{|x|>R}|x|\ud\rho_t(x)\le\frac{2B}{R},
 \quad B=\frac{(2-q)2^q A}{1-2^{q-2}}.
\end{equation}
For the middle estimate, evaluate the hinge at $R/2$; the last follows by layer cake. Integrating $m(R,t)\le\min\{1,BR^{-2}\}$ gives
\begin{equation}
 \sup_{t\ge0}\mathcal M_b(\rho_t)\le\frac2{2-b}B^{b/2},\qquad 0<b<2.
\end{equation}
These estimates refer to the common center; translating it changes none of the uniform-integrability conclusions.

In both cases tightness and uniform integrability of a moment strictly above $b$ imply relative $W_b$ compactness. The same argument shows that narrow convergence on the orbit closure implies $W_b$ convergence. Every limit is critical by \eqref{conditions}. Choose a moment order strictly between $q$ and two. Its uniform bound gives convergence of the pair integrals defining the energy under narrow convergence, and hence \eqref{eq:compact-omega-energy-level}.
\end{proof}

\section{Convergence to the target}\label{rigidity}
\subsection{Two criteria for identifying a limit point}
We recall two consequences of the static theory. Throughout this subsection $d+q>2$. The first, \cite[Proposition~6.1]{RSW}, allows us to use the sign of the divergence on a portion of the support of the limiting measure.
\begin{proposition}[A property of Lagrangian critical points]\label[proposition]{thm:exp}
Let $2<d+q\le4$. If a probability measure $\sigma$ is Lagrangian critical and
has finite extended energy, then
\begin{equation}
              \sigma=\mu\quad\text{or}\quad
              \sigma\{N\sigma>N\mu\}>0 .
\end{equation}
When $2<d+q\le3$ and $I_s(\sigma)<\infty$ only equality is possible.
\end{proposition}
Here the field is assumed defined $\sigma$-a.e. The moment needed
at infinity for $q>1$ follows from finite extended energy by the
cosine identity, or the annular lower bound in \Cref{tails}.

The second, \cite[Corollary~6.2]{RSW}, applies also when $d+q>4$. Let
$2m<d+q\le2m+2$ with $m\ge1$ an integer, and set $b=2m-q\in(0,d)$.
Let $\sigma$ be a Lagrangian critical point of finite extended energy. Assume that
\begin{equation}\label{diff}
 \begin{gathered}
  \sigma\text{ gives zero mass to every Lipschitz graph of dimension }d-1,\\
  \int |x-y|^{-b}\ud(\sigma+\mu)(y)<\infty
                   \quad\text{for }\sigma\text{-a.e. }x .
 \end{gathered}
\end{equation}
Then $\sigma=\mu$. The graph condition is imposed in all orthonormal coordinates. It permits differentiation of the critical point equation along a set of full $\sigma$-measure. We will also use this argument in \Cref{rough}.
\subsection{Entropy and convergence to the target}
We now use the evolution of the entropy $\operatorname{Ent}(\rho)\coloneqq\int_{\R^d}\rho\log\rho\ud x$ to obtain additional information on at least one $\omega$-limit point. The change of variables formula along the characteristics gives
\begin{equation}\label{entropy}
 \frac{\mathrm{d}}{\mathrm{d}t}\operatorname{Ent}(\rho_t)=-q\alpha
       \left(I_s(\rho_t)-\int N\mu\ud\rho_t\right).
\end{equation}
Indeed, by the change of variables formula, for $\rho_0$-a.e. $x$,
\begin{equation}
 \log\rho_t(X_t(x))=\log\rho_0(x)-\int_0^t\Div v_u(X_u(x))\ud u.
\end{equation}
The divergence is bounded on bounded time intervals. To check integrability, choose $0<\gamma<q/2$ and $1<r<\infty$ with $r\le p$. We have
\begin{align}
 \int\rho_t\log^+\rho_t\ud x&\le\frac1{r-1}\|\rho_t\|_{L^r}^r,\\
 \int_{\rho_t\le1}\rho_t\log\frac1{\rho_t}\ud x
 &\le\int|x|^\gamma\ud\rho_t(x)+\int e^{-1-|x|^\gamma}\ud x\le C.
\end{align}
Here we used $\sup_{a>0}(-a\log a-ba)=e^{-1-b}$ and \Cref{thm:tail}. Integrating in $x$ against $\rho_0$, then using $(X_u)_\#\rho_0=\rho_u$, gives
\begin{align}
 \operatorname{Ent}(\rho_T)-\operatorname{Ent}(\rho_0)
 &=-\int_0^T\int\Div v_u\ud\rho_u\ud u\notag\\
 &=-q\alpha\int_0^T I_s(\rho_u)\ud u
 +q\alpha\int_0^T\int N\mu\ud\rho_u\ud u.
\end{align}
This proves \eqref{entropy}. Adding the negative part of the entropy at time $T$ to both sides, we obtain
\begin{equation}
 H(T)+q\alpha\int_0^T I_s(\rho_u)\ud u
 \le 1+C+\operatorname{Ent}(\rho_0)+q\alpha T\|N\mu\|_\infty.
\end{equation}

The same calculation gives information about the critical points seen on averaging in time. Let $\mathcal K$ be the narrow closure of the orbit and write
\begin{equation}
 \Pi_T=\frac1T\int_0^T\delta_{\rho_t}\ud t\in\mathcal P(\mathcal K).
\end{equation}
For any weak limit $\Pi$ of these measures as $T\to\infty$,
\begin{equation}\label{eq:energy-distance-occupation-riesz}
 \Pi(\omega(\rho_0))=1,\qquad
 \int_{\mathcal K}I_s(\sigma)\ud\Pi(\sigma)
 \le\int_{\mathcal K}\int N\mu\ud\sigma\ud\Pi(\sigma)
 \le\|N\mu\|_\infty .
\end{equation}
Indeed, $\mathcal K$ is compact by \Cref{thm:tail}, and the orbit lies eventually in every neighborhood of $\omega(\rho_0)$. For the second assertion, integration of \eqref{entropy} gives
\begin{equation}
 \int_{\mathcal K}\left(I_s(\sigma)-\int N\mu\ud\sigma\right)\ud\Pi_T(\sigma)
 =\frac{\operatorname{Ent}(\rho_0)-\operatorname{Ent}(\rho_T)}{q\alpha T}
 \le \frac CT.
\end{equation}
For example, when $q=1$ we may take
\begin{equation}
 C=\frac{\operatorname{Ent}(\rho_0)+\log\int_{\R^d}e^{-|x|}\ud x+4\sqrt A}{d-1}
\end{equation}
by nonnegativity of the entropy relative to the density proportional to $e^{-|x|}$ and \eqref{eq:energy-distance-uniform-moments}. Since $I_s$ is lower semicontinuous by truncation and $N\mu$ is bounded and continuous, we obtain \eqref{eq:energy-distance-occupation-riesz} by passing to the limit along the defining subsequence. In particular, there is at least one limit point with finite $I_s$. The corresponding assertion for every $\omega$-limit point does not follow from this argument. For $d\ge3$ and $q=1$, even finiteness of $I_1$ and criticality together do not characterize the target, as seen from the spherical examples of \cite[Proposition~E.1]{RSW}.

\begin{corollary}[A sufficient condition for convergence to the target]\label[corollary]{ac}
Suppose that $d+q>2$. If some $\omega$-limit point satisfies \eqref{diff}, then \eqref{goal} holds. In particular, it suffices that one $\omega$-limit point be absolutely continuous, without any further moment assumption on this measure. Consequently, if \eqref{goal} fails, then
\begin{equation}
                 \lim_{t\to\infty}\int \rho_t\log^+\rho_t=+\infty .
\end{equation}
When $3<d+q\le4$, failure also forces at least one $\omega$-limit point to give
positive mass to a Lipschitz graph of dimension $d-1$.
In the plane, $1<q<2$, every $\omega$-limit point must do so.
\end{corollary}
\begin{proof}
By \eqref{conditions} every limit point is Lagrangian critical and has extended energy $E_\infty$. Thus, if one of them satisfies \eqref{diff}, it equals $\mu$ by \cite[Corollary~6.2]{RSW}, whence $E_\infty=0$.
If $\sigma\ll\mathcal L^d$, the graph condition is immediate. For the other condition in \eqref{diff}, we have, since $b<d$,
\begin{equation}
 \int_{B_R}\int|x-y|^{-b}\ud(\sigma+\mu)(y)\ud x
 \le 2\left(|B_R|+\int_{B_1}|z|^{-b}\ud z\right)<\infty .
\end{equation}
Thus the inner integral is finite Lebesgue-a.e., hence $\sigma$-a.e.

Suppose now that $\int\rho_{t_j}\log^+\rho_{t_j}\ud x\le M$ with $t_j\to\infty$. Passing to a subsequence, let $\rho_{t_j}\rightharpoonup\sigma$. For every open set $O$ and $L>1$,
\begin{align}
 \sigma(O)&\le\liminf_{j\to\infty}\rho_{t_j}(O)\notag\\
 &\le L|O|+\frac1{\log L}\liminf_{j\to\infty}
 \int_{\{\rho_{t_j}>L\}}\rho_{t_j}\log\rho_{t_j}\ud x\le L|O|+\frac M{\log L}.
\end{align}
Given a Lebesgue-null set, we may first take the infimum over its open neighborhoods and then let $L\to\infty$. This proves absolute continuity. Finally, a limit point of finite $I_s$ furnished by \eqref{eq:energy-distance-occupation-riesz}
satisfies the second line of \eqref{diff} for $m=1$. If $q>1$ this
holds at every limit by the uniform inverse-potential bound \eqref{strongpot} and lower semicontinuity.
\end{proof}

\begin{corollary}\label[corollary]{conditional-transport}
Under the assumptions of \Cref{thm:subquadratic-transport-compactness}, suppose that
$\liminf_{t\to\infty}\int\rho_t\log^+\rho_t<\infty$.
Then $\mmd_q(\rho_t,\mu)\to0$ and $W_b(\rho_t,\mu)\to0$ for every $1\le b<2$. In particular, it suffices that $\sup_t\|\rho_t\|_{L^p}<\infty$.
\end{corollary}
\begin{proof}
By \Cref{ac} the only narrow limit point is $\mu$. The conclusion now follows from \Cref{thm:subquadratic-transport-compactness}. For the last assertion, use $\log r\le r^{p-1}/(p-1)$ for $r\ge1$ and $1<p<\infty$, and the direct bound for $p=\infty$.
\end{proof}
\subsection{Localization along characteristics}
\begin{proof}[Proof of \Cref{positive} for $d+q>2$]
Suppose first that $2<d+q\le3$. Applying \Cref{thm:exp} to a limit point of finite $I_s$ given by \eqref{eq:energy-distance-occupation-riesz}, we obtain $\sigma=\mu$. It follows from \eqref{conditions} that $E_\infty=0$, as desired.

Suppose next that $3<d+q\le4$ and $E_\infty>0$. By \eqref{conditions} and \Cref{thm:exp}, for every $\omega$-limit point $\sigma$ we have $\sigma(\{\Div v_\sigma>0\})>0$. In particular, there exist concentric balls $B'\Subset B$ and constants $a,m>0$ such that for all $\rho$ in a narrow neighborhood of $\sigma$, we have
\begin{equation}
               \rho(B')>2m,\qquad \Div v_\rho>a\quad\text{on }B.
\end{equation}
Indeed, we choose a point in $\supp\sigma$ where $N\sigma>N\mu$ and truncate the kernel $|\cdot|^{-s}$ from above at a sufficiently large height. The resulting potential is jointly continuous in the point and the measure, and $N\mu$ is continuous. The assertion for $B'$ follows from lower semicontinuity of the mass of an open set.

By compactness of the $\omega$-limit set, we may choose $a,m>0$ uniformly and retain only finitely many pairs of balls. More precisely, there exists $\eta>0$ such that, for all sufficiently large $t$, if
\begin{equation}\label{stay}
                       \int_t^{t+L}\sqrt{D(u)}\ud u<\eta ,
\end{equation}
then the preceding two inequalities hold with the same pair of balls for every $\rho_u$, $u\in[t,t+L]$. To see this, we cover the $\omega$-limit set by finitely many balls in $d_{\rm BL}$ of half the radii of the above neighborhoods. For all sufficiently large times the trajectory belongs to their union. It suffices to take $\eta$ smaller than the least of these radii, since $d_{\rm BL}(\rho_t,\rho_u)$ is bounded by the left-hand side of \eqref{stay}.

Let $X_{t,u}$ denote the characteristic map from time $t$ to time $u$. By Minkowski's inequality and the pushforward relation $(X_{t,u})_\#\rho_t=\rho_u$,
\begin{equation}
 \left\|\sup_{t\le u\le t+L}|X_{t,u}-\Id|\right\|_{L^2(\rho_t)}
 \le\int_t^{t+L}\|v_u\circ X_{t,u}\|_{L^2(\rho_t)}\ud u
 =\int_t^{t+L}\sqrt{D(u)}\ud u.
\end{equation}
Set $h=\operatorname{dist}(B',\partial B)$ and decrease $\eta$ so that $\eta<\sqrt m\,h$ for every pair. If $A=\{x\in B':X_{t,u}(x)\in B\ \text{for all }t\le u\le t+L\}$, then
\begin{equation}
 \rho_t(B'\setminus A)\le\frac1{h^2}
 \int\sup_{t\le u\le t+L}|X_{t,u}(x)-x|^2\ud\rho_t(x)
 \le\frac{\eta^2}{h^2}<m .
\end{equation}
Hence $\rho_t(A)>m$. On the other hand, the Jacobian formula gives
\begin{equation}
 |B|\ge |X_{t,t+L}(A)|
 =\int_A\exp\left(\int_t^{t+L}\Div v_u(X_{t,u}(x))\ud u\right)\ud x
 \ge e^{aL}|A|.
\end{equation}
Consequently,
\begin{equation}
 \rho_t\left(A\cap\left\{\rho_t<\frac{me^{aL}}{2|B|}\right\}\right)
 \le\frac{me^{aL}}{2|B|}|A|\le\frac m2.
\end{equation}

For $0<b<1$ introduce the upper quantile
\begin{equation}
 Q_b(t)=\sup\{z\ge0:\rho_t\{\log^+\rho_t\ge z\}\ge b\}.
\end{equation}
Since $bQ_b(t)\le H(t)-1$, the quantile is finite. Its measurability follows by testing rational levels with a jointly measurable representative of the density. Under \eqref{stay} the preceding estimate implies
\begin{equation}
 \rho_t\left\{\log^+\rho_t\ge aL+\log\frac{m}{2|B|}\right\}\ge\frac m2,
 \qquad aL\le Q_{m/2}(t)+\log\frac{2|B|}m.
\end{equation}
In particular, taking the maximum over the finitely many pairs of balls, we obtain
\begin{equation}
 L\le C(1+Q_b(t)),\qquad b=m/2.
\end{equation}
This already rules out finite length, since otherwise \eqref{stay} would hold for some fixed $t$ and every $L>0$.

To quantify the amount of dissipation required by this concentration, we choose the length of the time interval as a function of the initial density on the interval. Setting $l(t)=2C(1+Q_b(t))$, we have
\begin{equation}
 \int_t^{t+l(t)}\sqrt{D(u)}\ud u\ge\eta.
\end{equation}
We claim that for every sufficiently large $T$,
\begin{equation}\label{budget}
 \frac{1}{1+Q_b(T)}+\int_T^\infty\frac{\ud t}{(1+Q_b(t))^2}
       \le C'\big(E(T)-E_\infty\big).
\end{equation}
Indeed, applying the Cauchy--Schwarz inequality with $t=T$ gives
\begin{equation}
 \frac{\eta^2}{l(T)}\le\int_T^{T+l(T)}D(u)\ud u\le E(T)-E_\infty .
\end{equation}
For the second term, we set $f=\mathbf1_{[T,\infty)}\sqrt D$ and denote by $Mf$ the uncentered Hardy--Littlewood maximal function on the line. Since $\eta/l(t)\le Mf(t)$ for $t\ge T$, we have
\begin{equation}
 \eta^2\int_T^\infty\frac{\ud t}{l(t)^2}
 \le \int_{\R}(Mf)^2\ud t
 \le 24\int_{\R}f^2\ud t=24(E(T)-E_\infty).
\end{equation}
For completeness, cover a compact subset of $\{Mg>u\}$ by finitely many intervals with average of $|g|$ greater than $u$. Select disjoint intervals in order of decreasing length, discarding at each step those that meet the one selected. The triples of the selected intervals cover the compact set. Thus $|\{Mg>u\}|\le 3\|g\|_1/u$. Since $M(f\mathbf1_{\{f\le u/2\}})\le u/2$, it follows that
\begin{align}
 \int_{\R}(Mf)^2\ud t
 &=2\int_0^\infty u|\{Mf>u\}|\ud u\notag\\
 &\le12\int_0^\infty\int_{\{f>u/2\}}f(t)\ud t\ud u
 =12\int_{\R} f(t)\int_0^{2f(t)}\ud u\ud t=24\|f\|_2^2.
\end{align}
This proves \eqref{budget}. Since $b(1+Q_b(t))\le H(t)$, we obtain
\begin{equation}
 \int_T^\infty\frac{\ud t}{H(t)^2}\le
 \frac{C'}{b^2}(E(T)-E_\infty)<\infty,
\end{equation}
as desired.
\end{proof}

Why do we need to localize the argument to a set of characteristics? In view of \eqref{entropy}, a natural question is whether the integral of $\Div v_\sigma$ against a critical measure $\sigma$ must be positive if $\sigma\ne\mu$. In fact, for every $\varepsilon>0$ and $3<d+q\le4$ there are a strictly positive Schwartz target and a critical probability with smooth positive density on a connected compact hypersurface for which
\begin{equation}\label{eq:mean-sign}
 \sigma\{\Div v_\sigma<0\}>1-\varepsilon,\qquad
 \int\Div v_\sigma\ud\sigma<0.
\end{equation}
For $d+q<4$ one can take the unit sphere. At $d=3$, $q=1$ the construction instead uses a surface containing a flat disk and the biharmonic equation on either side of the disk. We give the constructions in Section~S3 of the supplement. They answer the question about the sign of the integral. For an initial datum of full support they cannot be limits along the full time axis by \Cref{onelevel,new-two}.

\subsection{\texorpdfstring{The one-dimensional problem for $0<q\le1$}{The one-dimensional problem for 0<q≤1}}\label{one}
For completeness, at $d=q=1$ the quantile argument of \cite{quantile}
gives convergence for bounded densities with finite second moments.
Indeed, let $Q_t$ and $Q_\mu$ be the increasing quantile functions
and $A_\mu$ the continuous target distribution function. The
order-preserving characteristic map transports $Q_0(u)$ to $Q_t(u)$.
The fraction of source mass to its left remains $u$ for almost every
$u\in(0,1)$, by atomlessness. Hence
\begin{equation}
 \dot Q_t(u)=2(u-A_\mu(Q_t(u))).
\end{equation}
There are at most countably many levels at which $A_\mu$ is constant on a nontrivial interval. At every other level $u\in(0,1)$ the right-hand side vanishes only at $Q_\mu(u)$, and
\begin{equation}
 \frac{\mathrm d}{\mathrm dt}|Q_t(u)-Q_\mu(u)|^2
 =-4(Q_t(u)-Q_\mu(u))(A_\mu(Q_t(u))-A_\mu(Q_\mu(u)))\le0.
\end{equation}
By uniqueness the solution cannot cross $Q_\mu(u)$. Thus $Q_t(u)$ has a monotone limit, necessarily $Q_\mu(u)$, since otherwise its derivative has a nonzero limit. Coupling by the same uniform parameter and using dominated convergence, we obtain
\begin{equation}
 W_2^2(\rho_t,\mu)\le\int_0^1|Q_t(u)-Q_\mu(u)|^2\ud u\longrightarrow0,
 \qquad |Q_t-Q_\mu|^2\le 2|Q_0|^2+2|Q_\mu|^2\in L^1(0,1).
\end{equation}
In particular \eqref{goal} follows from \eqref{eq:energy} and uniform integrability.

We conclude this section by recalling the example of nested intervals from \cite[Proposition~5.19]{RSW} for $d=1$ and $0<q<1$. The distinction between the pointwise equation for the characteristics and the symmetrized weak formulation is important in this example.
Let $a=(1+q)/2$ and take the probability density proportional to
$(R^2-x^2)^{-a}$ on $(-R,R)$ and zero outside. It belongs to
$L^p$ exactly for $1\le p<1/a$. Its force is zero in the interior.
By scaling, it suffices to take $R=1$. The substitution $y=(x+u)/(1+xu)$ gives
\begin{equation}
 \int_{-1}^1 \operatorname{sgn}(x-y)|x-y|^{q-1}(1-y^2)^{-a}\ud y
 =-(1-x^2)^{q-a}\int_{-1}^1
        \operatorname{sgn}(u)|u|^{q-1}(1-u^2)^{-a}\ud u=0 .
\end{equation}
The scale factors in $1+xu$ cancel because $2a=1+q$. Using
radii $r<R$ for source and target respectively gives a constant
trajectory on source labels with strictly positive energy, hence a
stationary solution for the flux formed with the pointwise force.
If one defines the source term by
symmetrizing before integration, the test with derivative $x$ on
the source support gives
\begin{equation}
 \frac12\iint(x-y)F(x-y)\ud\rho(x)\ud\rho(y)
      =\frac q2\iint |x-y|^q\ud\rho(x)\ud\rho(y)>0
\end{equation}
instead of zero. The target term is absolutely integrable since its
density is bounded near the smaller interval. Thus, these examples
are only asserted for the material equation. They do not settle
selection from bounded data in that range.

\subsection{Dependence of the limiting energy on the exponent}\label{rough}
For $d=2$, \Cref{positive} gives $E_\infty=0$ at $q=1$. It is natural to ask whether $E_\infty$ can be bounded away from zero along a sequence of exponents approaching $1$ from above. We answer this question in the negative, uniformly over the initial datum and over bounded sets of targets in the sense made precise below. We treat simultaneously the analogous question for $d=3$ and $q\downarrow0$. In this case it is important to divide the energy by $q$. The role of \Cref{thm:tail} is to identify the energy of the critical point selected for each fixed exponent before passing to the limit in the exponent.

\begin{theorem}\label[theorem]{thm:rough}
Let $d\in\{2,3\}$, $p>d$, and let $\mu$ range over probability
densities with $\|\mu\|_p+\int |x|^2\ud\mu(x)\le C$. Then
\begin{equation}\label{uniform}
       \lim_{q\downarrow3-d}\sup_{\mu}\sup_{\rho_0}
                   \frac{E_\infty(q,\mu,\rho_0)}q=0 .
\end{equation}
The initial density may be any admissible density for the given
power, with no bound on its norm or second moment. The same limit
holds with the quotient replaced by
$\limsup_{t\to\infty}|\int f\ud(\rho_t-\mu)|$ for each $f\in C_c^\infty$.
\end{theorem}

\begin{proof}
For each $q$ choose a critical limit $\sigma$ by \eqref{entropy}
with $I_s(\sigma)\le 1+\|N\mu\|_\infty\le C'$, uniformly by $p>d$.
Indeed, one can take arbitrarily large times with this upper bound,
integrating \eqref{entropy} and using its lower bound for fixed data.
The full limiting energy is $\ext_q(\sigma\mid\mu)$ by \eqref{conditions}.
We record enough tail control to pass to the endpoint.

\smallskip\noindent\emph{A weighted dilation test.}
We use $A_i$ from \Cref{thm:tail}, $r=|x|$, $t=|y|$,
\begin{equation}
 k_q(x,y)=r^q+t^q-|x-y|^q,\qquad
 H_q(x,y)=r^q-q^{-1}x\cdot F(x-y).
\end{equation}
Thus, $H_q(x,y)+H_q(y,x)=k_q(x,y)$. We test criticality
against $xw(r)$, $w(r)=\min(r,T)^\beta$, $T\ge1$, with small
$\beta>0$. After symmetrization,
\begin{equation}\label{wstat}
 \tfrac12\iint\big(w(r)H_q(x,y)+w(t)H_q(y,x)\big)\ud\sigma(x)\ud\sigma(y)
       =\iint w(r)H_q(x,y)\ud\sigma(x)\ud\mu(y).
\end{equation}
For justification first multiply $w$ by a radial cutoff at radius
$S$ with derivative bounded by $C/S$. For fixed $T,q$ the
symmetrized integrand on neighboring annuli is bounded by $C_{T,q}2^{iq}$,
since the weight difference absorbs the singularity as in
\eqref{eq:near}. On separated annuli use \eqref{eq:cross}.
The annular lower bound \eqref{eq:kernel} also holds for extended
energy by the same cosine proof, so these bounds are integrable.
The target terms are integrable by the estimates below. Thus, one
can let $S\to\infty$.

In the plane let $1<q\le9/8$. In \eqref{eq:split} use
$\sqrt{w}$ in place of its weight and $\sigma$ in place of
$\rho$. The left side there is zero. All weight-ratio and difference
bounds following that formula hold with $\beta/2$ in place of
$\delta$, since $\log w(e^u)$ is $\beta$-Lipschitz in $u$.
The constants in \eqref{eq:kernel}--\eqref{eq:near} are uniform on
$[1,9/8]$ by their proofs. Absorption followed by Young's inequality
therefore gives
\begin{equation}
 \sum_i w(2^i)2^{iq}\sigma(A_i)^2
 \le C\sum_i w(2^i)
     \left(\sum_j2^{-\lambda|i-j|}2^{jq/2}\mu(A_j)\right)^2
 \le C'\sum_j w(2^j)2^{jq}\mu(A_j)^2\le C''.
\end{equation}
Indeed, for $\lambda=\min(q/2,1-q/2)$, choose $\beta$ small enough that $\beta<\lambda$ and $q+\beta<2$ uniformly on the indicated interval. Then
\begin{equation}
 w(2^i)^{1/2}2^{-\lambda|i-j|}
 \le 2^{-(\lambda-\beta/2)|i-j|}w(2^j)^{1/2}.
\end{equation}
Young's inequality on $\mathbb Z$ gives the middle inequality. For the last one, use $\mu(A_j)^2\le\mu(A_j)$ and $w(2^j)2^{jq}\le C(1+2^{2j})$. Letting $T\to\infty$, we obtain uniformly small tails of the energy by \eqref{eq:kernel}. Also
\begin{equation}
 \sum_{i\ge0}2^{i/3}\sigma(A_i)
 \le\left(\sum_{i\ge0}2^{i(2/3-q-\beta)}\right)^{1/2}
 \left(\sum_{i\ge0}2^{i(q+\beta)}\sigma(A_i)^2\right)^{1/2}\le C .
\end{equation}

For dimension three take $0<q\le1/8$. The lower bound from
\eqref{eq:kernel} need not be uniform as $q\downarrow0$.
Instead, for $r\ge t>0$ we have $k_q\ge(1-q)t^q$ by concavity and
\begin{equation}
  w(r)H_q(x,y)+w(t)H_q(y,x)
  =w(t)k_q+(w(r)-w(t))H_q(x,y)\ge\tfrac12 w(t)t^q.
\end{equation}
For $r\ge2t$, differentiation away from zero gives $|H_q(x,y)|\le Cr^{q-1}t$ uniformly.
We divide the error by $w(t)t^q$ to bound it by
$C\beta\log(r/t)(r/t)^{-3/4}$ for $\beta\le1/8$.
If $t\le r\le2t$, use
\begin{equation}
 w(r)-w(t)\le C\beta w(t)|x-y|/t,\qquad
 |H_q|\le r^q+r|x-y|^{q-1}.
\end{equation}
The error is then at most $C\beta w(t)t^q$ also in this case.
Hence, the left side of \eqref{wstat} is bounded below by
\begin{equation}
 \tfrac14\iint w(\min(r,t))\min(r,t)^q\ud\sigma(x)\ud\sigma(y).
\end{equation}
The right side of \eqref{wstat} is bounded uniformly in $T$.
For $r\le2$ this follows by H\"older. For $r>2$ and $t<r/2$
use $Cr^{q-1}t$, which after multiplication by $w(r)$ gives a
bounded integral. For $t\ge r/2$ let $m_r=\mu\{t\ge r/2\}\le Cr^{-2}$.
With $D_p=3(1-1/p)>2$,
\begin{equation}
 \int_{t\ge r/2}|H_q(x,y)|\ud\mu(y)
           \le C\left(r^qm_r+r m_r^{1-(1-q)/D_p}\right).
\end{equation}
Indeed, if $m_r>0$, put $a=m_r^{1/D_p}$. By H\"older's inequality,
\begin{align}
 \int_{t\ge r/2}|x-y|^{q-1}\ud\mu(y)
 &\le \|\mu\|_p\left(\int_{|z|\le a}|z|^{-(1-q)p'}\ud z\right)^{1/p'}
     +a^{q-1}m_r\notag\\
 &\le C a^{D_p+q-1}+a^{q-1}m_r
 \le C m_r^{1-(1-q)/D_p}.
\end{align}
For $m_r=0$ there is nothing to prove. Taking also $\beta<1-2/D_p$, we get
\begin{equation}
 w(r)\left(r^qm_r+r m_r^{1-(1-q)/D_p}\right)
 \le C\left(r^{q+\beta-2}+r^{\beta-1+2(1-q)/D_p}\right)\le C.
\end{equation}
Let $T\to\infty$ and restrict the lower bound to $r,t>L\ge1$. We find
\begin{equation}
 L^{q+\beta}\sigma\{|x|>L\}^2\le C,\qquad
 \int |x|^{\beta/4}\ud\sigma(x)
 \le 1+C\beta\int_1^\infty L^{-1-\beta/4-q/2}\ud L\le C'.
\end{equation}
In what follows take $q<\beta/8$.

\smallskip\noindent\emph{Passage to the endpoint.}
Along any sequence of such data with $q\downarrow3-d$ extract
narrowly convergent subsequences of both measures. We denote their limits by
$\sigma_*,\mu_*$. The target retains its bounds by weak compactness
and lower semicontinuity. We have $I_{d-1}(\sigma_*)\le C'$ and
\begin{equation}
       (x|x|^{1-d})*(\sigma_*-\mu_*)=0
                                   \quad\sigma_*\text{-a.e.}
\end{equation}
To prove these assertions, write $q_j\downarrow3-d$, $s_j=2-q_j$, and denote the corresponding measures by $\sigma_j,\mu_j$. For each $M<\infty$ the functions $\min\{M,|z|^{-s_j}\}$ converge uniformly on compact sets to $\min\{M,|z|^{1-d}\}$. By tightness,
\begin{equation}
 \iint\min\{M,|x-y|^{1-d}\}\ud\sigma_*^{\otimes2}
 =\lim_{j\to\infty}\iint\min\{M,|x-y|^{-s_j}\}\ud\sigma_j^{\otimes2}\le C'.
\end{equation}
Let $M\to\infty$. Next, for $\varphi\in C_c(\R^d;\R^d)$, we have
\begin{equation}
 0=\iint\varphi(x)\cdot\frac{x-y}{|x-y|^{s_j}}\ud(\sigma_j-\mu_j)(y)\ud\sigma_j(x).
\end{equation}
The contribution from $|x-y|\le b$ is bounded in absolute value by
\begin{equation}
 b\|\varphi\|_\infty\left(I_{s_j}(\sigma_j)+
 \||\cdot|^{-s_j}*\mu_j\|_\infty\right)\le C b\|\varphi\|_\infty .
\end{equation}
The same bound holds at the limit. At infinity the growth is at most $|x-y|^{(q_j-1)_+}$ for $|x-y|\ge1$. In dimension three this is bounded for large $j$. In dimension two we take $j$ large enough that $q_j-1$ is less than half a fixed positive order of uniform moment control from the preceding estimates. Thus the contribution from $|y|>R$ tends to zero uniformly in these $j$. Inserting continuous cutoffs at both ends, passing to the limit on the remaining compact set, then sending $b\downarrow0$ and $R\to\infty$, gives the asserted equation.

In the plane \Cref{thm:exp} at $q=1$ identifies the
limit, with finite extended energy by the annular bound or Fatou.
In three dimensions the limiting force is the logarithmic one.
We give the details of the differentiation in \cite[Section~6.1]{RSW} for this kernel. Set $\eta=\sigma_*-\mu_*$, $\lambda=\sigma_*+\mu_*$, $G(z)=z/|z|^2$, and $N_2\nu=|\cdot|^{-2}*\nu$. Since $I_2(\sigma_*)<\infty$ and $N_2\mu_*$ is bounded, we have
\begin{equation}
 \lim_{r\downarrow0}\int_{|x-z|<r}|x-z|^{-2}\ud\lambda(z)=0
 \qquad\text{for }\sigma_*\text{-a.e. }x.
\end{equation}
By Egorov's theorem we may cover a set of full $\sigma_*$-measure by countably many sets $E$ on each of which this limit is uniform and $G*\eta=0$. For $x,y\in E$ put $h=y-x$, $r=|h|$. On $|z-x|\le2r$ we have $|z-y|\le3r$, whence
\begin{align}
 &\frac1r\int_{|z-x|\le2r}|G(y-z)-G(x-z)-\nabla G(x-z)h|\ud\lambda(z)\notag\\
 &\qquad\le C\sum_{w=x,y}\int_{|z-w|\le3r}|z-w|^{-2}\ud\lambda(z)=o(1).
\end{align}
On the complement the quotient of the integrand by $r$ is bounded by $C|x-z|^{-2}$ and tends to zero pointwise for fixed $x$ as $y\to x$. Dominated convergence therefore gives
\begin{equation}
 0=(G*\eta)(y)-(G*\eta)(x)=A(x)(y-x)+o(|y-x|),
 \qquad A(x)=\int\nabla G(x-z)\ud\eta(z).
\end{equation}
If a row of $A(x)$ is nonzero, choose $a\in\mathbb Q^3\setminus\{0\}$ within $|a|/8$ of that row. Group the points according to the row, $a$, and an integer $n$ such that the corresponding remainder is at most $|a||y-x|/8$ for $0<|y-x|<1/n$. In each group, restricted to a ball of diameter less than $1/n$,
\begin{equation}
 |a\cdot(y-x)|\le \tfrac14|a||y-x|.
\end{equation}
Thus projection onto $a^\perp$ represents the group as a Lipschitz graph over a subset of that plane. A bounded piece of such a graph is covered by $O(r^{-2})$ sets of diameter at most $r$. If it carried a submeasure $\nu$ of mass $m>0$, disjointizing this cover and applying Cauchy--Schwarz to the masses would give
\begin{equation}
 \nu^{\otimes2}\{|x-y|\le r\}\ge c m^2 r^2,\qquad
 I_2(\nu)\ge 2cm^2\int_0^1\frac{\ud r}r=\infty.
\end{equation}
This contradicts $I_2(\sigma_*)<\infty$. By countability, $A(x)=0$ $\sigma_*$-a.e. Taking the trace gives $N_2\eta=0$ there, since $\Div G(z)=|z|^{-2}$. Consequently, at these points,
\begin{align}
 \int\frac{|y|^2}{|x-y|^2}\ud\eta(y)
 &=|x|^2N_2\eta(x)-2x\cdot(G*\eta)(x)+\eta(\R^3)=0.
\end{align}
Equivalently,
\begin{equation}
      N_2(|y|^2\sigma_*)=N_2(|y|^2\mu_*)\qquad\sigma_*\text{-a.e.}
\end{equation}
These integrals are finite there since the kernel with weight is
bounded at infinity for fixed $x$. We apply \cite[Theorem~2.2]{Zorii}
to $\mathbf1_{B_R}|y|^2\sigma_*$ and $|y|^2\mu_*$. The first measure
has finite energy and the second finite mass. Domination holds on
the first and hence everywhere. To recover the mass inequality, let $0\le\varphi\in C_c^\infty(\R^3)$ be nonzero. For a finite positive measure $\nu$, Tonelli's theorem and scaling give
\begin{equation}
 \frac1S\int\varphi(x/S)N_2\nu(x)\ud x
 =\int(N_2\varphi)(y/S)\ud\nu(y)\longrightarrow (N_2\varphi)(0)\nu(\R^3).
\end{equation}
Since $0<(N_2\varphi)(0)<\infty$, we obtain $\int_{B_R}|y|^2\ud\sigma_*\le\int|y|^2\ud\mu_*$. Letting $R\to\infty$ proves the second moment bound.

A second application of domination gives $N_2\eta\le0$ everywhere. Choose $\varphi$ even and equal to one near zero. Then $N_2\varphi$ has bounded second derivatives and $\nabla N_2\varphi(0)=0$. Since $\eta(\R^3)=0$,
\begin{align}
 0\le\int\varphi(x/S)(-N_2\eta)(x)\ud x
 &=-S\int\big((N_2\varphi)(y/S)-(N_2\varphi)(0)\big)\ud\eta(y)\notag\\
 &\le\frac C S\int|y|^2\ud\lambda(y)\xrightarrow[S\to\infty]{}0.
\end{align}
Fatou's lemma implies $N_2\eta=0$ Lebesgue-a.e. Taking Fourier transforms away from the origin yields $|\xi|^{-1}\widehat\eta(\xi)=0$ for $\xi\ne0$, and hence $\eta=0$ by continuity.

Finally, in dimension two the uniform energy tail bound just proved
allows truncation to a fixed ball, where $|x-y|^q\to |x-y|$ uniformly.
In dimension three use the signed interaction with kernel
$-(|x-y|^q-1)/(2q)$. At distances $z<1$ its modulus is at most
$|\log z|/2$, uniformly integrable near zero by the inverse-energy
bounds. For $z\ge1$ use $(z^q-1)/q\le z^q\log z\le C_\beta z^{3\beta/16}$
and the uniform $\beta/4$ moment. Between these two cutoffs the
kernel converges uniformly to $-\tfrac12\log z$. The two limiting
laws agree. This proves \eqref{uniform} since the sequence was arbitrary.
For smooth compactly supported tests use \eqref{eq:implantdual},
observing that $c_{d,q}/q$ in \eqref{eq:fourier} is bounded below
by splitting the cosine integral at one.
\end{proof}

\section{Gaussian-type targets and basins of attraction}\label{sec:gaussian-targets}

For suitable Gaussian-type targets, relative entropy supplies an additional monotone quantity. Its derivative contains both a positive Riesz form and the transport commutator associated with the logarithmic derivative of the target. We first give conditions under which this derivative is coercive, and then a small-energy result which does not require the perturbation to be small.

\subsection{Coercivity and convergence rates}
In this section and \Cref{gproof} we follow the Fourier convention of \cite{RSW}, with phase $e^{-2\pi i x\cdot\xi}$. The constant $C^{\mathrm E}_{d,q}$ is specified in \eqref{eq:supp-energy-fourier} below. We use $H$ here for the entropy relative to the target.

Put $s=2-q$ and $\kappa_q=q(d+q-2)$. For a finite real signed measure $\eta$ of zero mass and finite $q$th absolute moment, write
\begin{align}
\mathcal E_q(\eta)&=-\frac12\iint |x-y|^q\ud\eta(x)\ud\eta(y),\label{eq:gaussian-signed-energy}\\
Q_B(\eta)&=\frac12\iint(B(x)-B(y))\cdot\nabla K(x-y)\ud\eta(x)\ud\eta(y),\label{eq:gaussian-commutator}\\
\mathscr R_s(\eta)&=C^{\mathrm R}_{d,s}\int_{\R^d}|2\pi\xi|^{s-d}|\widehat\eta(\xi)|^2\ud\xi,
\qquad C^{\mathrm R}_{d,s}=2^{d-s}\pi^{d/2}\frac{\Gamma((d-s)/2)}{\Gamma(s/2)}.\label{eq:gaussian-riesz-form}
\end{align}
In \eqref{eq:gaussian-commutator}, $B$ is globally Lipschitz and the integrand is assigned value zero on the diagonal. The first two integrals are then absolutely convergent. The last form is nonnegative and may be infinite; when the physical integral is absolutely convergent, it equals
$\iint|x-y|^{-s}\ud\eta(x)\ud\eta(y)$, without a factor $1/2$. The normalizations satisfy
$\kappa_q C^{\mathrm R}_{d,2-q}=2C^{\mathrm E}_{d,q}$.

\begin{theorem}[Gaussian form coercivity]\label[theorem]{thm:gaussian-form-convergence}
Assume \eqref{hyp:data} and let
\begin{equation}\label{eq:gaussian-target-potential}
 V(x)=\frac12(x-m)^TA(x-m)+W(x),\qquad
 \mu(x)=Z^{-1}e^{-V(x)},\qquad Z=\int_{\R^d}e^{-V(x)}\ud x,
\end{equation}
where $A$ is symmetric positive definite, $W\in C^1$, $\nabla W$ is globally Lipschitz, and $W(x)=o(|x|^2)$ as $|x|\to\infty$. Set
$H(t)=\int\rho_t\log(\rho_t/\mu)\ud x$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that, for some $\gamma>0$ and every real $\eta\in C_c^\infty(\R^d)$ with $\int\eta=0$,
\begin{equation}\label{eq:gaussian-riesz-coercivity}
 \kappa_q\mathscr R_s(\eta)+Q_{\nabla V}(\eta)\ge\gamma\mathscr R_s(\eta).
\end{equation}
Then $H(t)\le H(0)$, $\sup_{t\ge0}\mathcal M_2(\rho_t)<\infty$, and
\begin{equation}
 \int_0^\infty\mathscr R_s(\rho_t-\mu)\ud t\le\frac{H(0)}\gamma.
\end{equation}
With $\theta=(2-q)/(4-q)$, one has
\begin{equation}\label{eq:gaussian-threshold-rates}
 E(t)=o(t^{-\theta}),\qquad \rho_t\rightharpoonup\mu,\qquad
 W_b(\rho_t,\mu)=o\!\left(t^{-\theta(2-b)/(b(2d+q))}\right)
 \quad(1\le b<2).
\end{equation}
\item Suppose instead that, for some $c>0$ and every such $\eta$,
\begin{equation}\label{eq:gaussian-energy-coercivity}
 \kappa_q\mathscr R_s(\eta)+Q_{\nabla V}(\eta)\ge c\mathcal E_q(\eta).
\end{equation}
Then $\sup_{t\ge0}\mathcal M_2(\rho_t)<\infty$,
\begin{equation}\label{eq:gaussian-energy-rates}
 \int_0^\infty E(t)\ud t\le\frac{H(0)}c,\qquad
 E(t)\le\min\left\{E(0),\frac{H(0)}{ct}\right\}\quad(t>0),\qquad
 tE(t)\longrightarrow0.
\end{equation}
Moreover $\rho_t\rightharpoonup\mu$ and
\begin{equation}
 W_b(\rho_t,\mu)=o\!\left(t^{-(2-b)/(b(2d+q))}\right)
 \qquad(1\le b<2).
\end{equation}
\end{enumerate}
\end{theorem}

The assumptions on $V$ imply that $\mu$ belongs to every $L^p$ and has a Gaussian exponential moment. The proof starts from the identity
\begin{equation}\label{eq:gaussian-entropy-identity-main}
 H'(t)=-\kappa_q\mathscr R_s(\rho_t-\mu)-Q_{\nabla V}(\rho_t-\mu).
\end{equation}
An entropy bound therefore controls the second moment. Under \eqref{eq:gaussian-riesz-coercivity}, a low-frequency estimate interpolates the energy with $\mathscr R_s$; under \eqref{eq:gaussian-energy-coercivity}, the energy is directly integrable in time. Energy monotonicity and \cite[Proposition~A.3]{RSW} then give the stated rates. The proof of the entropy identity, including the approximation needed to use the form inequalities on the actual discrepancy, is given in \Cref{sec:supp-gaussian-forms}.

\subsection{Perturbations of a Gaussian}
\begin{corollary}[Compact perturbations]\label[corollary]{cor:gaussian-compact-perturbation}
Assume \eqref{hyp:data}, and take
$V(x)=\tfrac12(x-m)^TA(x-m)+\varepsilon W(x)$ with $A$ symmetric positive definite and $W\in C_c^k(\R^d)$ for an integer $k>1+(d+q)/2$. Let $\mu=Z^{-1}e^{-V}$ and set
\begin{align}
 \lambda_A&=(d+q)\lambda_{\min}(A)-\operatorname{tr}A,\label{eq:gaussian-anisotropy-constant}\\
 \mathcal C_{d,q}(W)&=C_{d,q}\left(\|D^2W\|_{L^\infty}
 +\|\dm^{(d+q)/2}\nabla W\|_{L^{2d/(d+q-2)}}\right),\label{eq:gaussian-compact-control}
\end{align}
where $C_{d,q}>0$ is a constant in the commutator estimate, independent of $W$.
If $\lambda_A\ge|\varepsilon|\mathcal C_{d,q}(W)$, then \Cref{thm:gaussian-form-convergence}\textup{(i)} applies with $\gamma=\kappa_q$. If the inequality is strict, part~\textup{(ii)} also applies with
$c=\lambda_A-|\varepsilon|\mathcal C_{d,q}(W)$.
\end{corollary}

\begin{corollary}[Sobolev perturbations]\label[corollary]{cor:gaussian-sobolev-perturbation}
Let $d\ge1$, $0<q<2$, $d+q>2$, and $\ell>d/2+2$. There is $C_{d,q,\ell}>0$ such that, for every $W\in H^\ell(\R^d)$, represented by its unique $C^2$ representative, and every real $\eta\in C_c^\infty(\R^d)$ with $\int\eta=0$,
\begin{equation}\label{eq:gaussian-sobolev-form-bound}
 |Q_{\nabla W}(\eta)|\le C_{d,q,\ell}\|W\|_{H^\ell}\mathcal E_q(\eta).
\end{equation}
Under \eqref{hyp:data}, for the target
$\mu=Z^{-1}e^{-V}$ with $V(x)=\tfrac12(x-m)^TA(x-m)+\varepsilon W(x)$ and $A$ symmetric positive definite, the conclusions of \Cref{cor:gaussian-compact-perturbation} hold with $\mathcal C_{d,q}(W)$ replaced by $C_{d,q,\ell}\|W\|_{H^\ell}$.
\end{corollary}

The perturbation bounds follow from \cite[Proposition~4.15]{RSW}; the quadratic part is computed exactly in Fourier variables. The latter gives $Q_{Ax}\ge\lambda_A\mathcal E_q$. In particular, positive definiteness of $A$ alone does not imply the sufficient anisotropy condition $\lambda_A\ge0$. We prove in \Cref{sec:supp-gaussian-forms} the formula and the finite-regularity and Sobolev estimates used above.

\subsection{A basin of attraction in energy MMD}
For the next result, define the commutator seminorm of a globally Lipschitz vector field by
\begin{equation}\label{eq:gaussian-basin-seminorm}
 \|B\|_q=
 \sup_{\substack{\nu(\R^d)=0,\ \int|x|^q\ud|\nu|(x)<\infty\\
                  \mathcal E_q(\nu)>0}}
 \frac{|Q_B(\nu)|}{\mathcal E_q(\nu)},
\end{equation}
where the supremum ranges over finite real signed Borel measures. We use the diagonal convention in \eqref{eq:gaussian-commutator}.

\begin{theorem}[A small-energy basin]\label[theorem]{thm:gaussian-type-energy-basin}
Let $d\ge2$, $0<q<2$, and
\begin{equation}
 V(x)=a|x-m|^2+W(x),\qquad a>0,\qquad \mu=Z^{-1}e^{-V},
\end{equation}
where $W$ is smooth, $W=o(|x|^2)$, and $\nabla W$ is globally Lipschitz. Write $H(t)=\int\rho_t\log(\rho_t/\mu)\ud x$. Assume there are $B_j\in C_c^\infty(\R^d;\R^d)$ such that
\begin{equation}\label{eq:gaussian-basin-compact-approximation}
 \|\nabla W-B_j\|_q\longrightarrow0.
\end{equation}
There is $\varepsilon_*>0$, depending only on the target and $q$, such that the following holds for every admissible exponent $p$, every initial source and canonical solution satisfying \eqref{hyp:data}, and every $T\ge0$. If $E(T)\le\varepsilon_*$, then
\begin{equation}
 \sup_{t\ge T}H(t)<\infty,\qquad
 \sup_{t\ge T}\mathcal M_2(\rho_t)<\infty,\qquad
 \int_T^\infty E(t)\ud t<\infty,
\end{equation}
and
\begin{equation}\label{eq:gaussian-basin-rates}
 (t-T)E(t)\longrightarrow0,\qquad \rho_t\rightharpoonup\mu,\qquad
 W_b(\rho_t,\mu)=o\!\left((t-T)^{-(2-b)/(b(2d+q))}\right)
 \quad(1\le b<2).
\end{equation}
There is also a finite constant $C$, depending only on the target and the entry state $\rho_T$, such that
\begin{equation}
 E(t)\le\frac{C}{1+t-T}\qquad(t\ge T).
\end{equation}
The threshold $\varepsilon_*$ is independent of the initial source, its admissible exponent, and the entry time.
\end{theorem}

\begin{remark*}[Concrete perturbation classes]
The compact-approximation hypothesis holds if $W=c+\psi$, where $c\in\R$ and $\psi$ is a Schwartz function. It also holds if $W$ is smooth and, for some $0\le\theta<1$, every derivative order $j\ge0$ has a constant $C_j$ such that
\begin{equation}\label{eq:gaussian-basin-symbol-condition}
 |D^j\nabla W(x)|\le C_j\langle x\rangle^{\theta-j},
 \qquad \langle x\rangle=(1+|x|^2)^{1/2}.
\end{equation}
The latter condition also implies that $\nabla W$ is globally Lipschitz and $W=o(|x|^2)$. No smallness of $W$ is required in either class.
\end{remark*}

The quadratic term in $V$ contributes $2aqE$ to the entropy dissipation. Compact approximation controls the perturbation when the discrepancy is small. For states with small energy and small dissipation relative to energy, the normalized force has a locally uniform limit. The strict positivity of $\mu$ forces this limit to vanish; compact approximation then makes the normalized perturbation form vanish. The resulting entropy estimate is
\begin{equation}\label{eq:gaussian-basin-entropy-estimate-main}
 H(t)+aq\int_T^tE(s)\ud s
 \le H(T)+C_*\bigl(E(T)-E(t)\bigr),\qquad t\ge T,
\end{equation}
with $C_*$ depending only on the target and $q$. This yields the moment bound and the integrability of the energy after entry. The proof, including the compactness argument and the cutoff estimates for these concrete classes, is given in \Cref{sec:supp-gaussian-basin,sec:supp-basin-classes}.

\section{Failure of convergence to the target}\label{sec:trap}
We now turn to the proof of \Cref{thm:main}. We start with a Lagrangian critical point $\sigma$ for an auxiliary target $\mu_*$. There are two issues in using such a measure to construct a counterexample. We need to replace $\sigma$ by an absolutely continuous initial datum and to control the evolution for arbitrarily large times after this replacement. We will also need to modify the target in order to allow both densities to be strictly positive on the whole space. The argument below treats these two issues simultaneously.

\subsection{Reduction to a property of the potential}
For a smooth embedded submanifold $S\subset\R^d$, we denote by $N_xS$ the normal space to $S$ at $x$. We recall the definition of $\mathcal Q$ from \Cref{fixed}, with $\delta$ to be chosen in \Cref{roots}.

\begin{proposition}[Existence of a Lagrangian critical point with positive normal Hessian]\label[proposition]{prop:build}
For each $q\in\mathcal Q$ there exist a smooth compactly supported
probability density $\mu_*$ and a probability $\sigma$ carried
by finitely many disjoint connected compact smooth submanifolds
$S_i$ without boundary, of dimensions strictly between $2-q$ and $d$.
The measure has smooth strictly positive densities on them with
respect to surface measure. The function $\Phi_*=K*(\sigma-\mu_*)$
is $C^2$ near their union and
\begin{equation}\label{eq:core}
        \nabla\Phi_*(x)=0,\qquad
        D^2\Phi_*(x)|_{N_xS_i}>0 \qquad(x\in S_i).
\end{equation}
\end{proposition}
In particular, $\Div v_\sigma<0$ on the support for this target.
The dimension inequality implies $I_{2-q}(\sigma)<\infty$ by
integrating on smooth charts. In view of \Cref{thm:exp}
this particular construction is impossible for $d+q\le4$.

For $d+q>4$ there is still an obstruction to using concentric spheres. If the support of an $\omega$-limit point $\sigma$ is invariant under rotations about some point, then either $\sigma=\mu$ or $\Div v_\sigma>0$ on a set of positive $\sigma$-measure. No assumption is made on the angular distribution of either measure. In addition, under the trace hypotheses of Section~S4.1 of the supplement, small independent smooth perturbations of a finite family of concentric spheres do not suffice for \eqref{eq:core}. We therefore use a different geometry. Section~S4.2 of the supplement treats the related problem in which the potential is constant outside a ball.

We postpone the proof of \Cref{prop:build} to \Cref{sec:kernel,points,sectionlayer,fr:section,realization}. The rest of this section concerns the passage from \eqref{eq:core} to a statement about solutions with regular initial data.

\subsection{Stability under approximation of the initial datum}
An important feature of the next result is the dependence on the common density $\lambda$ added to the two measures. At time zero its contribution to the velocity field cancels identically. At positive times the portion of the initial datum corresponding to $\lambda$ is transported, whereas the target is fixed. We will therefore need estimates which are independent of the total mass of $\lambda$.

\begin{proposition}[Comparison with the singular critical point]\label[proposition]{trap}
Let $0<\theta<1$ and suppose that the conclusion of \Cref{prop:build} holds for $q=q_0$. There are smooth compactly supported probability
densities $\sigma_\delta,\mu_c$, a test function $0\le\psi\le1$
in $C_c^\infty$, a ball $B_R$ containing their supports, and
$\epsilon>0$ with the following property. For every nonnegative
bounded density $\lambda$ of finite mass and second moment with
$\|\lambda\|_{L^\infty(B_{2R})}<\epsilon$, let the initial datum and target be given by
\begin{equation}
       \nu_0=\sigma_\delta+\lambda,\qquad \eta=\mu_c+\lambda .
\end{equation}
One may first convolve both compact parts with the same centered
Gaussian of sufficiently small standard deviation. In either case
\begin{equation}\label{eq:implantclaim}
 \inf_{t\ge0}\mmd_q^2(\nu_t,\eta)\ge(1-\theta)\mmd_q^2(\nu_0,\eta)>0,
 \qquad\inf_{t\ge0}\int\psi\ud(\nu_t-\eta)>1-\theta .
\end{equation}
If $q_0\ne1$, the choices can be made uniformly for $q$ in a neighborhood of $q_0$. The second inequality in \eqref{eq:implantclaim} is stated for measures of common mass $1+\lambda(\R^d)$, which may be arbitrarily large.
\end{proposition}

\begin{proof}
We first explain the convention for measures of equal finite mass $m>0$. By homogeneity, the solution is obtained by normalizing both measures by $m$, evaluating the probability solution at time $mt$, and multiplying it by $m$. In particular, both energies in \eqref{eq:implantclaim} acquire the same factor $m^2$.

We fix disjoint closed tubular neighborhoods $T_i$ of small radius
$r_0$ about $S_i$. We write $p_i=\sigma(S_i)$. The value of $\Phi_*$
on $S_i$ is constant by connectedness and \eqref{eq:core}. By compactness of the unit normal bundles and continuity of $D^2\Phi_*$, we may take $c,r_0>0$ such that
\begin{equation}
 u\cdot D^2\Phi_*(y+\theta u)u\ge 2c|u|^2,\qquad
 y\in S_i,\quad u\in N_yS_i,\quad |u|\le r_0,\quad 0\le\theta\le1.
\end{equation}
Integrating once and twice in $\theta$ and recalling that $\nabla\Phi_*(y)=0$, we obtain
\begin{align}
 u\cdot\nabla\Phi_*(y+u)&=\int_0^1u\cdot D^2\Phi_*(y+\theta u)u\ud\theta,\\
 \Phi_*(y+u)-\Phi_*(y)&=\int_0^1(1-\theta)u\cdot D^2\Phi_*(y+\theta u)u\ud\theta.
\end{align}
In particular,
\begin{equation}
  \Phi_*(y+u)\ge\Phi_*(y)+c|u|^2,\qquad
  u\cdot\nabla\Phi_*(y+u)\ge 2c|u|^2
\end{equation}
for every $i$.
The outward normal on the boundary is $u/r_0$.
We choose $\psi$ equal to one on the tubes with $\int\psi\ud\mu_*<\theta/8$,
possible on shrinking them since their centers have zero volume.

\smallskip\noindent\emph{Modification of the target.}
For the comparison argument we only need approximate minimality of the potential on each $T_i$. This allows us to modify the target without changing the submanifolds. Writing $m(\nu)=\int x\ud\nu(x)$, we fix a smooth radial probability density $\beta$ supported in $1<|x|<2$ and set
\begin{equation}
 \begin{gathered}
 a=D^{-u},\qquad q_0/2<u<\min(1,q_0),\qquad
 b=m(\mu_*)+a^{-1}(m(\sigma)-m(\mu_*)),\\
 \mu_D=(1-a)\mu_*+a(b+D\Id)_\#\beta .
 \end{gathered}
\end{equation}
We have $|b|=o(D)$ and $m(\mu_D)=m(\sigma)$. At $q=q_0$ the
potential $\Phi_D=K*(\sigma-\mu_D)$ satisfies
\begin{equation}
 \mmd_q(\mu_D,\mu_*)=O(aD^{q/2})=o(1),\qquad
 \|\nabla(\Phi_D-\Phi_*)\|_{L^\infty(B_S)}
           =O_S(a(1+D^{q-1}))=o(1)
\end{equation}
on each fixed ball. Indeed, writing $\beta_D=(b+D\Id)_\#\beta$, we have
\begin{align}
 \mmd_q^2(\mu_D,\mu_*)&=a^2\mmd_q^2(\beta_D,\mu_*)
 \le a^2\iint|b+Dy-z|^q\ud\beta(y)\ud\mu_*(z)\le Ca^2D^q,\\
 \nabla(\Phi_D-\Phi_*)(x)&=a\int F(x-b-Dy)\ud\beta(y)-a(F*\mu_*)(x).
\end{align}
For $x\in B_S$ and $y\in\supp\beta$ we have $D/2\le|x-b-Dy|\le3D$ for large $D$. The two errors tend to zero since $q/2-u<0$ and $q-1-u<0$.
In particular, for any fixed $\zeta>0$ and large $D$ the inward
velocity margin on $\partial T_i$ is at least $cr_0$ and
\begin{equation}\label{osc}
 \Phi_D\ge c_i-\zeta\ \text{on }T_i,\qquad
             c_i=p_i^{-1}\int_{S_i}\Phi_D\ud\sigma .
\end{equation}
Indeed, the oscillation of the difference on the fixed ball tends
to zero, though its constant part may diverge.

We also have $\Phi_D>0$ everywhere for large $D$. Indeed, uniformly for $X$ in any fixed compact set,
\begin{equation}
 \frac{\Phi_D(DX)}{a D^q}\longrightarrow
     \int |X-y|^q\ud\beta(y)-|X|^q>0.
\end{equation}
To check this, set $H(X)=|X|^q$. On dividing by $aD^q$, the exact expression is
\begin{align}
 \frac{\Phi_D(DX)}{aD^q}
 &=\int H(X-y-b/D)\ud\beta(y)-H(X)\notag\\
 &\quad+\frac1a\int\big(H(X-y/D)-H(X)\big)\ud((1-a)\mu_*-\sigma)(y).
\end{align}
The last line is $O(D^{-\min(q,1)}/a)=o(1)$ on compact sets. To see the strict inequality, let $M_X(r)$ be the spherical mean of $H$ on $\partial B_r(X)$. The divergence theorem, first applied to a smooth regularization, gives
\begin{equation}
 M_X'(r)=\frac{q(d+q-2)}{|\Sph^{d-1}|r^{d-1}}\int_{B_r(X)}|z|^{q-2}\ud z>0 .
\end{equation}
Indeed the flux through a sphere of radius $\varepsilon$ about zero is $O(\varepsilon^{d+q-2})$. Thus $M_X(r)>H(X)$ for $r>0$, and we integrate this strict inequality against the radial law of $\beta$.

For $|x|\ge C_0D$ we use the cancellation of the zeroth and first moments of $\mu_D-\sigma$. With $c_\beta=d^{-1}\int |y|^2\ud\beta(y)$,
\begin{align}
 \int y\otimes y\ud(\mu_D-\sigma)(y)
 &=a(D^2c_\beta\Id+b\otimes b)+O(1)=aD^2(c_\beta\Id+o(1)),\\
 \int |y|^3\ud(\mu_D+\sigma)(y)&\le C(1+aD^3)\le C'aD^3.
\end{align}
For $C_0$ large, $|x-\theta y|\ge|x|/2$ on the supports for $0\le\theta\le1$. Taylor's formula therefore yields
\begin{equation}
 \Phi_D(x)=\frac12\int y\cdot D^2H(x)y\ud(\mu_D-\sigma)(y)
 +O(aD^3|x|^{q-3}).
\end{equation}
Using $\tr D^2H(x)=q(d+q-2)|x|^{q-2}$ gives
\begin{equation}
 \Phi_D(x)=a D^2|x|^{q-2}
 \big(\tfrac12 c_\beta q(d+q-2)+o(1)+O(D/|x|)\big).
\end{equation}
First choose $C_0$ large, then $D$ large. This and the compact
estimate prove the assertion. Once $D$ is fixed write
$\mu_c=\mu_D$ and $\Phi=K*(\sigma-\mu_c)$. By the matching moments,
Taylor expansion after differentiation also gives
\begin{equation}\label{eq:implantdecay}
 |\partial^\gamma\Phi(x)|\le C_\gamma |x|^{q-2-|\gamma|}
 \quad\text{for all sufficiently large }|x|,
\end{equation}
with constants allowed to depend on $D$. After $D$ has been fixed
the decay estimates are uniform in $q$ close to $q_0$.

\smallskip\noindent\emph{Estimates independent of the exterior mass.}
By \eqref{eq:fourier} and Fourier inversion, for a smooth compactly
supported $f$,
\begin{equation}\label{eq:implantdual}
 \left|\int f\ud(\nu-\eta)\right|\le C\mmd_q(\nu,\eta)
 \left(\int|\widehat f(\xi)|^2|\xi|^{d+q}\ud\xi\right)^{1/2}.
\end{equation}
For $f_{a,R,x}(y)=af((y-x)/R)$, a change of variables gives
\begin{align}
 \widehat{f_{a,R,x}}(\xi)&=aR^de^{-ix\cdot\xi}\widehat f(R\xi),\\
 \int |\widehat{f_{a,R,x}}(\xi)|^2|\xi|^{d+q}\ud\xi
 &=|a|^2R^{-q}\int|\widehat f(\xi)|^2|\xi|^{d+q}\ud\xi.
\end{align}
On a fixed annulus the last integral is bounded by $C\|f\|_{C^k}^2$ for any integer $k>d+q/2$, by integration by parts.

We take a smooth radial cutoff $\chi$ between zero and one, zero on
$B_1$ and one outside $B_2$, and put $\chi_R(x)=\chi(x/R)$.
We decompose $\chi_R=\sum_{i\ge0}(\chi_{2^iR}-\chi_{2^{i+1}R})$.
For $s=2^iR$ set $f_s(z)=(\chi(z)-\chi(z/2))s^{2-q}\Phi(sz)$. These functions are supported on $1\le |z|\le4$, and \eqref{eq:implantdecay} gives $\sup_{s\ge R}\|f_s\|_{C^k}<\infty$. Thus
\begin{align}
 \sum_{i\ge0}\left|\int(\chi_{2^iR}-\chi_{2^{i+1}R})\Phi\ud(\nu-\eta)\right|
 &\le C\mmd_q(\nu,\eta)\sum_{i\ge0}(2^iR)^{q-2}(2^iR)^{-q/2}.
\end{align}
Since $q/2-2<0$, we conclude that
\begin{equation}\label{eq:implanttail}
 \left|\int\chi_R\Phi\ud(\nu-\eta)\right|
 \le C R^{q/2-2}\mmd_q(\nu,\eta).
\end{equation}
Likewise, for every $r>0$, uniformly in $x$,
\begin{equation}\label{eq:implantforce}
 \left|\int\chi_r(x-y)F(x-y)\ud(\nu-\eta)(y)\right|
 \le C r^{q/2-1}\mmd_q(\nu,\eta).
\end{equation}
Indeed, this time the function on the fixed annulus is $(\chi(z)-\chi(z/2))F(z)$ and the sum is
\begin{equation}
 \sum_{i\ge0}(2^ir)^{q-1}(2^ir)^{-q/2}
 =\frac{r^{q/2-1}}{1-2^{q/2-1}}.
\end{equation}
For a derivative in $x$ the power $q-1$ is replaced by $q-2$, giving a bound by $Cr^{q/2-2}\mmd_q(\nu,\eta)$. In each case dominated convergence justifies summation under the integral by the second moment assumption.

\smallskip\noindent\emph{Control of the velocity field.}
Let $\sigma_\delta$ be the convolution of $\sigma$ with a smooth
probability mollifier of radius $\delta$ (a local parameter unrelated
to the width in \Cref{thm:main}). Write
$u=G_h*\sigma_\delta$, $w=G_h*\mu_c$, where $G_h$ is a centered
Gaussian of covariance $h^2\Id$ and $G_0=\delta_0$.
We set $\nu_0=u+\lambda$, $\eta=w+\lambda$,
$\nu_*=\sigma+\lambda$, $\eta_*=\mu_c+\lambda$, and set
\begin{equation}
 \begin{aligned}
 e&=\mmd_q(\sigma,\mu_c),& e_0&=\mmd_q(u,w),\\
 B_t&=\mmd_q(\nu_t,\nu_*),& \tau&=\mmd_q(u,\sigma)+\mmd_q(w,\mu_c).
 \end{aligned}
\end{equation}
Here $|e-e_0|\le\tau$, $B_0\le\tau$ and
$\mmd_q(\nu_t,\eta_*)\le e_0+\tau$ by dissipation.
At $q_0$, $e\to e_*=\mmd_{q_0}(\sigma,\mu_*)>0$ as $D\to\infty$.

We claim that we can choose $\gamma>0$ \emph{before} fixing
$D$ large, so that $B_t\le\gamma$ guarantees strict inward
velocity at every tube boundary, provided $\tau\le\gamma$.
For this choice allow $e_*/2\le e\le2e_*$, a boundary margin
$cr_0/2$, $R$ larger than a fixed ball containing the tubes with
a margin, $\epsilon\le1$, and $q$ in a small compact interval on the
same side of one as $q_0$, or the singleton at one. By \eqref{eq:implantforce}
the part away from distances below $2r$ of the velocity error
\begin{equation}
              F*(\nu_t-\nu_*)+F*(\mu_c-w)
\end{equation}
is bounded by $C r^{q/2-1}(\gamma+\tau)$.
For $q\ge1$ the remaining kernels are uniformly bounded at
distances less than one. For $r$ small compared with the tube
radius, $\nu_*(B_{4r}(x))\le C r^d$ on the boundaries. The same
bound holds for $w,\mu_c$ by the uniform density bound.
In fact, take $0\le f\le1$ smooth, equal to one on $B_2$ and supported in $B_4$. By \eqref{eq:implantdual},
\begin{align}
 \nu_t(B_{2r}(x))
 &\le \nu_*(B_{4r}(x))+\left|\int f((y-x)/r)\ud(\nu_t-\nu_*)(y)\right|\notag\\
 &\le Cr^d+C r^{-q/2}B_t.
\end{align}
The singular measure $\sigma$ does not meet $B_{4r}(x)$, since $x\in\partial T_i$ and $4r<r_0$ with the tubes chosen sufficiently small.

For $q<1$ choose $2(1-q)<b<2-q$ with strict margins on the
interval, also $b<\min_i\dim S_i$. On the fixed ball the three
reference measures $\nu_*,w,\mu_c$ have bounded local $I_b$.
So does $\nu_0$, by the convolution bound for $I_b$ and the unit
local bound on $\lambda$. The target $\eta$ has bounded local
density and $\mmd_q(\nu_t,\eta)\le e_0$ is uniformly bounded.
Thus, \eqref{eq:implantlocal} in \Cref{localinverse} bounds
$I_b$ of $\nu_t$ on a slightly smaller fixed ball still containing
the tubes with a margin. For any of the four measures $\xi=\nu_t,\nu_*,w,\mu_c$ and $x$ on a tube boundary, the resulting local bound gives $\xi(B_s(x))\le Cs^{b/2}$ for $s\le2r$. Hence
\begin{equation}
 \int_{B_{2r}(x)}|F(x-y)|\ud\xi(y)
 \le C\sum_{j\ge0}(2^{-j}r)^{q-1+b/2}\le C'r^{b/2+q-1}.
\end{equation}
Combining the estimates, we obtain on $\bigcup_i\partial T_i$, with $v_t=F*(\nu_t-\eta)$,
\begin{equation}
 |v_t+\nabla\Phi|\le Cr^{q/2-1}(\gamma+\tau)+C
 \begin{cases}
 r^d+r^{-q/2}\gamma,&q\ge1,\\
 r^{b/2+q-1},&q<1.
 \end{cases}
\end{equation}
The constants are independent of $D,R$ and the exterior mass. We first choose $r$ to make the terms independent of $\gamma,\tau$ smaller than $cr_0/4$, then $\gamma$ to make the remaining terms smaller than $cr_0/4$ for $\tau\le\gamma$. Since $\nabla\Phi$ has outward component at least $cr_0/2$, the velocity points strictly inwards. Decreasing $\gamma$ further, we may assume that for $\tau\le\gamma$ and the indicated energies
\begin{equation}
                    e-2\gamma>\sqrt{1-\theta}\,(e+\tau)>0 .
\end{equation}

\smallskip\noindent\emph{Energy comparison.}
Now fix $D$ large so that \eqref{osc} holds with
$\zeta=\gamma^2/16$, all the stated strict energy and boundary
margins hold at $q_0$, and $\int\psi\ud\mu_c<\theta/4$.
We take $R$ much larger than the radii of both supports and the test
support. We only require $\Phi\ge0$ on $\overline B_{2R}$.
Once $R$ is fixed this condition persists, along with
\eqref{osc} with $\zeta=\gamma^2/8$ and the preceding margins,
on shrinking the power interval. In \eqref{osc} use the current
averages $c_i=c_i(q)$. This follows by uniform continuity of the
potentials on compact sets and of their gradients on the tube
boundaries, where the singular source is separated. The density
term uses local integrability uniformly in the exponent.

Suppose that $B_u\le\gamma$ for $0\le u\le t$. Within the tubular neighborhood the squared distance to $S_i$ has gradient $2(x-\pi_i(x))$, where $\pi_i$ is nearest point projection. At a first contact with $\partial T_i$ from the interior, a characteristic $X$ would satisfy
\begin{equation}
 0\le\frac{\mathrm d}{\mathrm du}\operatorname{dist}(X(u),S_i)^2
 =2(X(u)-\pi_i(X(u)))\cdot v_u(X(u))<0.
\end{equation}
Thus $\nu_t(T_i)\ge\nu_0(T_i^\circ)$. Taking $0<\delta<r_0/2$ and writing $Z$ for a standard Gaussian, we obtain
\begin{equation}
 \nu_t(T_i)\ge p_i\,\mathbb P\{|hZ|<r_0/2\}=p_i-l_i,
 \qquad\sum_i l_i=\mathbb P\{|hZ|\ge r_0/2\}\longrightarrow0.
\end{equation}
Since $\Phi\ge0$ on $\overline B_{2R}$ and $1-\chi_R=1$ on the tubes, \eqref{osc} gives
\begin{equation}
 \int(1-\chi_R)\Phi\ud\nu_t
 \ge \sum_i(p_i-l_i)(c_i-\zeta)_+
 \ge \int\Phi\ud\sigma-\zeta-\max_i |c_i|\sum_i l_i .
\end{equation}
The point of the comparison with $\nu_*$ is the identity $\nu_*-\eta_*=\sigma-\mu_c$. By bilinearity in \eqref{eq:energy},
\begin{align}
 \mmd_q^2(\nu_t,\eta_*)
 &=\mathcal E_K((\nu_t-\nu_*)+(\sigma-\mu_c))\notag\\
 &=B_t^2+e^2+\int\Phi\ud(\nu_t-\nu_*).
\end{align}
We estimate the last integral separately on the two regions. Since $\nu_*=\sigma+\lambda$ and $\lambda\le\epsilon$ on $B_{2R}$,
\begin{align}
 -\int(1-\chi_R)\Phi\ud(\nu_t-\nu_*)
 &\le\zeta+\max_i|c_i|\sum_i l_i+\epsilon\int_{B_{2R}}\Phi\ud x,\\
 -\int\chi_R\Phi\ud(\nu_t-\nu_*)&\le C_D R^{q/2-2}B_t
\end{align}
by \eqref{eq:implanttail}. Since $\mmd_q(\nu_t,\eta_*)\le\mmd_q(\nu_t,\eta)+\mmd_q(w,\mu_c)\le e_0+\tau$, we conclude that
\begin{align}
 B_t^2
 &=\mmd_q^2(\nu_t,\eta_*)-e^2-\int\Phi\ud(\nu_t-\nu_*)\notag\\
 &\le (e_0+\tau)^2-e^2+\zeta+\max_i|c_i|\sum_i l_i
      +\epsilon\int_{B_{2R}}\Phi\ud x+C_D R^{q/2-2}B_t .
\end{align}
We can now close the argument. We first choose $R$ so large that the last term is bounded by $\gamma^2/8$ whenever $B_t\le\gamma$, using the uniform decay estimate before reducing the neighborhood of $q_0$. With $D$ and $R$ fixed, the $c_i$ and the integral over $B_{2R}$ are bounded. Moreover, $\tau\to0$ uniformly as $\delta,h\downarrow0$. Indeed, by the triangle inequality for the energy MMD applied to a coupling $\pi$ of two probability measures $\xi,\xi'$,
\begin{equation}
 \mmd_q(\xi,\xi')\le\int\mmd_q(\delta_x,\delta_y)\ud\pi(x,y)
 =\int |x-y|^{q/2}\ud\pi(x,y).
\end{equation}
Applying this bound to the two displacements and using $q/2<1$ gives
\begin{equation}
 \tau\le\delta^{q/2}+2h^{q/2}\mathbb E|Z|^{q/2},\qquad
 (e_0+\tau)^2-e^2\le4e\tau+4\tau^2.
\end{equation}
These bounds are uniform over the chosen compact interval of exponents. With the tail term already at most $\gamma^2/8$, choose $\epsilon$ so that $\epsilon\int_{B_{2R}}\Phi\ud x\le\gamma^2/8$. Next take $\delta,h$ small enough that $\tau<\gamma$ and
\begin{equation}
 4e\tau+4\tau^2+\max_i|c_i|\sum_i l_i\le\gamma^2/8 .
\end{equation}
Recalling that $\zeta=\gamma^2/8$, we have proved
\begin{equation}
 \sup_{0\le u\le t}B_u\le\gamma\quad\Longrightarrow\quad B_t^2\le\gamma^2/2.
\end{equation}
Since $B_0\le\tau<\gamma$ and $B_t$ is continuous, a first time with $B_t=\gamma$ is impossible. Thus, for all $t\ge0$,
\begin{equation}
 \mmd_q(\nu_t,\eta)\ge e-B_t-\tau
 > e-2\gamma>\sqrt{1-\theta}\,(e+\tau)
 \ge \sqrt{1-\theta}\,e_0.
\end{equation}
We may also require $\int\psi\ud\eta<\theta/2$ and $\sum_i l_i<\theta/4$. Since $\psi=1$ on the tubes, we obtain
\begin{equation}
 \int\psi\ud(\nu_t-\eta)\ge\sum_i(p_i-l_i)-\int\psi\ud\eta>1-3\theta/4.
\end{equation}
This completes the proof of \Cref{trap}.
\end{proof}

\subsection{Regularity and symmetry of the initial datum and target}

We next record a convenient open condition implying trivial Euclidean
symmetry. For a probability density $f$ with mean $m_f$ and covariance
$C_f$, let $v_f=\int |x-m_f|^2(x-m_f) f(x)\ud x$. Require
\begin{equation}\label{eq:implantmarker}
 \det(v_f,C_f v_f,\ldots,C_f^{d-1}v_f)\ne0 .
\end{equation}
Indeed, if $T(x)=Ox+a$ is an isometry and $T_\# f=f$, taking the mean and the two centered moments gives
\begin{equation}
 Om_f+a=m_f,\qquad OC_f O^\top=C_f,\qquad Ov_f=v_f.
\end{equation}
Thus $OC_f^jv_f=C_f^jOv_f=C_f^jv_f$ for $0\le j\le d-1$. By \eqref{eq:implantmarker} these vectors form a basis, so $O=\Id$ and $a=0$.

The determinant is a polynomial in the moments through order three. To see that this polynomial is nonzero, take independent centered two-point variables $X_i$ with distinct variances $\lambda_i$ and nonzero third moments $\gamma_i$. Writing $X=(X_1,\ldots,X_d)$, we have
\begin{align}
 \mathbb E(X_iX_j)&=\delta_{ij}\lambda_i,\qquad
 \mathbb E(|X|^2X_i)=\gamma_i+\sum_{j\ne i}\mathbb E(X_j^2)\mathbb E(X_i)=\gamma_i,\\
 \det(v_f,C_fv_f,\ldots,C_f^{d-1}v_f)
 &=\det(\gamma_i\lambda_i^{j-1})_{i,j=1}^d
 =\prod_{i=1}^d\gamma_i\prod_{i<j}(\lambda_j-\lambda_i)\ne0,
\end{align}
where $f$ in the last line denotes the law of $X$.

On strictly positive Schwartz densities the condition is open by continuity of the moments. For density, fix any open ball $B$. The linear map
\begin{equation}
 \left\{\phi\in C_c^\infty(B):\int\phi=0\right\}
 \longrightarrow\R^{\#\{\alpha:1\le|\alpha|\le3\}},\qquad
 \phi\longmapsto\left(\int x^\alpha\phi(x)\ud x\right)_{1\le|\alpha|\le3}
\end{equation}
is onto. Indeed, if a polynomial $P$ without constant term of degree at most three annihilated the domain, then, for $\psi\in C_c^\infty(B)$ of integral one, we would have
\begin{equation}
 \int P\varphi=\left(\int P\psi\right)\int\varphi,\qquad\varphi\in C_c^\infty(B),
\end{equation}
by testing against $\varphi-\psi\int\varphi$. Thus $P$ is constant on $B$, whence $P=0$. Choose preimages of a basis. Small linear combinations preserve positivity of the density on their joint compact support and realize an open set of moment vectors. A nonzero polynomial cannot vanish on this set. The perturbation has zero mass in $B$ and vanishes outside it, so coupling by the identity outside $B$ gives $W_\infty\le\operatorname{diam} B$, which can be taken arbitrarily small.

\begin{proof}[Proof of \Cref{thm:main}]
Apply \Cref{trap} with $\theta$ replaced by $\theta/4$ and $\lambda(\R^d)<\theta/4$. Put $m=1+\lambda(\R^d)$. As observed at the beginning of the proof of \Cref{trap}, $\rho_t=m^{-1}\nu_{t/m}$ solves the equation for $\mu=m^{-1}\eta$. Consequently,
\begin{align}
 \frac{\mmd_q^2(\rho_t,\mu)}{\mmd_q^2(\rho_0,\mu)}
 &=\frac{\mmd_q^2(\nu_{t/m},\eta)}{\mmd_q^2(\nu_0,\eta)}\ge 1-\theta/4,\\
 \int\psi\ud(\rho_t-\mu)&=\frac1m\int\psi\ud(\nu_{t/m}-\eta)
 \ge\frac{1-\theta/4}{1+\theta/4}>1-\theta .
\end{align}
We first take $\lambda$ to be a small positive multiple of $g(x)=\pi^{-d/2}e^{-|x|^2}$.
For the entire version take $0<h<1/\sqrt2$ in the proposition.
Include in the common background a second, arbitrarily small,
positive mixture of translates of a centered isotropic Gaussian
of variance less than $1/2$. Indeed, for any finite positive $\xi$ supported in $B_A$ and $0<h<1/\sqrt2$, we have for $|x|>A$
\begin{equation}
 \frac{(G_h*\xi)(x)}{g(x)}
 \le C_{h,\xi}\exp\left(|x|^2-\frac{(|x|-A)^2}{2h^2}\right)
 \xrightarrow[|x|\to\infty]{}0 ,
\end{equation}
where $G_h$ denotes the Gaussian of covariance $h^2\Id$. Replacing $|x-y|^2$ in the exponent by $\sum_{j=1}^d(z_j-y_j)^2$ gives the entire extension, by uniform convergence of the integral and all its derivatives on compact subsets of $\mathbb C^d$.

To enforce \eqref{eq:implantmarker} for both measures, vary the centers'
mixing weights with fixed small total. Finitely many centers can
be chosen so that the moment vectors through degree three of these
mixtures contain an open set. Indeed, if a polynomial of degree at
most three has constant expectation under all translates with centers
in a ball, averaging preserves its highest homogeneous part, so it is
constant. The affine span is therefore full and finitely many
affinely independent vectors suffice. Both determinants are nonzero
polynomials of the same moment increments after normalization, so
their product cannot vanish on this open set.
For equality with a Gaussian off a compact set take $h=0$ and
vary a compact bump in the background instead, as above.

For the two ball versions take $h=0$, choose a ball containing both
compact supports in its interior, and take as background either a
small smooth bump positive on the interior and vanishing outside,
or a small multiple of normalized volume. We use the same compact
perturbation for the moments. A translation and dilation give
any prescribed ball by homogeneity of \eqref{eq:flow}.
Absolute continuity and, where applicable, strict positivity
at finite times follow from the characteristic Jacobian.
\end{proof}

\subsection{Failure of convergence for a fixed target}\label{sec:implant}
We conclude the proof of the main results by establishing \Cref{fixed}. The key point is that the comparison of \Cref{trap} can be localized in an arbitrarily small ball. To see the role of scaling, let $D_h(x)=x_0+hx$ and $w,h>0$. If $\nu_t$ solves \eqref{eq:flow} with target $\eta$, then the solution with initial datum $w(D_h)_\#\nu_0$ and target $w(D_h)_\#\eta$ is
\begin{equation}
 w(D_h)_\#\nu_{wh^{q-2}t}.
\end{equation}
Indeed, writing $s=wh^{q-2}t$, a characteristic $X$ for the original flow satisfies
\begin{align}
 \frac{\mathrm d}{\mathrm dt}D_h(X(s))
 &=wh^{q-1}\int F(X(s)-y)\ud(\nu_s-\eta)(y)\notag\\
 &=\int F(D_h(X(s))-z)\ud\big(w(D_h)_\#(\nu_s-\eta)\big)(z).
\end{align}
Moreover, by \eqref{eq:energy},
\begin{align}
 \mathcal E_K(w(D_h)_\#(\nu_s-\eta))&=w^2h^q\mathcal E_K(\nu_s-\eta),\\
 \int(\psi\circ D_h^{-1})\ud\big(w(D_h)_\#(\nu_s-\eta)\big)&=w\int\psi\ud(\nu_s-\eta).
\end{align}
Thus the property we will use after rescaling is
\begin{equation}\label{small}
 \inf_{t\ge0}E(t)\ge(1-\theta)E(0)>0,
 \qquad \inf_{t\ge0}\int\psi\ud(\rho_t-\mu)>0 .
\end{equation}

\subsubsection{A residual set of smooth targets}
Let $\mathcal P_+$ denote the strictly positive Schwartz probability
densities on $\R^d$, with the relative Schwartz topology, given by
the seminorms $\sup_x(1+|x|)^m|\partial^\alpha f(x)|$.
We write $H(f\mid g)=\int f\log(f/g)$ for relative entropy.
Let $W_\infty$ be the infimum over couplings of the essential supremum
of the displacement. We take $\mathcal Q$ as in \Cref{fixed}.
\begin{theorem}\label[theorem]{thm:implant}
In $\mathcal P_+$ the smooth conclusion of \Cref{fixed}
holds on a countable intersection $\mathcal G$ of relatively
Schwartz-open sets, dense even for the topology obtained by
requiring $W_\infty$ convergence as well.
The target and every initial datum have trivial Euclidean symmetry
groups. Moreover $\rho_0^j-\mu$ is supported in a ball of radius
tending to zero.
\end{theorem}
\begin{proof}
We fix a metric $d_{\mathcal S}$ for the Schwartz topology. For each
integer $j\ge2$ take a countable cover $\mathcal C_j$ of
$\mathcal Q\setminus\{1\}$ by the neighborhoods from \Cref{trap} for
$\theta=1/j$, possible by second countability. Include the singleton
$\{1\}$ if $1\in\mathcal Q$. For $U\in\mathcal C_j$ consider the
targets in $\mathcal P_+$ admitting a single initial density satisfying
the two conclusions in \eqref{small} for every $q\in U$
with $\theta=1/j$, satisfying
\eqref{eq:implantmarker} for both measures, agreeing with the target
outside a ball of diameter $<1/j$, and such that
\begin{equation}\label{eq:implantclose}
 d_{\mathcal S}(\rho_0,\mu)+H(\rho_0\mid\mu)+H(\mu\mid\rho_0)<1/j .
\end{equation}
Let $\mathcal O_{j,U}$ be the relative Schwartz interior of this set.
We show that $\mathcal O_{j,U}$ is dense even for the joint topology.

We start with $\tau\in\mathcal P_+$ with \eqref{eq:implantmarker}, available
arbitrarily close to any given density by the preceding argument.
We fix the measures and parameters $R,\epsilon,\delta$ from the
comparison for $U$.
We take a smooth probability density $g$ supported in $B_{2R}$, strictly
positive on the supports of $\sigma_\delta$ and $\mu_c$. Choose
$0<\zeta<1$ so that $\zeta\|g\|_\infty<\epsilon/3$.
Let $a$ be a smooth cutoff between zero and one, equal to one on
$B_{2R}$ and supported in $B_{3R}$. For $P$ large let
$x_0=P e_1$, $h=1/P$, $a_h=a\circ D_h^{-1}$, and put
\begin{equation}
 m_h=\int a_h\tau>0,\qquad
 w=\frac{(1-\ell)m_h}{1+\zeta},\qquad
 \tau_h=(1-(1-\ell)a_h)\tau ,
\end{equation}
where $0<\ell<1/2$ is chosen so small that
$h^d\ell\|\tau\|_\infty/w<\epsilon/3$. Such a choice is possible
for every $P$ since $w\ge m_h/(2(1+\zeta))$. We use
\begin{equation}\label{eq:implanted}
 \mu=\tau_h+w(D_h)_\#(\mu_c+\zeta g),\qquad
 \rho_0=\tau_h+w(D_h)_\#(\sigma_\delta+\zeta g).
\end{equation}
These are strictly positive Schwartz probability densities. Their
common background in the coordinates of the comparison is
$w^{-1}(D_h^{-1})_\#\tau_h+\zeta g$, with density less than
$2\epsilon/3$ on $B_{2R}$. This proves the two dynamical conclusions.

Let us verify the approximation assertions. For each $M>0$, $m_h\le C_Mh^dP^{-M}$ since $|x|\ge P/2$ on $B_{3Rh}(x_0)$ for large $P$. For either $f=\mu_c+\zeta g$ or $f=\sigma_\delta+\zeta g$, and for any multi-index $\alpha$ and integer $k\ge0$, we have
\begin{align}
 \sup_x(1+|x|)^k|\partial^\alpha(wh^{-d}f((x-x_0)/h))|
 &\le C_{k,\alpha}P^k m_h h^{-d-|\alpha|},\\
 \sup_x(1+|x|)^k|\partial^\alpha(a_h\tau)(x)|
 &\le C_{k,\alpha,M}P^{k-M}\sum_{\beta\le\alpha}h^{-|\beta|}.
\end{align}
Both bounds tend to zero on taking $M>k+|\alpha|$. This proves convergence to $\tau$ in the Schwartz topology. Coupling the common part outside $B_{3Rh}(x_0)$ by the identity and the two equal masses inside arbitrarily gives $W_\infty\le6Rh$.

On the supports of $\sigma_\delta$ and $\mu_c$, $g$ has a strictly positive minimum. Thus $C^{-1}\le(\sigma_\delta+\zeta g)/(\mu_c+\zeta g)\le C$ wherever the denominator is positive. Adding the same nonnegative density to numerator and denominator preserves these inequalities for $C\ge1$. Since the measures in \eqref{eq:implanted} agree outside $B=B_{2Rh}(x_0)$ and $a_h=1$ on $B$,
\begin{align}
 H(\rho_0\mid\mu)+H(\mu\mid\rho_0)
 &=\int_B(\rho_0-\mu)\log(\rho_0/\mu)\ud x\notag\\
 &\le(\log C)(\rho_0(B)+\mu(B))
 \le2(\log C)(\ell m_h+w(1+\zeta))=2m_h\log C.
\end{align}
This proves \eqref{eq:implantclose} for large $P$, and \eqref{eq:implantmarker} follows by continuity.

In fact, this target belongs to $\mathcal O_{j,U}$. We keep $w,h,D_h$ and
the difference $\rho_0-\mu$ fixed and vary $\mu$ slightly in the
Schwartz topology within $\mathcal P_+$. The background obtained by
subtracting $w(D_h)_\#\mu_c$ from the new target stays positive on the
closed ball of radius $2Rh$ about $x_0$ by strict positivity there for
the original choice. It remains positive elsewhere since nothing is
subtracted there. Its rescaled density stays below $\epsilon$ on
$B_{2R}$. Thus, the same comparison still applies. Condition
\eqref{eq:implantclose} persists by continuity, since the two densities
agree off a fixed compact set and have a positive lower bound on
that compact set. This proves the asserted density of $\mathcal O_{j,U}$.

It remains to justify the use of the Baire category theorem for the stronger topology in the statement. Let $\mathcal G$ be the intersection of the sets $\mathcal O_{j,U}$ and the open set defined by \eqref{eq:implantmarker}. We fix $\tau\in\mathcal P_+$ and consider the space of nonnegative Schwartz probability densities at finite $W_\infty$ distance from $\tau$, equipped with the sum of $W_\infty$ and a complete metric for the Schwartz topology. This space is complete. Indeed, a Cauchy sequence $(f_i)_i$ converges in the Schwartz topology to a nonnegative Schwartz probability density $f$. For fixed $i$, we have
\begin{equation}
 W_\infty(f_i,f)\le\liminf_{k\to\infty}W_\infty(f_i,f_k).
\end{equation}
To see this, we pass to a narrow limit of almost optimal couplings along a subsequence realizing the lower limit. Tightness follows from that of the marginals, and the constraint $|x-y|\le R$ is closed for every $R$. The inequality implies both convergence in $W_\infty$ and finiteness of $W_\infty(f,\tau)$.

Strict positivity is a countable intersection of open conditions, as is seen by taking minima on closed balls of integer radius. The strictly positive subspace is therefore a Baire space. By the preceding construction each $\mathcal O_{j,U}$ is relatively open and dense in this subspace, and the same is true of the condition \eqref{eq:implantmarker}. It follows that $\mathcal G$ is dense in the stated topology.

Finally, given $\mu\in\mathcal G$ and $q\in\mathcal Q$, we choose for each $j$ an element $U\in\mathcal C_j$ containing $q$ and the associated initial datum. The two densities coincide off a ball of diameter less than $1/j$, so coupling the common exterior mass identically gives $W_\infty(\rho_0^j,\mu)<1/j$. The upper bound of one on the ratio of the energies follows from dissipation. This completes the proof of \Cref{thm:implant}.
\end{proof}
\begin{remark}
The fixed-target conclusion of \Cref{thm:implant} also holds
in the space of smooth probability densities supported on a given
closed ball and positive on its interior. We use a center $x_0$ at
distance $P^{-1}$ inside the boundary and $h=P^{-2}$. On the
perturbation ball every derivative of $\tau$ is smaller than every
power of $P^{-1}$ by Taylor's formula from the boundary, where
all derivatives vanish. This gives exactly the seminorm estimates
above. Positivity on the interior is a countable intersection of
open conditions on compact subsets of the interior, and support
inclusion is closed. The same Baire argument applies.
\end{remark}

\subsubsection{A real analytic target independent of the exponent}
The preceding Baire category argument does not produce an analytic target. We give a direct construction by superposing countably many rescaled densities. We can also control the decay of all derivatives in terms of the same Gaussian $g(x)=\pi^{-d/2}e^{-|x|^2}$.

\begin{theorem}\label[theorem]{thm:entire}
For the entire densities of \Cref{fixed} one may require
\eqref{small} with $\theta=1/j$ for each $j\ge2$.
All these densities $f=\mu,\rho_0^j$ have trivial Euclidean symmetry
groups and satisfy the common bounds
\begin{equation}\label{eq:entirebound}
 f(x)\ge c g(x),\qquad
 |\partial^\alpha f(x)|\le C_\alpha (1+|x|)^{|\alpha|}
                 \log(2+|x|)g(x).
\end{equation}
The target can be taken in any prescribed Schwartz neighborhood of $g$.
\end{theorem}
\begin{proof}
We write $G_a$ for a centered Gaussian with covariance $a^2\Id$.
We take countable covers as in the proof of \Cref{thm:implant}
for the indicated powers with $\theta=1/j$, $j\ge2$, using the
Gaussian version of \Cref{trap}. Enumerate the pairs consisting of $j$ and a member
of its cover by $i\ge1$. We denote the two local probability densities
by $u_i=G_{a_i}*\sigma_{\delta_i}$ and $v_i=G_{a_i}*\mu_{c,i}$,
where the reference submanifolds and their smoothing may depend on $i$.
We write $R_i,\epsilon_i$ for the comparison parameters. We denote by
$L_i$ a radius containing both supports before Gaussian convolution.
In particular, $W_\infty(u_i,v_i)\le2L_i$ by using the same Gaussian
displacement in both variables.

We choose a probability density $f_0$ satisfying \eqref{eq:implantmarker}
by mixing $g$ with a small amount of the law of the independent
two-point variables used above convolved with a narrower isotropic
Gaussian. The determinant for the latter measure is still nonzero,
since the covariance changes by a scalar matrix and the centered
third moments are unchanged. The determinant of the mixture is
polynomial in its mixing parameter and is nonzero for arbitrarily
small positive parameters. Thus, $f_0$ is entire, arbitrarily close
to $g$ in the Schwartz topology and bounded above and below by
positive multiples of $g$. Its derivatives obey \eqref{eq:entirebound}.

Inductively choose $P_i\to\infty$, $A_i>0$ and set
\begin{equation}
 D_i(x)=P_i e_1+P_i^{-1}x,\quad
 w_i=A_iP_i^{-d}e^{-P_i^2},\quad
 U_i=w_i(D_i)_\#u_i,\qquad V_i=w_i(D_i)_\#v_i .
\end{equation}
We identify the latter measures with their densities. Our target
and candidate initial densities are
\begin{equation}
 \mu=Z^{-1}\Big(f_0+\sum_{k\ge1}V_k\Big),\qquad
 f_i=\mu+Z^{-1}(U_i-V_i),\qquad Z=1+\sum_{k\ge1}w_k .
\end{equation}
For the comparison at $i$ it suffices to have
\begin{equation}\label{eq:entirelocal}
 \sup_{|y|\le2R_i}\Big(f_0+\sum_{k\ne i}V_k\Big)(D_i y)
       <\epsilon_i A_i e^{-P_i^2}.
\end{equation}
Indeed, the common density after pulling back by $D_i$ and dividing
by $w_i/Z$ is then smaller than $\epsilon_i$ on this ball.

Here are detailed choices giving both \eqref{eq:entirelocal} and
the global bounds. Each earlier $V_k$ will be bounded by some
constant times $g$. For $|y|\le2R_i$,
$g(D_i y)\le\pi^{-d/2}e^{4R_i-P_i^2}$. First choose $A_i$ so large
that the earlier terms and $f_0$ contribute less than one third
of the right side of \eqref{eq:entirelocal}, independently of $P_i$.
Then take $P_i$ large. Require $P_i>i(1+2L_i)$ and that $V_i$
contribute less than $2^{-i-1}$ times the right side of every
earlier inequality. These are finitely many conditions.

For precision, for $P=P_i$, $z=P(x-Pe_1)$ and
$B_i=U_i$ or $V_i$, Gaussian differentiation gives
\begin{equation}
 \frac{|\partial^\alpha B_i(x)|}{g(x)}
 \le C_{i,\alpha} A_i P^{|\alpha|}
   \exp\!\left(2z_1+\frac{|z|^2}{P^2}
            -\frac{(|z|-L_i)_+^2}{4a_i^2}\right)
 \le C'_{i,\alpha} A_i P^{|\alpha|} e^{-c_i|z|^2}
\end{equation}
for all large $P$, with $c_i>0$ and constants independent of $P$.
This proves the individual Gaussian bounds and the required
smallness on earlier balls. Moreover, for every fixed $\alpha$,
\begin{equation}
 \sup_x\frac{|\partial^\alpha B_i(x)|}
 {(1+|x|)^{|\alpha|}\log(2+|x|)g(x)}\longrightarrow0
 \quad(P\to\infty).
\end{equation}
On $|x|\ge P/2$ use the growing logarithm, elsewhere $|z|\ge P^2/2$.
We impose a bound $2^{-i}$ on this supremum for $|\alpha|\le i$.
In addition the Schwartz seminorms of each such component tend
to zero for fixed $i$ as $P\to\infty$, by its explicit scaling and
the factor $e^{-P^2}$. We make their sums and the sum of $w_i$ as small
as needed in the finitely many seminorms ensuring that every normalized
law satisfies \eqref{eq:implantmarker} and that $\mu$ is in the
specified neighborhood. This is possible using a summable allocation
of each tolerance.

The entire extensions also converge locally uniformly. For fixed $i$,
increase $P_i$ further so the complex supremum of both components on
$\{|\operatorname{Re}x|,|\operatorname{Im}x|\le i\}$ is below $2^{-i}$.
Indeed, the complex Gaussian modulus contributes a factor at most
$e^{P_i^2 i^2/(2a_i^2)}$ to the real Gaussian bound while the real
distance in rescaled coordinates from the original support is at
least $P_i(P_i-i)-L_i$. This completes the induction.

We have obtained \eqref{eq:entirelocal} at every index and
\eqref{eq:entirebound} by summation, with the lower bound supplied
by $f_0/Z$. In particular, $f_i\to\mu$ in the Schwartz topology.
Couple the unchanged parts identically and the remaining parts as
above to get $W_\infty(f_i,\mu)\le2L_i/P_i$. Both relative entropies
converge to zero by dominated convergence using
\eqref{eq:entirebound}. In fact,
\begin{equation}
 \int |\nabla\log f_i-\nabla\log\mu|^2(f_i+\mu)\ud x\longrightarrow0
\end{equation}
as well, since the logarithmic gradients converge pointwise and
are bounded by $C(1+|x|)\log(2+|x|)$.
Finally, for the given $q$ and each $j$
choose an index $i$ corresponding to a member of the $j$th cover
containing $q$. These indices tend to infinity as $j\to\infty$.
The local comparison, rescaled with weight $w_i/Z$, applies to
$\rho_0^j=f_i$ and proves the theorem.
\end{proof}

\begin{remark}
The logarithm in \eqref{eq:entirebound} can be replaced by any
nondecreasing function of $|x|$ bounded below by a positive constant
and tending to infinity. For the construction use the minimum of
that function and $\log(2+|x|)$, which still tends to infinity.
The conclusion concerns proximity to a Gaussian. It gives no
counterexample for the Gaussian target itself.
\end{remark}

\section{Construction of the critical point}\label{construct}
We prove \Cref{prop:build}. The starting point is a finite family of concentric or coaxial spheres, which we describe by their axial coordinates and radii. The exponent of the first nonsmooth term of the averaged kernel determines whether we can work directly with this finite family or have to replace its members by one-parameter families of spheres.
\subsection{Averaging the energy kernel over spheres}\label{sec:kernel}
We begin the proof of \Cref{prop:build}. The use of rotationally invariant measures in this proof allows us to prescribe the normal derivatives of a potential by solving a problem in two variables. We emphasize that the symmetry pertains to the auxiliary measures in \Cref{prop:build}. As we have seen in \Cref{sec:trap}, it need not be shared by either of the measures in \Cref{thm:main}.

\subsubsection{The averaged kernel}
In this and the following four sections, $p$ denotes the exponent $n+q$ of the kernel obtained after averaging. The integrability exponent of \eqref{hyp:data} will play no role here.
We write $d=k+n+1$, $k\ge1$, and $x=(z,y)\in\R^k\times\R^{n+1}$.
For $a=(z,r)$ with $r>0$ let $S_a$ be the probability law of
$(z,r\omega)$ with $\omega$ uniform on $\Sph^n$.
We set $\pi(z,y)=(z,|y|)$ and
\begin{equation}
 L(a,b)=\iint K(x-w)\ud S_a(x)\ud S_b(w).
\end{equation}
The average in the first variable may be replaced by evaluation at
any point of the first sphere. Invariance in the geometric construction refers to
rotations of the last $n+1$ variables, unless stated otherwise.
We first take $k=1$, so that $d_0=n+2$. A point in the half-plane of parameters $(z,r)$ corresponds to an $n$-sphere, while a simple closed curve in this half-plane gives rise to a hypersurface. The choices of $n$ and of the dimension of the support of $\sigma$ are given below. In the first two cases, we pass from dimension $d_0$ to any $d\ge d_0$ by the argument of \Cref{sec:lift}.
\begin{equation}
\begin{array}{@{}llcc@{}}
\toprule
\text{range}&\text{choice of } n & p=n+q&\text{occupied dimension}\\
\midrule
d+q>5,\ q\ne1 & n=2\ (q>1),\ n=3\ (q<1)&(3,4)&n\\
d+q>5,\ q=1 & n=3 &4&n\\
5-\delta<d+q\le5 & n=d-2 & (3-\delta,3]&n+1\\
\bottomrule
\end{array}
\end{equation}
For $a=(z,r)$ and $b=(w,s)$ the squared distance between samples on
the two spheres is $|a-b|^2+rs u^2$, where $u=|\omega-\omega'|$
has density
\begin{equation}\label{eq:chord}
 c_n u^{n-1}(1-u^2/4)^{(n-2)/2}\qquad(0<u<2).
\end{equation}
This follows from the distribution of one coordinate of $\omega$
by $\omega\cdot\omega'=1-u^2/2$. On compact parameter sets away
from the axis, the kernel $L$ is jointly $C^j$ for integers $j<n+q$.
Indeed, differentiation of order $j$ costs at most a constant times
the distance to power $q-j$, integrable by \eqref{eq:chord} when
$q-j<0$. The same estimate applies with one angle fixed.
\subsubsection{Expansion near the diagonal}
We use $k_p(Z)=|Z|^p/p$ for $2<p<4$ and $k_4(Z)=-|Z|^4\log|Z|$,
with value zero at zero. On a neighborhood of each diagonal point
of positive radius we have
\begin{equation}\label{lay:local}
       L(X,Y)=A(X,Y)+g(X,Y)k_p(X-Y),\qquad g(X,X)>0
\end{equation}
for smooth functions $A,g$. We give the computation simultaneously for the three cases above.
We write $r,s$ for the two radii, $a=q/2$, $b=n/2$, $m=a+b=p/2$.
By the chord density,
\begin{equation}
 L(X,Y)=(rs)^a f(|X-Y|^2/(rs)),\quad
 f(t)=-C_n\int_0^4 u^{b-1}(4-u)^{b-1}(t+u)^a\ud u .
\end{equation}
For $t>0$ we may differentiate under the integral. To eliminate the weight, we use the identity
\begin{align}
 &(a-1)t(t+4)-2(m-1)(t+2)(t+u)+(a+2b-1)(t+u)^2\notag\\
 &\qquad=-b(4-2u)(t+u)-(a-1)u(4-u).
\end{align}
Multiplying by $-C_n a u^{b-1}(4-u)^{b-1}(t+u)^{a-2}$, the right-hand side becomes $C_n a\,\partial_u(u^b(4-u)^b(t+u)^{a-1})$. Its integral vanishes since $b>0$. We obtain
\begin{equation}
 t(t+4)f''-2(m-1)(t+2)f'+a(a+2b-1)f=0.
\end{equation}
Substituting $t^z\sum_{j\ge0}a_jt^j$, $a_0=1$, we find $4z(z-m)=0$ from the coefficient of $t^{z-1}$. At order $t^{z+j-1}$, $j\ge1$, we obtain
\begin{equation}
 4(j+z)(j+z-m)a_j+(j+z-1-a)(j+z-a-2b)a_{j-1}=0.
\end{equation}
Thus the ratio $a_j/a_{j-1}$, whenever defined, is
\begin{equation}
 -\frac{(j+z-1-a)(j+z-a-2b)}{4(j+z)(j+z-m)}.
\end{equation}
For $1<m<2$ these give two independent convergent solutions for
$0<t<4$ (a zero numerator terminates the series).
At $m=2$ use the solution $f_2=t^2(1+O(t))$ from the second
series. A second solution is $f_2(t)\int^t u(u+4)f_2(u)^{-2}\ud u$,
by the differential equation. Integrating its convergent Laurent
series gives an analytic function plus a multiple of $f_2\log t$.
It remains to determine the sign of the singular term. Differentiating twice and substituting $u=tv$ in the integral over $0<u<1$ gives
\begin{equation}
 f''(t)=C_n a(1-a)t^{m-2}
 \int_0^{1/t}v^{b-1}(4-tv)^{b-1}(1+v)^{a-2}\ud v+O(1).
\end{equation}
For $m<2$, the integrand is bounded by $Cv^{b-1}(1+v)^{a-2}$, which is $O(v^{m-3})$ at infinity. In particular,
\begin{equation}
 \lim_{t\downarrow0}t^{2-m}f''(t)
 =C_n a(1-a)4^{b-1}\int_0^\infty v^{b-1}(1+v)^{a-2}\ud v>0 .
\end{equation}
The coefficient of $t^m$ is this limit divided by $m(m-1)$. When $m=2$, on $1\le v\le 1/t$ the integrand equals $4^{b-1}/v+O(v^{-2}+t)$. Hence
\begin{equation}
 f''(t)=C_n a(1-a)4^{b-1}\log(1/t)+O(1).
\end{equation}
Since $(t^2\log t)''=2\log t+3$, the coefficient of $t^2\log t$ is negative. Finally,
\begin{equation}
 (rs)^a t^m=(rs)^{-b}|X-Y|^p,\qquad \log t=2\log|X-Y|-\log(rs).
\end{equation}
The $\log(rs)$ term is smooth at $p=4$. This proves \eqref{lay:local} with the indicated sign for both choices of $k_p$.

\subsubsection{Positivity of the quadratic form}
For either the averaged kernel $L$ or the planar kernel $k_p$
with $2<p<4$, let $T$ be a compactly supported linear combination
of measures and their first derivatives (in the problem for the averaged kernel
supported away from the axis). Then
\begin{equation}\label{eq:pd}
 T^X T^Y L(X,Y)>0 \quad\text{if }T1=0,\ T\ne0,\qquad
 T^X T^Y k_p(X-Y)>0 \quad\text{if }T1=TX=0,\ T\ne0 .
\end{equation}
To prove the first assertion, we lift $T$ to a distribution on the ambient space by averaging the test function on each sphere. This operation is injective, as is seen by testing the resulting distribution against functions of $\pi$. Up to positive multiplicative constants, the kernels $-|x-y|^q$ in the ambient space and $k_p(x-y)$ in the parameter plane admit the respective representations
\begin{equation}
 \int_0^\infty(e^{-t|x-y|^2}-1)t^{-1-q/2}\ud t,
 \qquad
 \int_0^\infty(e^{-t|x-y|^2}-1+t|x-y|^2)t^{-1-p/2}\ud t .
\end{equation}
When the distributions are applied in both variables, the constant term drops out by the zero mass condition. In the planar case the quadratic term also drops out, since
\begin{equation}
 T^X T^Y|X-Y|^2=2(T1)(T|X|^2)-2|TX|^2=0.
\end{equation}
We justify the interchange with the $t$ integral. On compact sets, up to one derivative in each variable, the two expressions in parentheses are $O(t)$ and $O(t^2)$ as $t\downarrow0$, respectively, by Taylor's formula. For $t\ge1$, the mixed second derivatives of the Gaussian are bounded by $Ct e^{-t|x-y|^2/2}$. On averaging over spheres with radii bounded below, \eqref{eq:chord} gives
\begin{equation}
 Ct\int_0^2 e^{-ctu^2}u^{n-1}(1-u^2/4)^{(n-2)/2}\ud u
 \le Ct^{1-n/2}\int_0^\infty e^{-cv^2}v^{n-1}\ud v+Cte^{-ct}.
\end{equation}
Here we split at $u=1$. The large $t$ bounds including the subtractions are therefore $O(1+t^{1-n/2})$ and $O(t)$, respectively. The required integrals converge since $n+q>2$ and $2<p<4$.

Let $U$ denote the lifted distribution in the first case and $T$ in the second, and let $D$ be the dimension of its ambient space. Fourier inversion yields
\begin{equation}
 U^xU^y e^{-t|x-y|^2}=(4\pi t)^{-D/2}
 \int_{\R^D}e^{-|\xi|^2/(4t)}|\widehat U(\xi)|^2\ud\xi>0
\end{equation}
if $U\ne0$. This proves \eqref{eq:pd}. In particular, taking $Tf=\sum_i v_i\cdot\nabla f(X_i)$ at distinct sites gives
\begin{align}
 T^XT^YL(X,Y)&=\sum_{i,j}v_i\cdot\nabla_X\nabla_Y L(X_i,X_j)v_j,\\
 T^XT^Yk_p(X-Y)&=-\sum_{i,j}v_i\cdot D^2k_p(X_i-X_j)v_j .
\end{align}
Here $T1=0$ and $TX=\sum_i v_i$. Thus the first matrix is positive definite and the second is positive definite on the subspace $\sum_i v_i=0$.

\subsubsection{The stationary equations for a finite configuration}
For distinct sites $X_i$ consider the functional and potential
\begin{equation}\label{pointD}
 \begin{split}
 Df&=\sum_i(a_i f(X_i)+c_i\cdot\nabla f(X_i))-\int f\ud\lambda ,
    \qquad D1=0,\\
 W(X)&=\tfrac12 X^\top H X+\ell\cdot X+D^Y k_p(X-Y) .
 \end{split}
\end{equation}
Here $\lambda$ is nonnegative, compactly supported away from the
sites, and $H$ is symmetric. With $a_i,\lambda,H$ fixed, the
conditions prescribing $DX$ and each $\nabla W(X_i)$ determine
$c_i,\ell$ uniquely. Indeed, test the homogeneous gradient equations
by $c_i$ and use \eqref{eq:pd} and the zero sum to obtain $c_i=0$,
then $\ell=0$. The system is square. We call $c_i$ the dipoles.

We describe a configuration which will be used in both the point and the curve constructions. For $2<p<4$, we take
\begin{equation}
 X_\pm=\pm e_1/2,\qquad Y_\pm=\pm\sqrt3 e_2/2,\qquad
 a_\pm=1,\quad\lambda=\delta_{Y_+}+\delta_{Y_-},\qquad H=0 .
\end{equation}
All three distances from either site to the other three points
are one. Thus, $DX=0$ and $\nabla W(X_\pm)=0$ with zero dipoles
and $\ell=0$, since $X_\pm-X_\mp-(X_\pm-Y_+)-(X_\pm-Y_-)=0$.
Using $D^2k_p(Z)=\Id+(p-2)ZZ^\top$ at unit vectors gives
\begin{equation}\label{crossH}
 D^2W(X_\pm)=\operatorname{diag}
      \left(-1+\tfrac{p-2}2,-1-\tfrac{3(p-2)}2\right).
\end{equation}
After interchanging axes its entries satisfy
$\lambda_1<0$ and $\lambda_2>\lambda_1/(p-1)$, as multiplying
the difference by $p-1$ gives $p(p-2)/2$.
We will keep $D1=DX=0$ and $H=0$ for the final planar problems.

\subsection{\texorpdfstring{Construction of the critical point for $3<p<4$}{Construction of the critical point for 3<p<4}}\label{points}
The two eigenvalues in \eqref{crossH} are negative. To obtain \eqref{eq:core}, we will replace each of the two points by a finite configuration at which the Hessian is positive definite, while preserving the mass and first moment constraints and the vanishing of the gradient. We then pass from $k_p$ to $L$ and replace the resulting signed functional by a difference of probability measures.

\subsubsection{Splitting a site}
\begin{lemma}\label[lemma]{lem:binary}
For $3<p<4$ we can replace the two positive sites of
\eqref{crossH} by finitely many sites in \eqref{pointD} with
the same exterior measure, $D1=DX=0$, $H=0$,
$\nabla W(X_i)=0$ and $D^2W(X_i)>0$ at every new site.
\end{lemma}
\begin{proof}
We next compute the effect of replacing one site $X_*$ by two sites
$X_*\pm t e$, with $e$ a unit vector and $t>0$ small.
We use orthonormal coordinates with first vector $e$, and write
\begin{equation}
 D^2W(X_*)=\begin{pmatrix}h&b\\b&c\end{pmatrix}.
\end{equation}
Here and below $W$ uses the solution of the linear system for the
indicated configuration. We claim that the Hessians at the unchanged
sites converge to their previous values, while both new Hessians
converge to
\begin{equation}\label{eq:binaryrule}
 \begin{pmatrix}Bh&Bb\\Bb&c-Ah\end{pmatrix},
 \qquad A=\frac{p-2}{2(p-1)},\qquad B=\frac{4-p}{2}.
\end{equation}

We assign to each of $X_*\pm te$ half the mass at $X_*$. This preserves the first moment of the atomic part of the functional. The contributions of the two masses to the gradients and Hessians at one another are $O(t^{p-1})$ and $O(t^{p-2})$, respectively. In particular, the former still tend to zero when we divide the difference of the gradients by $2t$. The interactions with $\lambda$ are smooth.

For the two dipoles, we make the change of variables
\begin{equation}
 c_\pm=\frac{c_*}2\pm t^{3-p}v,
\end{equation}
where $c_*$ now denotes their unknown sum. We retain the gradient equations at all other points and replace the two equations at $X_*\pm te$ by their average and their difference divided by $2t$. These changes are invertible for $t>0$. We check convergence of the coefficients of the resulting affine system as $t\downarrow0$.

At each of the unchanged points, the terms containing $v$ combine to give $O(t^{4-p})v$ in both the gradient and the Hessian by smoothness away from the origin.
Their contribution to the sum of the dipoles vanishes identically.
The self term at either new site has zero gradient and Hessian
because $D^2k_p(0)=D^3k_p(0)=0$. For the interaction between the two
new sites we use
\begin{equation}
 D^2k_p(2te)=(2t)^{p-2}(\Id+(p-2)ee^\top).
\end{equation}
Write $M_t=D^2k_p(2te)$. Since differentiation in the source variable introduces a minus sign, the mutual contributions to the two gradient equations are $-M_t c_-$ and $-M_t c_+$, respectively. Their average and divided difference are
\begin{align}
 -\tfrac12M_t(c_-+c_+)&=-\tfrac12 M_t c_*=O(t^{p-2})c_*,\\
 \frac1{2t}M_t(c_+-c_-)&=t^{2-p}M_tv
 =2^{p-2}\begin{pmatrix}p-1&0\\0&1\end{pmatrix}v.
\end{align}
Thus the limiting equations for the original variables are unchanged. The divided difference of the remaining smooth terms converges to $D^2W(X_*)e$ since the old self-interaction has zero Hessian. We obtain the additional equation
\begin{equation}
 \binom{h}{b}+2^{p-2}
       \begin{pmatrix}p-1&0\\0&1\end{pmatrix}v=0 .
\end{equation}
The limiting system is block triangular with invertible diagonal
blocks. All transformed coefficients of the solution therefore
converge, including $v$.

At either new site the part of the mutual Hessian from $c_*/2$ is
$O(t^{p-3})c_*$, tending to zero. The contribution from $v$ is the
same at both sites by oddness of the third derivative. It is
\begin{equation}
 t^{3-p}D^3 k_p(2te)[v]
  =(p-2)2^{p-3}
    \begin{pmatrix}(p-1)v_1&v_2\\v_2&v_1\end{pmatrix}.
\end{equation}
The limiting equation for $v$ gives $v=-2^{2-p}(h/(p-1),b)^\top$. Consequently the limiting Hessian is
\begin{equation}
 \begin{pmatrix}h&b\\ b&c\end{pmatrix}
 -\frac{p-2}{2}\begin{pmatrix}h&b\\ b&h/(p-1)\end{pmatrix}
 =\begin{pmatrix}Bh&Bb\\Bb&c-Ah\end{pmatrix},
\end{equation}
as claimed in \eqref{eq:binaryrule}.

It remains to choose a finite sequence of splitting directions.
We first work with the limiting rule \eqref{eq:binaryrule}.
Start with either matrix in \eqref{crossH} in the indicated order.
In an eigenbasis apply the rule repeatedly
with the first direction fixed. After $j$ steps the diagonal entries are
\begin{equation}
 B^j\lambda_1,\qquad
 \lambda_2-A\lambda_1\frac{1-B^j}{1-B}
   =\lambda_2-\frac{\lambda_1}{p-1}(1-B^j).
\end{equation}
Since $0<B<1$ and the second entry has strictly positive limit,
we reach an indefinite matrix of positive trace $T$ after finitely
many steps. Now take a unit vector with quadratic form zero, so that
$h=0$. The rule preserves the trace and multiplies the determinant by
$B^2$. The matrix stays indefinite. Repeating with a zero direction
of each new matrix, we can make the negative determinant arbitrarily
close to zero.

For the last step choose a unit vector with $h=T/4$, possible since
the smaller eigenvalue is negative and the larger exceeds $T$.
Then $c=3T/4$. Writing $D$ for the determinant before the step,
we have $b^2=hc-D$. The new determinant is
\begin{equation}
 Bh(c-Ah)-B^2 b^2
   =\frac{BT^2}{16}\big(3(1-B)-A\big)+B^2D>0
\end{equation}
when $|D|$ is sufficiently small. The first diagonal entry $Bh$ is
positive, so both resulting matrices are positive definite.

We apply each split to all descendants of both sites at that stage. This specifies a finite list of individual
operations, each acting on one matrix and leaving the others
unchanged in the limit. With the directions fixed in the ambient
plane, each operation on the list of Hessians is continuous.
Finally, we explain why the limiting operations can be realized by configurations of distinct points. Positive definiteness of all the final Hessians is an open condition. Taking successive inverse images under the finitely many continuous transformations of the Hessians, we obtain an open neighborhood of each intermediate list of matrices. Starting with the two original points, we choose $t>0$ at each step sufficiently small that the resulting list belongs to the next neighborhood. This is possible by \eqref{eq:binaryrule} applied with the current configuration fixed. Taking $t$ also smaller than half the distance from the point being split to every other point ensures distinctness throughout the construction.
\end{proof}

\subsubsection{Passage to the averaged kernel}
We next construct distinct points $b_i$ in the half-plane of positive radii and a functional
\begin{equation}\label{physD}
 T f=\sum_i (A_i f(b_i)+v_i\cdot\nabla f(b_i))-\int f\ud\Lambda ,
 \qquad T1=0,\quad \Lambda\ge0
\end{equation}
such that $\Lambda$ has finite support in the same half-plane, disjoint from the $b_i$, and $T^Y L(\cdot,Y)$ has zero gradient and positive definite Hessian at every $b_i$. We prove this assertion for $p=4$ in \Cref{quart}.

For $3<p<4$, let $D$ be given by \Cref{lem:binary}. We set $o=(0,1)$ and consider the rescaled functional $Tf=D(f(o+r\,\cdot))$ for $r>0$ small. We keep the masses and points fixed in the rescaled coordinates and allow the dipoles to vary. We set
\begin{equation}
 A_r(X)=D^Y A(o+rX,o+rY),\quad
 g_0=g(o,o),\quad G=\nabla_X\nabla_Y A(o,o)>0 .
\end{equation}
The last inequality follows from \eqref{eq:pd}. Impose
\begin{equation}
 r^{-2}\nabla A_r(0)=r^{p-2}g_0\ell,\qquad
 \nabla W_r(X_i)=0,
\end{equation}
where
\begin{equation}
 W_r(X)=\frac{A_r(X)-A_r(0)-\nabla A_r(0)\cdot X}{r^p g_0}
 +\ell\cdot X+D^Y\!\left(\frac{g(o+rX,o+rY)}{g_0} k_p(X-Y)\right).
\end{equation}
On solutions, $W_r$ is the potential for $L$ in rescaled coordinates
divided by $r^p g_0$, up to a constant. To see the role of the first equation, expand in the source variable. Since $D1=0$, we have
\begin{align}
 r^{-2}\nabla A_r(0)
 &=r^{-1}D^Y\big(\nabla_1 A(o,o+rY)-\nabla_1 A(o,o)\big)=G DX+O(r),\\
 \nabla^2 A_r(X)
 &=r^2D^Y\big(\nabla_1^2 A(o+rX,o+rY)-\nabla_1^2 A(o+rX,o)\big)\notag\\
 &=r^3\nabla_2\nabla_1^2 A(o+rX,o)[DX]+O(r^4).
\end{align}
The remainders are uniform on bounded sets of coefficients and compact sets of $X$, since the Taylor expansion holds also after one derivative in $Y$. Use $DX$ as two of the dipole coordinates. The first equation has coefficient block $G+O(r)$ in these coordinates. Solving it gives $DX=O(r)+O(r^{p-2}|\ell|)=O(r)$ for bounded remaining variables. On any fixed ball centered at zero, Taylor's formula now gives
\begin{equation}
 \left\|\frac{A_r-A_r(0)-\nabla A_r(0)\cdot X}{r^p g_0}\right\|_{C^2}
 \le C r^{-p}\|\nabla^2 A_r\|_\infty\le C r^{4-p}\longrightarrow0.
\end{equation}
The last term of $W_r$ converges in $C^2$ since $k_p\in C^3$ for $p>3$. These estimates hold coefficientwise
for affine systems. We have exactly the invertible limiting system
\eqref{pointD} with $DX=0$. Its solution persists for small $r$,
including strict Hessian positivity. This proves \eqref{physD}
with $b_i=o+rX_i$ and the rescaled exterior measure.

\subsubsection{Construction of the probability measures}
Let $\eta=N^{-1}\sum_{i=1}^N\delta_{b_i}$ in parameter space. For $t$
near zero allow signed weights and use
\begin{equation}
     g_{t,Z}=\sum_i (N^{-1}-tA_i)\delta_{Z_i}+t\Lambda.
\end{equation}
We solve $\nabla_X\int L(b_i,Y)\ud(\eta-g_{t,Z})(Y)=0$ for all $i$,
where the derivative acts before evaluation. At $t=0,Z_i=b_i$
the derivative in $Z$ is $-N^{-1}(\nabla_X\nabla_Y L(b_i,b_j))_{ij}$,
invertible by \eqref{eq:pd}. The implicit function theorem gives
$Z(t)$. For every smooth test function $f$,
\begin{align}
 \left.\frac{\mathrm d}{\mathrm dt}\right|_{t=0}(\eta-g_{t,Z(t)})(f)
 &=\sum_i A_i f(b_i)-\frac1N\sum_i Z_i'(0)\cdot\nabla f(b_i)-\int f\ud\Lambda.
\end{align}
Subtracting \eqref{physD} from this identity and applying the difference to the gradient equations yields
\begin{equation}
 \sum_j\nabla_X\nabla_Y L(b_i,b_j)\big(-Z_j'(0)/N-v_j\big)=0
 \quad\text{for every }i.
\end{equation}
Thus $-Z_j'(0)/N=v_j$ by \eqref{eq:pd}. Since $p>3$, we may differentiate the observation Hessians once in $t$. Their values at $t=0$ vanish, so
\begin{equation}
 \int\nabla_X^2L(b_i,Y)\ud(\eta-g_{t,Z(t)})(Y)
 =t\,T^Y\nabla_X^2L(b_i,Y)+o(t).
\end{equation}
The coefficient of $t$ is positive definite by construction.
We fix $t>0$ so small that the weights are positive, the Hessians
are positive definite, and the derivative in $Z$ is still invertible.
The weights sum to one by $T1=0$.
We replace each atom at $A$ in $g_{t,Z}$ by the law of $A+\delta V$
where $V$ has a smooth compactly supported density in the unit disk.
The equations are continuously differentiable in $(Z,\delta)$ even
at $\delta=0$ by differentiation under a fixed integral. Varying the
centers $Z$ by the implicit function theorem preserves the exact
gradient equations and strict Hessian inequalities. For small
$\delta>0$ the resulting smooth parameter density $g$ is supported
away from radius zero. Lifting gives the smooth probability density
\begin{equation}
 \mu_*(z,y)=\frac{g(z,|y|)}{|\Sph^n|\,|y|^n},
\end{equation}
extended by zero near the axis. This proves \eqref{eq:core} in
dimension $d_0=n+2$.
Here $\sigma$ is the lift of $\eta$ and $\Phi_*=\phi\circ\pi$,
with $\phi$ the averaged potential. At a point of the support,
\begin{align}
 \nabla\Phi_*&=D\pi^\top(\nabla\phi)\circ\pi=0,\\
 D^2\Phi_*&=D\pi^\top(D^2\phi\circ\pi)D\pi+
 \sum_l(\partial_l\phi\circ\pi)D^2\pi_l=D\pi^\top(D^2\phi\circ\pi)D\pi.
\end{align}
Since $D\pi D\pi^\top=\Id$ and $\ker D\pi$ is tangent to the orbit, $D\pi$ maps the normal space isometrically onto the parameter plane. This gives the asserted positive normal Hessians.

\subsubsection{Extension to higher dimensions}\label{sec:lift}
Embed both measures in the coordinate plane $\R^{d_0}\times\{0\}$
of $\R^d$. We write $x$ for the original variables and $u$ for the added
coordinates. For the potential $\widetilde\Phi$ of the embedded
difference and every occupied point $x$, direct differentiation gives
\begin{equation}\label{eq:lift}
 \partial_{u_j u_j}\widetilde\Phi(x,0)
   =-q\int |x-w|^{q-2}\ud(\sigma-\mu_*)(w)
   =\frac{\Delta_x\Phi_*(x)}{d_0+q-2}>0.
\end{equation}
The singularity is integrable by $n+q>2$ and boundedness of the
old target density. One can differentiate the averaged potential
jointly using the chord bound and, for the target, integrating the
same bound over its projected support. At an occupied point
$\Delta_x\Phi_*=\phi_{zz}+\phi_{rr}+(n/r)\phi_r>0$ by stationarity
and positive definiteness in the two old coordinates. All first derivatives in the added coordinates and all mixed
Hessian entries involving an added coordinate vanish by reflection symmetry. Thus, all projected directions have strictly
positive curvature.

It remains to give the target a density in the added coordinates.
We use the product of the original target with the law of $\delta V$ in
those coordinates, for a smooth compactly supported probability
density of $V$. Let $\Lambda_\delta$ be this target in the projected coordinates. Allow the sites $b_i$ to vary in all $k+1$ projected directions and write
\begin{equation}
 \mathcal F_i(b,\delta)=\frac1N\sum_j\nabla_1L(b_i,b_j)
 -\int\nabla_1L(b_i,Y)\ud\Lambda_\delta(Y).
\end{equation}
At the embedded configuration, let $H_i$ denote the observation Hessian computed above. Differentiating in the observation variable and then in the source variables gives
\begin{equation}
 \sum_i u_i\cdot(D_b\mathcal F(b,0)u)_i
 =\sum_i u_i\cdot H_i u_i+
 \frac1N\sum_{i,j}u_i\cdot\nabla_1\nabla_2L(b_i,b_j)u_j>0
\end{equation}
for $u\ne0$, by \eqref{eq:pd}. Joint $C^2$ regularity of $L$ permits differentiation under the integral in the fixed law of $V$, including at $\delta=0$. The implicit function theorem therefore gives $b(\delta)$ with $\mathcal F(b(\delta),\delta)=0$. Small positive $\delta$ gives the required density with
strictly positive observation Hessians at the adjusted sites. This
completes the point construction.

\subsection{The stationary equations on curves}\label{sectionlayer}
In \Cref{points} we used that $D^3 k_p(0)=0$ both in splitting a point into two points and in perturbing the target. This is where the restriction $p>3$ entered. At $p=3$, the limit of the third derivative at the origin depends on the direction of approach. On the other hand, the restriction of the singularity $|X|^{p-3}$ to a smooth regular curve through the origin is locally integrable for every $p>2$. This observation suggests replacing the point evaluations in \eqref{pointD} by integration along curves. The finite system prescribing the gradient at each point is then replaced by a system prescribing two traces of the potential.
Let $2<p\le3$, $k_p(X)=|X|^p/p$, and let $Y_j$ be finitely many
disjoint smooth embedded closed curves in the plane, parametrized
on $\mathbb T=\mathbb R/(2\pi\mathbb Z)$ with nonzero speed.
We write $n_j$ for smooth unit normals and $\mathrm{d}m=\mathrm{d}t/(2\pi)$.
We consider the functional
\begin{equation}\label{lay:form}
 Df=\sum_j\int\big(a_j(t) f(Y_j(t))+
 b_j(t)n_j(t)\cdot\nabla f(Y_j(t))\big)\ud m(t)-\int f\ud \lambda .
\end{equation}
Here $\lambda$ is a fixed finite positive measure of compact support
disjoint from the curves. The sign convention is the derivative of
the test function in the positive normal direction. In the application, the
kernel is the average $L$ of $-|x-y|^q$ over spheres of dimension
$n=d-2$ in the last $n+1$ coordinates. We take $p=n+q$ and restrict
both parameters to the half-plane of positive radii for $L$.

\subsubsection{The trace equations}
\begin{lemma}\label[lemma]{lay:invert}
For $K=L$, let $V(X)=D^YK(X,Y)$. Prescribing the trace of $V$ up to an additive constant on each curve, the normal derivative of $V$ on each curve, and each mass $\int a_j\ud m$ determines uniquely the coefficients $a_j,b_j$ and the additive constants. For $K(X,Y)=k_p(X-Y)$, the same conclusion holds with $V(X)=D^YK(X,Y)+\ell\cdot X$ if we also prescribe $DX$ and include $\ell\in\R^2$ among the unknowns.

In both cases, smooth data give smooth solutions. For every $s\ge0$, the linear part of the system is a bounded isomorphism, where the domain and range for the function components are respectively given by
\begin{equation}
 \prod_j (H^s\times H^{s+1})(\mathbb T)
  \longrightarrow \prod_j (H^{s+p+1}\times H^{s+p})(\mathbb T).
\end{equation}
\end{lemma}

\begin{proof}
We first record an estimate which we will also use when perturbing the trace equations. Writing $h=t-u$ for the difference of the parameters, we consider a kernel $B(t,h)$ smooth away from $h=0$ and satisfying
\begin{equation}
 |\partial_t^l\partial_h^m B(t,h)|\le C_{lm}|h|^{\gamma-m},
 \qquad \gamma>-1,
\end{equation}
In the Fourier basis on $\mathbb T$, the operator $f\mapsto\int B(t,h)f(t-h)\ud m(h)$ has matrix coefficients
\begin{equation}
 B_{jr}=\int_{\mathbb T^2}e^{-\mathrm i(j-r)t}B(t,h)e^{-\mathrm irh}\ud m(t)\ud m(h).
\end{equation}
We claim that
\begin{equation}\label{lay:fourier}
 |B_{jr}|\le C_M(1+|j-r|)^{-M}(1+|r|)^{-1-\gamma}
\end{equation}
for every integer $M\ge0$. Indeed, we integrate by parts in $t$ at frequency $j-r$ and decompose the integral in $h$ using a smooth dyadic partition of unity away from zero. On $|h|\asymp l$, estimating directly or integrating by parts $N>1+\gamma$ times at frequency $r$ gives a bound of
\begin{equation}
 C_{M,N}(1+|j-r|)^{-M}l^{1+\gamma}\min\{1,(|r|l)^{-N}\},
\end{equation}
where we use the first bound for $r=0$. For $|r|\ge1$, summing over the dyadic scales gives
\begin{equation}
 \sum_{l\le |r|^{-1}}l^{1+\gamma}
 +|r|^{-N}\sum_{l>|r|^{-1}}l^{1+\gamma-N}
 \le C|r|^{-1-\gamma}+C|r|^{-N}|r|^{N-1-\gamma}.
\end{equation}
This proves \eqref{lay:fourier}, also for a different kernel in each input column $r$ provided the bounds are uniform. Writing $\langle r\rangle=1+|r|$, we obtain
\begin{align}
 \langle j\rangle^{s+1+\gamma}|(Bf)_j|
 &\le C_M\sum_r\langle j-r\rangle^{-M+|s+1+\gamma|}
 \langle r\rangle^s|\widehat f(r)|,\\
 \|Bf\|_{H^{s+1+\gamma}}
 &\le C_M\left(\sum_{k\in\mathbb Z}\langle k\rangle^{-M+|s+1+\gamma|}\right)\|f\|_{H^s}
\end{align}
by Young's inequality. Take $M>1+|s+1+\gamma|$. Smooth terms map into every Sobolev space.

For a single curve write $v(t)=|Y'(t)|$, $g_0(t)=g(Y(t),Y(t))$,
taking $g_0=1$ in the planar model. The two diagonal blocks of
the trace system have principal kernels
\begin{equation}
 g_0(t) v(t)^p |2\sin(h/2)|^p/p,\qquad
 -g_0(t)v(t)^{p-2}|2\sin(h/2)|^{p-2}.
\end{equation}
To verify these assertions, set $Z=Y(t)-Y(t-h)$, $n=n(t)$, and $n'=n(t-h)$. Taylor expansion and orthogonality give
\begin{equation}
 |Z|^2=h^2(v(t)^2+O(h)),\qquad Z\cdot n=O(h^2),\quad
 Z\cdot n'=O(h^2),\quad n\cdot n'=1+O(h^2),
\end{equation}
where the quotients in each remainder are smooth. The first normal derivatives of $k_p$ are therefore $O(|h|^p)$. For the mixed derivative we compute
\begin{align}
 -n\cdot D^2k_p(Z)n'
 &=-|Z|^{p-2}n\cdot n'-(p-2)|Z|^{p-4}(Z\cdot n)(Z\cdot n')\notag\\
 &=-v(t)^{p-2}|2\sin(h/2)|^{p-2}+O(|h|^{p-1}).
\end{align}
Terms in which a normal derivative falls on $g$ are $O(|h|^p)$. Since $g(Y(t),Y(t-h))=g_0(t)+O(h)$, the remainders in the two diagonal blocks have exponents $\gamma=p+1,p-1$ respectively, and the two other blocks have $\gamma=p$. The derivative bounds follow from the smooth quotients above.
The Fourier coefficients
$u_r$ of $|2\sin(h/2)|^\alpha$ are even and satisfy
\begin{equation}
 u_r/u_{r-1}=(r-1-\alpha/2)/(r+\alpha/2)\quad(r\ge1).
\end{equation}
We multiply by $e^{ih}-1$ and integrate by parts using
\begin{equation}
(e^{ih}-1)\partial_h|2\sin(h/2)|^\alpha
=(i\alpha/2)(e^{ih}+1)|2\sin(h/2)|^\alpha.
\end{equation}
Taking the $r$th Fourier coefficient gives
\begin{equation}
 (r-1)u_{r-1}-ru_r=\tfrac\alpha2(u_{r-1}+u_r),
\end{equation}
as asserted. For $\alpha=p,p-2$, $u_0>0$ and no factor in the recurrence vanishes. For $r$ large,
\begin{equation}
 \log|u_r/u_{r-1}|=\log\left(1-\frac{1+\alpha}{r+\alpha/2}\right)
 =-\frac{1+\alpha}{r}+O(r^{-2}).
\end{equation}
Summing gives $|u_r|\asymp(1+|r|)^{-1-\alpha}$. Thus the principal blocks are isomorphisms, since multiplication by each smooth positive coefficient is invertible. Applied to $(a,b)\in H^s\times H^{s+1}$, the remainder in the first row belongs to $H^{s+p+2}$ and that in the second row to $H^{s+p+1}$. Both inclusions into the stated target spaces are compact by Fourier truncation.
The extra scalar unknowns and equations have equal dimension. After
adjoining any isomorphism on these coordinates we have a compact
perturbation of an isomorphism, so it suffices to prove injectivity by
the Fredholm alternative. The same estimates applied repeatedly to the
equation show that a solution for smooth data is smooth.

In the homogeneous system let $T$ be the functional \eqref{lay:form} without $\lambda$ and set $\ell=0$ for $K=L$. We have $V(Y_j)=C_j$, $\partial_{n_j}V(Y_j)=0$ and $\int a_j\ud m=0$ for every $j$. Hence
\begin{align}
 T^XT^YK(X,Y)&=T(V)-\ell\cdot TX\notag\\
 &=\sum_j\left(C_j\int a_j\ud m+\int b_j\,\partial_{n_j}V(Y_j)\ud m\right)-\ell\cdot TX=0,
\end{align}
since $TX=0$ in the planar model. Thus $T=0$ by \eqref{eq:pd}. In a tube about $Y_j$, take $f(Y_j(t)+u n_j(t))=\chi(u)(f_0(t)+u f_1(t))$ with $\chi$ supported in the tube and equal to one near zero. Then
\begin{equation}
 0=Tf=\int(a_j f_0+b_j f_1)\ud m
\end{equation}
for arbitrary smooth $f_0,f_1$. Hence $a=b=0$. A linear function
constant on a closed embedded regular curve is constant on the
plane, so also $\ell=0$. All the additive constants vanish.
\end{proof}

\subsubsection{Replacement of points by families of curves}
We explain how to use a solution of the trace equations near each point of a finite configuration. In this argument, the smooth part of the averaged kernel refers to the following convention. When a point interacts with itself, we use the function $A$ of \eqref{lay:local}, including when differentiating in either variable. For interactions between distinct points, we use the full kernel. Since $p>2$, the value and the first two derivatives at coincidence are unchanged by this convention.

\begin{lemma}\label[lemma]{lay:promote}
We take distinct sites $z_i$ of positive radii. For an exterior positive
measure $\lambda$ of compact support disjoint from the sites and of
positive radii let
\begin{equation}
 T f=\sum_i (A_i f(z_i)+c_i\cdot\nabla f(z_i))-\int f\ud \lambda,
 \qquad \sum_i A_i=\lambda(1).
\end{equation}
We assume the gradients of $T^Y L(X,Y)$ vanish at all sites. Denote
the observation Hessian of its smooth part there by $H_i$ and put
$g_i=g(z_i,z_i)$. If $p<3$ require $c_i=0$. For $p=3$ arbitrary
$c_i$ are allowed.

For each $i$ suppose a planar family of curves as above with
functional $D_i$ satisfies
\begin{equation}
 D_i1=0,\qquad D_i X=g_i c_i,\qquad
 W_i(X)=\tfrac12 X^\top H_i X+\ell_i\cdot X+D_i^Y k_p(X-Y).
\end{equation}
Suppose $W_i$ is constant on each curve separately, its gradient
vanishes there, and its second normal derivative is strictly positive
there. The exterior measure of $D_i$ is allowed to be zero. Then
for all sufficiently small $r>0$, on the union of the curves
$z_i+rY_{ij}$ there is a functional of the form \eqref{lay:form}
of total mass zero whose $L$-potential is constant on each curve,
has vanishing gradient and has strictly positive second normal
derivative on each curve.

The same statement holds for an incoming planar problem with kernel
$k_p$ and an additional fixed quadratic polynomial of degree at most
two. In that case add this polynomial to the potential used to
define the gradients and Hessians, allow its linear coefficients to
be adjusted in the conclusion, and preserve the initial first moment
$TX$ as well as the mass.
\end{lemma}

\begin{proof}
For each $i$, we keep the exterior measure and the mass of each component of $D_i$ fixed and allow the two densities on each curve to vary. We fix a smooth probability measure $P_i$ on one of the curves of this family and consider the functional
\begin{equation}
 T_r f=\sum_i \left[
  \frac{r^{2-p}}{g_i}D_i(f(z_i+r\,\cdot))
   +A_i P_i(f(z_i+r\,\cdot))\right]-\int f\ud \lambda.
\end{equation}
Its mass is zero. We use the same notation for an incoming planar
problem, with $g_i=1$. Near $z_i$ write $V^s_{i,r}$ for the smooth
part of the new potential, removing the singular kernel in
\eqref{lay:local} for the entire contribution from family $i$,
including $P_i$. We write $\beta=3-p$. We impose as rows of the system
\begin{equation}\label{lay:grad}
 r^{-\beta}\nabla V^s_{i,r}(z_i)=r^{1-\beta}\ell_i
\end{equation}
with $\ell_i$ unknown. In the incoming planar variant vary the
original linear coefficients by $r^\beta l$, with $l$ unknown,
and append $r^{-\beta}(T_r X-TX)=0$.

On each reference family take the trace and normal derivative of the
following expression in $X$, requiring constant traces on separate
curves and zero normal derivatives,
\begin{align}
 &\frac{V^s_{i,r}(z_i+rX)-V^s_{i,r}(z_i)
             -r\nabla V^s_{i,r}(z_i)\cdot X}{r^2}
       +\ell_i\cdot X\notag\\
 &\quad+g_i^{-1} D_i^Y\big(g(z_i+rX,z_i+rY) k_p(X-Y)\big)\notag\\
 &\quad+r^{p-2} A_i P_i^Y\big(g(z_i+rX,z_i+rY) k_p(X-Y)\big).
\end{align}
On solutions of \eqref{lay:grad} these equations say exactly that
the original potential has the desired values and gradients. The
normal Hessian of this expression equals the normal Hessian in the original coordinates.

We describe the limit in the operator norms of \Cref{lay:invert}.
When taking differences of trial functions we restrict to the prescribed
component masses. Let $L^s_{ij}$ denote the smooth kernel used near $(z_i,z_j)$, so that for $i=j$ we have removed the singular part of \eqref{lay:local}. Since $D_j1=0$, Taylor expansion in $Y$ gives
\begin{align}
 r^{2-p}D_j^Y L^s_{ij}(x,z_j+rY)
 &=r^{3-p}(D_j X)\cdot\nabla_2 L^s_{ij}(x,z_j)+O(r^{4-p}),\\
 P_j^Y L^s_{ij}(x,z_j+rY)&=L^s_{ij}(x,z_j)+O(r).
\end{align}
The first Taylor remainder before multiplication by $r^{2-p}$ is $O(r^2)$ also in $C_Y^1$ on the fixed supports. This accounts for the derivatives in $D_j$. Since $4-p\ge1$, on bounded sets of coefficients we obtain, locally with every fixed number of observation derivatives,
\begin{equation}
 V^s_{i,r}=V^s_{i,0,\mathrm{mass}}
 +r^\beta\sum_j g_j^{-1}(D_j X)\cdot
       \nabla_Y L^s_{ij}(\cdot,z_j)+O(r).
\end{equation}
Here the first term consists of the original point charges, exterior
measure and any original polynomial. In the incoming planar problem
replace $L^s_{ij}$ by the corresponding smooth kernels and include
$r^\beta l\cdot X$ in the expansion. Write $d_j=g_j^{-1}D_j X$. Taking a gradient, subtracting the original stationary equation, and dividing by $r^\beta$ gives, in the averaged problem,
\begin{equation}
 \sum_j\nabla_1\nabla_2 L(z_i,z_j)(d_j-c_j)
 =r^{1-\beta}\ell_i+O(r^{1-\beta}).
\end{equation}
Here $c_j=0$ if $\beta>0$. When $\beta=0$ the old dipoles contribute at order one. In both cases the mixed derivative of the singular part at coincidence is zero since $p>2$. The limiting matrix is positive definite by \eqref{eq:pd}, so $d_j=c_j$ in the limit.

For the incoming planar system, write $M_{ij}=-D^2k_p(z_i-z_j)$ and $e_j=d_j-c_j$. The limiting gradient and first moment equations read
\begin{equation}
 \sum_j M_{ij}e_j+l=0,\qquad \sum_i e_i=0.
\end{equation}
Indeed, $r^{-\beta}(T_rX-TX)=\sum_j e_j+O(r^{1-\beta})$. Pairing the first equations with $e_i$ and summing gives
\begin{equation}
 0=\sum_{i,j}e_i\cdot M_{ij}e_j+l\cdot\sum_i e_i
 =\sum_{i,j}e_i\cdot M_{ij}e_j.
\end{equation}
The planar assertion of \eqref{eq:pd} implies $e=0$, and hence $l=0$. This proves invertibility of the finite system in either case.

For the trace equations, the smooth term has the exact representation
\begin{align}
 &\frac{V^s_{i,r}(z_i+rX)-V^s_{i,r}(z_i)-r\nabla V^s_{i,r}(z_i)\cdot X}{r^2}\notag\\
 &\qquad=\int_0^1(1-t)X^\top D^2V^s_{i,r}(z_i+trX)X\ud t
 \longrightarrow\tfrac12 X^\top H_iX
\end{align}
after solving for the limiting moments. In the $D_i$ term, $g(z_i+rX,z_i+rY)/g_i-1$ is $O(r)$ with all fixed derivatives on compact sets. Thus \eqref{lay:fourier} bounds the error in the corresponding trace operators by $O(r)$. The $P_i$ term is $O(r^{p-2})$. This leaves precisely the two traces of $W_i$.
More explicitly one first solves for the first moments by the finite
matrix and then applies the planar assertion of \Cref{lay:invert}
independently to each family with these prescribed first moments.
This procedure works for arbitrary right sides in the gradient and trace rows. To make the perturbation argument explicit, denote the linear parts on the fixed spaces by $\mathcal A_r$ and the right sides by $f_r$. We have shown $\|\mathcal A_r-\mathcal A_0\|\to0$ and $f_r\to f_0$. Once $\|\mathcal A_0^{-1}(\mathcal A_r-\mathcal A_0)\|\le1/2$ we have for $u_r=\mathcal A_r^{-1}f_r$
\begin{equation}
 \|u_r-u_0\|\le2\|\mathcal A_0^{-1}\|
 \left(\|f_r-f_0\|+\|\mathcal A_r-\mathcal A_0\|\,\|u_0\|\right)\longrightarrow0 .
\end{equation}
Take $s\ge2$ so that the densities converge uniformly. For the second normal derivatives the only additional singularity is bounded by $C|t-u|^{p-3}$. Its contribution on $|t-u|\le\delta$ is bounded uniformly by $2C\delta^{p-2}/(p-2)$. Off this strip the kernels converge uniformly, proving convergence of the normal Hessians and preserving strict positivity. The exterior measures remain nonnegative
since $g_i>0$. Smoothness of the actual coefficient functions follows
from \Cref{lay:invert} with the exterior terms moved to the right
side. In the incoming planar variant, the same regularity proof applies
when there are separate constants on different curves and a prescribed
quadratic term.
\end{proof}

\begin{remark}
The planar statement remains valid for prescribed nonzero total mass, provided that the sum of the original point masses minus the mass of the exterior measure equals the prescribed value. When iterating the lemma finitely many times, we require the strict inequalities only on the curves obtained at the last step. We apply the lemma in reverse order, choosing the separation parameter of each configuration once the parameters of all the configurations replacing its points have been fixed.
\end{remark}

\subsection{Construction of the curves for the cubic kernel}
\label{fr:section}

In this subsection put $k_3(X)=|X|^3/3$ for $X\in\mathbb R^2$.
We call $(H,c)$, with $H$ symmetric and $c\in\mathbb R^2$, admissible
if the planar curve problem in \Cref{lay:promote} has
a solution with quadratic term $X^\top H X/2$ and first moment $c$.
Thus, the functional on the curves, including the subtraction of a
nonnegative exterior measure, has mass zero, and its potential after
addition of the quadratic term and a freely chosen linear term has
zero gradient and strictly positive second normal derivative on
each curve.

\begin{proposition}\label[proposition]{fr:result}
Suppose $(\operatorname{diag}(0,1),0)$ is admissible.
Then $(H,c)$ is admissible whenever, in some orthonormal coordinates,
\begin{equation}
 H_{22}>\tfrac12 H_{11}.
\end{equation}
There is no restriction on $c$.
\end{proposition}

We verify the hypothesis of \Cref{fr:result} in \Cref{cub:main}. The purpose of the argument in this section is to deduce the full range of matrices and first moments in the proposition from this one case. Although we use several limiting arguments to choose the parameters, the construction involves only finitely many applications of \Cref{lay:promote}.

\subsubsection{Openness and splitting}
We first observe that admissibility is open in $(H,c)$. Indeed, with the curves, masses of the components, and exterior measure fixed, a change in $(H,c)$ amounts to a smooth perturbation of the right-hand side of the system in \Cref{lay:invert}. By boundedness of the inverse, the coefficients vary continuously in the uniform norm. The same is then true of the second derivatives of the potential along the curves, since $D^3 k_3$ is bounded on $\R^2\setminus\{0\}$. Thus, strict positivity of the second normal derivative persists under sufficiently small perturbations. We will also use invariance under orthogonal changes of coordinates and under multiplication of $H$ and $c$ by the same positive scalar.

For distinct sites $Z_i$, write a functional in the form
\begin{equation}
 Df=\sum_i\big(A_i f(Z_i)+d_i\cdot\nabla f(Z_i)\big)-\int f\ud \lambda,
 \qquad D1=0,\qquad DX=c.
\end{equation}
The measure $\lambda$ is nonnegative and supported away from the
sites. For the potential
\begin{equation}
 V(X)=\tfrac12 X^\top H X+\ell\cdot X+D^Y k_3(X-Y)
\end{equation}
require $\nabla V(Z_i)=0$ and denote by $H_i$ the Hessian
at $Z_i$ omitting the contribution of the site itself.
If all $(H_i,d_i)$ are admissible, so is $(H,c)$,
by \Cref{lay:promote}.

The uniqueness assertion following \eqref{pointD} applies also
with the quadratic term replaced by a fixed smooth function, since
the homogeneous system is unchanged.
For one site at zero, put a mass $a\ge0$ at $e_1$ in $\lambda$,
where $e_1,e_2$ are the standard basis vectors. The pair to be
tested is
\begin{equation}
 (H-a\operatorname{diag}(2,1),\ c+a e_1).
\end{equation}
Indeed, the site has mass $a$ and the linear term enforces the
gradient equation.

Write
\begin{equation}
 H=\begin{pmatrix}h&j\\j&k\end{pmatrix},\qquad c=(a,b).
\end{equation}
At $Z_s=s e_1/2$, $s\in\{1,-1\}$, take zero masses and no exterior
measure. Then the two pairs, written in the order
$(h_s,j_s,k_s,a_s,b_s)$, are
\begin{equation}\label{fr:split}
 \left(\tfrac h2-sa,\ \tfrac j2-\tfrac{s b}2,\
       k-\tfrac h4-\tfrac{s a}2,\
       \tfrac a2-\tfrac{s h}4,\ \tfrac b2-\tfrac{s j}2\right).
\end{equation}
Indeed, at $Z_s$ the only other dipole is $d_{-s}$. Subtracting the two gradient equations and using the first moment constraint gives
\begin{align}
 0&=He_1+D^2k_3(e_1)(d_+-d_-),\qquad d_++d_-=c,\\
 d_s&=\tfrac12 c-\tfrac s2(D^2k_3(e_1))^{-1}He_1
 =\left(\tfrac a2-\tfrac{s h}4,\tfrac b2-\tfrac{s j}2\right).
\end{align}
The smooth part of the Hessian at $Z_s$ is $H_s=H-sD^3 k_3(e_1)[d_{-s}]$. Substitution gives
\begin{equation}
 H_s=\begin{pmatrix}h-2s(a/2+sh/4)&j-s(b/2+sj/2)\\
 j-s(b/2+sj/2)&k-s(a/2+sh/4)\end{pmatrix},
\end{equation}
where we used
\begin{equation}
 D^2 k_3(e_1)=\operatorname{diag}(2,1),\qquad
 D^3 k_3(e_1)[u]=
 \begin{pmatrix}2u_1&u_2\\u_2&u_1\end{pmatrix}.
\end{equation}
Thus, $a_s=-s h_s/2$, $b_s=-s j_s$, and
$k_s-h_s/2=k-h/2$. After a central reflection for $s=-1$,
both pairs have the form
\begin{equation}\label{fr:special}
 c=(-h/2,-j),\qquad t:=k-h/2>0
\end{equation}
if $k-h/2>0$ initially. It remains to handle these pairs.

\subsubsection{Successive splittings in different directions}
At each step, we rotate coordinates, with the new first basis vector
$(\cos\theta,\sin\theta)$ and second basis vector
$(-\sin\theta,\cos\theta)$, and apply \eqref{fr:split}.
We continue with the positive site. On the subspace $c=(-h/2,-j)$
its three Hessian entries are
\begin{equation}
 (h,j,k)+\theta(2j,k/2-3h/4,-2j)+O(\theta^2).
\end{equation}
For the negative site, the entries are
\begin{equation}\label{fr:other}
 (0,0,t)+\theta(0,t/2,-3j)+O(\theta^2).
\end{equation}
Both expansions hold uniformly on bounded sets, by substitution
in \eqref{fr:split}. In particular, the negative site is admissible
for small $|\theta|$ whenever $t$ stays bounded below by a positive
constant and the inputs remain bounded. Here we use the hypothesis
of the proposition and openness.

We consider the linear system
\begin{equation}\label{fr:ode}
 \dot h=2j,\qquad \dot j=k/2-3h/4,\qquad \dot k=-2j .
\end{equation}
If two points of a trajectory are joined by a compact arc where
$t>0$, admissibility at either point implies admissibility at the other.
Indeed, starting from the latter point, divide the signed time
interval $s$ to the former into $N$ equal steps $\theta=s/N$.
The map of the positive site differs from the time-$\theta$ map
by $O(\theta^2)$ in operator norm, and both norms are bounded by
$1+C|\theta|$. Telescoping their products bounds the difference
at every intermediate step by
$C N\theta^2\exp(CN|\theta|)$. The negative sites are therefore
all admissible for large $N$, and so is the last positive site by
openness. Applying the two-site implication backwards through these
$N$ steps gives the assertion.

Two conserved quantities are
\begin{equation}\label{fr:invariants}
 T=h+k,\qquad R^2=(h-2T/5)^2+8j^2/5 .
\end{equation}
Indeed, $(h-2T/5,\sqrt{8/5}\,j)$ undergoes a rotation of
constant angular speed $\sqrt{5/2}$. On the circle of radius $R$
the condition $t>0$ reads $h-2T/5<4T/15$. Its intersection with
the circle is connected whenever nonempty, as it is either the
whole circle or a single arc. One can in particular move to
$h=2T/5-R$, $j=0$. If $R=0$ or $T/R\ge5/2$ (with $R>0$ in
the latter condition), this gives $h\ge0$. The single exterior
mass $h/2$ at $e_1$ then gives the pair
$(\operatorname{diag}(0,t),0)$, proving admissibility in this case.
This argument includes $R=0$ directly, since then $t=2T/5>0$.

We also need the pair
\begin{equation}\label{fr:edgepair}
 (h,j,k,a,b)=(1,0,1/2,-1/2,0).
\end{equation}
Here $t=0$. We split after a small nonzero rotation $\theta$.
Both resulting values of $t$ equal $3\sin^2\theta/4$.
The positive site satisfies $T/R\to15/4>5/2$.
At the negative site
\begin{equation}
 h_-=(1-\cos\theta)^2/4,\qquad
 j_-=\sin\theta(1-\cos\theta)/4,
 \qquad k_-=3\sin^2\theta/4+h_-/2.
\end{equation}
After division by $k_-$ its pair tends to
$(\operatorname{diag}(0,1),0)$. Thus, both sites are admissible
for sufficiently small $|\theta|>0$, establishing \eqref{fr:edgepair}.

\subsubsection{A four-point configuration in a cubic external potential}
The following computation yields a strictly positive second moment
for a signed functional of vanishing mass and first moments.
The function $y^3/2$ here is a polynomial in the vertical coordinate
$y$ of $X=(x,y)$.

\begin{lemma}\label[lemma]{fr:four}
There are distinct $Z_i$, real $A_i$ and $d_i\in\mathbb R^2$,
$1\le i\le4$, such that, for
\begin{equation}
 Df=\sum_i\big(A_i f(Z_i)+d_i\cdot\nabla f(Z_i)\big),
 \qquad D1=0,\quad DX=0,\quad M:=D(y^2)>0,
\end{equation}
the function
\begin{equation}
 \tfrac12 y^3+\ell\cdot X+D^Y k_3(X-Y)
\end{equation}
has zero gradient at the four sites for some $\ell$, and each pair
of the Hessian omitting the self-interaction and the corresponding
dipole is admissible.
\end{lemma}

\begin{proof}
Let $x_1<\cdots<x_4$, $l_i=x_{i+1}-x_i$, and let $y_1,\dots,y_4$
be parameters to be chosen below. We set $b_1=-1,b_2=0,b_3=1$
and $b_0=b_4=0$, with $b_0/l_0=b_4/l_4=0$ by convention.
For small $\delta>0$ take
\begin{equation}
 Z_i=(x_i,\delta y_i),\qquad
 A_i=\delta \alpha_i,\qquad
 \alpha_i=-\tfrac12\left(\frac{b_i}{l_i}
                      -\frac{b_{i-1}}{l_{i-1}}\right).
\end{equation}
The masses sum to zero. Determine the dipoles and the linear
term by the first moment and gradient equations. Their dependence
on $\delta$ is smooth near zero by the invertible matrix above,
and at zero they vanish. We claim
\begin{equation}\label{fr:fourjets}
 d_i=(\delta u_i+O(\delta^2),\delta^2 v_i+O(\delta^3)),
 \qquad u_i=-\tfrac14(b_i+b_{i-1}).
\end{equation}
The first order vertical equations have zero data and decouple
from the horizontal equations at $\delta=0$. For the horizontal
equations observe that $\sum_i(\alpha_i x_i+u_i)=0$ by telescoping.
The function
\begin{equation}
 f(x)=\sum_i\big(\alpha_i(x-x_i)|x-x_i|-2u_i|x-x_i|\big)
\end{equation}
is constant on each exterior half-line. Its second derivative on
$(x_i,x_{i+1})$ is $-2 b_i/l_i$, and the jump of its first derivative
at $x_i$ equals $-4u_i=b_i+b_{i-1}$. Consequently, the derivatives
at the two ends of each open gap, taken from within it, are
$b_i$ and $-b_i$. Integrating shows that $f(x_i)$ is the same for
all $i$, which proves the horizontal equations after adding a
constant to the derivative. This verifies \eqref{fr:fourjets} by
uniqueness.

We set $h_i=(b_i-b_{i-1})/2$. The limit of the pair at $Z_i$
after division by $\delta$ is
\begin{equation}\label{fr:limitfour}
 \left(\operatorname{diag}(h_i,h_i/2+3y_i),\ (u_i,0)\right).
\end{equation}
Indeed, omitting the self-interaction gives the average of the
two one-sided derivatives of $f$ in the horizontal entry, namely
$h_i$. On a horizontal line the other diagonal entry from the
kernel is half as large by the derivatives of $k_3$ displayed
above. The polynomial contributes $3y_i$ in the vertical entry
after division by $\delta$.

We compute the term of order $\delta^3$ in $M$. We put
$w_i=\alpha_i y_i+v_i$ so $\sum_i w_i=0$ by the first moment,
and $F(x)=\sum_i w_i |x-x_i|$. In the vertical gradient equation
at $Z_i$, the coefficient of $\delta^2$ from the kernel is
\begin{align}
 &\sum_{l\ne i}\big[
 |x_i-x_l|\big(\alpha_l(y_i-y_l)-v_l\big)
 -u_l\operatorname{sgn}(x_i-x_l)(y_i-y_l)\big] \notag\\
 &\hspace{15mm}=\tfrac12 y_i h_i-F(x_i)
       +\sum_{l\ne i}u_l y_l\operatorname{sgn}(x_i-x_l).
\end{align}
Here the coefficient of $y_i$ is $h_i/2$ by the same
one-sided derivative computation. Thus, up to a common constant,
\begin{equation}
 F(x_i)=\tfrac32y_i^2+\tfrac12 y_i h_i
       +\sum_{l\ne i} u_l y_l\operatorname{sgn}(x_i-x_l).
\end{equation}
Subtracting consecutive equations and using
$h_{i+1}/2+u_{i+1}=-b_i/2$ and
$-h_i/2+u_i=-b_i/2$ yields
\begin{equation}
 F(x_{i+1})-F(x_i)=(y_{i+1}+y_i)
    \big(\tfrac32(y_{i+1}-y_i)-b_i/2\big).
\end{equation}
The slopes of $F$ vanish on the exterior half-lines and jump
by $2w_i$ at $x_i$. Summation by parts gives
\begin{align}
 \lim_{\delta\to0}\delta^{-3} M
 &=2\sum_i y_i w_i-\sum_i\alpha_i y_i^2\notag\\
 &=-\sum_{i=1}^3\frac{(y_{i+1}-y_i)(F(x_{i+1})-F(x_i))}{l_i}
   -\tfrac12\sum_{i=1}^3\frac{b_i(y_{i+1}^2-y_i^2)}{l_i}\notag\\
 &=-\tfrac32\sum_{i=1}^3
         \frac{(y_{i+1}-y_i)^2(y_{i+1}+y_i)}{l_i}.
\end{align}

We take $y_2,y_3$ distinct, strictly negative and sufficiently close
to zero. At zero the inner pairs in \eqref{fr:limitfour}
are half of \eqref{fr:edgepair}, up to a reflection. Thus, they
remain admissible by openness. We take $y_1=y_4$ positive and large
enough to make the two outer pairs admissible, by division by
$3y_1$ and the hypothesis of the proposition. Now take $l_2=1$
and $l_1=l_3$ sufficiently large. The inner summand in the last
line before the factor $-3/2$ is strictly negative, and the two
others can be made arbitrarily small. The limit is strictly
positive. Fixing all these parameters and then taking $\delta>0$
sufficiently small gives $M>0$ and the desired four admissible
pairs by \eqref{fr:limitfour}.
\end{proof}

\subsubsection{Increasing the ratio of the conserved quantities}
We normalize $R=1$ by positive scaling. On the part of the circle
where $t>0$ one necessarily has $T>-15/4$. We have proved
admissibility there for $T\ge5/2$. We next consider
\begin{equation}\label{fr:level}
 -15/4<T<5/2,\qquad R=1,\qquad t=0,\qquad j>0,
 \qquad c=(-h/2,-j).
\end{equation}
This point exists for each such $T$, since $h=2T/3$ and
$|4T/15|<1$. We will show that the pair at this point is admissible
provided all the pairs in \eqref{fr:special} with $R>0$ and
strictly larger $T/R$ are admissible.

We write $B=(-1,0)$. The potential of the sole dipole $c$ at zero
with its quadratic term is
\begin{equation}
 V_0(X)=\tfrac12 X^\top H X-(c\cdot X)|X|.
\end{equation}
For $s$ near one and $y$ near zero, $k=h/2$ gives
\begin{align}
 V_0(-s,y)
 &=\tfrac12 h s^2-jsy+\tfrac14 h y^2
       -(hs/2-jy)\sqrt{s^2+y^2}\notag\\
 &=\frac{j}{2s} y^3+O(y^4).
\end{align}
In particular, for small $\varepsilon>0$,
\begin{equation}\label{fr:poly}
 V_0(B+\varepsilon X)
     =j\varepsilon^3 y^3/2+O(\varepsilon^4)
\end{equation}
locally in $C^2$ in $X=(x,y)$ by smooth Taylor expansion.

We use the four sites of \Cref{fr:four} and define
\begin{equation}
 D_\varepsilon f=\sum_i
  \big(A_i f(Z_i)+d_i^\varepsilon\cdot\nabla f(Z_i)\big),
 \qquad m=j\varepsilon D_\varepsilon X.
\end{equation}
At zero take a dipole $c-m$ and zero mass, and at the four sites
$B+\varepsilon Z_i$ take masses $jA_i$ and dipoles
$j\varepsilon d_i^\varepsilon$. The mass and first moment are
then $0,c$ exactly. The new potential is
\begin{equation}\label{fr:newpot}
 V_\varepsilon(X)=V_0(X)+m\cdot\nabla k_3(X)
       +\ell_\varepsilon\cdot X
       +j D_\varepsilon^Y k_3(X-B-\varepsilon Y).
\end{equation}
We verify the estimates
\begin{equation}\label{fr:correction}
 d_i^\varepsilon=d_i+O(\varepsilon),\qquad
 m=O(\varepsilon^2),\qquad \ell_\varepsilon=O(\varepsilon^2)
\end{equation}
for the exact solution of the gradient equations.

For this purpose use independent unknowns $d_i^\varepsilon$ and
$z=m/\varepsilon^2$, imposing
$D_\varepsilon X=\varepsilon z/j$. Eliminate the linear term by
the equation at zero. Taylor expansion at $e_1=-B$ gives
\begin{align}
 \ell_\varepsilon
 &=-jD_\varepsilon^Y\nabla k_3(e_1-\varepsilon Y)\notag\\
 &=\varepsilon^2 D^2 k_3(e_1)z
 -\tfrac12 j\varepsilon^2
       D_\varepsilon^Y\big(D^3 k_3(e_1)[Y,Y]\big)
 +O(\varepsilon^3).
\end{align}
In this substitution the first moment equation has been used
in the linear Taylor term, an equivalent row operation.
All remainders in this finite linear system are uniform for bounded
unknowns. Dividing the equations at $B+\varepsilon Z_i$ by
$j\varepsilon^2$ gives
\begin{align}
 0={}&\left.\nabla(y^3/2)\right|_{X=Z_i}
      +D_\varepsilon^Y\nabla k_3(Z_i-Y)
      +\frac{2}{j}D^2 k_3(e_1)z \notag\\
    &\quad-\tfrac12 D_\varepsilon^Y
                   \big(D^3 k_3(e_1)[Y,Y]\big)+O(\varepsilon).
\end{align}
Here the two equal coefficients of $z$ come from
$D^2 k_3(B)=D^2 k_3(e_1)$ and the linear term.
In the limiting equations $D_0 X=0$. Since $D^2 k_3(e_1)$
is invertible, the common vector on the right formed by the last
two displayed terms before the error can be used as independent
linear coefficient in place of $z$, keeping the dipoles unchanged.
The resulting system is exactly the invertible one of
\Cref{fr:four}. This proves \eqref{fr:correction}
by continuity of the inverse matrix. The four pairs away from
zero, divided by $j\varepsilon>0$, converge to the four pairs
of that lemma. Indeed, \eqref{fr:poly} gives the polynomial part,
the contribution of $m$ to their Hessians is $O(\varepsilon^2)$,
and the interactions within the group rescale by homogeneity.
All four pairs are therefore admissible.

It remains to treat the pair at zero. We denote its Hessian omitting
the self-interaction by $H'$. Since
$D^4 k_3(e_1)=3e_2^{\otimes4}$, Taylor expansion and
\eqref{fr:correction} give
\begin{equation}\label{fr:gain}
 H'=H-\begin{pmatrix}2m_1&m_2\\m_2&m_1\end{pmatrix}
       +\tfrac32 j\varepsilon^2 M e_2e_2^\top
       +O(\varepsilon^3),\qquad c'=c-m .
\end{equation}
For the fourth derivative one can expand
$k_3(s,y)=s^3/3+sy^2/2+y^4/(8s)+O(y^6)$ near $(1,0)$.
In \eqref{fr:gain} the first source moment multiplies
$-D^3 k_3(e_1)$ and the second moment contracts with
$D^4 k_3(e_1)/2$. The limiting vertical second moment is $M>0$.

We apply \eqref{fr:split} to $(H',c')$. At angle zero every term
involving $m$ cancels in the positive site. In fact, its entries are
$h'/2-a'$, $(j'-b')/2$, $k'-h'/4-a'/2$.
To keep the other pair admissible as well, use instead
$\theta=-\varepsilon^{3/2}$. By linearity of the splitting
for fixed angle and smoothness in the angle, the resulting
positive site satisfies
\begin{align}
 (h_+,j_+,k_+)
   ={}&(h,j,k)+\theta(2j,k/2-3h/4,-2j)\notag\\
      &+\tfrac32 j\varepsilon^2 M(0,0,1)+O(\varepsilon^3).
\end{align}
By \eqref{fr:other} and $t=0$,
\begin{equation}
 (h_-,j_-,k_-)=(0,0,3j\varepsilon^{3/2})+O(\varepsilon^2).
\end{equation}
Both values of $t$ are $3j\varepsilon^{3/2}+O(\varepsilon^2)>0$.
The negative site is admissible by division by
$3j\varepsilon^{3/2}$ and openness. At the positive site,
the first variation of $T/R$ in the direction multiplying
$\theta$ vanishes by \eqref{fr:ode}--\eqref{fr:invariants}, whereas
\begin{equation}
 \partial_k(T/R)=\frac1R+
   \frac{2T(h-2T/5)}{5R^3}
   =1+\frac{8T^2}{75}
\end{equation}
at \eqref{fr:level}. Consequently
\begin{equation}
 \frac{T_+}{R_+}=T+
   \tfrac32 j M\left(1+\frac{8T^2}{75}\right)\varepsilon^2
      +O(\varepsilon^3)>T .
\end{equation}
Thus, the positive site is admissible under the stated hypothesis
on higher ratios. The two-site implication gives admissibility at
zero in \eqref{fr:newpot}, and the five-site implication now
proves admissibility at \eqref{fr:level}.

\subsubsection{Proof of the admissibility criterion}
\begin{proof}[Proof of \Cref{fr:result}]
Suppose some pair in \eqref{fr:special} is inadmissible. Normalize
$R=1$, since $R=0$ was settled above. By \eqref{fr:ode} and
the argument following it, inadmissibility at any such pair is
equivalent to inadmissibility at the point
\begin{equation}
 h=2T/5-1,\qquad j=0,\qquad k=T-h,\qquad c=(-h/2,0).
\end{equation}
The set of those $T$ in $(-15/4,\infty)$ is relatively closed
by openness of admissibility, and it is contained in
$(-15/4,5/2)$. If nonempty it therefore has a largest element.
For that $T$ the preceding argument applies, giving admissibility
at the point of \eqref{fr:level}. By openness there is also an
admissible point on the same circle with $t>0$, contradicting
the choice of $T$. This proves admissibility for every pair
in \eqref{fr:special}. A single application of
\eqref{fr:split} proves the general assertion.
\end{proof}

\subsubsection{Continuity with respect to the exponent}\label{sec:physical}
We now return to the exponent $p=n+q$. Having obtained a fixed finite configuration at $p=3$, we only need to continue the solution of the trace equations for this configuration. In particular, we do not need estimates uniform in the number of splittings.
\begin{lemma}\label[lemma]{contp}
Suppose the planar curve problem with quadratic matrix $H$,
first moment $c$ and exponent $p=3$ has a solution with strictly
positive normal second derivatives. The same is true for all
$(p',H',c')$ sufficiently close to $(3,H,c)$ with $2<p'\le3$.
One can keep the same curves, the same component masses and the
same exterior measure.
\end{lemma}
\begin{proof}
We use the system of \Cref{lay:invert} with $s=4$ and denote
the variable exponent by $p$. In each of the two functional rows
apply the Fourier multiplier $(1+|j|)^{p-3}$ in the output index
$j$. The resulting operators have fixed domain and range, those
of the system at $3$. We show norm convergence as $p\to3$.

In the two principal terms, let $\alpha=p$ or $p-2$ respectively
and write $a_p(t)$ for the smooth prefactor. For the convolution
coefficient $u_r(\alpha)$ in that lemma,
\begin{equation}
 (1+|r|)^{1+\alpha} u_r(\alpha)
\end{equation}
is continuous in $\alpha$ as an $\ell^\infty$ sequence near the given exponent. Indeed, writing $v_r=(1+|r|)^{1+\alpha}u_r(\alpha)$, for $r\ge4$ we find
\begin{align}
 \frac{v_r}{v_{r-1}}
 &=\left(1+\frac1r\right)^{1+\alpha}
 \frac{r-1-\alpha/2}{r+\alpha/2}\notag\\
 &=\left(1+\frac{1+\alpha}{r}+O(r^{-2})\right)
 \left(1-\frac{1+\alpha}{r}+O(r^{-2})\right)
 =1+O(r^{-2}),
\end{align}
uniformly in $\alpha$. Since each fixed term is continuous and $\sum_{r\ge4}r^{-2}<\infty$, the products converge uniformly. Evenness handles $r<0$.

Write $\langle r\rangle=1+|r|$. On a diagonal $j-r=l$, the principal matrix from $H^a$ to $H^{a+1+\alpha}$ after weighting has entry
\begin{equation}
 \langle j\rangle^{a+1+\alpha}\widehat a_p(l)u_r(\alpha)\langle r\rangle^{-a}
 =\widehat a_p(l)v_r\left(\frac{\langle r+l\rangle}{\langle r\rangle}\right)^{a+1+\alpha},
\end{equation}
where $a=4$ or $5$. The ratio belongs to $[\langle l\rangle^{-1},\langle l\rangle]$. Hence the entries on each diagonal converge uniformly in $r$. Since $|\widehat a_p(l)|\le C_N\langle l\rangle^{-N}$ for every $N$, the suprema are summable in $l$ uniformly in $p$.

All remaining blocks between the function spaces gain at least
one additional order by \eqref{lay:fourier}, with uniform constants
for $p$ near $3$. Indeed, the smooth quotients in the proof there
depend smoothly on $p$, and one can take a single integer number
of integrations by parts strictly above all the exponents plus one.
Thus the remaining weighted entries satisfy $|B_{r+l,r}(p)|\le C_N\langle l\rangle^{-N}\langle r\rangle^{-1}$. Cutting off large $|r|$ first, entrywise convergence by dominated convergence implies uniform convergence along each diagonal. For any matrix $B$ with summable diagonal bounds, Minkowski's inequality gives
\begin{equation}
 \|Bf\|_{\ell^2}\le\sum_l\left(\sum_r|B_{r+l,r}f_r|^2\right)^{1/2}
 \le\|f\|_{\ell^2}\sum_l\sup_r|B_{r+l,r}|.
\end{equation}
Applying this to the difference of the matrices proves operator norm convergence. The finite rows and columns are continuous as well. The exterior terms have smooth
traces by separation. Hence, all solutions converge in the fixed
domain by invertibility at $3$. For the second normal derivative,
third derivatives off the diagonal are bounded by $C|t-u|^{-1/2}$
in local coordinates for $p\ge5/2$. Cutting out a small diagonal
strip and then using uniform convergence on the remainder proves
uniform convergence of the normal second derivatives. Smoothness
follows from the original system. This proves the lemma.
\end{proof}

\begin{proposition}\label[proposition]{roots}
There exists $\delta>0$ such that for each $3-\delta<p\le3$
the planar curve problem is solvable with zero quadratic term
and zero prescribed first moment. Consequently, for $d\in\{3,4\}$,
$0<q<2$ and $5-\delta<d+q\le5$, there is a functional for the averaged kernel
\eqref{lay:form} of mass zero for which the $L$-potential is
constant on each curve, with zero gradient and strictly positive
normal Hessian there.
\end{proposition}
\begin{proof}
At $p=3$, the four points in \eqref{crossH} give the two identical
Hessians $\operatorname{diag}(-1/2,-5/2)$ and zero dipoles.
After swapping the axes this satisfies the strict inequality of
\Cref{fr:result}, since $-1/2>-5/4$.
That proposition applies by \Cref{cub:main}, proved in
\Cref{cub:laurent}. Hence, the planar version of
\Cref{lay:promote} gives a solution for $(H,c)=(0,0)$ at
$p=3$. \Cref{contp} proves the assertion for $p$ sufficiently
close to three. In particular, by openness and positive scaling
every pair $(H,c)$ is admissible at each such exponent.

Now take $p=d-2+q$. In the version for the averaged kernel of
\Cref{lay:promote} use just one site $o=(0,1)$,
with zero mass, zero dipole and no exterior term, so that
$T=0$. Its gradient vanishes and its Hessian is zero.
The nonzero functional in this application comes entirely from
the planar solution on the curves $o+rY_j$ and their associated
exterior measure. The lemma applies since $D1=0$, $DX=0$ and
the required quadratic term is zero. We can insist that all
projected supports lie in any prescribed neighborhood of $o$
in the half-plane. This proves the proposition.
\end{proof}

\subsection{Construction of the target from the solution of the trace equations}\label{realization}
The functional in \eqref{lay:form} involves normal derivatives of measures, whereas \Cref{prop:build} requires a difference of nonnegative measures. We approximate the normal derivatives by differences of measures on nearby curves and solve the trace equations again. In doing so, we need to preserve both the sign of the second normal derivative and the positivity of the densities. We prove a slightly more general result, allowing also for a strictly positive target on $\R^d$.

\begin{theorem}\label[theorem]{lay:static}
Under the last conclusion of \Cref{roots} one can obtain
an exact critical probability $\sigma$ of smooth strictly positive
surface density on the lifted curves, with a strictly positive
Schwartz probability density $\mu$ on $\R^d$, such that
$D^2(K*(\sigma-\mu))$ is positive semidefinite on the entire
support of $\sigma$, with strictly positive normal entry.
In particular, the velocity divergence is strictly negative there.
Alternatively the target may be a smooth density supported on a
sufficiently large closed ball and positive throughout its interior.
\end{theorem}

\begin{proof}
First approximate the exterior measure by smooth densities of the same mass supported away
from the curves and the axis. Their potentials converge in every
smooth norm near the curves. In addition put a small positive multiple
of a centered radial Gaussian in the ambient target, increasing the
prescribed mass of one source component by the same amount.
For the compact version instead add a smooth radial probability
density supported on a sufficiently large closed ball, strictly
positive throughout its interior, times the same small constant.
The ball is chosen to contain all lifted tubes and exterior supports
in its interior. In either case the added potential is smooth by
differentiating the density factor in the convolution. By \Cref{lay:invert} these
changes preserve the existence of an exact solution with strictly
positive second normal derivatives, since they give small changes
in the right sides. Include the added density, by projection, in
the measure being subtracted. The added potential is treated
separately as a fixed smooth term.

\smallskip\noindent\emph{Approximation of the normal derivatives by differences.}
For a parameter $0<\tau\ll1$ replace the term
$\int b n\cdot\nabla f(Y)\ud m$ on each curve by
\begin{equation}
 \sum_{r\in\mathbb Z} \widehat b(r)
 \int e^{irt}\frac{f(Y(t)+\tau_r n(t))-f(Y(t)-\tau_r n(t))}
                     {2\tau_r}\ud m(t),
 \qquad \tau_r=\frac{\tau}{1+|r|}.
\end{equation}
We choose $0\le\chi\in C_c^\infty((1,2))$ with integral one.
Throughout the construction use the offsets $z\tau_r$ instead
of $\tau_r$, including in the denominator, and average against
$\chi(z)\ud z$. The estimates below apply before averaging with
uniform constants for $1\le z\le2$, so we give them at $z=1$.
The formula preserves reality. We denote the resulting functional by
$D_\tau$, with the same $a$ and $\lambda$ terms as before.
The trace operator for $D_\tau$ differs from the one for $D$ by
$O(\tau)$ in the operator norms of \Cref{lay:invert}.
We justify this estimate carefully.

For the singular part of \eqref{lay:local}, use $u$ as the
integration parameter and $h=t-u$. If the source curve is offset by
$z n(u)$, the distance from $Y(t)$ to $Y(u)+z n(u)$ is comparable
to $|h|+|z|$ near the diagonal for small $|z|$. Indeed, the partial
derivatives in $(h,z)$ at $(0,0)$ are linearly independent with a
uniform lower bound on the least singular value. Away from the
diagonal use compactness and embeddedness. Let $i=0$ for the
observation value and $i=1$ for its normal derivative. After taking
two derivatives in $z$ of this kernel, $l$ derivatives in $t$
holding $h$ fixed and $m$ in $h$, the local bound is
\begin{equation}
 C_{lm}(|h|+|z|)^{p-i-2-m}.
\end{equation}
This follows by the chain rule, since the $t$ derivatives of
$Y(t)-Y(t-h)-z n(t-h)$ are $O(|h|+|z|)$.
Write $B(t,h,z)$ for the kernel after $i$ observation derivatives. The error in the $r$th input column before Fourier transformation is
\begin{align}
 E_r(t,h)
 &=\frac{B(t,h,\tau_r)-B(t,h,-\tau_r)}{2\tau_r}-\partial_z B(t,h,0)\notag\\
 &=\frac1{2\tau_r}\int_{-\tau_r}^{\tau_r}\int_0^z\partial_z^2 B(t,h,w)\ud w\ud z.
\end{align}
Put $R=1+|r|$. For $|h|\ge R^{-1}$ we have $|\partial_t^l\partial_h^m E_r|\le C_{lm}\tau_r|h|^{p-i-2-m}$. For the integral on the smaller interval, since $p-i-2>-1$ and $\tau_r\le R^{-1}$, we have
\begin{align}
 \int_{|h|\le R^{-1}}|\partial_t^l E_r(t,h)|\ud h
 &\le C_l\tau_r\sup_{|w|\le\tau_r}
 \int_0^{1/R}(h+|w|)^{p-i-2}\ud h\notag\\
 &\le C_l\tau_r R^{-p+i+1}=C_l\tau R^{-p+i}.
\end{align}
On the larger interval, for $|r|\ge1$, the sum in the proof of \eqref{lay:fourier} is bounded by
\begin{equation}
 C\tau_r R^{-N}\sum_{l\ge R^{-1}}l^{p-i-1-N}
 \le C'\tau_r R^{1+i-p},\qquad N>p-i-1,
\end{equation}
where $l$ runs over dyadic scales bounded above by a fixed constant. Integrating also in $t$ by parts, we obtain the following bound on the difference matrix,
\begin{equation}
 C_M\tau (1+|j-r|)^{-M}(1+|r|)^{-p+i}.
\end{equation}
In the transition annulus derivatives of the cutoff cost at most
$C_m(1+|r|)^m$. Off the diagonal and for all smooth pieces one
integrates by parts directly. This proves the operator norm claim
for the map from $H^{s+1}$ to $H^{s+1+p-i}$. For the second
observation derivative there is uniform convergence on bounded sets
of coefficients in $H^{s+1}$, $s\ge2$, by the bound
$C|h|^{p-3}$ on the first source derivative integrated along the
offset, dominated convergence after a uniform near-diagonal cutoff,
and absolute summability of Fourier coefficients.

\smallskip\noindent\emph{Positivity of the densities on either side of the curves.}
We fix weights $w_j>0$ with $\sum_j w_j=1$ and any probability
weights $v_r>0$ on $r\ge0$. Let $P$ be the probability
on the unshifted curves with densities $w_j$ relative to $dm$.
Let $P_\tau$ distribute each of these masses on the two displaced
curves $Y_j\pm\tau_r n_j$ with weights $v_r/2$ on each sign for
$r\ge0$. The $L$-potential of $P-P_\tau$ has traces and normal
derivatives of orders zero and one bounded by $C\tau^2$ in any
fixed Sobolev norm. Indeed, the preceding second-offset derivative
bound is integrable with $m=0$ for all $l$ when $i\le1$, so one
uses the second-order Taylor remainder under the integral in $h$.

We set $\epsilon=\tau^{p/2}$. We solve the trace system for the potential
of
\begin{equation}\label{lay:splitreal}
 D_\tau+\epsilon^{-1}(P-P_\tau)
\end{equation}
with the original component masses for $a_j$, requiring constant
values on the separate curves and zero normal derivatives.
For any fixed $s\ge5$ the system is invertible for all small $\tau$
by \Cref{lay:invert} and the operator norm estimate. Its
solutions converge to the original coefficients by the trace bound
$O(\tau^2/\epsilon)$. To control the second normal derivative, let $B$ now denote the kernel with $i=2$. For the symmetric average, the first-order terms in the offset cancel. We have
\begin{align}
 \int_{|h|<2\tau_r}|B(t,h,\pm\tau_r)-B(t,h,0)|\ud h
 &\le C\tau_r\int_0^{2\tau_r}h^{p-3}\ud h\le C'\tau_r^{p-1},\\
 \left|\tfrac12(B(t,h,\tau_r)+B(t,h,-\tau_r))-B(t,h,0)\right|
 &\le C\tau_r^2|h|^{p-4}\qquad (|h|\ge2\tau_r).
\end{align}
These estimates remain uniform with $\tau_r$ replaced in the offsets by $z\tau_r$, $1\le z\le2$. The sum of the two contributions is at most
\begin{equation}
 C\left(\tau_r^{p-1}+\tau_r^2\int_{2\tau_r}^1 h^{p-4}\ud h\right)
 \le C'\tau_r^{p-1}(1+|\log\tau_r|).
\end{equation}
In particular, using $\sum_r v_r=1$ and $\epsilon=\tau^{p/2}$, the error after division is bounded by
\begin{equation}
 \frac C\epsilon\sum_{r\ge0}v_r\tau_r^{p-1}(1+|\log\tau_r|)
 \le C'\tau^{p/2-1}(1+|\log\tau|)\longrightarrow0.
\end{equation}
Here we used $\sup_{r\ge0}(1+r)^{1-p}\log(1+r)<\infty$. Hence the second normal derivatives converge uniformly and remain strictly positive.

\smallskip\noindent\emph{Choice of the weights and regularity of the densities.}
The solutions of the modified system are bounded in every
Sobolev norm, uniformly over those weights and all sufficiently
small $\tau$, with a single upper bound on $\tau$.
To see this, conjugate the trace system at $s=5$ by its defining
Sobolev weights so that it acts on a finite sum of copies of
$\ell^2$ and scalar coordinates. The inverse is uniformly bounded
there. Its matrix before inversion has entries bounded by
$C_N(1+|i-j|)^{-N}$ for every $N$, uniformly in $\tau$, by
\eqref{lay:fourier} and the difference estimate above,
assigning frequency zero to scalar coordinates. Write $A$ for this matrix and $U(t)x=(e^{\mathrm i t j}x_j)_j$. For $A(t)=U(t)AU(-t)$ the diagonal estimate just proved gives
\begin{align}
 \partial_t^m A(t)_{ij}
 &=(\mathrm i(i-j))^m e^{\mathrm i t(i-j)}A_{ij},\\
 \|\partial_t^m A(t)\|&\le C_N\sum_{l\in\mathbb Z}|l|^m(1+|l|)^{-N}<\infty
 \qquad(N>m+1),
\end{align}
where at $m=0$ we take the numerator equal to one. The series converges in operator norm uniformly in $t$ and $\tau$. By unitarity, $\|A(t)^{-1}\|=\|A^{-1}\|$, and differentiating $A(t)A(t)^{-1}=\Id$ gives for $m\ge1$
\begin{equation}
 \partial_t^m A(t)^{-1}
 =-A(t)^{-1}\sum_{k=1}^m\binom mk(\partial_t^k A(t))(\partial_t^{m-k} A(t)^{-1}).
\end{equation}
Induction gives uniform bounds for every derivative. For the right side $f$, the estimates on $P-P_\tau$ and the smooth exterior terms give uniform bounds on $\partial_t^m(U(t)f)$ for each $m$. If $x=A^{-1}f$, then $U(t)x=A(t)^{-1}U(t)f$, whence
\begin{equation}
 \sum_j |j|^{2m}|x_j|^2
 =\left\|\left.\partial_t^m(U(t)x)\right|_{t=0}\right\|_{\ell^2}^2\le C_m,\qquad m\ge1.
\end{equation}
This proves the required simultaneous bounds.

Consequently, there is a fixed strictly positive rapidly decreasing
sequence $B_r$ bounding $|\widehat b_j(\pm r)|$ for all components
and all the above choices. For example take the supremum and add
$e^{-r}$. We choose $v_r$ proportional to $(1+r) B_r$.
There is no circularity in this choice, since the preceding estimates are uniform in the weights. After multiplication of \eqref{lay:splitreal} by $\epsilon$, the density on $Y_j$ is $w_j+\epsilon a_j$, which is strictly positive for $\tau$ small. On either side of the curve, the mass assigned to the $r$th frequency in the measure being subtracted is $w_jv_r/2$. The absolute value of the corresponding correction, including both signs of the frequency, is bounded by
\begin{equation}
 C\frac{\epsilon}{\tau}v_r=C\tau^{p/2-1}v_r<\frac{w_jv_r}{4}
\end{equation}
for all sufficiently small $\tau$, uniformly in $r$, since $p>2$. Each of the averaged translates therefore contributes a nonnegative density to the target.

It remains to check smoothness of the sum of these densities. In tubular coordinates the transverse density
factor is $\tau_r^{-1}\chi(\pm u/\tau_r)$ at signed distance
$u$, with an additional smooth factor bounded with all derivatives
in the rescaled variable $u/\tau_r$ for the difference quotient.
Consequently, for fixed $\tau$, differentiating any fixed number of times introduces at most polynomial growth in $1+r$. The rapid decay of $v_r$ gives convergence in every $C^k$ norm. The lift is smooth since the tubes are compact and disjoint from the axis. Together with the ambient density, this gives the desired smooth target, which is Schwartz in the Gaussian case since the other terms are smooth and compactly supported.

By construction, the two nonnegative measures have the same mass $1+\epsilon\sum_j\int a_j\ud m$. We divide both by this mass, preserving the vanishing of the gradient and the strict inequality for the second normal derivative. Differentiating the identity for the gradient in tangent directions, we see that the Hessian annihilates every tangent vector. This proves the assertion.
\end{proof}
Each lifted curve is an embedded hypersurface parametrized by
$(t,\omega)\mapsto(z(t),r(t)\omega)$ with $r(t)>0$. The projected
normal lifts isometrically and the area factor is smooth and positive.
Thus, the compact choice proves \Cref{prop:build} in the
last row of the table in \Cref{sec:kernel}.

\section{The limit set and the geometry of the support}\label{full}
In the proof of \Cref{positive}, we used a lower bound on the volume occupied by a given amount of mass. In this section we exploit a different consequence of transport by a bi-Lipschitz flow. If $\supp\rho_0=\R^d$, then every nonempty open set has positive $\rho_t$-measure for every finite $t$. No quantitative lower bound on this mass will be needed.

\subsection{The limiting potential}
We assume for now that $d\ge2$ and $\supp\rho_0=\R^d$, and denote the narrow $\omega$-limit set by $\Omega$. As an $\omega$-limit point need not a priori have a finite $q$th moment, we normalize the potential by setting
\begin{equation}
 V_\nu(x)=\int (|x-y|^q-|y|^q)\ud(\nu-\mu)(y),
 \qquad W_\nu=V_\nu-\int V_\nu\ud\mu .
\end{equation}
With this choice of sign, $\nabla W_\nu=v_\nu$. Moreover, on the narrow closure of the orbit, the map $\nu\mapsto W_\nu$ is continuous with values in $C^1_{\rm loc}(\R^d)$. Indeed, the assertion for the gradients follows from \Cref{dynamic}. Since $V_\nu(0)=0$ and the gradients are uniformly bounded, the averages against $\mu$ converge by dominated convergence. We also have
\begin{equation}
                 \int W_\sigma\ud\sigma=-2E_\infty,\qquad
                 \int W_\sigma\ud\mu=0\quad(\sigma\in\Omega).
\end{equation}
Indeed, set $\eta=\sigma-\mu$. Since $\eta(\R^d)=0$, $V_\sigma(x)=-\int k(x,y)\ud\eta(y)$ for the kernel of \eqref{eq:kernel}. The annular estimate in \Cref{tails} gives $u_i=2^{iq/2}(\sigma+\mu)(A_i)\in\ell^2$ as a sequence in $i$. Hence, by \eqref{eq:cross},
\begin{equation}
 \iint |k(x,y)|\ud|\eta|(x)\ud|\eta|(y)
 \le C\sum_{i,j}2^{-\lambda|i-j|}u_i u_j\le C'\sum_i u_i^2<\infty .
\end{equation}
Move both tails outside $B_R$ to zero, denoting the resulting probabilities by $\sigma^R,\mu^R$. Since $k(x,0)=k(0,y)=0$, dominated convergence and the truncation estimate of \Cref{tails} give
\begin{align}
 \int W_\sigma\ud\sigma
 &=\int V_\sigma\ud\eta=-\lim_{R\to\infty}\iint_{B_R^2} k(x,y)\ud\eta(x)\ud\eta(y)\notag\\
 &=-2\lim_{R\to\infty}\mmd_q^2(\sigma^R,\mu^R)=-2E_\infty.
\end{align}

\begin{proposition}\label[proposition]{regular}
We set $M_*=\sup_{\sigma\in\Omega}\sup_{\supp\sigma} W_\sigma$.
For each $M_*<\ell<0$, either some $W_\sigma$, $\sigma\in\Omega$,
has a critical point at level $\ell$, or
$W_{\rho_{t_j}}(x_j)\to\ell$ for some $t_j,|x_j|\to\infty$.
\end{proposition}
\begin{proof}
Suppose neither alternative holds. There exist $\delta,c,R>0$ and $T$ such that for $t\ge T$,
\begin{equation}
 |W_{\rho_t}(x)-\ell|\le3\delta\quad\Longrightarrow\quad
 |x|\le R,\qquad |\nabla W_{\rho_t}(x)|\ge c.
\end{equation}
Indeed, failure of the first bound gives the second alternative. With the first bound in hand, failure of the gradient bound gives a sequence $t_j\to\infty$, $x_j\in\overline B_R$ with $W_{\rho_{t_j}}(x_j)\to\ell$ and $v_{t_j}(x_j)\to0$. Passing to a convergent subsequence of both $x_j$ and $\rho_{t_j}$ gives the first alternative.

For every sufficiently large integer $n$,
\begin{equation}
 \sup_{n\le t\le n+1}d_{\rm BL}(\rho_t,\rho_n)
 \le\left(\int_n^{n+1}D(t)\ud t\right)^{1/2}\longrightarrow0 .
\end{equation}
By uniform continuity on the compact orbit closure, $\varepsilon_n=\sup_{n\le t\le n+1}\|W_{\rho_t}-W_{\rho_n}\|_{C^1(\overline B_R)}\to0$. Fix the potential at time $n$ and let $X(t)$ be a characteristic. Whenever $|W_{\rho_n}(X(t))-\ell|\le3\delta$, we have
\begin{align}
 \frac{\mathrm d}{\mathrm dt}W_{\rho_n}(X(t))
 &=|v_n(X(t))|^2+v_n(X(t))\cdot(v_t-v_n)(X(t))\notag\\
 &\ge |v_n(X(t))|\big(|v_n(X(t))|-\varepsilon_n\big)\ge c^2/2.
\end{align}
Put $K_n=\{W_{\rho_n}\ge\ell\}$ and $a=\min(\delta,c^2/4)$. A label starting in $K_n$ must reach level $\ell+a$ by time $n+1$ if it starts below it, and cannot cross it downwards. Thus $W_{\rho_n}(X(n+1))\ge\ell+a$. Inside $\overline B_R$ this implies $X(n+1)\in K_{n+1}$ for $\varepsilon_n<a$. Outside that ball the value at the fixed point $X(n+1)$ cannot cross $\ell$ during $[n,n+1]$. We conclude that
\begin{equation}
 \rho_{n+1}(K_{n+1})\ge\rho_n(K_n)>0.
\end{equation}
The strict inequality follows from $\int W_{\rho_n}\ud\mu=0>\ell$ and full support at finite times.

Take $\rho_{n_j}\rightharpoonup\sigma$ and fix $M_*<b<\ell$. On any fixed $\overline B_L$ we have $K_{n_j}\cap\overline B_L\subset\{W_\sigma\ge b\}$ for large $j$. Therefore
\begin{equation}
 \limsup_{j\to\infty}\rho_{n_j}(K_{n_j})
 \le\sigma(\{W_\sigma\ge b\})+\sup_t\rho_t(B_L^c)
 =\sup_t\rho_t(B_L^c)\longrightarrow0
\end{equation}
as $L\to\infty$. This contradicts monotonicity.
\end{proof}

\begin{proposition}\label[proposition]{onelevel}
Suppose $\rho_t\rightharpoonup\sigma$ along the full time axis.
If $q\le1$, then
\begin{equation}
                \sup_{\supp\sigma}W_\sigma=\sup_{\R^d}W_\sigma .
\end{equation}
The same holds for $1<q<2$ if $\sigma$ has finite $q$th moment
and the same barycenter as $\mu$. For $1<q<2$, uniform integrability
of the first moments of the trajectory forces equality of the
barycenters, even without the $q$th moment of the limit. If the suprema agree and $W_\sigma$ is constant on
$\supp\sigma$, in particular if the support is connected, then
$\sigma=\mu$.
\end{proposition}
\begin{proof}
$W_\sigma$ is $C^1\cap W^{d,1}_{\rm loc}$ since derivatives of the
kernel through order $d$ are locally integrable, with boundary
terms at the last differentiation $O(r^q)$ and with growth controlled
by the moment of order $(q-1)_+$. Its critical values form a null
set by \cite[Theorem~4.1]{BKK} applied with cutoffs. The support
is critical by continuity, proving constancy on each connected
component. If the equality of suprema fails choose a regular value
$\ell$ strictly between them, with the finite exclusions below.
The open set $\{W_\sigma>\ell\}$ is nonempty. It suffices to show that
\begin{equation}\label{levelsign}
             \nabla W_\sigma\cdot v_t>0
             \quad\text{on }\{W_\sigma=\ell\}
             \quad\text{for all sufficiently large }t .
\end{equation}
Indeed, the closed superlevel set then retains positive mass for all
later times by the first contact argument, contradicting the
upper bound for its mass under weak convergence.

For $q<1$, \eqref{eq:inverse} and the small-ball estimate give the
absolute force bound in \cite[Lemma~F.1]{RSW}. Thus, $\sigma$ has
a finite $q$th moment. To check the behavior at infinity, if $q<1$ we use
\begin{equation}
 \big||x-y|^q-|x|^q\big|\le |y|^q,\qquad
 \lim_{|x|\to\infty}(|x-y|^q-|x|^q)=0.
\end{equation}
If $1<q<2$ and the means agree, the linear term also integrates to zero. In this case
\begin{align}
 |x-y|^q-|x|^q+F(x)\cdot y
 &=\int_0^1(F(x)-F(x-\theta y))\cdot y\ud\theta,\\
 \left||x-y|^q-|x|^q+F(x)\cdot y\right|
 &\le C\begin{cases}|y|^2|x|^{q-2},&|x|>2|y|,\\ |y|^q,&|x|\le2|y|.\end{cases}
\end{align}
The first bound tends to zero for fixed $y$ and is also bounded by $C|y|^q$. Thus, assuming a finite $q$th moment in the second case as well, dominated convergence gives a constant limit for $W_\sigma$ at infinity. We choose $\ell$ different from this constant. The level is then compact and \eqref{levelsign} follows from local uniform convergence.

For the remaining assertions first moments are uniformly integrable
by \eqref{eq:energy-distance-tail-mass} or hypothesis. Setting $b_t=\int y\ud(\mu-\rho_t)$
and $b=\lim b_t$, we have uniformly in $t$ and $|\omega|=1$
\begin{equation}
 r^{2-q}v_t(r\omega)=q(\Id-(2-q)\omega\omega^\top)b_t+o(1)
                  \quad(r\to\infty),
\end{equation}
also for $\sigma$. Indeed, for $q\ge1$, writing $P_\omega=q(\Id-(2-q)\omega\omega^\top)$, we have
\begin{align}
 |r^{2-q}(F(r\omega-y)-F(r\omega))+P_\omega y|
 &\le C\begin{cases}|y|^2/r,& |y|\le r/2,\\ |y|,&|y|>r/2.\end{cases}
\end{align}
The first estimate follows from Taylor's formula, the second from $r^{2-q}|y|^{q-1}\le C|y|$ on this region. Subtracting $F(r\omega)$ under the integral and splitting at $M<r/2$ gives
\begin{equation}
 \sup_{|\omega|=1}|r^{2-q}v_t(r\omega)-P_\omega b_t|
 \le C M^2/r+C\int_{|y|>M}|y|\ud(\rho_t+\mu)(y).
\end{equation}
Let $r\to\infty$, then $M\to\infty$.

Suppose $q>1$ and $b\ne0$. Since $b\cdot P_\omega b\ge q(q-1)|b|^2$, we have $b\cdot v_t(x)\ge c|x|^{q-2}$ for $t\ge T$ and $|x|$ large. Choose $R$ so that the half-space $\{b\cdot x>R\}$ is in this region. Every characteristic starting there at time $T$ remains there. Since $|X_{T,t}(x)|\le|x|+C(t-T)$ and $q-2<0$,
\begin{align}
 b\cdot(X_{T,t}(x)-x)
 &\ge c\int_T^t(|x|+C(u-T))^{q-2}\ud u\notag\\
 &=\frac{c}{C(q-1)}\big((|x|+C(t-T))^{q-1}-|x|^{q-1}\big)\longrightarrow\infty.
\end{align}
Consequently, for every $L>0$, Fatou's lemma gives $\liminf_{t\to\infty}\rho_t(B_L^c)\ge\rho_T\{b\cdot x>R\}>0$, contradicting tightness. This proves equality of the means.
For $q=1$, $|r\omega-y|-r\to-\omega\cdot y$ uniformly in $\omega$ for fixed $y$, with absolute value bounded by $|y|$. Thus $W_\sigma(r\omega)=C+\omega\cdot b+o(1)$ uniformly. Choose $\ell\ne C\pm|b|$. If the level is unbounded then $|\ell-C|<|b|$, and along it
\begin{align}
 |P_\omega b|^2&=|b|^2-(\omega\cdot b)^2=|b|^2-(\ell-C)^2+o(1),\\
 r^2\nabla W_\sigma(r\omega)\cdot v_t(r\omega)
 &=|P_\omega b|^2+O(|b_t-b|)+o(1).
\end{align}
The last quantity is positive for $r,t$ sufficiently large. On the remaining compact part use local uniform convergence. This proves \eqref{levelsign}. Finally, if $W_\sigma$ has just one occupied value, it equals $-2E_\infty$. Equality of the suprema gives
\begin{equation}
 0\ge -2E_\infty=\sup_{\R^d} W_\sigma\ge\int W_\sigma\ud\mu=0.
\end{equation}
Hence $\sigma=\mu$.
\end{proof}

In particular, the everywhere positive examples below for $q\le1$
cannot have a limit with connected support as $t\to\infty$. We emphasize that the argument uses convergence along the full time axis. The vanishing of the dissipation alone does not give this convergence.

\subsection{\texorpdfstring{Nonuniqueness of the $\omega$-limit point}{Nonuniqueness of the ω-limit point}}
We next consider the possibility that $\Omega$ contains more than one element. For this result, we drop the full support assumption on $\rho_0$.
\begin{proposition}\label[proposition]{ch12-ex:continuum}
Let $\sigma\in\Omega$. We take finitely many pairwise disjoint bounded
open sets $D_1,\ldots,D_m$ whose boundaries do not meet the zero
set of the limiting velocity $v_\sigma$. If $\Omega\ne\{\sigma\}$,
then for every sufficiently small $\delta>0$ there is a compact
connected subset of
\begin{equation}\label{ch12-ex:set}
 \{\tau\in\Omega:\ d_{\rm BL}(\tau,\sigma)\le\delta,\
        \tau(D_i)=\sigma(D_i)\ \text{for }1\le i\le m\}
\end{equation}
containing $\sigma$ and meeting the sphere of radius $\delta$
about $\sigma$. All of these laws are critical and have exactly
the same energy relative to the target.
\end{proposition}
\begin{proof}
We choose smooth compactly supported functions $\psi_i$ equal to
$\mathbf1_{D_i}$ outside a fixed thin neighborhood of $\partial D_i$
on which $|v_\sigma|\ge 3c>0$. Such functions are obtained by
convolving the indicators with a compactly supported probability
mollifier of sufficiently small radius. By continuity of the force
on compact sets, whenever $d_{\rm BL}(\rho_t,\sigma)\le 2\delta$,
one has $|v_t|\ge c$ on those neighborhoods for all sufficiently
small $\delta$. The same applies to every $\tau\in\Omega$ in
that ball. By criticality such a $\tau$ gives no mass to the
neighborhoods, so $\int\psi_i\ud \tau=\tau(D_i)$.

We take $t_j\to\infty$ with $\rho_{t_j}\rightharpoonup\sigma$.
We choose $\delta$ also smaller than the distance to a second
accumulation point. For large $j$ let $s_j$ be the first time
after $t_j$ at distance $\delta$ from $\sigma$. For
$t_j\le u\le s_j$ the continuity equation and the support of $\nabla\psi_i$ give
\begin{align}
 \left|\int\psi_i\ud(\rho_u-\rho_{t_j})\right|
 &=\left|\int_{t_j}^u\int\nabla\psi_i\cdot v_t\ud\rho_t\ud t\right|\notag\\
 &\le\|\nabla\psi_i\|_\infty\int_{t_j}^u\int_{\{|v_t|\ge c\}}|v_t|\ud\rho_t\ud t .
\end{align}
Since $|v_t|\le |v_t|^2/c$ on the last domain, we conclude that
\begin{equation}
 \left|\int\psi_i\,d(\rho_u-\rho_{t_j})\right|
 \le \frac{\|\nabla\psi_i\|_\infty}{c}
 \int_{t_j}^\infty\int |v_t|^2\ud \rho_t\ud t=o(1).
\end{equation}
This estimate is independent of the duration of the excursion.
The trajectory segments over $[t_j,s_j]$ are compact connected
subsets of the compact orbit closure. By the Arzelà--Ascoli theorem, we may extract a subsequence on
which the distance functions to these sets converge uniformly. The zero set of the limit is their Hausdorff
limit, since any sequence of points on the segments has all its
cluster points in that zero set and every point of the zero set is
approached by the segments. The limit is connected, since otherwise
disjoint neighborhoods of two separated compact parts would
separate the trajectory segment for every sufficiently large $j$. This connected set contains $\sigma$ and a limit of the measures at times $s_j$. It is contained in $\Omega$, and the preceding estimate yields the asserted identities for the masses. The last assertion follows from \Cref{thm:tail}.
\end{proof}

\subsection{The complementary regions of the support in dimension three}\label{sec:three}
Let $\sigma$ be a limit of the flow and let $S=\supp\sigma$. As we saw in \Cref{onelevel}, if $q\le1$ and the initial datum has full support, a limit along the full time axis distinct from the target must have disconnected support. We now ask how the components of $S$ can be situated relative to one another. We begin with an estimate which localizes the energy to each component below the maximum of the potential. At $d=3$, $q=1$, the biharmonic equation in the complement of $S$ permits us to localize at other levels as well.

\subsubsection{A localization inequality}
Let $d\ge2$, $0<q<2$, $3<d+q\le4$, and put $s=(d+q)/2$.
For probabilities $\sigma,\mu$ of finite $q$th moment write
\begin{equation}
 U(x)=\int |x-y|^q\ud(\sigma-\mu)(y).
\end{equation}
Assume $U\in C^1$ and $M=\sup_{\R^d}U<\infty$. Write $w=M-U$.
We take $\widehat f(\xi)=\int e^{-ix\cdot\xi}f(x)\ud x$ and
$\|f\|_{\dot H^s}^2=(2\pi)^{-d}\int |\widehat f(\xi)|^2
 |\xi|^{2s}\ud\xi$ for test functions. The completion is taken
modulo constants. Define $a_{d,q}>0$ by
\begin{equation}
 |x|^q=\frac{a_{d,q}}{(2\pi)^d}
  \int_{\R^d}\frac{1-\cos(x\cdot\xi)}{|\xi|^{d+q}}\ud\xi .
\end{equation}
This follows from scaling, rotation and integrability.

\begin{theorem}\label[theorem]{ch3-loc}
For every connected component $D$ of $\{U<M\}$,
\begin{equation}\label{ch3-locineq}
 a_{d,q}\int_D (M-U)\ud(\sigma-\mu)
 \ge \|\mathbf1_D(M-U)\|_{\dot H^s}^2 .
\end{equation}
The inequality is an equality for $s=2$. If $D$ is a proper
subset of $\R^d$, the right side is strictly positive.
For $D=\R^d$ it is strictly positive unless $\sigma=\mu$.
More quantitatively, if $D$ is proper, for all $x\in D$,
\begin{equation}
 \int_D (M-U)\ud(\sigma-\mu)
 \ge \frac{(M-U(x))^2}{2\operatorname{dist}(x,\partial D)^q}.
\end{equation}
\end{theorem}

The main point is the sign of the interaction between disjoint pieces
after cutting at a maximum. Cutting at a different critical level
does not in general give this sign.

\begin{proof}
Cauchy--Schwarz and Fourier inversion give
\begin{equation}\label{ch3-emb}
 |f(x)-f(y)|^2\le 2a_{d,q}^{-1}
   |x-y|^q\|f\|_{\dot H^s}^2 .
\end{equation}
The completion therefore has continuous representatives after fixing
the value at zero. The weighted Fourier transforms
$|\xi|^s\widehat f$ of test functions are dense in $L^2$.
Indeed a function perpendicular to all of them, after multiplication
by $|\xi|^s$, has zero inverse transform as a tempered distribution.
The cosine formula and equal masses give
\begin{align}
 w&\in\dot H^s,\qquad
 \langle w,f\rangle_{\dot H^s}=a_{d,q}\int f\ud(\sigma-\mu).
 \label{ch3-pair}
\end{align}
To see this directly, the candidate weighted transform
$a_{d,q}|\xi|^{-s}(\widehat\sigma-\widehat\mu)$ belongs to $L^2$
by the cosine identity integrated against the two probabilities.
Its representative has the required increments by the same identity.
Interchanging the order of integration for increments is justified
by bounding the product of $|e^{ix\cdot\xi}-e^{iy\cdot\xi}|$
and $|e^{-iz\cdot\xi}-1|$ in the weighted integral by
$C|x-y|^{q/2}|z|^{q/2}$ after Cauchy--Schwarz in $\xi$.
Equation \eqref{ch3-pair} extends by \eqref{ch3-emb} to the completion.
If an element has constant representative, its weighted transform
vanishes, as follows by testing the increments against Schwartz
functions whose Fourier transforms have compact support away from
zero. Hence it is the zero element.

First assume $w$ has compact support, and consider any open $D$
on whose boundary $w=0$. Both $u=\mathbf1_Dw$ and $v=w-u$
are nonnegative, compactly supported $H^1$ functions with disjoint
values and disjoint gradients almost everywhere. Indeed $w$ is
$C^1$ and $\nabla w=0$ at each zero, so both cuts are $C^1$ with
zero derivative at the cutting points. For $1<s<2$, the spectral
identity
\begin{equation}
 \|f\|_{\dot H^s}^2
 =c_s\int_0^\infty
 \big(\langle f,e^{t\Delta}f\rangle_{L^2}
      -\|f\|_2^2+t\|\nabla f\|_2^2\big)\frac{\ud t}{t^{1+s}}
\end{equation}
holds in $[0,\infty]$ for $f\in H^1$. This is Plancherel and
Tonelli with $c_s^{-1}=\int_0^\infty(e^{-r}-1+r)r^{-1-s}\ud r$.
At every $t>0$, the quadratic expression in parentheses is
nonnegative and its mixed term for $u,v$ equals
$\langle u,e^{t\Delta}v\rangle_{L^2}\ge0$ by positivity of the
heat kernel. Thus both cuts belong to $\dot H^s$, and
\begin{equation}\label{ch3-cut}
 \|u\|_{\dot H^s}^2\le\langle w,u\rangle_{\dot H^s}.
\end{equation}
This avoids any extension assumption on $D$.
For $s=2$, $\nabla w\in H^1$ and vanishes continuously on
$\partial D$. On almost every line in each coordinate direction
each component of $\nabla w$ is absolutely continuous on compact
intervals. Its restriction to $D$ extended by zero has derivative
equal to the restricted derivative. Indeed this follows by summing
the fundamental theorem of calculus on the open intervals of the
slice, using the zero endpoints. Thus $D^2 u=\mathbf1_D D^2 w$,
and \eqref{ch3-cut} holds with equality by Plancherel.

We justify the removal of the support restriction. Let
$0\le\chi\le1$ be smooth of compact support and equal to one near
the closed unit ball, and write $\chi_R(x)=\chi(x/R)$.
For every element $f$ of the completion and fixed representative,
\begin{equation}\label{ch3-cutoff}
 \chi_R f\to f\quad\text{in }\dot H^s .
\end{equation}
We first prove the bound
\begin{equation}
 \|\chi_R(f-f(0))\|_{\dot H^s}\le C_\chi\|f\|_{\dot H^s}.
\end{equation}
By dilation it suffices to take $R=1$. We write $f-f(0)=u+v-v(0)$, where
\begin{equation}
 u(x)=(2\pi)^{-d}\int_{|\xi|\le1}(e^{ix\cdot\xi}-1)\widehat f(\xi)\ud\xi,
 \qquad \widehat v=\mathbf1_{|\xi|>1}\widehat f.
\end{equation}
For $x\in\supp\chi$ and $|\alpha|\le2$, we have
$|\partial_x^\alpha(e^{ix\cdot\xi}-1)|\le C_\chi|\xi|$ on $|\xi|\le1$. Hence
\begin{align}
 \|\chi u\|_{\dot H^s}
 &\le\|\chi u\|_{H^2}
 \le C_\chi\int_{|\xi|\le1}|\xi|\,|\widehat f(\xi)|\ud\xi\notag\\
 &\le C_\chi\left(\int_0^1r^{d+1-2s}\ud r\right)^{1/2}\|f\|_{\dot H^s}
 \le C_{d,q,\chi}\|f\|_{\dot H^s},
\end{align}
since $d+1-2s=1-q>-1$. At high frequencies, $2s>d$ gives
\begin{equation}
 |v(0)|\le C_d\left(\int_1^\infty r^{d-1-2s}\ud r\right)^{1/2}\|f\|_{\dot H^s},
 \qquad \|v\|_{H^s}\le 2^{s/2}\|f\|_{\dot H^s}.
\end{equation}
Using $(1+|\xi|)^s\le(1+|\xi-\eta|)^s(1+|\eta|)^s$ and Young's convolution inequality, we find
\begin{equation}
 \|\chi(v-v(0))\|_{H^s}
 \le C\|(1+|\cdot|)^s\widehat\chi\|_1\|v\|_{H^s}
 +|v(0)|\|\chi\|_{H^s}\le C_\chi\|f\|_{\dot H^s}.
\end{equation}
This proves the bound and also shows that compact cutoffs belong to $H^s$.
Finally, for $\varphi\in C_c^\infty$ and $R$ so large that $\chi_R\varphi=\varphi$,
\begin{align}
 \|\chi_R f-f\|_{\dot H^s}
 &\le (1+C_\chi)\|f-\varphi\|_{\dot H^s}
 +|f(0)-\varphi(0)|R^{-q/2}\|\chi\|_{\dot H^s}.
\end{align}
Taking the upper limit as $R\to\infty$ and then using density proves \eqref{ch3-cutoff}.

Apply \eqref{ch3-cut} to $\chi_Rw$ on the same $D$.
The norms of $\chi_Ru$ are uniformly bounded and the increments
converge pointwise to those of $u$. Weak compactness and
\eqref{ch3-emb} imply $u\in\dot H^s$. Now \eqref{ch3-cutoff} applies
to both $u$ and $w$, giving \eqref{ch3-cut} also in the unbounded
case and preserving equality at $s=2$. Equation \eqref{ch3-pair}
gives \eqref{ch3-locineq}. For proper $D$ take $y$ a nearest boundary
point in \eqref{ch3-emb}. For $D=\R^d$ use \eqref{ch3-pair}.
\end{proof}

\subsubsection{Application to the flow}
Let $d=3$, $0<q<1$, and let $\rho_0,\mu\in\mathcal P_2\cap L^p$
be probability densities with $p>3/(1+q)$ and
$\supp\rho_0=\R^3$. Consider the ordinary characteristic flow
\begin{equation}
 \partial_t\rho_t+\operatorname{div}(\rho_t v_t)=0,
 \qquad v_t=\nabla |\cdot|^q*(\rho_t-\mu).
\end{equation}
Let $G$ be a compact group of isometries preserving $\mu$.
Assume a weak accumulation point $\sigma$ has the property that
all the accumulation points belong to $G_\#\sigma
=\{g_\#\sigma:g\in G\}$. This includes full weak limits.
Write $S=\supp\sigma$.

\begin{theorem}\label[theorem]{ch3-flow}
One has $\sup_S U=\sup_{\R^3} U=M$.
If $\sigma\ne\mu$, every component of $\{U<M\}$ meets $S$
in positive $\sigma$-mass, with the quantitative excess
\eqref{ch3-locineq}. In particular every such component contains a
connected component of $S$ at a strictly lower potential level.
Every complementary component of $S$ with boundary contained
in $\{U=M\}$ has $U=M$ throughout. If $\sigma\ne\mu$, no
such complementary component exists. In particular, if $S$ is
connected, then $\rho_t$ converges to $\mu$ weakly and in the
energy-kernel discrepancy.
\end{theorem}

\begin{proof}
The density flow and dissipation are those of \cite{RSW}.
By \Cref{dynamic} and \cite[Appendix~F]{RSW} every limit
$\sigma$ is critical, has a moment of order strictly greater than $q$,
and has $U\in C^1$ with $\nabla U=0$ on $S$. The velocities converge
locally uniformly along the corresponding sequence.
The $q$-H\"older bound and dominated convergence in
$|x-y|^q-|x|^q$ show $U(x)\to0$ at infinity.

The derivatives of $|x|^q$ through order three are locally integrable.
They coincide off zero with the classical derivatives, without
point masses at zero by integration by parts outside a shrinking
ball. Consequently $U\in W^{3,1}_{\rm loc}$ and the Sobolev
Morse--Sard theorem \cite[Theorem 4.1]{BKK}, applied with cutoffs,
implies that its critical values form a null set. In particular
$U$ is constant on each connected component of $S$.

Suppose $\sup_S U<M$. Choose a nonzero regular value $a$ between
these two numbers. The closed set $K=\{U\ge a\}$ has nonempty
interior and is disjoint from $S$. It need not be bounded, but
a band $|U-a|\le2\eta$ is compact and has $|\nabla U|\ge c>0$
for sufficiently small $\eta>0$. The next argument is the
regular-level transport test used again in \Cref{sec:distance3}.
Recenter at the barycenter of $\mu$, so $G$ is orthogonal.
At every positive integer $n$ choose $g_n\in G$ minimizing
the bounded Lipschitz distance from $\rho_n$ to $(g_n)_\#\sigma$.
Such a minimizer exists by compactness. The minimum tends to zero, since otherwise a subsequence realizing a positive lower bound would have an accumulation point in $G_\#\sigma$. Moreover,
\begin{align}
 \sup_{n\le t\le n+1}d_{\rm BL}((g_n^{-1})_\#\rho_t,\sigma)
 &\le d_{\rm BL}(\rho_n,(g_n)_\#\sigma)
 +\left(\int_n^{n+1}D(t)\ud t\right)^{1/2}\longrightarrow0 .
\end{align}
Since $G$ preserves $\mu$ and the force kernel is equivariant under orthogonal transformations, the preceding bound and the continuity of the force on the orbit closure, also in rotated coordinates, imply
\begin{equation}
 \sup_{n\le t\le n+1}\sup_{|U(x)-a|\le2\eta}
 |g_n^{-1}v_t(g_n x)-\nabla U(x)|\longrightarrow0 .
\end{equation}
In particular, if $X(t)$ is a characteristic and $Y(t)=g_n^{-1}X(t)$ belongs to the band, then
\begin{equation}
 \frac{\mathrm d}{\mathrm dt}U(Y(t))
 =\nabla U(Y(t))\cdot g_n^{-1}v_t(g_nY(t))
 \ge|\nabla U(Y(t))|(|\nabla U(Y(t))|-c/2)\ge c^2/2.
\end{equation}
As in the proof of \Cref{regular}, taking $\delta=\min(\eta,c^2/4)$ and $K'=\{U\ge a+\delta\}$, we conclude $X_{n,n+1}(g_nK)\subset g_nK'$.

It remains to compare consecutive choices of coordinates. Put $h_n=g_{n+1}^{-1}g_n$. Then
\begin{align}
 d_{\rm BL}((h_n)_\#\sigma,\sigma)
 &\le d_{\rm BL}((g_n)_\#\sigma,\rho_{n+1})
 +d_{\rm BL}(\rho_{n+1},(g_{n+1})_\#\sigma)\longrightarrow0.
\end{align}
Every accumulation point $h$ of $h_n$ therefore preserves $\sigma$, and hence $U$. Since $U$ tends to zero at infinity, convergence of rotations implies uniform convergence of the rotated potentials on the whole space. Thus $\|U\circ h_n-U\|_\infty\to0$, which implies $g_nK'\subset g_{n+1}K$ for large $n$. Consequently,
\begin{align}
 0<\rho_n(g_nK)&\le \rho_{n+1}(g_nK')\le\rho_{n+1}(g_{n+1}K),\\
 \limsup_{n\to\infty}\rho_n(g_nK)
 &=\limsup_{n\to\infty}(g_n^{-1})_\#\rho_n(K)\le\sigma(K)=0 .
\end{align}
The first strict inequality uses full support, and the last equality uses $a>\sup_S U$. This contradiction proves the supremum assertion.

Apply Theorem~\ref{ch3-loc}. Every component of $\{U<M\}$ has positive
$\sigma$-mass if $\sigma\ne\mu$, and any component of $S$ through
one of these points is contained there. If a complementary region
$O$ has its boundary at level $M$, every component of $\{U<M\}$
meeting $O$ is contained in $O$, which is impossible. Hence $w=0$
on $O$. Suppose $w$ is nonzero. Let $0\le f\in C_c^\infty(O)$ be nonzero. For a nonnegative smooth cutoff $\chi_R$ equal to one on $B_R$, the two local pairings of $\chi_R w$ with $f$ and of their gradients vanish. The heat formula above therefore gives, for large $R$,
\begin{align}
 \langle \chi_R w,f\rangle_{\dot H^s}
 &=c_s\int_0^\infty\langle \chi_R w,e^{t\Delta} f\rangle_{L^2}\frac{\ud t}{t^{1+s}}\notag\\
 &\ge c_s\int_1^2\int_{B_{R_0}}w(x)(e^{t\Delta} f)(x)\ud x\frac{\ud t}{t^{1+s}}>0 ,
\end{align}
where $R_0$ is fixed with $w>0$ on some open subset of $B_{R_0}$. Here we used strict positivity of the heat kernel. Passing to the limit by \eqref{ch3-cutoff} and using \eqref{ch3-pair} gives the contradiction
\begin{equation}
 0<\langle w,f\rangle_{\dot H^s}=a_{d,q}\int f\ud(\sigma-\mu)
 =-a_{d,q}\int f\ud\mu\le0.
\end{equation}
Finally, connectedness makes $U$ constant on $S$.
Then there can be no component below the supremum, and
\eqref{ch3-pair} gives $\sigma=\mu$. The full convergence assertion
follows from tightness, invariance of $\mu$ and energy retention.
\end{proof}

\subsubsection{The energy distance in dimension three}\label{sec:distance3}
We now set $q=1$. We use the normalization of the potential in \Cref{full} with the value at the origin subtracted.
Let $p>3/2$ and let $\mu,\rho_0$ be probability densities on
$\R^3$ belonging to $L^p$ and having finite second moments.
Consider the ordinary characteristic flow
\begin{equation}\label{ch4-flow}
 \partial_t\rho_t+\operatorname{div}(\rho_t v_{\rho_t})=0,
 \qquad v_\nu(x)=\int \frac{x-y}{|x-y|}\ud(\nu-\mu)(y),
\end{equation}
with zero diagonal convention. We assume $\supp\rho_0=\R^3$.
Write $G$ for any compact group of isometries preserving $\mu$.
Center at the barycenter of $\mu$, so $G$ acts by orthogonal
transformations. For any probability $\nu$ define
\begin{equation}
 U_\nu(x)=\int (|x-y|-|y|)\ud(\nu-\mu)(y).
\end{equation}
This normalization requires no moment of $\nu$.
We write $g_\#\nu$ for pushforward by $g$.

\begin{theorem}\label[theorem]{ch4-thm:main}
Assume $\sigma$ is a weak accumulation point of $\rho_t$ as
$t\to\infty$ and every such point is in
$\{g_\#\sigma:g\in G\}$. Put $S=\supp\sigma$ and $U=U_\sigma$.
For every bounded component $D$ of $\R^3\setminus S$ one has
\begin{equation}\label{ch4-bound}
 \max_{\overline D} U=\max_{\partial D} U .
\end{equation}
If $U$ is constant on $\partial D$, then $\mu(D)=0$ and
$U$ is constant throughout $D$. In particular, if $\mu(D)>0$,
then $\partial D$ meets at least two connected components of $S$.
\end{theorem}

\begin{corollary}\label[corollary]{ch4-cor:top}
Under the assumptions of Theorem~\ref{ch4-thm:main}, let
$\supp\mu=\R^3$. If $A$ is any connected component of $S$,
every bounded component of $\R^3\setminus A$ contains a
connected component $C$ of $S$ for which $\R^3\setminus C$
is connected.
In particular, $S$ cannot be compact with all its components
separating $\R^3$. This excludes arbitrary nonempty finite
unions of pairwise disjoint smooth connected closed embedded
surfaces, and also compact sets with infinitely many components
provided every component separates.
\end{corollary}

Taking $G$ trivial gives the assertions for full weak limits.
We localize the regular level set argument of \Cref{full} to each bounded component of the complement of the support. The local biharmonic identity below supplies the
strict gap without a global comparison of potential values.
The group hypothesis is used to keep track of the trapping
region as the law changes. No convergence claim is made for a
general family of accumulation points.

\subsubsection{Accumulation points and material transport}
We use the global ordinary flow and energy identity of
\cite[Theorem~1.2 and Proposition~3.8]{RSW}. With
$D(t)=\int |v_{\rho_t}|^2\ud\rho_t$ they give
\begin{equation}
 \int_0^\infty D(t)\ud t<\infty,
 \qquad
 \sup_{0\le h\le1} d_{\mathrm{BL}}(\rho_t,\rho_{t+h})
 \le \left(\int_t^{t+1}D(s)\ud s\right)^{1/2},
\end{equation}
where $d_{\mathrm{BL}}$ is bounded Lipschitz distance. The second
inequality follows by integration along characteristics.
At each finite time $\rho_t$ has full support, since the
characteristic flow is a homeomorphism with inverse given by
backward characteristics on the same finite interval.

By \Cref{dynamic} the laws are tight, and the velocities
converge locally uniformly along every convergent subsequence, to a
field which vanishes on the limiting support. In particular $U$
is $C^1$ with $\nabla U=v_\sigma$, and $U_{\rho_t}\to U$ locally
uniformly along this subsequence since all the potentials vanish
at zero. Write $e(x)=x/|x|$ for $x\ne0$ with $e(0)=0$.

For each $1\le j\le3$ the derivatives of order $j$ of
$|x|$ are locally integrable functions bounded by
$C_j|x|^{1-j}$ away from zero. Integration by parts outside a
ball of radius $r$ gives a boundary error $O(r^{4-j})$.
Convolution therefore gives $U\in W^{3,1}_{\rm loc}$, and
$U\in H^2_{\rm loc}$ as well, since $|x|^{-1}$ is locally
square integrable with uniformly bounded norm on balls of
fixed radius. By the scalar Sobolev Morse--Sard theorem
\cite[Theorem~4.1]{BKK} applied after multiplication by cutoffs,
$U(\{\nabla U=0\})$ has Lebesgue measure zero. In particular
$U$ is constant on every connected component of $S$.

\subsubsection{A compact trapping region}
Suppose \eqref{ch4-bound} fails and choose a regular value $a$
strictly between the two maxima. Let
$H=\{g\in G:g_\#\sigma=\sigma\}$ and
$D_*=\bigcup_{g\in H}gD$. These translates are components of
$\R^3\setminus S$ and any two distinct ones are disjoint.
Since they have the same positive volume and lie in a bounded
ball, there are only finitely many. Put
\begin{equation}
 K=\{x\in\overline{D_*}:U(x)\ge a\}.
\end{equation}
This compact subset of $D_*$ has nonempty interior, is invariant
under $H$, and is disjoint from $S$. For sufficiently small
$\eta>0$, the band
$\{x\in\overline{D_*}: |U(x)-a|\le2\eta\}$
is compactly contained in $D_*$ and satisfies
$|\nabla U|\ge c>0$ there.

For every positive integer $n$ choose $g_n\in G$ minimizing
$d_{\rm BL}(\rho_n,(g_n)_\#\sigma)$. This minimum tends to zero
by tightness and the hypothesis on accumulation points. Thus
\begin{equation}
 \sup_{n\le t\le n+1}\sup_{x\in\overline{D_*}}
 |g_n^{-1}v_{\rho_t}(g_n x)-\nabla U(x)|\longrightarrow0.
\end{equation}
Indeed $(g_n^{-1})_\#\rho_t$ tends to $\sigma$ uniformly on
these intervals in bounded Lipschitz distance, so the preceding
force convergence applies, using invariance of $\mu$.

Let $X$ be any characteristic with $X(n)\in g_n K$.
In the band for $g_n^{-1}X(t)$ one has for all sufficiently
large $n$
\begin{equation}
 \frac d{dt}U(g_n^{-1}X(t))
 =\nabla U(g_n^{-1}X(t))\cdot g_n^{-1}v_{\rho_t}(X(t))
 \ge c^2/2 .
\end{equation}
The characteristic cannot leave $g_n K$ on $[n,n+1]$. Moreover
$X(n+1)\in g_n K'$ with
\begin{equation}
 K'=\{x\in K:U(x)\ge a+\min(\eta,c^2/4)\}.
\end{equation}
Indeed a characteristic starting below that threshold reaches
it in time at most $1/2$, and none crosses it downward.
Every limit of $g_{n+1}^{-1}g_n$ lies in $H$, since consecutive
laws have vanishing bounded Lipschitz distance. Compactness of
$G$, $H$-invariance of $K'$, and $K'\Subset\operatorname{int}K$
give $g_nK'\subset g_{n+1}K$ eventually.
Hence $\rho_n(g_n K)$ is eventually nondecreasing and strictly
positive by full support. On the other hand it tends to zero
by the closed-set bound for $(g_n^{-1})_\#\rho_n\rightharpoonup\sigma$.
This proves \eqref{ch4-bound}.

\subsubsection{Testing the biharmonic equation}
Assume $U=c$ on $\partial D$. We have
$\Delta^2 U=8\pi(\mu-\sigma)$ in distributions since
$\Delta^2|x|=-8\pi\delta_0$. We claim that
$w=(U-c)\mathbf 1_D$ belongs to $H^2(\R^3)$ and that
$D^2w=\mathbf 1_D D^2U$ almost everywhere. Indeed $w$ is $C^1$
with $\nabla w=\mathbf 1_D\nabla U$ since $U-c$ and its gradient
vanish on $\partial D$. On almost every line parallel to a
coordinate axis each component of $\nabla U$ is locally
absolutely continuous. On such a line, integrate by parts on
each interval of the open section of $D$. The endpoint terms
vanish and the integrals sum absolutely on compact sets.
Fubini proves the claim without any boundary regularity.
Testing against smooth mollifications of $w$, which converge
uniformly and in $H^2$ on a common compact set, yields
\begin{equation}\label{ch4-local}
 \frac1{8\pi}\int_D |\Delta U|^2\ud x
 =\int_D (U-c)\ud\mu .
\end{equation}
Here $D\cap S=\varnothing$. By \eqref{ch4-bound} the right-hand
side is nonpositive. Thus $\Delta U=0$ in $D$, and then
$\mu(D)=0$ by the distributional equation in $D$. The maximum
principle gives $U=c$ throughout $D$. This proves the theorem.

\begin{proof}[Proof of Corollary~\ref{ch4-cor:top}]
Let $D_0$ be a bounded component of $\R^3\setminus A$.
Its complement is connected. Indeed it is the union of the
connected closed set $A$ with the other components of its open
complement, each having closure meeting $A$. The boundary
of every such open component is contained in $A$.
The same assertions hold for each region considered below.

Suppose every component of $S$ meeting $D_0$ separates
$\R^3$. Each is contained in $D_0$ by connectedness, and
compact. If $D_0$ misses $S$, then $D_0$ is a component of
$\R^3\setminus S$ with boundary in $A$, contrary to the theorem.
Otherwise let $B$ be any component of $S$ contained in $D_0$.
All bounded components of $\R^3\setminus B$ have closures inside
$D_0$. Indeed $\R^3\setminus D_0$ is connected, unbounded,
and disjoint from $B$, and the boundaries in question lie in $B$.
At least one bounded component exists, as the complement of a
compact set has just one unbounded component.

Continue inductively. For $D_n$ let $a_n$ be the infimum
of the volumes of bounded components of $\R^3\setminus B$
over components $B$ of $S$ contained in $D_n$. This family
cannot be empty by the preceding argument. Choose $D_{n+1}$
in this family with $|D_{n+1}|<a_n+2^{-n}$.
Then $\overline D_{n+1}\subset D_n$ and $a_n$ is nondecreasing.
The volumes $|D_n|$ decrease to the same limit $a$ as $a_n$.

Choose a limit point $x$ of a sequence $x_n\in\partial D_n$.
It belongs to $S$ and to every $D_n$, since
$\overline D_{n+1}\subset D_n$. Its component $B$ in $S$
is contained in every $D_n$. Indeed each $D_n$ is a component
of the complement of a component of $S$ distinct from $B$.
By assumption $B$ separates. A bounded component $D'$ of its
complement is contained in every $D_n$, so
$a_n\le |D'|\le |D_n|$ for every $n$. Hence $|D'|=a$.
If $D'$ met $S$, a further such bounded component would have
closure in $D'$ and strictly smaller volume, while still being
admissible for every $a_n$. This is impossible. Thus $D'$ is a
bounded component of $\R^3\setminus S$ whose boundary lies in
$B$, contradicting the theorem. The assertion about closed
embedded surfaces follows by separation.
\end{proof}

\subsubsection{Complementary regions with several boundary values}
Here is an additional consequence of the same test.
Let $D$ be a bounded component of $\R^3\setminus S$
and assume $\R^3\setminus D$ has finitely many connected
components $H_0,\ldots,H_k$, with $H_0$ unbounded.
Suppose $U=c_j$ on $\partial H_j$ and put $M=\max_j c_j$.
We have
\begin{equation}\label{ch4-branch}
 \frac1{8\pi}\int_D |\Delta U|^2\ud x
  +\int_D (M-U)\ud\mu
  =\sum_{j=0}^k(M-c_j)(\sigma-\mu)(H_j).
\end{equation}
Indeed take $w=U-c_0$ in $D$ and $w=c_j-c_0$ in $H_j$.
The $H_j$ are closed and pairwise separated, and
$\partial H_j\subset\partial D\subset S$.
Thus the same linewise argument gives a compactly supported
$H^2$ test with $D^2w=\mathbf1_D D^2U$. Testing gives
\begin{equation}
 \frac1{8\pi}\int_D |\Delta U|^2\ud x
 =\int_D(U-c_0)\ud\mu
  +\sum_{j=0}^k(c_j-c_0)(\mu-\sigma)(H_j).
\end{equation}
Using $\sum_j(\sigma-\mu)(H_j)=\mu(D)$ gives \eqref{ch4-branch}.
If $\mu(D)>0$, the left side of \eqref{ch4-branch} is strictly
positive by \eqref{ch4-bound} and the distributional equation.
Consequently at least one component $H_j$ with $c_j<M$
has strictly more source than target mass.
This constraint allows components at different levels and
does not exclude general disconnected support.

\subsubsection{Unbounded components for a full limit}
\begin{theorem}\label[theorem]{ch4-thm:unbounded}
If $\rho_t\rightharpoonup\sigma$ on the full time axis,
the conclusions of Theorem~\ref{ch4-thm:main} hold for every
component $D$ of $\R^3\setminus S$, with suprema in place
of maxima in \eqref{ch4-bound}. In particular, suppose
$\supp\mu=\R^3$ and $S$ is compact. The boundary of the
unbounded component of $\R^3\setminus S$ must meet at least
two components of $S$ at different potential levels.
Consequently $S$ cannot consist of a connected closed embedded
surface and an arbitrary compact subset of its bounded side.
\end{theorem}

\begin{proof}
\Cref{dynamic} gives
$\rho_t\{|x|>R\}\le C/R^2$. Thus the first moments are uniformly
integrable and converge along the full limit.

Put $b=\int y\ud(\mu-\sigma)(y)$ and
$k=\int |y|\ud(\mu-\sigma)(y)$. Uniformly for unit vectors
$\theta$ one has
\begin{equation}
 U(r\theta)=k+\theta\cdot b+o(1),\qquad
 r\nabla U(r\theta)=(I-\theta\otimes\theta)b+o(1).
\end{equation}
The same expansions hold for $U_{\rho_t}$ with its own $b,k$,
uniformly in $t$. To verify this, on $|y|\le L$ the errors in
expanding $|r\theta-y|$ and $r e(r\theta-y)$ to first order
in $y$ are $O(L^2/r)$ if $r>2L$. On $|y|>L$ the errors are
bounded by $3|y|$ using $r|e(r\theta-y)-\theta|\le2|y|$.
Now use the uniform first-moment tails. In particular
\begin{equation}
 \sup_x(1+|x|)|v_{\rho_t}(x)-\nabla U(x)|\longrightarrow0 ,
\end{equation}
by the far-field estimate and local uniform convergence.

If $\sup_D U>\sup_{\partial D}U$, choose a regular value $a$
strictly in this interval and different from $k\pm|b|$.
On the entire level $U=a$ there holds
$\inf (1+|x|)|\nabla U(x)|>0$.
On bounded regions this follows by compactness. On a sequence
$r\theta$ in the level escaping to infinity,
$\theta\cdot b\to a-k$, so either the sequence is impossible
or the norm of $(I-\theta\otimes\theta)b$ stays away from zero.
Thus $\nabla U\cdot v_{\rho_t}>0$ everywhere on this level at
all sufficiently late times. The closed set
$\{x\in\overline D:U(x)\ge a\}$ is disjoint from $S$, has
nonempty interior and is forward invariant at late times.
It captures positive mass by full support, contrary to the
closed-set bound for the full limit.

If $U=c$ on $\partial D$, use $w=(U-c)\mathbf 1_D$ as
before. Now $w$ is bounded, $|\nabla w|\le C/(1+|x|)$, and
$\Delta U$ is globally in $L^2$. For the last assertion,
\begin{equation}
 \Delta U=2\int \big(|x-y|^{-1}-|x|^{-1}\big)\ud(\sigma-\mu)(y)
\end{equation}
and the kernel difference has $L^2(\R^3)$ norm $C|y|^{1/2}$
by scaling and rotation. For $|y|=1$ it is square integrable
at the two poles and $O(|x|^{-2})$ at infinity.
Use a smooth cutoff $\chi_R$ equal to one on $B_R$, zero
off $B_{2R}$ and with derivatives of order $j$ bounded by
$C_jR^{-j}$. The linewise argument gives
$\Delta w=\mathbf1_D\Delta U$ locally, whence
\begin{equation}
 \|\Delta(\chi_R w)-\Delta w\|_2
 \le \|(1-\chi_R)\Delta w\|_2+C R^{-1/2}\longrightarrow0.
\end{equation}
Testing with $\chi_R w$ by approximation, then passing to
the limit, gives \eqref{ch4-local}. Thus $\Delta U=0$ on $D$
and $\mu(D)=0$. Finally $w$ is bounded and harmonic on
all of $\R^3$, so it is constant and hence zero since
$S\ne\varnothing$.
\end{proof}

In particular, under the hypotheses of \Cref{ch4-thm:main}, if the target has full support, the boundary of any bounded complementary region must meet at least two components of $S$. One may ask whether this condition can be met by allowing surfaces with boundary to meet along their edges. We give restrictions on such junctions, including the case in which the density vanishes at a free edge, in Section~S1.1 of the supplement.

\subsection{Separation by the critical set in the plane}\label{sec:sep}
We next consider $d=2$ and $1<q<2$. In this case \Cref{thm:exp} gives a set of positive mass on which the divergence is strictly positive if the limiting measure differs from the target. The following theorem relates this local information to the topology of the zero set of the velocity. The distinction between this set and the support of the limiting measure is important. We do not assume full support of the initial datum in this section.

\subsubsection{The two sides of a critical arc}
Let $1<q<2$, $s=2-q$, and let $\rho_0,\mu\in\mathcal P_2(\R^2)\cap L^p$
be probability densities with $p>2/q$. Write
\begin{equation}
 F(x)=qx|x|^{-s},\qquad B(x)=DF(x)=q|x|^{-s}(\id-s\hat x\hat x^\top),
 \qquad v_t=F*(\rho_t-\mu),
\end{equation}
where $\hat x=x/|x|$ for $x\ne0$. We use the ordinary
characteristic flow $\partial_t\rho_t+\operatorname{div}(\rho_t v_t)=0$
from \cite[Theorem~1.2 and Proposition~3.8]{RSW}.
Put $N\nu(x)=\int |x-y|^{-s}\ud\nu(y)$.
\begin{theorem}\label[theorem]{ch5-th:top}
Suppose $\rho_t$ converges weakly to a probability $\sigma$ as
$t\to\infty$. Let $v=F*(\sigma-\mu)$, $Z=\{x:v(x)=0\}$ and
$S=\supp\sigma$. Then $S\subset Z$ and the following holds for
$\sigma$-almost every $x_0\in S$ where $N\sigma(x_0)>N\mu(x_0)$.
The matrix $Dv(x_0)$ has one positive and one zero eigenvalue.
In coordinates $(x,z)$ centered at $x_0$, with $z$ the positive
eigendirection, the points $(0,h)$ and $(0,-h)$ belong to different
connected components of $\R^2\setminus Z$ for all sufficiently small
$h>0$. Locally $Z$ is the graph of a $C^1$ function over an entire
open interval about $x=0$.
\end{theorem}
Here the separating set is the full zero set of the limiting velocity.
The support may be smaller.

\subsubsection{Control of the derivative}\label{sec:der}
By \Cref{dynamic}, $v_t\to v$ locally uniformly, $v=0$ on $S$, and $\int_0^\infty D(t)\ud t<\infty$, where $D(t)=\int |v_t|^2\ud\rho_t$. We will also need control of the derivatives near a point of positive divergence.

On bounded time intervals all the velocities are $C^1$ in space,
with bounded continuous derivative in space and time. This follows by
cutting $B$ off near zero, since the omitted portion is bounded by
$C\|\rho_t+\mu\|_p r^{2/p'-s}$ at cutoff radius $r$ and the density
norm is locally bounded in time. The flows $X_{t,u}$ from $t$ to $u$
are bi-Lipschitz $C^1$ diffeomorphisms on finite time intervals.
Write $L=\|B*\mu\|_\infty$.

We first give a general local estimate. Suppose on a space-time
cylinder $I\times U$, with $U$ a ball, all positions of a fixed
set of labels lie in $U$. Denote their distribution at time $t\in I$
by $m_t\le\rho_t$, and let $X$ be any one other characteristic
staying in the same ball. Suppose
\begin{equation}
 Dv_t(y)\ \ge\ -\eta\id + B*m_t(y)\quad (y\in U, t\in I)
\end{equation}
as quadratic forms. For $P(t)=Nm_t(X(t))$, we claim
\begin{equation}\label{ch5-ode}
 P'(t)\le s\eta P(t)-c_q P(t)^2,
 \qquad c_q=sq(q-1)2^{-s-1}.
\end{equation}
Along the segment joining $X$ to a position $Y$ in this family,
each other position $W$ with $|W-X|\ge |Y-X|$ is at distance
at most $2|W-X|$. The smallest eigenvalue of $B(w)$ is
$q(q-1)|w|^{-s}$. Integration of the derivative on the segment gives
\begin{equation}
 \frac{(v_t(X)-v_t(Y))\cdot(X-Y)}{|X-Y|^2}
 \ge -\eta+ q(q-1)2^{-s}
 \int_{|W-X|\ge|Y-X|}|W-X|^{-s}\ud m_t(W).
\end{equation}
Differentiate $|X-Y|^{-s}$ on labels and integrate in $Y$. The
ordered double integral accounts for at least half of $P^2$ by
symmetry. This gives \eqref{ch5-ode}. Differentiation under the integral
is justified on every finite interval by the bi-Lipschitz estimates
and the spatial Lipschitz bound on the velocity. In particular
\begin{equation}\label{ch5-bound}
 P(t)\le s\eta/c_q+1/(c_q(t-t_0))\qquad(t>t_0,\ [t_0,t]\subset I)
\end{equation}
by differentiating the reciprocal of the positive excess over $s\eta/c_q$.
The same proof with $U=\R^2$, $m_t=\rho_t$ and $\eta=L$ gives
$\sup_{t\ge1}\|N\rho_t\|_\infty<\infty$, since
the observation characteristic may end at any point.
Hence $N\sigma$ is bounded everywhere by lower semicontinuity.
In particular $\sigma$ is atomless.

The field $v$ is Lipschitz and differentiable at every point,
with derivative $H=B*(\sigma-\mu)$. Indeed the elementary estimate
\begin{equation}
 |F(x)-F(y)|\le C|x-y|\, |x|^{-s},\qquad x\ne0
\end{equation}
follows from the derivative bound when $|x-y|<|x|/2$, and from
the $(1-s)$-H\"older bound otherwise. Apply dominated convergence
at the observation point. The derivative at each support point has
a nonzero vector in its kernel by taking secants in the nonisolated
support. At a point $x_0$ with $N\sigma>N\mu$ the trace
$q^2(N\sigma-N\mu)$ is strictly positive, so $H(x_0)$ has the
claimed eigenvalues.

At any such point,
\begin{equation}\label{ch5-joint}
 \lim_{t\to\infty,\ y\to x_0} Dv_t(y)=H(x_0),
 \qquad \lim_{y\to x_0} H(y)=H(x_0).
\end{equation}
For $\eta>0$ approximate $B$ from below in matrix order by
a smooth cutoff vanishing on a ball about zero. Its convolution
at $x_0$ with $\sigma$ approximates $B*\sigma(x_0)$ by boundedness
of $N\sigma(x_0)$. Since $H(x_0)\ge0$, choose a ball $U$ about
$x_0$ of diameter less than that cutoff radius and $T$ so large that
the truncated source derivative minus $B*\mu$ is at least
$-\eta\id$ throughout $U$ for $t\ge T$. Uniformity follows by
weak convergence and a finite net. The hypothesis of \eqref{ch5-ode}
then holds for every such family remaining in $U$.
Fix $A>0$ large. All characteristics ending in a sufficiently
small ball $B_{2r}(x_0)$ at sufficiently late $t$ remain in $U$
for $[t-A,t]$. This follows by backward Gronwall comparison with
the constant solution $x_0$ for $v$, using local uniform convergence
and $\operatorname{Lip}(v)<\infty$. Take the family of all these
endpoints. By \eqref{ch5-bound}, at $y\in B_r(x_0)$,
\begin{equation}
 \int_{|w-y|<r}|w-y|^{-s}\ud\rho_t(w)
         \le s\eta/c_q+1/(c_q A).
\end{equation}
This estimate passes to $\sigma$ by lower semicontinuity for
each $y$. Take $\eta$ small and $A$ large, and then use a fixed
continuous cutoff at this $r$ to obtain \eqref{ch5-joint}.

\subsubsection{Transport of two transverse graphs}\label{sec:graphs}
Translate and rotate as in the theorem. Denote the positive eigenvalue
by $\lambda$ and write $v_t=(a_t,b_t)$. In a small rectangle
$[-b,b]\times[-h,h]$ and on the full late time interval, \eqref{ch5-joint}
ensures
\begin{equation}\label{ch5-matrix}
 |\partial_x a_t|+|\partial_z a_t|+|\partial_x b_t|
         +|\partial_z b_t-\lambda|<\lambda/20.
\end{equation}
Use the same bounds for the limit. We may take $b=h$, with
$\operatorname{sgn}(z)b_t(x,z)\ge\lambda h/4$ when $|z|\ge h/2$,
since $v_t(0,0)\to0$. Thus the zeros of $v$ in the rectangle
belong to the graph $z=g(x)$ of the unique root of its vertical
component, with $g(0)=0$ and Lipschitz constant below $1/10$ by the
mean value theorem. In particular the support lies on this graph.

We may suppose that the projected support has points of positive
mass in every one-sided interval about the origin, meaning that the
projection of the restricted measure charges each such interval.
This excludes only a $\sigma$-null set. Indeed cover the expanding
part of $S$ by countably many interiors of such rectangles, using
one chart in each. Within each chart the measure on the horizontal
coordinate is atomless, hence the endpoints of the countably many
complementary intervals and its isolated points have zero mass.
The condition is preserved when passing to the chart at the point
itself, since in the first chart the two kernel directions are
within angle $\arctan(1/10)$ of horizontal up to sign, by
\eqref{ch5-matrix} and the secant argument.

Suppose the two sides communicate in $\R^2\setminus Z$. Choose
a simple polygonal arc there joining the upper and lower portions
of the vertical segment at zero. There is then a simple closed
polygonal curve $C$ consisting of a straight vertical segment through
zero and a closing arc disjoint from $Z$. Indeed the open connected
component is polygonally connected. Perturb the joining path slightly
to make intersections with the vertical segment finite, delete
loops and retain a subarc between consecutive intersections of
opposite sign. Close by the interval on the original segment.
By shrinking the rectangle, preserve \eqref{ch5-matrix} and the outward
bounds, and arrange that $C$ meets the entire rectangle only in its
central vertical segment. Write $O$ for the bounded component of the
complement of $C$. Reflect horizontally if needed so $O$ is on the
left in the rectangle.

At a sufficiently late time $T$, start with the vertical graph
$x=p$, $-h\le z\le h$, for $p$ close to zero.
Transport it by the characteristics, discarding points when they
exit through $z=\pm h$. While $|x|<b/2$ holds, the surviving graph
$x=f_t(z)$ spans the height and has $|\partial_z f_t|\le1/4$.
Indeed, a transported tangent $(u,w)$ starting from $(0,1)$ satisfies
\begin{equation}
 \binom{u'}{w'}=\begin{pmatrix}\partial_x a_t&\partial_z a_t\\
 \partial_x b_t&\partial_z b_t\end{pmatrix}\binom uw .
\end{equation}
As long as $w>0$, its ratio $k=u/w$ obeys
\begin{equation}
 k'=\partial_z a_t+(\partial_x a_t-\partial_z b_t)k
                  -\partial_x b_t k^2 .
\end{equation}
When $|k|\le1/4$, \eqref{ch5-matrix} implies
\begin{align}
 |k'+\lambda k|&\le|\partial_z a_t|+\tfrac14(|\partial_x a_t|+|\partial_z b_t-\lambda|)
 +\tfrac1{16}|\partial_x b_t|<\lambda/20,\\
 w'/w&=\partial_z b_t+k\partial_x b_t\ge\lambda-\lambda/20>\lambda/2.
\end{align}
Thus $k'<0$ at $1/4$ and $k'>0$ at $-1/4$. In particular $w$ stays positive and the slope remains in $[-1/4,1/4]$. The inverse function theorem now gives the graph assertion. To spell out continuation,
for a small time step the transported endpoints are beyond the
two faces by strict outward speed, and the vertical coordinate
is strictly increasing in the old height by the variational
equation. Restrict to the subinterval between the two new face
intersections. This procedure extends to any fixed finite time
while the horizontal margin holds. On a finite interval a common
small step can be used by the uniform velocity and derivative
bounds, the positive outward margin and continuity in a slightly
larger rectangle. Equivalently extend the variational estimate
slightly beyond the faces using those same strict margins.
In particular the graphs satisfy
\begin{equation}\label{ch5-material}
 \partial_t f_t(z)=a_t(f_t(z),z)-b_t(f_t(z),z)\partial_z f_t(z)
\end{equation}
and are Lipschitz in space and time with a bound independent of $T$.

\subsubsection{Control of the graph position}\label{sec:position}
For a graph $f$ with the indicated bounds and $|f(0)|\le b/5$,
write $O_f$ for the set obtained from $O$ by replacing its portion
in the rectangle by $x<f(z)$, with any convention on the two
faces. We claim that for all times of transport in these bounds,
there is an absolute constant $C_0$ depending on the chosen
geometry and the limiting field such that
\begin{equation}\label{ch5-mass}
 |\rho_t(O_{f_t})-\rho_T(O_p)|
 \le C_0\int_T^tD(u)\ud u+o_{T\to\infty}(1)
\end{equation}
uniformly, where $O_p$ uses the constant graph $p$.

Here are details of the cutoff. The boundary of $O$ outside
$\{|x|<b,\ |z|<h/2\}$ is compact and disjoint from $Z$. Also
$[-b,b]\times\{h/2\le |z|\le h\}$ is disjoint from $Z$.
Choose a compact neighborhood $K$ of these two sets disjoint from
$Z$, so $\inf_K|v_t|\ge c>0$ at late times. For small $\varepsilon$
let $w_\varepsilon$ be the indicator of $O$ convolved with a
smooth nonnegative radial unit-mass mollifier of radius
$\varepsilon<b/10$. In the central portion $|x|<3b/4$,
$|z|<3h/4$ this is a function $P_\varepsilon(x)$, equal to one for
$x<-\varepsilon$ and zero for $x>\varepsilon$.
Take a fixed sufficiently small $\varepsilon_0>0$.
Make $w$ equal to $w_{\varepsilon_0}$ outside the rectangle
and replace its values in the rectangle near $|z|\le h/2$
by the sharp indicator $\mathbf 1_{x<0}$. More explicitly choose
a smooth cutoff $\eta(z)$ equal to one for $|z|\le h/2$
and zero for $|z|\ge 2h/3$. Use
\begin{equation}
 w_{f_t}(x,z)=w_{\varepsilon_0}(x,z)
        +\eta(z)\big(\mathbf 1_{x<f_t(z)}-P_{\varepsilon_0}(x)\big)
\end{equation}
inside the rectangle and $w_{\varepsilon_0}$ elsewhere.
The added term vanishes in a neighborhood of the vertical sides
because $|f_t|\le b/5+h/4<b/2$. Off $K$ this function coincides
with the indicator of $O_{f_t}$ up to null boundaries.
The material derivative of the moving indicator in this formula
is zero in the interior of the rectangle by \eqref{ch5-material}.
To justify integration with only the density and flow regularity,
replace this indicator by $P_\varepsilon(x-f_t(z))$.
Its material derivative is bounded on each finite time interval
by a constant independent of $\varepsilon$ times
$\mathbf 1_{|x-f_t(z)|\le\varepsilon}$. Indeed the derivative
of the argument is zero at $x=f_t(z)$ and bounded elsewhere by
$C|x-f_t(z)|$ by the spatial Lipschitz estimate.
Integration on labels and passage to the limit by dominated
convergence eliminates that term, since the laws are densities
at each time. The remaining differentiated terms are bounded by
$C|v_t|\mathbf1_K$, using cancellation of the two fixed smooth
gradients in the central part. Their integral against $\rho_t$
is at most $(C/c)D(t)$. The error of replacing the indicators at
the two endpoints is bounded by $2\sup_{u\ge T}\rho_u(K)$,
which tends to zero by weak convergence and $K\cap S=\varnothing$.
This proves \eqref{ch5-mass}.

Weak convergence gives
\begin{equation}\label{ch5-uniform}
 \sup_f|\rho_t(O_f)-\sigma(O_f)|\longrightarrow0
\end{equation}
over graphs with $|f(0)|\le b/5$ and Lipschitz constant at most
$1/4$. Indeed every sequence of these has a uniformly convergent
subsequence with the same bounds. The boundary of the limiting
set is $\sigma$-null. Away from the moving graph the only relevant
boundary consists of portions of $C$ off $Z$ and portions of the
two horizontal faces. Along the moving graph there is at most one
intersection with the support by the two Lipschitz constants, and
$\sigma$ has no atoms. Neighborhoods of this compact null boundary
therefore give \eqref{ch5-uniform} by the closed-set bound under weak
convergence.

On the support in the rectangle the defining inequality for $O_f$ is $x<f(g(x))$. Since $\Lip(f)\le1/4$, $\Lip(g)\le1/10$, and $g(0)=0$, for $x>y$ we have
\begin{equation}
 (x-f(g(x)))-(y-f(g(y)))\ge\tfrac{39}{40}(x-y).
\end{equation}
The function changes sign in $(-b,b)$, so it has a unique root $r_f$ there and the inequality is equivalent to $x<r_f$. Moreover
\begin{equation}
 |r_f-f(0)|\le\tfrac14|g(r_f)|\le |r_f|/40 .
\end{equation}
If $|f_t(0)|=b/5$, then $|r_{f_t}|\ge 8b/41>b/6$, with the same sign as $f_t(0)$.

Let $\nu$ denote the horizontal projection of $\sigma$ restricted to the rectangle. By two-sided accumulation choose $-b/10<p_-<0<p_+<b/10$ such that
\begin{equation}
 m=\min\{\nu((-b/6,p_-)),\nu((p_-,p_+)),\nu((p_+,b/6))\}>0 .
\end{equation}
For either initial graph $p=p_\pm$, \eqref{ch5-mass} and \eqref{ch5-uniform} give, up to and including a putative first hitting time,
\begin{align}
 |\sigma(O_{f_t})-\sigma(O_p)|
 &\le 2\sup_{u\ge T}\sup_f|\rho_u(O_f)-\sigma(O_f)|
 +C_0\int_T^\infty D(u)\ud u+o_{T\to\infty}(1).
\end{align}
At a first hit the left side is at least $m$, while the right side tends to zero. Both graphs thus continue for all time, and they stay strictly ordered by injectivity. Denote the open region between them in the rectangle by $A_t$. Applying \eqref{ch5-mass} to the two graphs and subtracting, we obtain
\begin{equation}
 \rho_t(A_t)\ge \rho_T(O_{p_+})-\rho_T(O_{p_-})
 -2C_0\int_T^\infty D(u)\ud u-o_{T\to\infty}(1)\ge m/2
\end{equation}
for $T$ large, since the difference at time $T$ tends to $\nu((p_-,p_+))$.

Finally the portion of the rectangle between the graphs can
receive no material. A backward characteristic started there
cannot cross either graph by \eqref{ch5-material} and uniqueness.
It cannot exit through a horizontal face because the vertical
velocity points strictly outward there in forward time. The mass
at any late time $t$ between the graphs thus comes from labels
present in the rectangle over all of $[T,t]$.
Put $B_t=X_{T,t}^{-1}(A_t)$. Since \eqref{ch5-matrix} gives $\Div v_u\ge\lambda/2$ along these characteristics, we have
\begin{align}
 4bh\ge|A_t|&=\int_{B_t}\exp\left(\int_T^t\Div v_u(X_{T,u}(x))\ud u\right)\ud x
 \ge e^{\lambda(t-T)/2}|B_t|,\\
 m/2\le\rho_t(A_t)&=\rho_T(B_t)\le\|\rho_T\|_p(4bh)^{1-1/p}
 e^{-(1-1/p)\lambda(t-T)/2}\longrightarrow0 .
\end{align}
This contradiction proves separation.

If any vertical fiber in the interior of this rectangle had
no zero, the horizontal faces and that fiber would connect the
two sides in $\R^2\setminus Z$. Hence $Z$ fills the graph locally.
At every point of this graph the secant argument gives a zero
eigenvalue, with strictly positive trace by \eqref{ch5-matrix}.
The proof of \eqref{ch5-joint} requires only that $v$ vanish at
the point and that $H$ be nonnegative there. It thus gives
continuity of $H$ on this graph. Differentiating the vertical
equation at each graph point, justified by differentiability of
$v$, Lipschitz continuity of $g$ and the strict vertical derivative,
gives $g'=-\partial_x v_2/\partial_z v_2$ there. This is continuous,
proving Theorem~\ref{ch5-th:top}.

\subsubsection{Separation by one connected component}
We supply the planar topological step used below.
\begin{lemma}\label[lemma]{ch6-top}
Let $Z\subset\R^2$ be closed. Suppose a line segment $N$
with endpoints $x_+,x_-$ meets $Z$ only at a single
interior point $x_0$. If $Z$ separates the endpoints, then
the component $Z_0$ of $Z$ containing $x_0$ separates them.
\end{lemma}
\begin{proof}
Suppose instead there is a compact path $K$ joining the
endpoints and avoiding $Z_0$. Choose a large closed square
$Q$ containing $K\cup N$ in its interior. The compact set
$Z\cap Q$ splits into two disjoint compact sets $A,B$ with
$x_0\in A$ and $K\cap A=\varnothing$. Indeed, take in
$Z\cap Q$ the points reachable from $x_0$ by finite chains
of steps shorter than $1/n$. These sets are relatively open
and closed, nested, and intersect in a connected set.
Otherwise a separation of the intersection into compact
pieces at positive distance would confine all sufficiently
late chain sets to two separated neighborhoods meeting both,
an impossibility. Thus the intersection lies in $Z_0$, so a
late chain set serves as $A$.

We give the elementary separation argument for the two compact
sets $A'=A\cup\partial Q$ and $B'=B\cup\partial Q$.
The first misses $K$ and the second misses $N$, and their
intersection is $\partial Q$. Choose a small neighborhood of
$\partial Q$ avoiding $K\cup N$ in which a point can be joined
to a fixed point of $\partial Q$ by a path in the neighborhood.
For sufficiently small $\eta>0$, the $\eta$-neighborhoods of
$A'$ and $B'$ still miss $K$ and $N$ respectively, and their
intersection lies in the chosen boundary neighborhood by
compactness.

Use a square grid with mesh much smaller than $\eta$, shifted
so neither endpoint lies on a grid line, and so the two
closed grid squares containing the endpoints miss $A'\cup B'$.
Take the squares reachable from the positive endpoint square
by edge adjacency among closed squares missing $A'\cup B'$.
There are only finitely many because of $\partial Q$.
The negative endpoint square is absent by separation.
Write $\mathcal Q$ for this finite family of squares, take each boundary counterclockwise, and cancel the common edges in $\Gamma=\sum_{Q'\in\mathcal Q}\partial Q'$. Since neither endpoint lies on the grid, the winding numbers satisfy
\begin{equation}
 \operatorname{ind}_{\Gamma}(x_\pm)
 =\sum_{Q'\in\mathcal Q}\mathbf1_{\operatorname{int}Q'}(x_\pm)
 =\begin{cases}1&\text{at }x_+,\\0&\text{at }x_-.\end{cases}
\end{equation}
Each remaining edge is
adjacent to a square meeting $A'\cup B'$, hence lies in one
of the two $\eta$-neighborhoods. Color it accordingly.
Decompose the directed edges into closed walks, possible since
incoming and outgoing degrees agree. At each change of color,
the vertex belongs to both neighborhoods. Insert a path to
the fixed boundary point and its reverse there. The resulting
cycle is a sum of closed walks $\Gamma_j$ each of which follows a single color and possibly the inserted boundary paths. Each walk therefore misses either $K$ or $N$. Its winding number is constant along that path. Since the inserted paths cancel in opposite pairs, it follows that
\begin{equation}
 1=\operatorname{ind}_{\Gamma}(x_+)-\operatorname{ind}_{\Gamma}(x_-)
 =\sum_j\big(\operatorname{ind}_{\Gamma_j}(x_+)-\operatorname{ind}_{\Gamma_j}(x_-)\big)=0,
\end{equation}
a contradiction.
\end{proof}

The separating set in \Cref{ch5-th:top} is $Z$. To replace $Z$ by $S$ one needs to control transport along parts of the critical set which carry no limiting mass. In Section~S1.2 of the supplement we study this question under an additional bound on the distance traveled by the solution. We also consider the case of an $\omega$-limit set contained in the orbit of a single measure under a group of isometries.

\subsection{The number of components of a planar limit}\label{sec:planar}
At a point as in \Cref{ch5-th:top}, the potential increases in both directions along the expanding eigenvector. Just above the value at the point, the two sides therefore belong to different components of the superlevel set. In order to deduce that either set contains a point of the support, we would like to trap a positive amount of mass there. For a bounded component of a superlevel set with regular boundary this follows as in \Cref{onelevel}. We first examine what can happen at infinity.

\subsubsection{The values of the potential on large circles}\label{sec:circles}
We recall the notation of \cite[Section~6.4]{RSW}. For $d=2$, $1<q<2$, $s=2-q$, $A=q-1$, put
\begin{align}
 U(x)&=\int (|x-y|^q-|y|^q)\ud(\sigma-\mu)(y),\\
 Z&=\{\nabla U=0\},\qquad S=\supp\sigma,\qquad
 \beta=\sup\{b\ge0:\textstyle\int |x|^b\ud\sigma(x)<\infty\}.
\end{align}
We first consider an arbitrary critical probability $\sigma$ with finite first moment, so that $S\subset Z$. We use the compensated potentials
\begin{equation}
 U^0_\lambda(x)=\int\big(|x-y|^q-|x|^q-|y|^q+F(x)\cdot y\big)\ud\lambda(y)
 \quad(\lambda=\sigma,\mu).
\end{equation}
If $Z$ is unbounded, the barycenters coincide by \cite[(6.28)]{RSW}, and $U=U^0_\sigma-U^0_\mu$. We recall also the conclusion of \cite[Theorem~6.6]{RSW} in the case that $\sup_S U<\infty$ and $\int|x|^q\ud\sigma=\infty$. Then $\beta=(1+q)/2$, and for suitable $R_i\to\infty$, $h_i>0$ with $R_i^{q-\beta}h_i\to\infty$, one has
\begin{equation}
 \frac{R_i^\beta}{h_i}(x\mapsto x/R_i)_\#\sigma
 \longrightarrow c_*r^{-1-\beta}\ud r\,\delta_e(\ud\omega)
\end{equation}
vaguely off the origin, for some unit vector $e$ and $c_*>0$. The functions $U(R_i\,\cdot)/(R_i^{q-\beta}h_i)$ converge locally in $C^1$ off the origin to a function vanishing on the positive ray through $e$ and strictly negative elsewhere.
\begin{theorem}\label[theorem]{new-circle}
Let $d=2$ and let $\sigma$ be critical.
If $C$ is an unbounded connected component of $Z$, then $U$ is
constant on $C$, say equal to $c$, and
\begin{equation}\label{circles}
 \liminf_{r\to\infty}\max_{|x|=r} U(x)=c .
\end{equation}
Thus all unbounded critical components have the same value, and
every connected component of $\{U>b\}$ is bounded for every $b>c$.
\end{theorem}
The normalization of $U$ recalled above by itself would give only an error
$o(R_i^{q-\beta}h_i)$ in \eqref{circles}. To recover the unscaled assertion
we use the sign of the source in a hyperbolic equation for $U$.

For arbitrary finite first moments, $U\in C^1\cap W^{2,1}_{\rm loc}$,
since the second derivatives of the kernel are bounded by
$C|x-y|^{-s}$, integrable on bounded sets uniformly in $y$.
The planar Morse--Sard theorem of Bourgain, Korobkov and Kristensen
\cite[Theorem~4.1]{BKK}, applied after a cutoff on each disk, gives
$|U(Z)|=0$. In particular $U$ is constant on each connected subset
of $Z$.

Suppose $C$ is as in Theorem~\ref{new-circle}. It meets every sufficiently
large circle by connectedness. If $\int |x|^q\ud\sigma<\infty$,
\cite[(6.28)]{RSW} gives equal barycenters, and
\begin{equation}
 U(x)\to -\int |y|^q\ud(\sigma-\mu)(y).
\end{equation}
In fact $|x-y|^q-|x|^q+F(x)\cdot y$ tends to zero for fixed $y$
and is dominated by $C_q|y|^q$. This proves \eqref{circles} in this case.

\paragraph{The case of bounded occupied values from above}\label{new-simple}
Suppose for the moment that $\sup_S U<\infty$. In the infinite moment case rotate the ray of \cite[Theorem~6.6]{RSW} to angle zero.
In logarithmic polar coordinates $(t,\varphi)$ put $t_i=\log R_i$.
Take
\begin{equation}
 L=\sqrt A/q,\qquad T=2L/\sqrt A .
\end{equation}
Throughout $|t-t_i|\le T$ all points with $U\ge c$ have
$|\varphi|<L/4$ for $i$ large, taking angles in $[-\pi,\pi]$.
This follows from uniform convergence to a strictly negative profile
off that angular interval and $R_i^a h_i\to\infty$.

We give the separation argument explicitly, allowing $C$ to have
no parametrization. Work in the open rectangle
\begin{equation}
 B_i=(t_i-T,t_i+T)\times(-2L,2L).
\end{equation}
No component of $B_i\setminus C$ meets both strips $\varphi>L/2$
and $\varphi<-L/2$. Otherwise a path in it, extended vertically
within the strips, joins the two horizontal edges while missing $C$.
Its compact image, mapped to the plane, stays a positive distance
from the closed set $C$. For arbitrarily small $\eta>0$, the open
$\eta$-neighborhood of $C$ in the plane is connected and thus
path connected. Take a path in this neighborhood from a point
of $C$ below the inner radius to a point above the outer radius,
and keep the part between its last inner hit before its first outer
hit and that outer hit. By compactness of the closed annulus and
closedness of $C$, for small $\eta$ this part stays in
$|\varphi|<L/2$. We obtain disjoint crossings of a closed rectangle
in opposite directions. This is impossible. For example, the
difference of the two paths as a function on the product of their
parameter intervals has opposite strict signs in its first component
on the two vertical edges, and opposite strict signs in its second
component on the two horizontal edges. The normalized difference on
the boundary has winding number of absolute value one by linear
homotopy to the corresponding signed coordinate map, and hence
cannot extend to the square.

Fix $\varphi_*$ with $U(t_i,\varphi_*)>c$ and let $D$ be its component
in $B_i\setminus C$. Select the sign in $\varphi=\varphi_*\pm\tau$
so that at $\tau=L$ the angle lies in the strip missed by $D$.
Use $W=\mathbf1_D(U-c)$ in $B_i$. This function is $C^1$ and belongs
to $W^{2,1}_{\rm loc}$, with derivatives through order two given by
restriction to $D$ and zero extension. Indeed $U-c$ and all its first
derivatives vanish on $\partial D\cap B_i\subset C$. On almost every
coordinate line integrate the absolutely continuous first derivatives
on the component intervals in $D$. All interior endpoint terms vanish
and the sum of the absolute integrals is finite. This proves the
derivative assertion by Fubini.

The calculation in \cite[(6.42)]{RSW} gives, for $x=e^t\omega(\varphi)$,
\begin{align}
 W_{tt}-qW_t-AW_{\varphi\varphi}
 &=\mathbf1_D(P_\sigma-P_\mu),\\
 P_\lambda(t,\varphi)&=qs(1+A)e^{2t}
 \int |\omega'\cdot y|^2 |x-y|^{-s-2}\ud\lambda(y).
\end{align}
In particular $P_\sigma\ge0$ and
\begin{equation}\label{new-small}
 \int_{B_i} P_\mu\ud t\ud\varphi\le C_{q,T}R_i^{-s}\int |y|^2\ud\mu(y).
\end{equation}
For $|y|<R_i e^{-T}/2$ use $|\omega'\cdot y|\le|y|$ and
$|x-y|\gtrsim R_i$. On the remaining set use
$|\omega'\cdot y|\le |x-y|$, $e^{2t}\ud t\ud\varphi=\ud x$,
$\int_{|x|<R_i e^T}|x-y|^{-s}\ud x\le C_T R_i^{2-s}$ and the
second moment tail estimate.

We integrate the following equation over a characteristic triangle. Set
$z=\sqrt A(t-t_i)$, $u=e^{-qt/2}W$, $m=q/(2\sqrt A)$, so that
\begin{equation}
 u_{\tau\tau}-u_{zz}+m^2u
 =-A^{-1} e^{-qt/2}\mathbf1_D(P_\sigma-P_\mu).
\end{equation}
On $0\le\tau\le L$, $|z|\le\tau$ use
\begin{equation}
 K(\tau,z)=\sum_{n\ge0}\frac{(-m^2(\tau^2-z^2)/4)^n}{(n!)^2}.
\end{equation}
It solves the homogeneous equation, equals one on the sloping edges
and lies in $[0,1]$ by the alternating series estimate. The base
has a neighborhood on which $u=0$. Integrating
\begin{equation}
 \partial_\tau(Ku_\tau-uK_\tau)-\partial_z(Ku_z-uK_z)
\end{equation}
gives $2u(0,0)$ since each sloping edge contributes
$-\int_0^L\frac{d}{d\tau}u(\tau,\pm\tau)\ud\tau$.
Mollification on a neighborhood of the closed triangle justifies
the computation in the stated regularity. By \eqref{new-small},
\begin{equation}
 2e^{-qt_i/2}(U(t_i,\varphi_*)-c)
 \le C_q e^{-qt_i/2}R_i^{-s}\int |y|^2\ud\mu(y).
\end{equation}
Taking the maximum proves \eqref{circles}. The last conclusion of
Theorem~\ref{new-circle} follows by taking radial images of connected sets.

\paragraph{Removing the bound on occupied values}
We now give an argument for \eqref{circles} requiring no bound on
$U|_S$. It also proves the assertion for an unbounded closed connected
subset $C$ of $Z$ even when $S$ itself has no unbounded component.
The finite moment case is unchanged. Suppose therefore that the
$q$th moment is infinite, and suppose towards a contradiction that
for all sufficiently large $r$,
\begin{equation}\label{escape}
 \max_{|x|=r}U(x)\ge c+\eta
\end{equation}
for some $\eta>0$. We shall use both choices of the time variable
for the hyperbolic equation in \Cref{sec:circles}.

\paragraph*{Choice of scales}
Set $M(r)=\int\min(|y|^q,r^q)\ud\sigma(y)$, which tends to infinity.
Fix $\gamma=A+s/4<\min(1,q/2)$. Since $M(r)\le r^A\int|y|\ud\sigma$,
we can choose $R_i\to\infty$ so that
\begin{equation}\label{records}
 M(R_i r)\le r^\gamma M(R_i)\qquad(r\ge1).
\end{equation}
Take a maximizer of $M(r)r^{-\gamma}$ on each $[i,\infty)$.
Put $M_i=M(R_i)$, $V_i(x)=(U(R_i x)-c)/M_i$, and write
$\lambda_i,\tau_i$ for the images of $\sigma,\mu$ under division
by $R_i$, multiplied by $R_i^q/M_i$.
After passage to a subsequence, the measures
$\min(|y|^q,1)\ud\lambda_i$ converge weakly to
$h\delta_0+\min(|y|^q,1)\ud\lambda$, with $\lambda$ on the punctured
plane. Indeed their masses are one, and
$\lambda_i\{|y|>r\}\le r^{\gamma-q}$ for $r\ge1$.
Since $q-\gamma>A$, also $|y|^A$ is uniformly integrable at infinity
for these measures.

With a smooth radial cutoff $g$ vanishing on the unit ball and equal
to one outside the ball of radius two, put
\begin{equation}
 B(x,y)=|x-y|^q-|x|^q-|y|^q+(1-g(y))F(x)\cdot y.
\end{equation}
Then, locally in $C^1$ off the origin,
\begin{equation}\label{blow}
 V_i\longrightarrow V=-h+F(x)\cdot b+\int B(x,y)\ud\lambda(y)
\end{equation}
for some vector $b$. In fact $B(x,y)=-|y|^q+O(|y|^2)$ near zero,
with the error estimate also for its first two $x$ derivatives.
At infinity the function and its first derivatives are $O(1+|y|^A)$
on compact sets of observation points. The integral of $B$ against
$\lambda_i$ thus converges as claimed by the weighted convergence.
The target contribution $U^0_\mu(R_i x)/M_i$ tends to zero locally
in $C^1$ by \cite[(6.29)]{RSW}. It remains to bound the coefficients
$\int g(y)y\ud\lambda_i(y)$ of $F(x)$, which follows by evaluating
the gradient at a unit point of $R_i^{-1}C$ and using invertibility
of $DF$ there. This proves \eqref{blow} after extraction.

Every radius $r>0$ contains a point with $V=0$ and $\nabla V=0$,
by taking limits on circles. The measure $\lambda$ is nonzero,
since otherwise $h=1$ and the gradient condition forces $b=0$.
Write $M_*(r)=h+\int\min(r^q,|y|^q)\ud\lambda(y)$.
Then $M_*(1)=1$ and $M_*(r)\le r^\gamma$ for $r\ge1$.
We derive two estimates for the angular dependence of the potential.
For $r>0$ write
\begin{align}
 J(r,\omega,y)&=r^q+|y|^q-qr\max(r,|y|)^{-s}\omega\cdot y-|r\omega-y|^q,\\
 B_r&=b+\int\left((1-(r/|y|)^s)_+-g(y)\right)y\ud\lambda(y).
\end{align}
The second integral is absolutely convergent at infinity by the
$A$th moment there and is zero near the origin. The map $r\mapsto B_r$
is continuous. Direct expansion gives
\begin{equation}\label{band}
 V(r\omega)=q r^A\omega\cdot B_r-h-\int J(r,\omega,y)\ud\lambda(y),
 \qquad J\ge (s/2)\min(r^q,|y|^q).
\end{equation}
For the inequality use the upper tangent of $z^{q/2}$ at
$z=\max(r,|y|)^2$. Also $J$ and its angular derivative are bounded
by $C\min(r^q,|y|^q)$ by Taylor expansion when the radii differ by
a factor greater than two and homogeneity otherwise. At a critical
zero we conclude
\begin{equation}
 (s/2)M_*(r)\le q r^A |B_r|\le C_q M_*(r).
\end{equation}
In particular all zeros lie in an open semicircle about $B_r$,
with a uniform angular margin. There is a point with
$V\le-sM_*(r)/2$ on every circle. Moreover
\begin{equation}\label{growthV}
 |V(x)|+|x|\,|\nabla V(x)|\le C_q M_*(|x|).
\end{equation}
For the gradient estimate freeze $B_r$ at the observation radius in
\eqref{band} and differentiate the residual at that radius, keeping
the splitting of the integral fixed. For $|y|\le r$ the residual
under differentiation is $|x-y|^q-|x|^q-|y|^q+F(x)\cdot y$.
For $|y|>r$ it is $|x-y|^q-|x|^q-|y|^q+F(y)\cdot x$.
Multiplying the respective gradient bounds by $r$ gives
$C|y|^q$ and $Cr^q$, by Taylor expansion for separated radii and
homogeneity otherwise. This proves \eqref{growthV}.

\paragraph*{The connected zero set in the limit}
Fix a large $T>0$. There is a compact connected set $E$ of critical
zeros of $V$ in $1\le|x|\le e^T$ joining the two boundary circles.
Indeed, take the crossings of this annulus by paths arbitrarily
close to $R_i^{-1}C$ as in the rectangle argument above, prior to
choosing angular coordinates. Take the distances to $R_i^{-1}C$
to tend to zero and pass to a Hausdorff limit. Compactness here
follows for example by uniform compactness of the distance functions.
Connectedness persists, since a separation by two disjoint compact
neighborhoods would separate the approximating crossings.
Every point of $E$ is approached by actual points of $R_i^{-1}C$.
Lift $E$ to $(t,\varphi)$ coordinates by taking $t=\log|x|$ and
the angles within $\pi/2$ of a continuous argument of $B_{e^t}$,
possible by \eqref{band}. This lift is homeomorphic to $E$.
We use both descriptions below.

For each $x\in E$ the following pointwise facts hold:
\begin{equation}\label{pointwise}
 \int_{|x-y|<|x|/2}|x-y|^{-s}\ud\lambda(y)<\infty,\qquad
 D^2V(x)\ \text{exists},\qquad
 \Delta V(x)\ge0 .
\end{equation}
We prove them in detail since ordinary weak convergence does not
preserve the last inequality at an arbitrary sequence of points.
Locally near $x$ write $V$ as a smooth function plus the potential
of a finite restriction of $\lambda$ to a neighborhood of $x$.
The smoothness of the other terms follows by expanding at zero and
infinity in \eqref{blow}. There exist distinct points $x'\in E$
tending to $x$. Taking the scalar product of the gradient difference
with $x'-x$ gives, for the local measure,
\begin{equation}
 q A \int (|x-y|+|x'-x|)^{-s}\ud\lambda_{\rm loc}(y)\le C_x ,
\end{equation}
because $DF(z)\ge q A |z|^{-s}\id$ and the gradient difference of
the whole function vanishes. Integrating on a segment through the
singularity is valid since $s<1$. Fatou proves integrability, and
differentiability follows by dominated convergence using
$|F(z+v)-F(z)|\le C|z|^{-s}|v|$ for $z\ne0$.

To prove the trace inequality, work on a slightly enlarged compact
annulus around the given point. Write $V_i=P_i-Q_i$ where
$P_i$ includes the source, the compensating terms and the constant,
and $Q_i=U^0_\mu(R_i\,\cdot)/M_i$.
For $z\in R_i^{-1}C$ on this annulus, let $r=|z|$.
For every $z'$ of the same length,
\begin{equation}\label{angconc}
 P_i(z')-P_i(z)\le \nabla P_i(z)\cdot(z'-z)
               +\tfrac1{2q} |z'-z|^2\Delta P_i(z).
\end{equation}
If the trace is infinite we read the inequality as vacuous for
$z'\ne z$. For the term $|z-y|^q$ use the upper tangent of the
concave power at $|z-y|^2$, giving coefficient
$q|z-y|^{-s}/2$ in front of $|z'-z|^2$.
Here the trace of $|z-y|^q$ is $q^2|z-y|^{-s}$.
Consequently the precise coefficient for that term is $1/(2q)$,
and the same coefficient gives equality for the compensating terms
$-|z|^q$ and $F(z)\cdot y$ on equal radii.
Indeed $\Delta(F(z)\cdot y)=-s q |z|^{-2} F(z)\cdot y$ and
$z\cdot(z'-z)=-|z'-z|^2/2$.

There is a fixed $a_0>0$ depending on the enlarged annulus such that
\begin{equation}\label{angerror}
 |Q_i(z')-Q_i(z)-\nabla Q_i(z)\cdot(z'-z)|
 \le |z'-z|^2\left[o(1)+C\int_{|y|>a_0}|z-y|^{-s}\ud\tau_i(y)\right].
\end{equation}
For small $|y|\le a_0$ expand the compensated kernel in $y$ on an
annulus away from zero. The remainder after first-order expansion
in $z$ is $O(|y|^2|z'-z|^2)$, using the $C^2$ bound for nearby
points and the size and gradient bounds for separated points.
Here $\int |y|^2\ud\tau_i=R_i^{-s}\int|y|^2\ud\mu/M_i\to0$.
For larger $|y|$ the smooth compensating terms cost $C(1+|y|)$
in the bracket, negligible by the same bound. The power term
costs $C|z-y|^{-s}$ by the difference estimate for $F$.
This proves \eqref{angerror} with a uniform $o(1)$.

At $z$ we have $V_i=0$, $\nabla V_i=0$, and some $z'$ of the same
radius has $V_i(z')>0$ by \eqref{escape}. Thus
\begin{equation}\label{traceapprox}
 0\le \Delta P_i(z)+o(1)+C\int_{|y|>a_0}|z-y|^{-s}\ud\tau_i(y).
\end{equation}
In this formula $\Delta P_i$ means the integrated kernel trace.
To pass to the limit, suppose $\Delta V(x)<0$, and take $\delta>0$
with $\Delta V(x)<-4\delta$. For $l>0$ small with
$\lambda(\partial B(x,2l))=0$, remove the power terms for
$y\in B(x,2l)$ from $P_i$, leaving their compensations in place.
On $\overline B(x,l)$ the remaining traces converge uniformly for
fixed $l$ by \eqref{blow} and the same tail estimates, now for smooth
kernels away from coincidence. The limiting traces converge uniformly
there to $\Delta V(x)$ as $l\downarrow0$ in the sense that the
supremum of the difference on these shrinking balls tends to zero.
Indeed the excluded trace at $x$ tends to zero, and the retained
singular part is dominated by $C|x-y|^{-s}$ locally, since
$|z-y|\ge |x-y|/2$ for $|z-x|\le l$, $|y-x|\ge2l$.
The same truncation of the target in \eqref{traceapprox} has an
$o(1)$ far part for fixed $l$. Consequently for all small such $l$
and large $i$,
\begin{equation}
 \delta\le C\int_{B(x,2l)} |z-y|^{-s}\ud(\lambda_i+\tau_i)(y)
 \quad (z\in R_i^{-1}C\cap B(x,l)).
\end{equation}
The distances $|z-x|$ represented here include $[l/4,l/2]$ by
connectedness, unboundedness and approximation of $x$. Replace
$|z-y|$ on the right by $\big||z-x|-|y-x|\big|$ and integrate in
$|z-x|$ over this interval. The integral of this inverse power
is at most $C_s l^{1-s}$ uniformly in $y$. It follows that
\begin{equation}
 \delta\le C l^{-s}\lambda(B(x,2l))
 \le C'\int_{B(x,2l)} |x-y|^{-s}\ud\lambda(y)
\end{equation}
after sending $i\to\infty$. This contradicts the integrability in
\eqref{pointwise} as $l\to0$. The proof of \eqref{pointwise} is complete.

\paragraph*{The slope restriction}
Use logarithmic polar derivatives on the lift of $E$. At each of
its points the Hessian in these coordinates has a nonzero kernel
since the gradient vanishes on a set accumulating there. Its trace
is $e^{2t}\Delta V\ge0$, so it is positive semidefinite. Moreover
\begin{equation}\label{limitwave}
 V_{tt}-q V_t-A V_{\varphi\varphi}=P,\qquad
 P=qs(1+A)e^{2t}\int |\omega'\cdot y|^2|e^t\omega-y|^{-s-2}\ud\lambda(y).
\end{equation}
This holds pointwise on $E$ by \eqref{pointwise}, and weakly
throughout the punctured plane, where $V\in C^1\cap W^{2,1}_{\rm loc}$.
The latter follows by separating the smooth terms from the local
finite measure as above.

First suppose $P$ vanishes somewhere on $E$. Then $\lambda$ is
supported on the line through that point and the origin. The vector
$b$ is parallel to the line by the angular criticality equation there.
At fixed radius $V$ is a strictly concave function of the cosine of
the angle with this line, by strict concavity of the power and
$\lambda\ne0$. At a critical point off the line its angular second
derivative is strictly negative. This can also be seen by retaining
a compact annulus of positive $\lambda$-mass in the twice differentiated
integral in the cosine variable. Thus $E$ lies on a single ray.
Every radius of the slab then has $V=\nabla V=0$ on this ray,
so $V_{tt}=0$ there at interior radii and \eqref{limitwave} gives
$V_{\varphi\varphi}=0$. Equivalently the derivative with respect
to the cosine measured from the ray is zero at cosine one.
This last assertion follows also from the second-order expansion
at zero angle using $1-\cos\varphi\sim\varphi^2/2$.
Strict concavity gives $V<0$ off the ray at these radii.
On a smaller closed slab about $T/2$, all original points where
$U\ge c$ must therefore lie in an arbitrarily narrow angle for
large $i$. The triangle argument in \Cref{sec:circles}, centered
at $\log R_i+T/2$ with half-width $2L/\sqrt A$ and with $T$
large enough, contradicts \eqref{escape}. In that argument the
only use of the ray profile was the angular confinement on this slab.

It remains to treat $P>0$ on $E$. At each point of $E$ we have
$V_t=0$, $V_{tt}>A V_{\varphi\varphi}\ge0$. Hence the kernel line
of the rank-one Hessian has
\begin{equation}\label{slope}
 |\ud t|\le A^{-1/2}|\ud\varphi|.
\end{equation}
Indeed, writing $(u,v)$ for a nonzero vector in the kernel and using the vanishing determinant, we have
\begin{equation}
 V_{tt}u+V_{t\varphi}v=0,\qquad
 \frac{u^2}{v^2}=\frac{V_{t\varphi}^2}{V_{tt}^2}
 =\frac{V_{\varphi\varphi}}{V_{tt}}\le\frac1A .
\end{equation}
Here $v\ne0$ since $V_{tt}>0$. We next show that this bound also holds for limiting directions of chords whose two endpoints vary.

We justify passage from these directions to a graph joining the
boundary circles. Locally on $E$ the coordinate projection to
$\varphi$ is one-to-one with Lipschitz inverse. To see this, take
a small neighborhood of a point $x$ and decompose $V$ into a
smooth part and the positive potential of $\lambda$ in a small
ball about $x$. The latter contributes to the Hessian in polar
coordinates a positive semidefinite matrix plus terms bounded by
a constant times the integral of $|F(z-y)|$. By \eqref{pointwise}
the entire local Hessian contribution at $x$ can be made arbitrarily
small as the ball shrinks. One must also control mixed derivatives
at nearby points. Write $\Psi(t,\varphi)=e^t(\cos\varphi,\sin\varphi)$. For $z=\Psi(w)$ the contribution of a point $y$ to the Hessian in the new coordinates is
\begin{equation}
 D_w^2|\Psi(w)-y|^q
 =D\Psi(w)^\top DF(z-y)D\Psi(w)+\sum_{k=1}^2 F_k(z-y)D^2\Psi_k(w).
\end{equation}
The first matrix is positive semidefinite since $q>1$. Fix a ball $B_\delta(x)$ in physical coordinates about the point under consideration. For $|z-x|<\delta$, the integral of the second matrix on that ball has norm bounded by $C\delta^{q-1}\lambda(B_\delta(x))$.

Let $w_1,w_2$ be two nearby critical points in the lifted coordinates, $r=|w_2-w_1|>0$, $u=(w_2-w_1)/r$, and $w_\theta=w_1+\theta ru$. The projection of $\Psi(w_\theta)$ onto its initial unit tangent has derivative at least $cr$ on $[0,1]$ for small $r$. Changing variables in this projection, since $s<1$, gives
\begin{equation}
 \sup_y\int_0^1|\Psi(w_\theta)-y|^{-s}\ud\theta
 \le\frac C r\int_0^{Cr}t^{-s}\ud t\le C'r^{-s}.
\end{equation}
Thus Fubini's theorem and absolute continuity along the segment give
\begin{equation}
 0=\frac{\nabla_w V(w_2)-\nabla_w V(w_1)}r
 =\int_0^1D_w^2V(w_\theta)u\ud\theta .
\end{equation}
Let $V_\delta$ be the smooth part with this local potential removed. Taking the scalar product with $u$ and dropping the nonnegative contribution gives
\begin{equation}
 \int_0^1u^\top D_w^2V_\delta(w_\theta)u\ud\theta
 \le C\delta^{q-1}\lambda(B_\delta(x)).
\end{equation}
First let the endpoints approach the fixed point along a sequence with $u\to u_*$, then let $\delta\downarrow0$. By \eqref{pointwise}, the omitted Hessian at $x$ tends to zero. Hence $u_*^\top D_w^2 V u_*\le0$ at the fixed point. Positive semidefiniteness puts $u_*$ in the kernel, so every such direction satisfies
\eqref{slope}. In particular for each $\epsilon>0$ all short chords
near each point obey \eqref{slope} with $A^{-1/2}+\epsilon$.
This proves the local assertion.

Here are details to avoid assuming path connectedness of a general
continuum. A finite cover by these local graphs bounds the size of
every $l$-separated subset of $E$ by $C_E/l$ for $0<l<1$, by
projection in each graph. Take a maximal such set containing chosen
endpoints on the two edges. The graph joining centers within $3l$
is connected, since the $l$-balls cover the connected set $E$.
A simple polygonal chain between the chosen endpoints has length
at most $3C_E$ and stays within $3l$ of $E$. Parametrize at constant
speed and pass to a uniformly convergent subsequence. There is
therefore a rectifiable path in $E$, and the same compactness and
lower semicontinuity of length give a shortest one. Parametrized
by length it is injective by removing loops. Its angle is locally
strictly monotone by local injectivity, hence strictly monotone
on the path. Reflect the angle if needed. Starting at angle zero
after translation, we obtain
\begin{equation}
 t=f(\varphi),\quad 0\le\varphi\le B,\qquad
 f(0)=0,\quad f(B)=T,\quad
 |f(\varphi)-f(\psi)|\le A^{-1/2}|\varphi-\psi|.
\end{equation}
The sharp constant follows by subdivision and $\epsilon\downarrow0$.
We can take the portion from the last bottom hit to the first top
hit, so that $0<f<T$ in the interior. In particular $B\ge\sqrt A T$.

\paragraph*{Propagation from the outer circle}
Write $v=\sqrt A$. On the universal cover $0<t<T$ use $W=V$ where
$0<\varphi<B$ and $t<f(\varphi)$, and also where $\varphi\ge B$.
Set $W=0$ on the other side. This is well defined across the two
vertical end lines since $f(0)=0$ and $f(B)=T$. The function and
its gradient extend continuously to the horizontal edges.
The zero value and gradient on the graph give the same restriction
property for derivatives as in the earlier triangle argument. In particular
\begin{equation}
 W=0\quad\text{if }\varphi<vt,\qquad
 u(t,z)=e^{-qt/2} W(t,vz),\qquad
 u_{tt}-u_{zz}-(q/2)^2u\ge0
\end{equation}
in the weak sense, and by \eqref{growthV}
\begin{equation}\label{damped}
 |u|+|u_t|+|u_z|\le C_q e^{-s t/4}\qquad(0\le t\le T).
\end{equation}
All constants are independent of $T$ and the chosen graph.
Select $\varphi_0\in[\pi,3\pi]$ where $V(1,\varphi_0)\le-s/2$,
using the radius notation in \eqref{band}. For $T>3\pi/v$,
$z_0=\varphi_0/v$ satisfies $u(0,z_0)\le-s/2$.

On $|z-z_0|\le t\le T$ use
\begin{equation}
 K(t,z)=\sum_{j\ge0}
 \frac{((q/2)^2(t^2-(z-z_0)^2)/4)^j}{(j!)^2}.
\end{equation}
It is positive, solves $K_{tt}-K_{zz}-(q/2)^2K=0$, and equals
one on the sloping edges. Integration of the same divergence as
before, now keeping the base terms, gives
\begin{align}
 0\le{}&2u(0,z_0)-u(T,z_0+T)-u(T,z_0-T)\notag\\
 &+\int_{z_0-T}^{z_0+T}(K u_t-u K_t)(T,z)\ud z .
\end{align}
Only $T\le z\le T+z_0$ can contribute at the top, and on this
interval $T^2-(z-z_0)^2\le2Tz_0$ when $T>z_0$.
The series and its differentiated series give
$|K|+|K_t|\le C_q(1+T)e^{C_q\sqrt T}$ there, by
$\sum_{j\ge0}x^{2j}/(j!)^2\le e^{2x}$.
Thus all terminal contributions tend to zero by \eqref{damped}.
The inequality contradicts $2u(0,z_0)\le-s$ for arbitrarily large
$T$. This proves \eqref{circles} without a bound on occupied values.

\subsubsection{Application to the planar density flow}\label{new-flow}
Let $\rho_0,\mu\in\Pp_2(\R^2)\cap L^p$ be densities, $p>2/q$,
$\supp\rho_0=\R^2$. Consider the ordinary characteristic solution
of \cite[Theorem 1.2 and Proposition 3.8]{RSW},
\begin{equation}
 \partial_t\rho_t+\operatorname{div}(\rho_t v_t)=0,
 \qquad v_t=F*(\rho_t-\mu).
\end{equation}
Assume $\rho_t$ converges weakly to a probability $\sigma$ as
$t\to\infty$. Set $N\lambda(x)=\int|x-y|^{-s}\ud\lambda(y)$.

\paragraph{A bound along circles for disconnected supports}\label{chordsec}
The following result uses the dynamical separation property. It is
important here that the second angular derivative of the homogeneous
profile of \cite[Theorem~6.6]{RSW} vanishes on its ray. Uniform convergence
to that profile cannot give a definite second derivative there.

\begin{proposition}\label[proposition]{disconnect}
Suppose $S$ is unbounded, $\sup_S U<\infty$, and $\sigma$ is a full
weak limit as above. Then
\begin{equation}\label{disclaim}
 \liminf_{r\to\infty}\max_{|x|=r}U(x)
 \le \limsup_{\substack{x\in S\\|x|\to\infty}} U(x).
\end{equation}
\end{proposition}
\begin{proof}
Equal barycenters follow from \cite[(6.28)]{RSW}. If the $q$th moment is
finite, $U$ tends to a constant and we are done. In the other case
use $R_i,h_i$ from \cite[Theorem~6.6]{RSW}. Put
$D_i=R_i^{q-\beta}h_i\to\infty$ and write $\lambda_i,\tau_i$
for the images of $\sigma,\mu$ under division by $R_i$, multiplied
by $R_i^q/D_i$. In this proof write
\begin{equation}
 V_i(x)=U(R_i x)/D_i=P_i(x)-Q_i(x),\qquad
 P_i=U^0_\sigma(R_i\,\cdot)/D_i,\quad Q_i=U^0_\mu(R_i\,\cdot)/D_i .
\end{equation}
Rotate the ray to angle zero. On each fixed compact annulus the
$V_i$ converge in $C^1$ to the profile of \cite[Theorem~6.6]{RSW}.
In particular the limit is strictly negative off this ray.
We will use
\begin{equation}\label{scaledbounds}
 \sup_i\int_{|y|<1}|y|^q\ud\lambda_i(y)
 +\sup_i\int_{|y|\ge1}|y|\ud\lambda_i(y)<\infty,
 \qquad
 m_i:=\int |y|^2\ud\tau_i=O(R_i^{-s}/D_i).
\end{equation}
Indeed, \cite[(6.36)]{RSW} applied to the scales in the proof of \cite[Theorem~6.6]{RSW} gives
\begin{equation}
 \int_{e^j\le |y|<e^{j+1}} |y|^\beta\ud\lambda_i(y)
 \le C(1+|j|) e^{\delta_i|j|},\qquad \delta_i\to0 .
\end{equation}
The first two estimates follow by summing with weights
$e^{(q-\beta)j}$ on the negative and $e^{(1-\beta)j}$ on the
positive half-line, after dropping finitely many terms of the sequence.
The last one is a change of variables.

If \eqref{disclaim} fails there is $\eta>0$ such that on every
sufficiently large circle every occupied point has value at least
$\eta$ below the maximum on that circle. The same comparison holds
at every point of a critical component with that occupied value,
provided the occupied point and the observation circle are both
sufficiently far out. This follows by choosing two distinct real
numbers strictly between the two sides of \eqref{disclaim}.

\paragraph*{Choosing a point with small target contribution}
On $1/2\le |x|\le 3$ define
\begin{equation}
 T_i(x)=m_i+\int_{|y|>1/8}|x-y|^{-s}\ud\tau_i(y).
\end{equation}
We can choose $x_i\to e$ in $R_i^{-1}S$, where $e$ is the unit ray
direction, at which all almost-everywhere conclusions of the separation
theorem hold when the divergence is positive, and
\begin{equation}\label{good}
 \epsilon_i:=T_i(x_i)=o(1/D_i).
\end{equation}
Here and below we may pass to a subsequence. To justify the choice,
on the smaller annulus $3/4\le |x|\le 2$ restrict to points of
accumulation of $R_i^{-1}S$, a full measure set for $\lambda_i$
by atomlessness of the limit. Indeed, by the uniform bound on the inverse potential in \Cref{dynamic} and lower semicontinuity, $\sup_x N\sigma(x)<\infty$. Since $s>0$, this excludes atoms of $\sigma$ and hence of its rescaled restrictions.
At such a point the monotonicity argument of \eqref{pointwise}
gives
\begin{equation}\label{controlN}
 \int_{1/4\le |y|\le4}|x-y|^{-s}\ud\lambda_i(y)
 \le C(1+T_i(x)).
\end{equation}
Indeed remove these power terms from $P_i$. The remaining Hessian
is bounded uniformly nearby by \eqref{scaledbounds}, Taylor expansion
at zero and separation from the other sources. The difference
quotients of $\nabla Q_i$ from $x$ are at most $C T_i(x)$ by the
proof of \eqref{angerror}. At the target the integrals are finite
by H\"older's inequality. Use two critical points and send one to
$x$. This also justifies differentiation of the source gradient at $x$.

Here is a useful measure comparison. For finite positive measures
$\alpha,\zeta$ and any $L>0$,
\begin{equation}\label{ratioN}
 \alpha\{N\zeta>L N\alpha\}\le C_s\zeta(\R^2)/L.
\end{equation}
At each such point there is a radius $r$ with
$\alpha(B(x,5r))< 2\cdot5^s\zeta(B(x,r))/L$, by integrating in
$r$ with the weight $s r^{-1-s}$ and changing variables.
Take disjoint balls whose fivefold enlargements cover the centers
by the elementary covering lemma, first restricting the radii to a
bounded range and then exhausting. Summation proves \eqref{ratioN}.
Apply it with the two restrictions in \eqref{controlN} and $T_i$.
The mass of $\tau_i$ away from the ball of radius $1/8$ is at most
$64m_i$. On $T_i>D_i^{-1}R_i^{-s/2}$ we have
$N\zeta\ge c D_i^{-1}R_i^{-s/2}N\alpha$ by \eqref{controlN}
for large $i$. This bad set has $\lambda_i$-mass $O(R_i^{-s/2})$
on the smaller annulus. Every fixed neighborhood of $e$ has limiting
mass bounded below by \cite[(6.27)]{RSW}. This proves \eqref{good}
by a diagonal choice.

In particular \eqref{angconc}--\eqref{angerror} imply at $x_i$
\begin{equation}\label{pospoint}
 \Delta P_i(x_i)\ge c_q\eta/D_i-C\epsilon_i,
\end{equation}
since the squared distance to the maximizing point is bounded above.
The same inequality holds at points $z$ on its critical component
near $x_i$, with $T_i(z)$ in place of $\epsilon_i$. In these estimates
the smooth target error is $O(m_i)$ by \eqref{scaledbounds}.
As $|\Delta Q_i(x_i)|\le C\epsilon_i$, the limiting velocity has
positive divergence at the corresponding physical point.
Thus the local critical set is a $C^1$ arc there with tangent the
kernel of the Hessian and two globally separated sides.

\paragraph*{Two lines through the selected point}
Translate the coordinates by $(\log|x_i|,\arg x_i)$
so that the selected point has coordinates $(0,0)$. Write $v=\sqrt A$
and $a_\pm=(1,\pm v)$. We use subscripts on functions to denote
directional derivatives. Each line transverse to the arc in these
two directions returns to the same critical component on at least
one side at a distance tending to zero, in these coordinates.
Indeed let $C_i$ be the component through $x_i$. Its value is
$V_i(x_i)\to0$. In the fixed slab $|t|\le1/4$, all its points are
in an angular band $|\varphi|\le o(1)$ by strict negativity off
the ray. The two exterior angular regions in the cylinder, joined
through the opposite angle, are in one complementary component of
$C_i$. The small transverse segment has its two ends separated
by $C_i$ by Theorem~\ref{ch5-th:top} and Lemma~\ref{ch6-top}.
Here transversality gives the same two local sides as the normal
segment by the local graph property. Continuing the two line rays
up to their exit from the band proves the return assertion.

Take a first return on such a side for each transverse line,
counting a tangent line as length zero. Let $l>0$ be the larger
absolute time displacement of the returns, with $l\to0$.
By reflection of angle write the longer displacement as $h a_+$,
$|h|=l$. Use an average over $u$ between $0$ and $h$, denoted
by $\langle\cdot\rangle$. Put
\begin{equation}
 J=\langle P_{\lambda_i}(u a_+)\rangle,
\end{equation}
where $P_{\lambda_i}$ denotes the nonnegative right hand side
in \eqref{limitwave}, with the observation point in the translated
coordinates. In particular this symbol denotes the wave source,
whereas $P_i$ denotes the potential. All constants below are independent
of $i$. For a fixed large $K$, say $100$, one has
\begin{align}
 J&\ge c l^2,\qquad
 l^{-s}\lambda_i(B(x_i,Kl))\le C J,\label{chordnear}\\
 \int_{1/4\le |y|\le4,\ |y-x_i|>Kl}
 \frac{ |\omega_i'\cdot y|^2+l^2}{|x_i-y|^{s+2}}\ud\lambda_i(y)
 &\le C J,\qquad
 \langle P_{\tau_i}(u a_+)\rangle\le C\epsilon_i,
 \label{chordfar}
\end{align}
where $\omega_i=x_i/|x_i|$. Indeed on the indicated annulus
the average of $|\omega'(u)\cdot y|^2$, where the angle changes
by $v u$, is bounded below by
$c_q(|\omega_i'\cdot y|^2+l^2)$.
For example diagonalize the average of $\omega'\otimes\omega'$
in the frame at the midpoint. Its small eigenvalue is the average
of $\sin^2(v(u-h/2))$, comparable to $l^2$, and the other tends
to one. Compare the denominator with $(|y-x_i|+Cl)^{s+2}$.
The first bound uses positive mass in a fixed subannulus by
\cite[(6.27)]{RSW}. For the target use $|\omega'\cdot y|\le|x-y|$
and
\begin{equation}\label{line}
 \left\langle |x(u a_+)-y|^{-s}\right\rangle
 \le C_q (l+|x_i-y|)^{-s}.
\end{equation}
For nearby $y$ this follows by projection on the initial tangent
and $s<1$, and otherwise by distance comparison. For $|y|\le1/8$
use the factor $|y|^2$ in the wave source. These arguments justify
also the line integrations of second derivatives below, by Fubini
and absolute continuity of the gradients on the lines.

\paragraph*{A Taylor estimate along the longer line}
Remove from $P_i$ the power terms with $|y-x_i|\le Kl$, writing
\begin{equation}
 P_i=H+N_0,\qquad
 N_0(x)=\int_{|y-x_i|\le Kl}|x-y|^q\ud\lambda_i(y).
\end{equation}
Derivatives of $H$ in what follows use the translated coordinates.
On the coordinate disk of radius $3l$ we have
\begin{align}
 \sup |\nabla N_0|&\le C l J, &
 l^2\sup |D^4 H|&\le C J.\label{four}
\end{align}
The first is \eqref{chordnear}. For the second use the fourth
derivative bound $C|x_i-y|^{-s-2}$ on the remaining annular power
terms and \eqref{chordfar}. All other terms have bounded derivatives
at orders one through four by \eqref{scaledbounds}, expanding the
compensated terms for small $|y|$. Use $l^2\le C J$.
At the origin of these coordinates $|\nabla Q_i|\le C\epsilon_i$,
and the difference of its gradients from the origin at coordinate
displacement $w$ is bounded by $C|w|\epsilon_i$ throughout this disk.
This follows from the same estimates as \eqref{angerror}.

The endpoint gradients of $V_i$ are zero and the endpoint values
agree. Along $a=a_+$ the function
$H(ua)-H(0)-u H_a(0)$ thus has derivative $O(l(J+\epsilon_i))$
at $u=h$ and value $O(l^2(J+\epsilon_i))$ there. Its derivative
and value vanish at zero. Taylor expansion through order three
with \eqref{four} gives
\begin{equation}\label{cubic}
 |H_{aa}(0)|+l|H_{aaa}(0)|\le C(J+\epsilon_i).
\end{equation}
Indeed after division by $h$ and $h^2$ the two rows on
$(H_{aa},hH_{aaa})$ are $(1,1/2)$ and $(1/2,1/6)$, with nonzero
determinant. It follows throughout the line segment that
$|V_i(ua)-V_i(0)|\le C l^2(J+\epsilon_i)$.

Apply $\partial_t-v\partial_\varphi$ to
$e^{-qt/2}(V_i-V_i(0))$ and integrate its derivative along $a_+$.
The endpoint terms vanish. Factoring the wave operator gives
\begin{equation}
 0=\left\langle e^{-qu/2}
 \left(P_{\lambda_i}-P_{\tau_i}+\tfrac{q^2}{4}(V_i-V_i(0))\right)
 (u a_+)\right\rangle .
\end{equation}
Consequently $J\le C\epsilon_i+C l^2(J+\epsilon_i)$, whence
\begin{equation}\label{Jsmall}
 J\le C\epsilon_i .
\end{equation}

\paragraph*{Control in the transverse direction}
Here the third derivatives matter. Put $B=H_{\varphi\varphi}(0)$.
The wave equation for $H$ has source $P_{\lambda_i}$ with the
near measure removed, since all compensating terms solve the
homogeneous equation. Denote this source by $P^f$. At the origin
\begin{equation}\label{third}
 |P^f|+l|\nabla P^f|+
 l|H_{\varphi\varphi\varphi}+H_\varphi|\le C J.
\end{equation}
We supply details for the angular cancellation. In the annulus
put $d_y=|x_i-y|$, $w_y=|\omega_i'\cdot y|$.
The absolute values of the differentiated wave terms are bounded by
$C(w_y d_y^{-s-2}+w_y^2 d_y^{-s-3}+w_y^2 d_y^{-s-2})$.
Use $l\le d_y/K$ and $2l w_y\le l^2+w_y^2$.
For the angular expression the compensations cancel. Write
$D=|x-y|^2$ at fixed radius. Since $D'''=-D'$ in angle, the
uncanceled terms in $(D^{q/2})'''+(D^{q/2})'$ are bounded by
\begin{equation}
 C\left(w_y|x_i\cdot y| d_y^{-s-2}+w_y^3 d_y^{-s-4}\right).
\end{equation}
These are controlled after multiplication by $l$ since $w_y\le d_y$.
For $|y|<1/4$ both types of bounds after multiplication by $l$
are at most $C(w_y^2+l^2|y|^2)$ by the same product inequality.
Here the first term integrates to $O(J)$ by the angular average in
\eqref{chordnear}, using bounded distances, and the second by
\eqref{scaledbounds}. For $|y|>4$ distances are comparable to
$|y|$, and the analogous bounds are
$C(w_y^2+l^2|y|^2)|y|^{-s-2}$, also controlled by $J$.
This proves \eqref{third}.

Suppress the evaluation at zero. By criticality and \eqref{four},
$|\nabla H|\le C\epsilon_i$. Equations
\eqref{cubic}, \eqref{Jsmall}, \eqref{third} and the wave equation give
\begin{equation}
 H_{tt}=A B+O(\epsilon_i),\qquad
 H_{t\varphi}=-v B+O(\epsilon_i),\qquad
 l|D^3 H|\le C(\epsilon_i+l|B|).
\end{equation}
For the last bound first use \eqref{third} on $H_{\varphi\varphi\varphi}$.
The differentiated equations give
$H_{tt\varphi}=A H_{\varphi\varphi\varphi}+q H_{t\varphi}+P^f_\varphi$
and $H_{ttt}=A H_{t\varphi\varphi}+q H_{tt}+P^f_t$.
In $H_{aaa}$ substitution leaves the coefficient $4A$ of
$H_{t\varphi\varphi}$. Thus throughout the disk of radius $3l$,
\begin{equation}\label{matrix}
 D^2 H=B\begin{pmatrix} A&-v\\-v&1\end{pmatrix}
          +O(\epsilon_i+l|B|).
\end{equation}

We claim $B\le C\epsilon_i$. If $a_-$ is transverse, integrate
the second derivative along it up to its return, whose absolute
time displacement is at most $l$. The averaged second derivative
of $V_i$ is zero by criticality. The $H$ term is
$4AB+O(\epsilon_i+l|B|)$. The $Q_i$ term is $O(\epsilon_i)$
by its gradient difference from the origin. The $N_0$ term is
bounded below by $-ClJ$ because the Cartesian Hessian is nonnegative
and the first derivatives account for the coordinate change.
If $a_-$ is tangent, use the pointwise Hessian at the origin
annihilating the tangent instead, with the identical lower bound.
This proves the claim for small $l$.

Finally, on the portion of $C_i$ within Cartesian distance $l/2$
of $x_i$, \eqref{matrix} gives a Cartesian trace of $H$ bounded
above by $C\epsilon_i$. Indeed its polar trace is
$(1+A)B+O(\epsilon_i+l|B|)$, so the error is absorbed also when
$B$ is large negative. Apply \eqref{pospoint} at these points $z$,
using their common value. This yields
\begin{equation}
 c_q\eta/D_i\le C\epsilon_i+
 C\int_{|y-x_i|\le Kl}|z-y|^{-s}\ud\lambda_i(y)+C T_i(z).
\end{equation}
Distances $|z-x_i|$ fill $[l/4,l/2]$ by connectedness and the longer
return (the Cartesian length of its displacement is at least
$3l/4$ for large $i$). As in the proof of \eqref{pointwise}, replace
$|z-y|$ by $\big||z-x_i|-|y-x_i|\big|$ and average over this interval.
The source contribution is at most $C l^{-s}\lambda_i(B(x_i,Kl))$
with the closed ball understood, and the target contribution is
at most $C T_i(x_i)$ by the integrated inverse power bound.
This gives $\eta/D_i\le C\epsilon_i$ by \eqref{chordnear}
and \eqref{Jsmall}, contrary to \eqref{good}. The proof is complete.
\end{proof}

\paragraph{Occupied components}\label{conclude}
\begin{theorem}\label[theorem]{new-two}
If $\sigma\ne\mu$, then $S$ is disconnected. It has at least three connected components
under any one of the following assumptions.
\begin{enumerate}
\item $S$ is unbounded.
\item The barycenters of $\sigma$ and $\mu$ agree.
\item The first moments along the trajectory are uniformly integrable.
\end{enumerate}
More precisely, if one of these
assumptions holds, then at $\sigma$-almost every $x_0$ with
$N\sigma(x_0)>N\mu(x_0)$ there are two different components of
$\R^2\setminus C$ containing occupied points of value strictly greater
than $U(x_0)$, where $C$ is the component of $Z$ containing $x_0$.
Even without any of the three additional assumptions, at least one side
contains a compact connected component of $S$ consisting of local
maxima of $U$ of strictly higher value.
\end{theorem}

\begin{proof}
By \eqref{conditions}, $S\subset Z$ and $\sigma$ has finite extended energy. Thus \cite[Theorem~6.3]{RSW} gives a finite first moment. If $S$ is unbounded the barycenters agree by the same theorem. They also agree if the first moments of the trajectory are uniformly integrable, by \Cref{onelevel}. Hence it suffices to consider the case of equal barycenters for the assertion concerning three components.

By \Cref{thm:exp}, $\sigma\{N\sigma>N\mu\}>0$ if $\sigma\ne\mu$. By \Cref{ch5-th:top}, for almost every such $x_0$
a short segment in the expanding eigendirection meets $Z$ only at
$x_0$ and has endpoints $x_\pm$ in distinct complementary components
of $Z$. If $e$ is the expanding unit eigenvector with eigenvalue $\lambda>0$, then
\begin{equation}
 U(x_0\pm he)=U(x_0)+\tfrac12\lambda h^2+o(h^2)>U(x_0)
\end{equation}
for small $h>0$. Thus $U(x_\pm)>c=U(x_0)$. By Lemma~\ref{ch6-top},
$C$ itself separates these endpoints. Write $O_\pm$ for the distinct
components of $\R^2\setminus C$ containing them. Constancy on connected
sets of critical points shows $U=c$ on $C$.

For any regular value $b$ with $c<b<\min U(x_\pm)$, let $D_\pm$
be the components of $\{U>b\}$ containing the endpoints. Their
closures lie in $O_\pm$, respectively, since $\partial O_\pm\subset C$.
Let $D$ be either $D_+$ or $D_-$. If it is bounded, regularity of the level and compactness of $\partial D$ give $\delta=\min_{\partial D}|\nabla U|>0$. For $t\ge T$ sufficiently large,
\begin{equation}
 \inf_{\partial D}\nabla U\cdot v_t
 \ge\inf_{x\in\partial D}\left\{|\nabla U(x)|\big(|\nabla U(x)|-\|v_t-\nabla U\|_{L^\infty(\partial D)}\big)\right\}
 \ge\delta^2/2 .
\end{equation}
At a first exit, the derivative of $U$ along the characteristic would be nonpositive, a contradiction. Using the pushforward relation, full support at time $T$ and the closed-set inequality, we find
\begin{equation}
 0<\rho_T(D)\le\limsup_{t\to\infty}\rho_t(\overline D)\le\sigma(\overline D).
\end{equation}
In particular $\overline D$ meets $S$. This argument also applies to an unbounded $D$ whenever $\nabla U\cdot v_t>0$ on its entire boundary for all $t\ge T$ with one common $T$.

If $C$ is unbounded both components $D_\pm$ are bounded by
Theorem~\ref{new-circle}. Otherwise $C$ is compact and at least one
of $O_\pm$ is bounded. If the other side is unbounded and $S$ is unbounded, we may suppose
the unbounded side contains no occupied point above $c$. It contains
the exterior of a large disk, so $U$ is bounded above on $S$ and
$\limsup_{x\in S,\ |x|\to\infty}U(x)\le c$. Proposition~\ref{disconnect}
then makes every component of $\{U>b\}$ bounded, giving the desired
higher point on that side too.

If $S$ is bounded with matching barycenters, $U$ tends to a constant at
infinity. Choose $b$ different from that limit, so the level $U=b$
is compact. It follows that $\nabla U\cdot v_t>0$ on the level for all sufficiently large times. This proves the assertion for both sides in all three cases.

For a bounded $D_\pm$, maximize $U$ on its closure. The maximum
$M$ exceeds $b$. Use the same trapping argument on superlevel
components inside $D_\pm$ at regular values increasing to $M$.
Compactness gives a point of $S\cap D_\pm$ attaining $M$.
The connected component of $S$ through it has constant value $M$,
is contained in $D_\pm$ and is closed, hence compact. All its points
are local maxima. In all cases at least one of $D_\pm$ is bounded. The component just found is distinct from the component through $x_0$, since the potential is constant on each component of $S$. Under the additional hypotheses, the two strictly higher occupied points cannot belong to
the same connected component of $S$ since such a component would
avoid $C$ and join the two sides. Neither can belong to the
component of $x_0$. This proves the theorem.
\end{proof}

\subsubsection{Compact limits with different barycenters}\label{new-rate}
We give an additional dynamical restriction on the remaining case
of Theorem~\ref{new-two}. This argument is valid in any dimension $d\ge2$.
We use $1<q<2$, $A=q-1$, $s=2-q$ as before, with probability
densities in $\Pp_2\cap L^p$, $p>d/(d+q-2)$. Assume
$\rho_t\rightharpoonup\sigma$ along the full time axis, with
$\sigma$ compactly supported and
\begin{equation}
 b=\int y\ud(\mu-\sigma)(y)\ne0.
\end{equation}
For a large fixed $R$ write
\begin{equation}
 e_R(t)=\int_t^\infty\int_{|x|>R}|v_u|^2\ud\rho_u\ud u .
\end{equation}
This is bounded by the remaining drop of the energy by
\cite[Proposition 3.8]{RSW}.

\begin{theorem}\label[theorem]{escape-rate}
For every sufficiently large fixed $R$, there is $C<\infty$ such that
for all sufficiently large $t$
\begin{equation}\label{exterior}
 \sup_{u\ge t}\int_{|x|>2R}|x|^{q-1}\ud\rho_u(x)\le C e_R(t).
\end{equation}
If $\supp\rho_0=\R^d$, one necessarily has
\begin{equation}\label{necessary}
 \limsup_{t\to\infty} t^{s/(1+s)} e_R(t)=+\infty.
\end{equation}
Consequently, for a full-support source and a compact full limit,
$e_R(t)=O(t^{-s/(1+s)})$ for some fixed $R$ forces equality
of the barycenters. In particular in the plane the conclusion on
both sides in Theorem~\ref{new-two} also holds under this decay condition.
\end{theorem}

\begin{proof}
Use constants independent of $t$ throughout. Let $H(t)$ denote
the left side of \eqref{exterior}. It tends to zero by compact support
of the limit and the uniform moment bound of order $b'$ for
$A<b'<q/2$, provided $R$ is large. We may suppose $H(t)>0$.
Fix a small $\eta>0$ and set
\begin{equation}
 L=(\eta/H(t))^{1/s}.
\end{equation}
We first show that for $u\ge t$,
\begin{align}
 |v_u(x)|&\le C |x|^{-s}+C H(t) && (|x|\ge R),\label{upperv}\\
 v_u(x)\cdot b&\ge c |x|^{-s} &&(R\le |x|\le L).\label{lowerv}
\end{align}
In the source term put all mass outside $2R$ at the origin.
This costs at most $C_q H(t)$ in the force by the global H\"older
bound on $F$. The modified probabilities are supported in the
fixed closed ball of radius $2R$ and converge weakly to $\sigma$.
The corresponding fields converge to $\nabla U$ uniformly with
weight $|x|^s$ on $|x|\ge R$. Indeed on compact sets this follows
from uniform continuity, and at infinity it follows by the uniform
first-order expansion with common compact support and convergence
of the modified barycenters. Apply \cite[(6.28)]{RSW} to $\nabla U$.
By taking $R$ large, then $\eta$ small, then $t$ large, we obtain
\eqref{upperv}--\eqref{lowerv}. The constants in these inequalities
can be kept fixed when $\eta$ decreases.

\paragraph*{Crossings of the inner annuli}
Almost every trajectory issued at time $u$ reaches the ball of
radius $R$ at a later time. Indeed the mass that never reaches
it is at most the exterior mass at each future time, tending to zero.
For $2R\le r\le L$ any trajectory starting outside radius $r$
must cross $r/2\le |x|\le r$. On such a crossing its action is at
least $c r^{-s}$ times its length there, hence at least $c' r^A$.
Integration on labels gives
\begin{equation}\label{crossrate}
 r^A\rho_u\{|x|\ge r\}
 \le C\int_u^\infty\int_{r/2\le |x|\le r}|v_w|^2\ud\rho_w\ud w.
\end{equation}
Sum over $r=2R,4R,\ldots$ up to the last such radius at most $L$.
Since the shells have disjoint interiors, for every fixed $K\ge2$
\begin{equation}\label{inne}
 \int_{2R<|x|\le K L}|x|^A\ud\rho_u(x)\le C_K e_R(t).
\end{equation}
Here the last crossing pays for the entire last interval up to $KL$.

\paragraph*{A bound on the more distant annuli}
Define $r_j=2^j L$, $D_j=\{r_j\le|x|<2r_j\}$ for $j\ge0$, and set
\begin{equation}
 B=\sup_{j\ge0,\ u\ge t} r_j^{q/2}\rho_u(D_j).
\end{equation}
We prove by a localized dilation, following \Cref{tails},
\begin{equation}\label{BB}
 B\le C(\sqrt{e_R(t)}+L^{-s/2}).
\end{equation}
We give details in particular of the contribution of the moving
inner boundary. The quantity $B$ is finite by the uniform energy
bound. Indeed the energy of $\rho_u-\delta_0$ is bounded by the
triangle inequality in Fourier variables. Integrating the real
part $1-\Re\widehat\rho_u$ over $1/r_j\le|\xi|\le2/r_j$ and
dividing by the volume gives a lower bound $c_d\rho_u(D_j)$
by compactness and strict positivity of the average of
$1-\cos(y\cdot\xi)$ at the indicated scales. Cauchy--Schwarz
gives the upper bound $C r_j^{-q/2}$.

Suppose $B>C_0 L^{-s/2}$ for a sufficiently large fixed $C_0$.
Choose $j$ and $u\ge t$ with $r_j^{q/2}\rho_u(D_j)>3B/4$.
For any fixed $n$ we can ensure $j>n+3$ by increasing $C_0$,
since for $i\le n+3$
\begin{equation}
 r_i^{q/2}\rho_u(D_i)\le r_i^{s/2}H(t)
 \le 2^{(n+3)s/2}\eta L^{-s/2}.
\end{equation}
Take $0\le\psi\le1$ smooth, one on $1\le |x|\le2$ and supported
on $1/2<|x|<4$. Write
$Z(w)=r_j^{q/2}\int\psi(x/r_j)\ud\rho_w(x)$.
We claim at every $w\ge t$ with $Z(w)\ge B/2$ there is a fixed
radial cutoff $W$, supported on
$\mathcal A=\bigcup_{|i-j|\le n+2}D_i$, $0\le W\le1$, for which
\begin{equation}\label{dil}
 -\int W^2 x\cdot v_w(x)\ud\rho_w(x)\ge c B^2 .
\end{equation}

To see this put
$k_*(x,y)=|x|^q+|y|^q-|x-y|^q$ and
$H_*(x,y)=x\cdot(F(x)-F(x-y))$.
On $D_i\times D_l$ one has
\begin{equation}
 |H_*|+|k_*|\le C(r_i r_l)^{q/2}2^{-s|i-l|/2}.
\end{equation}
For $|i-l|\le1$ use homogeneity and continuity. For other pairs
use the mean value bound for the power, $|DF(x)|\le C|x|^{-s}$,
and $|F(x)-F(x-y)|\le C|y|^A$. Also
$H_*(x,y)+H_*(y,x)=q k_*(x,y)$.
Let $g(x)=2^{-\delta|\log_2(|x|/r_j)|}$ with small fixed
$\delta>0$, and put $\nu=\rho_w\restriction\{|x|\ge L\}$.
Abbreviate $m_i=r_i^{q/2}\nu(D_i)$, $g_i=2^{-\delta|i-j|}$.
Symmetrization and the preceding kernel bound give
\begin{align}
 \iint g(x)^2 H_*(x,y)\ud\nu(x)\ud\nu(y)
 &\ge \frac q2\iint k_*(x,y)\ud(g\nu)(x)\ud(g\nu)(y)
       -C\delta\sum_i g_i^2m_i^2\notag\\
 &\ge c\sum_i g_i^2m_i^2.
\end{align}
For the error use
$|g(x)-g(y)|\le C\delta(1+|i-l|)2^{\delta|i-l|}g(y)$
and sum the resulting geometric convolution. For the lower bound
on the energy of $g\nu$ use the Fourier annular argument just given
with $g\nu$ in place of $\rho_u$, subtracting its mass at zero,
and sum the disjoint frequency annuli. The Fourier identity follows
by integrating $1-\cos$ and using the two equal masses. The last
sum bounds $c B^2$ from below since $Z(w)\ge B/2$ involves only
three adjacent annuli.

Take $W=g$ on $|\log_2(|x|/r_j)|\le n$, zero elsewhere.
The error in the last quadratic estimate is at most
$C B^2\sum_{|i-j|\ge n-1}g_i^2$ by the unsymmetrized kernel bound
and $m_i\le B$. Fix $n$ large enough to absorb it.
For $x\in\mathcal A$ we must also include the inner source and
the target in $-x\cdot v_w$. Their absolute contribution to the
row is at most
\begin{equation}
 C|x|^A\left(\int_{|y|<L}|y|\ud\rho_w(y)+\int|y|\ud\mu(y)\right)
 \le C_R |x|^A,
\end{equation}
using the difference bound of \cite[(6.28)]{RSW} and
$\int_{2R<|y|<L}|y|\ud\rho_w\le L^s H(t)=\eta$.
Integration costs at most $C_{R,n} B r_j^{-s/2}$, absorbed by
choosing $C_0$ sufficiently large now that $n$ is fixed.
This proves \eqref{dil}.

Let $d(w)=\int_{\mathcal A}|v_w|^2\ud\rho_w$.
Since $\rho_w(\mathcal A)\le C_n B r_j^{-q/2}$, Cauchy--Schwarz
in \eqref{dil} and the continuity equation for $Z$ give
\begin{equation}
 d(w)\ge c B^3 r_j^{-2+q/2},\qquad
 |Z'(w)|\le C B^{1/2}r_j^{-1+q/4}d(w)^{1/2}.
\end{equation}
Thus $|Z'|\le C d/B$ until the first later time when $Z=B/2$.
This time exists by weak convergence to the compact limit.
The drop is at least $B/4$, so $B^2\le C e_R(t)$, proving \eqref{BB}.

For dyadic $K$ summation now gives
\begin{align}
 \int_{|x|>KL}|x|^A\ud\rho_u(x)
 &\le C(KL)^{-s/2}B\notag\\
 &\le C K^{-s/2}\left(\sqrt{e_R(t)H(t)/\eta}+H(t)/\eta\right).
\end{align}
Choose $K$ large with $\eta$ fixed and apply Young's inequality.
Taking the supremum in $u$ and using \eqref{inne} gives
\eqref{exterior}.

\paragraph*{The borderline decay rate}
Suppose now that $e_R(t)=O(t^{-\alpha})$, with $\alpha=s/(1+s)$.
By \eqref{exterior}, $H(t)=O(t^{-\alpha})$. We claim that
\begin{equation}\label{actionaux}
 \int_t^\infty\int_{|x|>2R}|x|^{-2s}\ud\rho_u(x)\ud u
 \le C t^{-\alpha}.
\end{equation}
Indeed for $2R<|x|\le c u^{1/(1+s)}$ the integrand is bounded by
$C|v_u|^2$ by \eqref{lowerv} applied with starting time $u$ and
$c$ small. Above this radius use
\begin{equation}
 \int_{|x|>c u^{1/(1+s)}}|x|^{-2s}\ud\rho_u
 \le C u^{-(2s+A)/(1+s)}H(u)\le C u^{-1-\alpha}.
\end{equation}

Take a second, arbitrarily large, fixed cutoff radius $K>2R$.
Use a smooth nondecreasing function $\chi(r)$ equal to zero for
$r\le K$, one for $r\ge2K$, and with $0\le\chi'\le C/K$.
Write $\nu_u=\chi\rho_u$ and set
\begin{align}
 P(x)&=F(x)\cdot b,\qquad
 W_u(x)=P(x)-\int k_*(x,y)\ud\nu_u(y),\\
 J(u)&=\int P\ud\nu_u-\tfrac12\iint k_*\ud\nu_u\ud\nu_u .
\end{align}
For all sufficiently large $u$, depending on $K$,
\begin{equation}\label{frozen}
 |v_u(x)-\nabla W_u(x)|\le\delta_K |x|^{-s}\quad(|x|\ge K),
 \qquad\delta_K\to0\quad(K\to\infty).
\end{equation}
Indeed remove $\nu_u$ from $\rho_u$ and put its mass at the origin.
The resulting probability is supported in the ball of radius $2K$
and converges weakly to $\sigma$. As in the proof of \eqref{upperv}
the corresponding velocity converges uniformly with the indicated
weight to $\nabla U$ on $|x|\ge K$. Its difference from $v_u$ is
$\int\nabla_x k_*(x,y)\ud\nu_u(y)$. Apply \cite[(6.28)]{RSW} to $\nabla U$.
On the transition annulus $K<r<2K$, increasing the starting time if
needed, we also have
\begin{equation}\label{trans}
 |W_u-P|\le\delta_K r^A,\qquad |v_u-\nabla P|\le 2\delta_K r^{-s},
 \qquad |v_u|\ge c r^{-s}.
\end{equation}
Here $|\nabla_x k_*(x,y)|\le C|y|^A$ and $k_*(0,y)=0$, so the
additional errors tend uniformly to zero on the fixed annulus.
The lower bound uses $b\ne0$ and $DF(x)\ge q A r^{-s}\id$.

We have $J(u)\to0$. For the linear term use $H(u)\to0$.
For the quadratic term, \Cref{thm:tail} gives
$\sum_{j\in\mathbb Z}2^{jq}\sup_{w\ge0}\rho_w\{2^j\le|x|<2^{j+1}\}^2
<\infty$. The corresponding sum for $\nu_u$ tends to zero by
dominated convergence. The kernel estimate used for \eqref{dil},
now summed on the fixed dyadic annuli by geometric convolution,
proves the assertion. The quadratic term before its minus sign is
nonnegative by the same Fourier identity as before.

Differentiation using the flow and symmetry gives
\begin{equation}
 J'(u)=\int\chi\nabla W_u\cdot v_u\ud\rho_u+
 \int \chi'(r) W_u (x/r)\cdot v_u\ud\rho_u .
\end{equation}
All derivatives under the integrals here and below are justified
on bounded time intervals by the characteristic formula, the finite
second moments and at most linear growth of the velocity. The first
term is bounded below by
$-\delta_K\int_{r>K} r^{-s}|v_u|\ud\rho_u$ by \eqref{frozen}.
On the transition annulus,
the product
$P(x)\,[(x/r)\cdot\nabla P(x)]$ equals $A P(x)^2/r\ge0$.
Replacing the two factors by those in the boundary term costs
at most $C\delta_K r^{-2s}$ after multiplication by $\chi'$,
by \eqref{trans}. Thus \eqref{actionaux} and Cauchy--Schwarz give
\begin{equation}\label{Jbound}
 J(t)=-\int_t^\infty J'(u)\ud u\le C\delta_K t^{-\alpha}.
\end{equation}
The constant is independent of $K$, though the starting time may
depend on it.

Take $G_K(r)=\int_0^r v\chi(v)\ud v$. By \eqref{frozen} and the
homogeneities $A$ and $q$, symmetrizing the quadratic term yields
\begin{align}
 \frac d{dt}\int G_K(|x|)\ud\rho_t
 &=\int x\cdot v_t\ud\nu_t\notag\\
 &\le A\int P\ud\nu_t-\frac q2\iint k_*\ud\nu_t\ud\nu_t+
       \delta_K H(t)\notag\\
 &\le A J(t)+\delta_K H(t)\le C\delta_K t^{-\alpha}.
\end{align}
Since $0\le r^2/2-G_K(r)\le 2K^2$, integration, then $t\to\infty$
and $K\to\infty$ give
\begin{equation}\label{smallsecond}
 \int |x|^2\ud\rho_t(x)=o(t^{1/(1+s)}).
\end{equation}
For any $c>0$ split the exterior first moment at $c t^{1/(1+s)}$.
We have for late $t$
\begin{equation}
 \int_{|x|>2R}|x|\ud\rho_t
 \le c^s t^\alpha H(t)+
      c^{-1}t^{-1/(1+s)}\int|x|^2\ud\rho_t .
\end{equation}
First take $t\to\infty$ and then $c\downarrow0$. This proves
uniform integrability at late times and hence on the full trajectory
by the locally bounded second moments.

\Cref{onelevel} now forces $b=0$,
contradicting the hypothesis. This proves \eqref{necessary}.
\end{proof}

\subsection{Exclusion of the examples with sharp first moment}\label{exclude}
We return to the construction in \cite[Section~6.3]{RSW}. Let $d\ge3$, $1<q<2$ and $s=2-q$. As in that construction, we suppress the positive factor $q$ and put $F(x)=x|x|^{-s}$. Let $e$ be the axial unit vector and let $\tau$ be uniform probability on the unit sphere in $e^\perp$. With $v$ a point of this sphere, set $a=\tfrac12\int |v-\omega|^q\ud\tau(\omega)$. The $k$th outer sphere is parametrized by
\begin{equation}
 R_k u_k(v)=R_k(\alpha_k e+\beta_k v),\qquad
 R_k=A^{k(k+1)/2},\qquad \alpha_k^2+\beta_k^2=1 .
\end{equation}
Its mass is $(1-\lambda_k)T_k/(\alpha_kR_k)$, where $T_k$ is the axial first moment of this and all subsequent spheres and $\lambda_k=T_{k+1}/T_k$. We use the estimates of \cite[Sections~6.3.2 and~6.3.3]{RSW}.

For all sufficiently large $A$, neither choice of target in \cite[Theorem~6.5]{RSW} admits the corresponding critical probability as a narrow limit of the density flow as $t\to\infty$ under \eqref{hyp:data}. No full-support assumption on the initial datum is required.

Write $m=d-2$ for the dimension of a transverse sphere, and
$\alpha,\beta,\lambda$ for the limiting algebraic parameters in \cite[Section~6.3.2]{RSW}.
Put $u=\alpha e+\beta v$, $u^\perp=-\beta e+\alpha v$, and
\begin{equation}
 b=\int |v-\omega|^{-s}\ud\tau(\omega).
\end{equation}
Then $b/a=(2m-s)/(2m-2s)$. Indeed for the random variable
$z=|v-\omega|^2/4$ the density is proportional to
$z^{m/2-1}(1-z)^{m/2-1}$ by the spherical area element. Taking
the quotient of the beta integrals for $a$ and $b$ gives the formula.

Consider $D[F*(\sigma-\mu)]$ at $R_k u_k(v)$, restricted to
the plane of $e,v$. After multiplication by $R_k^{1+s}/T_k$ it
converges, as $A\to\infty$ for fixed $k=1$, to
\begin{align}
 &-w(I-suu^\top)
 -s(eu^\top+ue^\top+\alpha I-(s+2)\alpha uu^\top)
 +w\beta^{-s}
 \begin{pmatrix} b&0\\0&b-sa/2\end{pmatrix}_{e,v},\notag\\
 &\hspace{30mm} w=(1-s\alpha^2)/\alpha .
\end{align}
For this derivative the observation point moves with the source
sphere held fixed. In detail the first term differentiates
$-w F(X)$ in the scaled variable $X=x/R_k$, and the second
differentiates $DF(X)e$. The third is the self term,
using $(v\cdot(v-\omega))^2/|v-\omega|^2=|v-\omega|^2/4$.
The inner and target remainders tend to zero by the $D_xP$ bound
and the target-tail estimate of \cite[Section~6.3.3]{RSW}. For $i>k$ the scaled
derivative of the last line of \cite[(6.25)]{RSW} is bounded by
$C(T_i/T_k)(R_k/R_i)$, since $R_i\ge2R_k$.
These errors vanish on summation. All differentiated kernels have
locally continuous integrals about the sphere since $m>s$ and
the sphere has ball mass $O(r^m)$.

Substitute $a\beta^{-s}=(1-s\alpha^2)^{-1}$ and change the basis.
The limiting matrix becomes
\begin{equation}
 \frac{s}{2\alpha}\left[
  \frac{I}{m-s}
  +\begin{pmatrix}2-\beta^2&\alpha\beta\\
                   \alpha\beta&-\alpha^2\end{pmatrix}
 \right]_{u,u^\perp}.
\end{equation}
It has strictly positive trace and no zero eigenvalue. For $m=1$
the second matrix plus $I$ is positive definite, with determinant
$2\beta^2$. For $m\ge2$ the determinant inside the brackets is
\begin{equation}
 (m-s)^{-2}+(m-s)^{-1}-2\alpha^2<0 .
\end{equation}
Indeed $\beta^2<(1-s)/2$. To see this, Jensen gives
$a<2^{-s/2}$, and at $z=\sqrt{(1-s)/2}$ we have
\begin{equation}
 a(1-s+sz^2)<2^{-s/2}(1-s)(1+s/2)\le z^s ,
\end{equation}
where $(1-s)^{1-s/2}(1+s/2)<1$ follows by taking logarithms.
Use uniqueness of the zero in \cite[Section~6.3.2]{RSW}. Finally
$(3-s)/(2-s)^2<1+s$ follows from
$1+s-3s^2+s^3=(1-s)(1+2s-s^2)>0$.
The tangential derivatives vanish by criticality. Thus for large
$A$ a fixed small tube about the first outer sphere has strictly
positive limiting divergence everywhere and a nonzero limiting
velocity on a closed annulus bordering the tube. For the latter
claim, expand the field along the normal segments, using uniform
continuity of its derivative and invertibility on the normal spaces.

Suppose now that $\rho_t\rightharpoonup\sigma$. The physical velocity
includes the positive factor $q$. The forces converge uniformly on
the closed annulus by the local uniform convergence established in \Cref{dynamic}. On the tube the actual divergence stays uniformly
positive at late times. Indeed truncate $|\cdot|^{-s}$ at a large
height in the positive source term, using uniform convergence of
the truncated potentials on compact sets and uniform smallness
of the limiting truncation error on the tube.
Choose two nested tubes within this region so that
$|v_t|\ge c>0$ throughout the closed annulus between them at
late times. The total mass of labels which enter the inner tube
after $T$ and subsequently exit the outer tube, counting also
labels in the inner tube at $T$, is at most
\begin{equation}
 (c\,l)^{-1}\int_T^\infty\int |v_t|^2\ud\rho_t\ud t ,
\end{equation}
where $l>0$ is the difference of the tube radii. Each such label
travels at least $l$ in the annulus and $|v_t|^2\ge c|v_t|$
there. Take $T$ so large this bound is less than half the mass
inside the inner tube at $T$, possible by weak convergence and
dissipation. A fixed positive mass then stays forever in a bounded
tube with uniformly positive divergence. Its characteristic
Jacobian grows at least exponentially, contradicting absolute
continuity at $T$ and finite tube volume. This rules out the full
limit. The argument does not exclude an isolated subsequential
visit.

\subsection{Further questions and directions}\label{scope}
The question of convergence to the target under \eqref{hyp:data} remains open for $3<d+q\le5-\delta$. We conclude by describing three questions suggested by the proofs.

\subsubsection{Concentration along the flow}
In the range $3<d+q\le4$, can one preclude the concentration quantified by \eqref{budget}? The examples in \eqref{eq:mean-sign} show the difficulty with an argument based only on the sign of the entropy production at a critical point. In Section~S2 of the supplement we give bounds on how rapidly a solution can concentrate near a circle in the plane and near a smooth surface in dimension three, respectively. It would be interesting to obtain estimates of this type without an a priori description of the geometry of the limiting measure.

\subsubsection{The set of limiting measures}
Do the solutions of \Cref{thm:main,fixed} converge to a single Lagrangian critical point? Even in these examples we do not know the answer. By \Cref{ch12-ex:continuum}, near a nonisolated $\omega$-limit point there is a connected set of critical points satisfying additional constraints on the masses separated by the zero set of the velocity. Can one use these constraints to deduce the conclusions of \Cref{sec:three,sec:planar} without assuming convergence along the full time axis?

For $1<q<2$, does every $\omega$-limit point have finite second moment? By \cite[Theorem~6.9]{RSW}, it suffices to prove that $\sum_{j\ge0}e^{(1+q)j}\sigma(\{e^j\le|x|<e^{j+1}\})^2<\infty$. The example of \cite[Theorem~6.5]{RSW} shows that one would have to use more than criticality and finiteness of the energy. The sharp range of powers in a related quadratic inequality for radial test fields is given in Section~S5.1 of the supplement.

\subsubsection{\texorpdfstring{Failure of convergence for $4<d+q\le5$}{Failure of convergence for 4<d+q≤5}}
Can one extend \Cref{prop:build} to the entire range $4<d+q\le5$? For the curve construction at a given $p=d-2+q\in(2,3)$, it suffices
to solve either of two planar problems. One may prescribe zero
quadratic term and a nonzero first moment, or quadratic matrix
$\operatorname{diag}(0,-1)$ and zero first moment
(see \Cref{di:section}). We do not know whether these equivalent conditions hold for every $2<p<3$. A negative answer would leave open the possibility of constructing counterexamples by other means.

\appendix
\section{Proof of the compactness estimate}\label[appendix]{tails}
We prove \Cref{thm:tail} by a localization of the dilation
test to dyadic annuli.
\subsection{The weighted dilation identity}
We use the centered kernel, with a factor of two relative to the normalization in \eqref{eq:energy},
$k(x,y)=|x|^q+|y|^q-|x-y|^q$ and put
$\lambda=\min(q/2,1-q/2)>0$.
For finite nonnegative measures $\nu$ with finite $q$th moment set
$u_i(\nu)=2^{iq/2}\nu(A_i)$. We first record
\begin{equation}\label{eq:kernel}
 c\sum_i u_i(\nu)^2\le
 \iint k(x,y)\ud\nu(x)\ud\nu(y)
 \le C\sum_i u_i(\nu)^2 .
\end{equation}
To prove \eqref{eq:kernel}, we observe that the middle expression in \eqref{eq:kernel} is twice the squared energy MMD of $\nu$ and $\nu(\R^d)\delta_0$. For the lower bound, we use the nonnegativity of $1-\cos(x\cdot\xi)$. Writing $A_i^*=\{2^{-i-1}\le|\xi|<2^{-i}\}$, we have
\begin{align}
 \int_{A_i^*}\frac{\nu(\R^d)-\Rea\widehat\nu(\xi)}{|\xi|^{d+q}}\ud\xi
 &\ge 2^{iq}\int_{A_i}\int_{1/2\le|\xi|<1}
 \frac{1-\cos(2^{-i}x\cdot\xi)}{|\xi|^{d+q}}\ud\xi\ud\nu(x)\notag\\
 &\ge c2^{iq}\nu(A_i).
\end{align}
Indeed, the inner integral is continuous and strictly positive as a function of $2^{-i}x$ on the closed annulus of radii $1$ and $2$. By Cauchy--Schwarz,
\begin{align}
 c\,2^{2iq}\nu(A_i)^2
 &\le\left(\int_{A_i^*}\frac{|\nu(\R^d)-\widehat\nu(\xi)|^2}{|\xi|^{d+q}}\ud\xi\right)
 \left(\int_{A_i^*}\frac{\ud\xi}{|\xi|^{d+q}}\right)\notag\\
 &= C2^{iq}\int_{A_i^*}\frac{|\nu(\R^d)-\widehat\nu(\xi)|^2}{|\xi|^{d+q}}\ud\xi .
\end{align}
Dividing by $2^{iq}$ and summing over the disjoint $A_i^*$ gives the lower bound by \eqref{eq:fourier}. For the upper bound we claim that for $x\in A_i$ and $y\in A_l$,
\begin{equation}\label{eq:cross}
 |k(x,y)|\le C 2^{(i+l)q/2}2^{-\lambda|i-l|}.
\end{equation}
For $|i-l|\le1$, this follows from the definition. If $i\ge l+2$, then $r=|x|\ge2|y|=2s$, so the mean value theorem gives
\begin{align}
 |k(x,y)|&\le s^q+Csr^{q-1}\notag\\
 &\le C(rs)^{q/2}\big((s/r)^{q/2}+(s/r)^{1-q/2}\big)
 \le C'2^{(i+l)q/2}2^{-\lambda(i-l)}.
\end{align}
Interchanging $x,y$ gives the other case. Since $k(x,0)=0$, summing over annuli yields
\begin{align}
 \iint|k(x,y)|\ud\nu(x)\ud\nu(y)
 &\le C\sum_{i,l}2^{-\lambda|i-l|}u_i(\nu)u_l(\nu)\notag\\
 &\le C\sum_{h\in\mathbb Z}2^{-\lambda|h|}\sum_i u_i(\nu)^2 .
\end{align}
This proves \eqref{eq:kernel}.

For $x,y\ne0$, $x\ne y$, write
\begin{equation}
 H(x,y)=x\cdot\nabla_x k(x,y)=x\cdot(F(x)-F(x-y)).
\end{equation}
Euler homogeneity gives $H(x,y)+H(y,x)=qk(x,y)$.
For $|i-l|\ge2$ the right side of \eqref{eq:cross} also bounds
$|H(x,y)|+|H(y,x)|$ up to a constant, by differentiating the power
away from zero and using $|DF(z)|\le C|z|^{q-2}$.
For $|i-l|\le1$ we have instead
\begin{equation}\label{eq:near}
 |H(x,y)|\le C2^{iq}
 \left(1+(|x-y|/2^i)^{q-1}\right).
\end{equation}
When $q\ge1$ this too is bounded by the right side of
\eqref{eq:cross} up to constants.

Define
\begin{equation}
 m_i(t)=u_i(\rho_t),\qquad M_i=\sup_{t\ge0}m_i(t).
\end{equation}
The sequence $M$ is bounded. Indeed, \eqref{eq:kernel} and the
triangle inequality against $\delta_0$, together with
\eqref{eq:dis}, give a common bound on $\sum_i m_i(t)^2$.
We also choose a fixed nonnegative $\ell^2$ sequence $B_i$ such that
\begin{equation}\label{eq:target}
 \sup_{x\in A_i}\int|H(x,y)|\ud\mu(y)\le 2^{iq/2}B_i.
\end{equation}
For $q\ge1$ take $B_i=C\sum_l 2^{-\lambda|i-l|}u_l(\mu)$.
Its squared norm is at most $C\int |x|^q\ud\mu$. For $0<q<1$
add to this sequence
\begin{equation}
 C 2^{(1-q/2)i}\|\mu\|_p^\theta
 \big(\mu(A_{i-1}\cup A_i\cup A_{i+1})\big)^{1-\theta},
 \qquad \theta=\frac{1-q}{d(1-1/p)}.
\end{equation}
Indeed, for the restriction $g$ of $\mu$ to these annuli, split
$|\cdot|^{q-1}*g$ at distance
$(\|g\|_1/\|\mu\|_p)^{1/(d(1-1/p))}$ when the mass is nonzero.
H\"older on the inside and the $L^1$ estimate on the outside give
$\||\cdot|^{q-1}*g\|_\infty\le
 C\|\mu\|_p^\theta\|g\|_1^{1-\theta}$.
Now use \eqref{eq:near}. The added sequence is square summable
since $\theta<(1-q)/(2-q)<1/2$ and $\mu$ has finite second moment.

We fix $j\in\mathbb Z$ and let
\begin{equation}
 w(x)=2^{-\delta|\log_2|x|-j|}\quad(x\ne0),\quad
 w(0)=0,\quad w_i=2^{-\delta|i-j|},
\end{equation}
where $0<\delta<\lambda/8$ will be chosen depending on $d,q$.
The estimates below are uniform in $j,t$. We suppress $t$ in
$\rho,v,m_i$. By symmetrization and equal mass,
\begin{align}
 -\int w^2 x\cdot v\ud\rho
 &= \tfrac q2\iint w(x)w(y)k(x,y)\ud\rho(x)\ud\rho(y)
   -\iint w(x)^2 H(x,y)\ud\rho(x)\ud\mu(y)\notag\\
 &\quad+\tfrac12\iint(w(x)-w(y))
   \big(w(x)H(x,y)-w(y)H(y,x)\big)\ud\rho(x)\ud\rho(y).
 \label{eq:split}
\end{align}
All integrals are absolutely convergent at each finite time by the
$L^p$ and moment bounds. For $|i-l|\le1$,
$|w(x)-w(y)|\le C\delta w_i |x-y|/2^i$, absorbing the singularity
in \eqref{eq:near}. For $|i-l|\ge2$ use
\begin{equation}
 |w(x)-w(y)|\le C\delta(1+|i-l|)(w_i+w_l),\qquad
 w_i/w_l\le2^{\delta|i-l|}.
\end{equation}
Thus, the last integral in \eqref{eq:split} is bounded in magnitude by
\begin{equation}
 C\delta\sum_{i,l}(1+|i-l|)2^{-(\lambda-\delta)|i-l|}
               (w_i m_i)(w_l m_l)
 \le C'\delta\sum_i w_i^2 m_i^2.
\end{equation}
Here $w$ lies between $2^{-\delta}w_i$ and $2^\delta w_i$ on $A_i$.
By \eqref{eq:kernel} the first term in \eqref{eq:split} dominates
$c\sum_i w_i^2 m_i^2$. We take $\delta$ small enough for absorption.
Using \eqref{eq:target} and Young's inequality for the remaining
term proves
\begin{equation}\label{eq:soft}
 -\int w^2x\cdot v\ud\rho
 \ge c\sum_i w_i^2 m_i^2-C\sum_i w_i^2 B_i^2.
\end{equation}

\subsection{Dissipation on an enlarged annulus}
We fix $\varepsilon=\delta/4$. We call an index $j$ maximal if $M_j>0$ and
\begin{equation}\label{eq:max}
 M_i\le 2^{\varepsilon|i-j|}M_j\qquad\text{for every }i .
\end{equation}
Every $i$ with $M_i>0$ has a maximal index $j$ such that
$M_i\le 2^{-\varepsilon|i-j|}M_j$. In fact, maximize
$2^{-\varepsilon|i-j|} M_j$ over $j$, using boundedness of $M$.
The triangle inequality gives \eqref{eq:max} for that maximizer.
Consequently
\begin{equation}\label{eq:maxsum}
 \sum_i M_i^2\le C\sum_{j\ \mathrm{maximal}} M_j^2.
\end{equation}

For a fixed maximal $j$, we write $B(j)^2=\sum_i w_i^2 B_i^2$ using
the weight centered at $j$. We may assume
$B(j)\le\gamma M_j$ for a small constant $\gamma>0$ to be chosen.
Indeed, the sum of $M_j^2$ over the other maximal indices is at most
$\gamma^{-2}\sum_j B(j)^2\le C_\gamma\sum_i B_i^2$.

We need a compactly supported version of \eqref{eq:soft}. Let
$\chi_L(u)$ equal one for $|u|\le L$, zero for $|u|\ge L+1$,
and be linear in between, for an integer $L\ge4$.
We set $W=w\,\chi_L(\log_2|x|-j)$. Then
\begin{equation}\label{eq:trunc}
 \left|\int (w^2-W^2)x\cdot v\ud\rho\right|
 \le C 2^{-c L} M_j^2
\end{equation}
for constants $C,c>0$ independent of $L,j,t$, assuming $\gamma\le1$.
To verify it put $a(x)=w^2-W^2$. The target term is at most
\begin{equation}
 C\sum_{|i-j|\ge L-1}w_i^2 m_i B_i
 \le C2^{-(\delta-\varepsilon)(L-1)} M_j B(j).
\end{equation}
For the source term symmetrize
$a(x)H(x,y)+a(y)H(y,x)$. On neighboring annuli use
$a(y)qk(x,y)+(a(x)-a(y))H(x,y)$ with
$|a(x)-a(y)|\le C w_i^2 |x-y|/2^i$. On separated annuli use
\eqref{eq:cross} for both derivatives. Thus, the absolute bound
after summation is
\begin{equation}
 C\!\sum_{\max(|i-j|,|l-j|)\ge L-1}
 2^{-(\lambda-\delta)|i-l|} (w_i m_i)(w_l m_l).
\end{equation}
This is $O(2^{-cL}M_j^2)$ by \eqref{eq:max}, since
$w_i m_i\le2^{-(\delta-\varepsilon)|i-j|}M_j$.
This proves \eqref{eq:trunc}.

We choose a smooth cutoff $0\le\psi\le1$ equal to one on $A_0$,
supported in $\{1/2<|x|<4\}$. We set
\begin{equation}
 Z(t)=2^{jq/2}\int \psi(2^{-j}x)\ud\rho_t(x),\qquad
 D_j(t)=\int_{\cup_{|i-j|\le L+2}A_i}|v_t|^2\ud\rho_t .
\end{equation}
Whenever $Z(t)\ge M_j/2$, we have
$\sum_i w_i^2m_i(t)^2\ge c_0 M_j^2$ by Cauchy--Schwarz on
the three annuli supporting the cutoff. First choose $\gamma$ small,
then $L$ large, so that \eqref{eq:soft} and \eqref{eq:trunc} imply
\begin{equation}
 -\int W^2 x\cdot v_t\ud\rho_t\ge c_1 M_j^2 .
\end{equation}
Cauchy--Schwarz on the enlarged annulus, whose mass is at most
$C_L 2^{-jq/2}M_j$ by \eqref{eq:max}, now gives
\begin{equation}\label{eq:cost}
 D_j(t)\ge c_2\,2^{-(2-q/2)j} M_j^3\qquad
 \text{when }Z(t)\ge M_j/2 .
\end{equation}
The continuity equation and the same mass estimate give for a.e. $t$
\begin{equation}\label{eq:rate}
 |Z'(t)|\le C\,2^{-(1-q/4)j}M_j^{1/2}D_j(t)^{1/2}.
\end{equation}

By definition of the supremum choose a time when $Z>3M_j/4$.
There is a later first time with $Z=M_j/2$ by continuity,
\eqref{eq:cost} and finite dissipation. Between these times
\eqref{eq:cost} gives
$D_j(t)^{1/2}\ge c_2^{1/2}2^{-(1-q/4)j}M_j^{3/2}$.
Thus, \eqref{eq:rate} implies $|Z'(t)|\le C M_j^{-1} D_j(t)$.
Integrating gives
\begin{equation}
 M_j^2\le C\int_0^\infty D_j(t)\ud t .
\end{equation}
Summing over the selected maximal indices costs at most $2L+5$
times the total dissipation, up to a fixed factor. The ignored
indices were bounded by the target term. Now \eqref{eq:maxsum}
and \eqref{eq:dis} prove \eqref{eq:tail}.

\subsection{Passage to the limit in the energy}
The mass outside radius $2^J$ is uniformly bounded by
$\sum_{i\ge J}2^{-iq/2}M_i$, which tends to zero. In particular
the measures are tight, and inserting the extra factor $2^{(i+1)b}$
gives uniform integrability for $0<b<q/2$.
For each $t$ send the mass at $|x|>2^J$ to the origin to obtain
a probability $\rho_t^J$. By the upper bound in \eqref{eq:kernel},
\begin{equation}
 \mmd_q^2(\rho_t,\rho_t^J)\le C\sum_{i\ge J}M_i^2 .
\end{equation}
Now suppose that $\rho_{t_i}\rightharpoonup\sigma$. We choose instead radii $R_J\in(2^J,2^{J+1})$ such that $\sigma(\partial B_{R_J})=0$. The estimate above continues to hold and, for fixed $J$, the truncated measures converge narrowly to the corresponding truncation $\sigma^J$ of $\sigma$. Since the supports of the truncated measures are contained in a common compact set, this convergence holds in $\mmd_q$. By lower semicontinuity in \eqref{eq:fourier}, the same tail estimate holds for $\sigma$ and $\sigma^J$. Hence
\begin{align}
 \limsup_{i\to\infty}\mmd_q(\rho_{t_i},\sigma)
 &\le\limsup_{i\to\infty}\left(\mmd_q(\rho_{t_i},\rho_{t_i}^J)
 +\mmd_q(\rho_{t_i}^J,\sigma^J)\right)+\mmd_q(\sigma^J,\sigma)\notag\\
 &\le C\left(\sum_{j\ge J}M_j^2\right)^{1/2}\xrightarrow[J\to\infty]{}0.
\end{align}
This completes the proof of \Cref{thm:tail}.

\section{Coercivity estimate for the inverse energy}\label[appendix]{sec:coercivityB}
We give a proof of the estimate used to obtain \eqref{eq:inverse}. We subtract the value of the potential at a given center and then average in the center. Here we compute the multiplier directly on $\R\times\Sph^{d-1}$. For the lower bound it will suffice to estimate a regularized derivative of the spherical mean.

\begin{lemma}\label[lemma]{lem:coercivityB}
Let $d\ge2$, $1<s<2$, $0<b<s$, and $B_s(x)=x|x|^{-s}$ for $x\ne0$.
For every probability density $\rho$ with bounded $|\cdot|^{-s}*\rho$,
\begin{align}
 J_b(\rho)&:=\frac12\iint\frac{x-y}{|x-y|^{b+2}}\cdot
 \big((B_s*\rho)(x)-(B_s*\rho)(y)\big)\ud\rho(x)\ud\rho(y)\notag\\
 &\ge c_{d,b,s}\left(\iint|x-y|^{-b}\ud\rho(x)\ud\rho(y)\right)^{1+s/b}
\end{align}
for a constant $c_{d,b,s}>0$.
\end{lemma}

\begin{proof}
First let $\rho\in C_c^\infty(\R^d)$. We set
\begin{equation}
 U=|\cdot|^{-b}*\rho,\qquad
 k=\tfrac12(s+b),\qquad \kappa=\tfrac12(s-b).
\end{equation}
We observe that $0<\kappa<1$, $k+\kappa=s$ and $k-\kappa=b$.
For each $z\in\supp\rho$, with surface measure $d\omega$ on
$\Sph^{d-1}$, introduce
\begin{equation}
 f_z(t,\omega)=e^{(d-k)t}\rho(z+e^t\omega),\qquad
 g_z(t,\omega)=e^{-\kappa t}\big(U(z+e^t\omega)-U(z)\big).
\end{equation}
Both functions and their first $t$ derivatives belong to $L^2(dt\ud \omega)$,
uniformly for such $z$. At $-\infty$ they are respectively
$O(e^{(d-k)t})$ and $O(e^{(1-\kappa)t})$ by smoothness. At $+\infty$
the first vanishes and the second is $O(e^{-\kappa t})$ by the decay
of $U$ and its gradient. Direct substitution of $x=z+e^t\omega$ gives
\begin{align}
 -\int\langle f_z,\partial_t g_z\rangle_{L^2}\ud\rho(z)
 &=-\iint |x-z|^{-s}
 \big((x-z)\cdot\grad U(x)-\kappa(U(x)-U(z))\big)\ud\rho(x)\ud\rho(z)
 \notag\\
 &=-\int (B_s*\rho)\cdot\grad U\ud\rho=b J_b(\rho).
 \label{eq:Bpair}
\end{align}
The potential difference cancels by antisymmetry. For the last
identity one may truncate the odd kernel of $\grad U$ at radius
$\ep$ and symmetrize before sending $\ep$ to zero. The truncated
gradients converge uniformly to $\grad U$ since subtracting $\rho(x)$
on the unit ball leaves an integrable bound $C|x-y|^{-b}$, and the
boundary term from differentiation on the sphere of radius $\ep$ is
$O(\ep^{d-b})$ by oddness. The symmetrized integrand is bounded by
$C|x-y|^{-b}$ by the Lipschitz bound on $B_s*\rho$.

\smallskip
\noindent\textit{The multiplier.}
Changing variables in $U$ gives
\begin{equation}
 g_z(t,\omega)=\int_{\R}\int_{\Sph^{d-1}}
 e^{-\kappa(t-u)}\big(|e^{t-u}\omega-\theta|^{-b}-1\big)
 f_z(u,\theta)\ud\theta\ud u .
\end{equation}
The absolute integral of the kernel in $(t-u,\theta)$ is bounded
uniformly in $\omega$. At $-\infty$ the subtraction gains a factor
$e^{t-u}$, at $+\infty$ there is exponential decay, and the only
local singularity is integrable because $b<d$. The same bound holds
with the angular variables exchanged. In particular, this operator
is bounded in $L^2$ by Cauchy--Schwarz and Fubini.

We use the Fourier phase $e^{-it\xi}$ and an orthonormal basis of spherical
harmonics. For a harmonic of degree $\ell$ put $a=\ell-\kappa$ and
$L=d-b$. The multiplier of this operator is
\begin{equation}\label{eq:Bsymbol}
 m_\ell(\xi)=
 \frac{\pi^{d/2}\Gamma(L/2)}{\Gamma(b/2)}
 \frac{\Gamma((a-i\xi)/2)\Gamma((a+s+i\xi)/2)}
 {\Gamma((a+L-i\xi)/2)\Gamma((a+s+L+i\xi)/2)}.
\end{equation}
We apply the calculation in \cite[Appendix~F, (F.5)]{RSW}
with exponent $-b$, $n=\ell$ and $w=-\kappa-i\xi$. Indeed, in
the convergent strip $0<\operatorname{Re}w<b$ it gives
\begin{align}
 &\int_0^\infty r^{w-1}\int_{\Sph^{d-1}}|r\omega-\theta|^{-b}
 Y(\theta)\ud\theta\ud r
 =\int_{\R^d}|\omega-y|^{-b}|y|^{w-d-\ell}P(y)\ud y\notag\\
 &\qquad=\frac{\pi^{d/2}\Gamma(L/2)}{\Gamma(b/2)}
 \frac{\Gamma((\ell+w)/2)\Gamma((\ell+b-w)/2)}
 {\Gamma((\ell+d-w)/2)\Gamma((\ell+d-b+w)/2)}Y(\omega).
\end{align}
We subtract $1$ from the angular kernel for $0<r<1$ and add back
$w^{-1}\int Y(\theta)\ud\theta$. This continues the identity to
$-1<\operatorname{Re}w<b$ away from $w=0$. When $\operatorname{Re}w<0$
the added term equals the integral of the subtraction $-1$ for
$r>1$. Taking $w=-\kappa-i\xi$ proves \eqref{eq:Bsymbol}.
The harmonics are complete since restrictions of polynomials are
dense and each homogeneous polynomial is a sum of harmonic homogeneous
polynomials times powers of $|x|^2$. The latter decomposition follows
by induction using
$\Delta(|x|^{2j}P)=2j(2\ell+d+2j-2)|x|^{2j-2}P$
for harmonic $P$ of degree $\ell$. The operator bound above extends
the calculation from finite sums to $L^2$.

\smallskip
\noindent\textit{Positivity and a lower bound for the constant harmonic.}
For $\xi>0$ the phase of $m_\ell(\xi)$ can be chosen as
\begin{equation}\label{eq:Bphase}
 \Theta=\sum_{j=0}^\infty\int_{a+2j}^{a+2j+s}
 \left(\frac{\xi}{u^2+\xi^2}
       -\frac{\xi}{(u+L)^2+\xi^2}\right)\ud u .
\end{equation}
Indeed, Euler's limit for the gamma function gives the product
of the factors
\begin{equation}
 \frac{(a+2j+L-i\xi)(a+2j+L+s+i\xi)}
 {(a+2j-i\xi)(a+2j+s+i\xi)}
\end{equation}
times positive real normalizations. For each factor use the derivative
$-\xi/(u^2+\xi^2)$ of $\arg(u+i\xi)$, continuous for all real $u$.
Euler's limit itself follows for $\operatorname{Re}v>0$ by substituting
$x=y/N$ in $N^v\int_0^1 x^{v-1}(1-x)^N\ud x$ and using dominated
convergence, then by the gamma recurrence.

Every difference in \eqref{eq:Bphase} is positive, since
$2u+L\ge L-2\kappa=d-s>0$. The intervals are disjoint since $s<2$,
so the series converges and
\begin{equation}
 0<\Theta\le\int_{-\kappa}^\infty\frac{\xi}{u^2+\xi^2}\ud u
 =\tfrac\pi2+\arctan(\kappa/\xi)<\pi.
\end{equation}
Thus, $\xi\operatorname{Im}m_\ell(\xi)\ge0$ at every real frequency
by complex conjugation.

For $\ell=0$ and $0<\xi\le1$, the first integral in
\eqref{eq:Bphase} is bounded below by a positive constant, by continuity
and its limit $\pi$ at zero. Also $\pi-\Theta\ge\arctan(\xi/\kappa)$.
Hence, $\sin\Theta\ge c\xi$. For $\xi\ge1$ the first integrand is
bounded below on $[-\kappa,k]$ by $c\xi^{-3}$, as follows by putting
the fractions over a common denominator. Since
$\Theta\le\pi/2+\arctan\kappa$, this gives $\sin\Theta\ge c\xi^{-3}$.
Finally, $m_0(0)$ is finite and nonzero. Dividing the moduli of the
Euler products at $\xi$ and zero, dropping numerator ratios at least
one, and using $\log(1+x)\le x$ gives
\begin{equation}
 \frac{|m_0(\xi)|}{|m_0(0)|}
 \ge \exp\left(-\frac{\xi^2}2
 \sum_{j=0}^\infty\left((2j-\kappa)^{-2}+(2j+k)^{-2}\right)\right).
\end{equation}
Increasing $C$ to absorb the polynomial loss at infinity, we obtain
\begin{equation}\label{eq:Bzero}
 \xi\operatorname{Im}m_0(\xi)\ge c\xi^2 e^{-C\xi^2}.
\end{equation}

\smallskip
\noindent\textit{Recovering the inverse energy.}
Let $G_z$ be the convolution in $t$ of
$\int_{\Sph^{d-1}}f_z(t,\omega)\ud\omega$ with the centered Gaussian
probability density of variance $C$ from \eqref{eq:Bzero}.
In \eqref{eq:Bpair} each harmonic contributes its squared Fourier
modulus times $\operatorname{Re}(-i\xi m_\ell)=\xi\operatorname{Im}m_\ell$,
with Plancherel measure $d\xi/(2\pi)$. The expansion is justified by
Cauchy--Schwarz since $f_z,\partial_tg_z\in L^2$. Keeping only the
normalized constant harmonic and applying \eqref{eq:Bzero} gives
\begin{equation}
 \int\|G_z'\|_2^2\ud\rho(z)\le C_1 J_b(\rho).
\end{equation}
For $\alpha=k,\kappa$ we have
\begin{equation}
 \int e^{\alpha t}G_z(t)\ud t
 =e^{C\alpha^2/2}\int |x-z|^{\alpha-k}\ud\rho(x).
\end{equation}
For $\alpha=k$ the last integral is one, and for $\alpha=\kappa$ it
is $U(z)$. In addition $G_z(T)\le C_2 e^{-kT}$ for every $T\in\R$,
by bounding the Gaussian density at $T-u$ by $C_2e^{-k(T-u)}$.
For $t<T$ use
\begin{equation}
 G_z(t)\le C_2e^{-kT}+\sqrt{T-t}\|G_z'\|_2 .
\end{equation}
Since $k-\kappa=b$, integration on the two half-lines gives
\begin{align}
 \int_{-\infty}^T e^{\kappa t}G_z(t)\ud t
 &\le\frac{C_2}\kappa e^{-bT}
 +e^{\kappa T}\|G_z'\|_2\int_0^\infty e^{-\kappa u}\sqrt u\ud u,\\
 \int_T^\infty e^{\kappa t}G_z(t)\ud t
 &\le e^{-bT}\int_\R e^{kt}G_z(t)\ud t=e^{-bT+Ck^2/2}.
\end{align}
Adding, integrating against $\rho(z)$ and using $\int\|G_z'\|_2\ud\rho(z)\le(\int\|G_z'\|_2^2\ud\rho(z))^{1/2}$, we obtain
\begin{equation}
 I_b(\rho)\le C_3\big(e^{-bT}+e^{\kappa T}\sqrt{J_b(\rho)}\big).
\end{equation}
In particular, $J_b(\rho)>0$ by sending $T$ to infinity if it were zero.
Taking $e^{-kT}=\sqrt{J_b(\rho)}$ makes both terms equal to $J_b(\rho)^{b/(2k)}$. Thus
\begin{equation}
 J_b(\rho)\ge(2C_3)^{-2k/b}I_b(\rho)^{2k/b},\qquad
 \frac{2k}b=1+\frac sb,
\end{equation}
which proves the lemma for smooth compactly supported densities.

For the general case truncate, normalize, then convolve with smooth
compactly supported probability mollifiers. The resulting probabilities
$\rho_j$ converge in $L^1$ to $\rho$ and satisfy
$\||\cdot|^{-s}*\rho_j\|_\infty\le2\||\cdot|^{-s}*\rho\|_\infty$
for large $j$. Thus, $B_s*\rho_j$ have uniformly bounded Lipschitz constants
by $|DB_s(x)|\le C|x|^{-s}$ and converge uniformly to $B_s*\rho$.
Indeed, on distances below $r$ the field contributions are $O(r)$ and
elsewhere the kernel is bounded. The integrands for $J_b$ and $I_b$
are bounded by $C|x-y|^{-b}$ and their integrals on $|x-y|<r$ are
uniformly $O(r^{s-b})$. On $|x-y|\ge r$ use the uniform convergence
of fields and total variation convergence of the product measures.
This proves convergence of both functionals and completes the proof.
\end{proof}

\subsection{Local control independent of the exterior mass}\label{localinverse}
For $0<q<1$ write $s=2-q$ and choose $2s-2<b<s$.
Suppose $\nu_t$ is the characteristic solution of
\eqref{eq:flow} with target $\eta$ on a finite time interval. The two
measures have equal finite mass, finite second moments and bounded densities
on that interval. Assume, on a fixed ball $B_S$ centered at the origin,
\begin{equation}\label{eq:implantassume}
 \sup_t\mmd_q(\nu_t,\eta)+\|\eta\|_{L^\infty(B_S)}
       +I_b(\nu_0|_{B_S})\le M .
\end{equation}
For any $0<S_0<S$ we claim
\begin{equation}\label{eq:implantlocal}
 \sup_t I_b(\nu_t|_{B_{S_0}})\le C(M,S,S_0,d,q,b).
\end{equation}
The constant is independent of the time interval, the total mass
and the global density bounds.

We set $S_1=(S+S_0)/2$. Then $\nu_t(B_{S_1})\le C$ by a smooth
cutoff in \eqref{eq:implantdual}. We take $S_0\le r<r+\lambda\le S_1$,
$0<\lambda\le1$, and a smooth cutoff $0\le u\le1$ equal to one
on $B_r$, supported in $B_{r+\lambda/3}$ with
$|\grad u|\le C/\lambda$. Write
\begin{equation}
 \omega=\nu_t|_{B_{r+\lambda}},\qquad Z=I_b(\omega),\qquad
 I=I_b(u^{3/2}\nu_t).
\end{equation}
On $B_{r+\lambda/3}$ decompose the velocity as
$v=F*\omega+V$. Then $\|V\|_\infty+\Lip V\le C\lambda^{-m}$ there
for some fixed $m\ge1$. Indeed, use \eqref{eq:implantforce} with
$r$ there replaced by $\lambda/4$ for the far part of $v$ and
its derivative. The remaining part of $V$ is the negative of
$(\chi_{\lambda/4}F)*\omega+((1-\chi_{\lambda/4})F)*\eta$.
The first term is bounded with its derivative by the local mass bound
and the cutoff. The second uses only the local density bound and
integrability of $|x|^{-s}$ near zero. Also
\begin{equation}\label{eq:implantnear}
 \sup_x\int|x-y|^{1-s}\ud\omega(y)\le C(1+\sqrt Z).
\end{equation}
In fact, $\omega(B_l(x))\le(2l)^{b/2}\sqrt Z$ by restricting the
pair integral to this ball, so summation over dyadic annuli inside the
unit ball converges by $b/2>s-1$.

We prove
\begin{equation}\label{eq:implantode}
 I'\le -c I^{1+s/b}+C\lambda^{-m}(1+Z^{3/2}).
\end{equation}
We differentiate on material labels. This is justified on a finite
interval by the spatial Lipschitz bound, the bi-Lipschitz flow, and
local boundedness of velocities on the cutoff support. In detail the
absolute time derivative of the weighted pair kernel is bounded by
a finite interval constant times the initial $|x-y|^{-b}$, integrable
against the initial product. The derivatives of the two weights
cost at most $C\lambda^{-m}Z(1+\sqrt Z)$ by \eqref{eq:implantnear}.
The term from differentiating the kernel with velocity $V$ costs at
most $C\lambda^{-m}Z$ by its Lipschitz bound.

In the remaining triple integral the weight of the three variables
$x,y,z$ is $u(x)^{3/2}u(y)^{3/2}$. Replacing it by $u(x)u(y)u(z)$
gives exactly $-2bq J_b(u\omega)$ in the notation of
\Cref{lem:coercivityB}. The error in the weight is at most
$C\lambda^{-1}(|x-z|+|y-z|)$ since $\sqrt{u(x)u(y)}$ lies between
$u(x)$ and $u(y)$. For nonzero $a,c$ one has
\begin{equation}
 (|a|+|c|)|B_s(a)-B_s(c)|
 \le C|a-c|(|a|^{1-s}+|c|^{1-s}).
\end{equation}
We use differentiation if $|a-c|<\max(|a|,|c|)/2$ and the triangle
inequality otherwise. With $a=x-z$, $c=y-z$, this bounds the integrated
error by $C\lambda^{-1}Z(1+\sqrt Z)$ via \eqref{eq:implantnear}.
Normalizing $u\omega$ by its mass $m_0$ when positive, the lemma gives
\begin{equation}
 J_b(u\omega)\ge c m_0^{1-2s/b} I_b(u\omega)^{1+s/b}
 \ge c' I^{1+s/b}.
\end{equation}
Here $m_0\le C$, $1-2s/b<0$ and $u\ge u^{3/2}$. For zero mass
the inequality is immediate. This proves \eqref{eq:implantode}.

Finally, take $r_i=S_0+\delta(1-2^{-i})$, $i\ge0$, with
$0<\delta<\min(1,S_1-S_0)$, and $\lambda_i=r_{i+1}-r_i$.
We define $I_i$ with the corresponding cutoffs. Then $Z_i\le I_{i+1}$.
We choose $p>0$ with $p(1+s/b-3/2)>m$. For $A$ sufficiently large
depending only on the indicated constants,
\begin{equation}
 -c(A2^{pi})^{1+s/b}
 +C\lambda_i^{-m}\big(1+(A2^{p(i+1)})^{3/2}\big)<0
 \qquad (i\ge0).
\end{equation}
Initially $I_i<A2^{pi}$ by \eqref{eq:implantassume} after increasing
$A$. On the given interval the global finite-time bounds imply
$\sup_{i,t} I_i(t)<\infty$, so only finitely many indices could reach
their thresholds. At a first such time \eqref{eq:implantode} gives a
strictly negative derivative, a contradiction. This proves
\eqref{eq:implantlocal} by taking $i=0$.
All constants can be taken locally uniform in $q$ for a fixed admissible $b$.
Indeed, in \eqref{eq:Bphase} the first integral at $\ell=0$ tends
to $\pi$ uniformly as $\xi\downarrow0$, the series for the
modulus is uniformly bounded and $|m_0(0)|$ stays away from zero.
The large frequency estimate uses $d-s>0$, and the Gaussian
moment argument uses $\kappa>0$, both with uniform margins.
All geometric sums and the choice of $p$ after \eqref{eq:implantode}
then work on a small closed interval of powers.

\section{Construction for the logarithmic kernel}\label[appendix]{quart}
In order to complete the proof of \Cref{prop:build} for $d+q>5$, it remains to establish \eqref{physD} for $n=3$ and $q=1$, i.e., $p=4$. In this case, the scaling of $k_4$ introduces an additional term proportional to $\log(1/\ep)$, which requires prescribing the second moment as well as the first. We use an exterior point to obtain an indefinite second moment matrix.

\subsection{The second moment constraint}
We set $o=(0,1)$, $L_\ep(X,Y)=L(o+\ep X,o+\ep Y)$,
$\gamma=g(o,o)>0$ and $h_\ep=\log(1/\ep)$. Expanding the smooth
parts of \eqref{lay:local} and using
$k_4(\ep Z)=\ep^4(k_4(Z)+h_\ep|Z|^4)$ gives on compact sets
\begin{equation}\label{eq:expansion}
 L_\ep(X,Y)=
 \sum_{|\alpha|+|\beta|\le\lfloor p\rfloor}
 \ep^{|\alpha|+|\beta|} G^\ep_{\alpha\beta}X^\alpha Y^\beta
 +\gamma\ep^p k_p(X-Y)+o_{C^3}(\ep^p).
\end{equation}
Below order $p$ these are the ordinary Taylor coefficients at $(o,o)$.
When $p=4$ the coefficients of order four are
\begin{equation}
 \gamma h_\ep[X^\alpha Y^\beta]|X-Y|^4+O(1).
\end{equation}
The error from the varying prefactor is $O_{C^3}(\ep^5(1+h_\ep))$,
since $k_4\in C^3$. We set $U=|\omega-\omega'|^2$ as in \eqref{eq:chord}.
Let $G_{ij}$ be the block of Taylor coefficients with observation
degree $i$ and source degree $j$, $i+j\le3$, in \eqref{eq:expansion}.
We identify a homogeneous polynomial with its ordinary coefficient
vector and pair it with the vector of monomial moments, without
factorials. For a quadratic form we also use its symmetric matrix,
so that the coefficient of the mixed monomial is twice the
off-diagonal entry. Let $a=q/2$, $D=\mathbb E U^a$, and
\begin{equation}
 \rho=\frac{\mathbb E U^{a-1}}{D}=\frac{2n+q-2}{4(p-2)}.
\end{equation}
This is the beta integral ratio since $U/4$ has both parameters
equal to $n/2$. For increments $X=(x,y)$ and $Y=(w,v)$ the terms
of degree at most three are those of
\begin{equation}
 -D\left(((1+y)(1+v))^a
 +a\rho\big((x-w)^2+(y-v)^2\big)((1+y)(1+v))^{a-1}\right).
\end{equation}
In particular, $G_{11}=aD\operatorname{diag}(2\rho,2\rho-a)$.
For a linear coefficient vector $l=(l_1,l_2)$,
\begin{equation}\label{eq:ratiojet}
 (G_{21}G_{11}^{-1}l)(x,y)
 =(1-a)\left(\frac{\rho}{2\rho-a}x^2l_2
                 -\frac12y^2 l_2-xy l_1\right).
\end{equation}
Indeed, the $xw$ term comes from $-2xw$ in the squared difference,
and the $yv$ coefficient is $aD(2\rho-a)$. The $x^2v,xyw,y^2v$
coefficients are $aD(1-a)$ times $\rho,-2\rho,-(2\rho-a)/2$.

We fix a site $b$ far from $o$ and let $l_j$ be the degree-$j$ Taylor
term at $X=0$ of $L(o+X,b)-L(o+X,o)$. Write
\begin{equation}\label{eq:Tdef}
 X^\top T X=l_2(X)-(G_{21}G_{11}^{-1}l_1)(X).
\end{equation}
First allow $b=(R,0)$, a point on the axis. The first potential
is $-((R-x)^2+(1+y)^2)^a$. Its linear coefficients are
$q(R,-1)(1+R^2)^{a-1}$ and its quadratic coefficients are
$O(R^{q-2})$. Those of the second potential are
$-aD y$ and $-aD(\rho x^2+(\rho+(a-1)/2)y^2)$.
Using $2\rho-a=(1-a)(p-1)/(p-2)$ we get
\begin{equation}\label{eq:Tfar}
 T_{11}=\frac{aD\rho}{p-1}+O(R^{q-2}),\qquad
 T_{22}=aD\rho+O(R^{q-2}),\qquad
 T_{12}=\frac{(1-a)q}2 R^{q-1}+O(R^{q-2}).
\end{equation}
At $p=4$, let $J$ be the linear map on symmetric two by two matrices
specified by
\begin{equation}
 X^\top J(M)X=2|X|^2\operatorname{tr}M+4X^\top M X .
\end{equation}
It is invertible and gives the contribution of the terms of degrees
$(2,2)$ in $|X-Y|^4$ from a second moment matrix $M$.
Now $q=1$. In the limit $R\to\infty$ we have $T_{22}=3T_{11}>0$
and $T_{12}=1/4$. Hence, $J^{-1}(T)$ in the limit has first diagonal
entry zero and nonzero off-diagonal entry. In particular
\begin{equation}\label{eq:Mfar}
 M=J^{-1}(T)\quad\text{has one positive and one negative eigenvalue}
\end{equation}
for large $R$. We fix such $R$ and move $b$ to $(R,s)$ with $s>0$
sufficiently small, preserving this strict condition.
\subsection{A three-point configuration for the logarithmic kernel}
\label{sec:quartic-log}
The following lemma allows the ratio of the two nonzero eigenvalues
of the moment matrix to be arbitrarily large.
\begin{lemma}\label[lemma]{lem:log-quartic}
Let $A>0$ and $k(X)=-|X|^4\log |X|$ on $\mathbb R^2$, with $k(0)=0$.
There exist three noncollinear sites $X_i$, a functional
\begin{equation}
 D f=\sum_{i=0}^2\big(\alpha_i f(X_i)+c_i\cdot\nabla f(X_i)\big),
\end{equation}
and a polynomial $P$ of degree at most two such that
\begin{equation}
 D1=0,\qquad D X=0,\qquad D(XX^\top)=\operatorname{diag}(A,-1).
\end{equation}
The function $W(X)=D^Y k(X-Y)+P(X)$ satisfies
$\nabla W(X_i)=0$, $D^2W(X_i)>0$ for all three $i$.
The conclusion remains true if the prescribed second
moment matrix is multiplied by any positive number and conjugated
by any orthogonal transformation.
\end{lemma}
\begin{proof}
We fix $0<h<1/2$ and let $x=(0,h,1)$, $L=\log(1/h)$.
We use $k(t)=-t^4\log |t|$ also for the restriction to a line.
We first determine which forces and curvatures are attainable on
this line. For a functional
$D_0 f=\sum_{i=0}^2(\alpha_i f(x_i)+u_i f'(x_i))$
and a quadratic $P_0$ with zero constant consider the linear map
\begin{equation}
 (\alpha,u,P_0)\longmapsto
 \big(D_0 1,D_0 t,D_0 t^2,(H'(x_i))_i,(H''(x_i))_i\big),
 \qquad H(t)=D_0^s k(t-s)+P_0(t).
\end{equation}
We show that for small $h$ its range is exactly the hyperplane
\begin{equation}\label{eq:log4dual}
 D_0 t^2+d_1D_0t+d_0D_0 1+\sum_i\big(a_i H''(x_i)+b_i H'(x_i)\big)=0,
\end{equation}
with all $a_i>0$.

Indeed, a relation on the range with coefficient $1$ on $D_0 t^2$
amounts to
\begin{equation}
 \sum b_i=\sum(a_i+x_i b_i)=0,\qquad
 F(x_i)=F'(x_i)=0,
\end{equation}
where
\begin{equation}
 F(t)=t^2+d_1t+d_0+
 \sum_i\big(a_i k''(t-x_i)-b_i k'(t-x_i)\big).
\end{equation}
The first two conditions come from $P_0$ and the last six from testing
all $D_0$. We write $a=(a_0,a_1,a_2)$ and
$b=(-w/h-b_2,w/h,b_2)$ with $b_2=-w-\sum a_i$. The affine part of
$F$ is uniquely fixed by $F(0)=F'(0)=0$. To determine $a,w$, set
\begin{equation}
 R(t)=\frac{F'(t)-F'(0)}{t},\qquad
 S(t)=\frac{F(t)-F(0)-t(F'(0)+F'(t))/2}{t^2}.
\end{equation}
For $R(h),S(h),R(1),S(1)$, respectively, one gets the following
expressions up to errors $O(h(1+L))$ in each coefficient,
\begin{align}
 &24L(a_0+a_1+w)-24a_2+12w+2,\\
 &6(a_0-a_1),\\
 &-12(a_0+a_1+a_2+w)+2,\\
 &6(a_0+a_1-a_2+w).
\end{align}
These expansions follow by substituting
$k'=-(4\log|t|+1)t^3$, $k''=-(12\log|t|+7)t^2$ and
$k'''=-(24\log|t|+26)t$, using Taylor expansion at $1$ for $1-h$.
In particular, in the first row the two near sites give
$(24L-26)(a_0+a_1)+(12L-7)(2w+hb_2)$ and the far site gives
$-50a_2-26b_2+O(h)(|a_2|+|b_2|)$.
In the variables $a_0+a_1+w,a_2,a_0-a_1,w$ the last three
displayed rows fix the first three variables and the first row
then fixes the last one. The inverse norm of this leading system
is $O(1+L)$. Perturbation gives invertibility for small $h$ and
\begin{equation}\label{eq:log4coeff}
 (a_0,a_1,a_2,w)=
 \left(\frac L{12}+\frac1{24},\frac L{12}+\frac1{24},
       \frac1{12},-\frac L6\right)+O\big(h(1+L)^3\big).
\end{equation}
This also excludes a nonzero relation with zero coefficient on
$D_0 t^2$, by the corresponding homogeneous system. Thus, the map
has rank eight, proving the claim.

We next move the sites off the line. We introduce a second parameter
$\delta>0$, set $X_i=(x_i,\delta z_i)$ and take
\begin{equation}
 c_i=(u_i,v_i/\delta),\qquad
 P(t,y)=P_0(t)+\frac{y^2}{2\delta^2}.
\end{equation}
In the mean and mixed moments involving one power of $y$, multiply
the equations by $\delta$. The three equations involving $y$ become
\begin{align}
 \sum_i(v_i+\delta^2\alpha_i z_i)&=0,\\
 \sum_i(x_i v_i+\delta^2 z_i(x_i\alpha_i+u_i))&=0,\\
 \sum_i(2z_i v_i+\delta^2\alpha_i z_i^2)&=-1.
\end{align}
The other three moment equations remain
$D_0 1=D_0t=0$, $D_0t^2=A$.

We set $G(t)=t^2(4\log |t|+1)$ and
$G^{(j)}_{il}=G^{(j)}(x_i-x_l)$ for $i\ne l$, assigning zero
to the diagonal of each matrix. In particular, $G''(0)$ is never
required. At $\delta=0$ the three vertical force equations
$\delta W_y(X_i)=0$ reduce to $z+Gv=0$. Together with the three
limiting vertical moment equations they have the solution
\begin{equation}
 v^0=(1-h,-1,h)^\top,\qquad z^0=-Gv^0,\qquad
 r=2(v^0)^\top Gv^0,\qquad
 (z,v)=\frac{(z^0,v^0)}{\sqrt r}.
\end{equation}
We verify below that $r>0$. These six equations have invertible
differential in $(z,v)$ since the first two moments restrict $v$
to the span of $v^0$, the force equations give $z=-Gv$, and the
remaining quadratic equation has a simple root.

At the sites define the scaled Hessian entries
$W_{tt},\delta W_{ty},\delta^2 W_{yy}$. As $\delta\to0$ their limits are
\begin{equation}
 H''(x_i)+\sum_{l\ne i}v_l(z_i-z_l)G''_{il},\qquad
 (G'v)_i,\qquad 1 .
\end{equation}
The horizontal force $W_t(X_i)$ tends to
$H'(x_i)+\sum_{l\ne i}v_l(z_i-z_l)G'_{il}$.
In fact, the contribution to $W$ from a vertical dipole is
$v_l(y/\delta-z_l)G(\sqrt{(t-x_l)^2+(y-\delta z_l)^2})$.
The formulas follow by differentiation for $i\ne l$.
For $i=l$ all the kernel derivatives through order three vanish
at zero. With these zero terms omitted the equations for the
scaled forces and scaled Hessian entries extend smoothly through
$\delta=0$ for fixed $h$.

Write
\begin{equation}
 V_i=\sum_{l\ne i} v_l^0(z_i^0-z_l^0)G'_{il},\qquad
 T_i=\sum_{l\ne i} v_l^0(z_i^0-z_l^0)G''_{il}
                    -((G'v^0)_i)^2.
\end{equation}
At the limiting vertical solution the horizontal forces and the
Schur complements of the scaled vertical Hessian entries are,
respectively, $H'(x_i)+V_i/r$ and $H''(x_i)+T_i/r$.
The key estimate is
\begin{equation}\label{eq:log4gain}
 \frac{\sum_i(a_i T_i+b_i V_i)}{r}=\frac{2L+3}{6}+o(1)
       \qquad(h\downarrow0).
\end{equation}
Here are the scalar expansions for this computation. Using
$G'(t)=t(8\log|t|+6)$ and $G''(t)=8\log|t|+14$ off zero gives
\begin{align}
 z^0&=(-h,-h,-5h)^\top+h^2(1-4L,4L+5,7)^\top+O(h^3(1+L)),\\
 r/h^2&=16L+16+O(h(1+L)),\\
 T_0/h^2,\ T_1/h^2&=-128L^2+80L+112+O(h(1+L)^2),\\
 T_2/h^2&=112L+16+O(h(1+L)^2),\\
 V_0/h^2&=-24+h(64L^2+8L+12)+O(h^2(1+L)^2),\\
 V_1/h^2&=-24+h(-64L^2-8L+92)+O(h^2(1+L)^2),\\
 V_2/h^2&=48L-8+O(h(1+L)^2).
\end{align}
For example $z_0^0=G(h)-hG(1)$,
$z_1^0=-(1-h)G(h)-hG(1-h)$ and
$z_2^0=-(1-h)G(1)+G(1-h)$.
Combining the force terms as
$w(V_1-V_0)/h+b_2(V_2-V_0)$ and using \eqref{eq:log4coeff} gives
\begin{equation}
 h^{-2}\sum_i(a_iT_i+b_i V_i)
   =\frac{8}{3}(L+1)(2L+3)+o(1),
\end{equation}
which proves \eqref{eq:log4gain}.

We fix $h$ so small that the left side of \eqref{eq:log4gain} exceeds $A$.
By \eqref{eq:log4dual} we can set all three limiting horizontal
forces to zero and all three limiting Schur complements to the same
positive number
\begin{equation}
 \frac{r^{-1}\sum_i(a_i T_i+b_i V_i)-A}{\sum_i a_i}.
\end{equation}
Indeed, this makes the nine prescribed values satisfy their unique linear
relation. The six vertical equations have invertible differential
in $(z,v)$ and are independent of $(\alpha,u,P_0)$ at $\delta=0$.
For the remaining equations, take the three horizontal moments,
three horizontal forces, and the two differences of the Schur
complements from the first one. Their differential in $(\alpha,u,P_0)$
is invertible by the rank-eight assertion and $\sum_i a_i>0$.
The implicit function theorem therefore gives solutions for all
small positive $\delta$. Both the vertical entry and the Schur
complement of the scaled Hessian stay positive. The three sites
are noncollinear. Indeed, $v^0$ annihilates the constant vector and
$x$, while $(v^0)^\top z=-\sqrt r/2$ at the limiting solution.
This pairing remains nonzero by continuity, so the three heights
$\delta z_i$ cannot be affine in $x_i$. This proves all
claims. Scaling the functional and
polynomial together and rotating the variables proves the final
statement.
\end{proof}
\subsection{Exact equations for the averaged kernel}
At $p=4$ use \Cref{lem:log-quartic} with the second moment matrix
in \eqref{eq:Mfar}, using orthogonal conjugation and positive scaling.
We set $a_i=\alpha_i$. We relabel the sites from $1$ to $N$. For the sites so obtained let
\begin{equation}
 \mathcal D f=\sum_i\big(a_i f(X_i)+c_i\cdot\grad f(X_i)\big),
 \qquad m_j=(\mathcal D Y^\beta)_{|\beta|=j}.
\end{equation}
Thus, $m_0=0$. We keep the sites and $a_i$ fixed. The vectors $c_i$
will be varied. For $m_2$ we also use matrix notation with entries
$\mathcal D(Y_iY_j)$, $i,j=1,2$.

We first record that the logarithmic system is invertible with
these fixed sites and masses. Its unknowns are $c_i$ and the five
nonconstant coefficients of a quadratic polynomial. The equations
are the two first moments, three second moments and the two gradient
coordinates at each site. For a homogeneous solution write
$T_0 f=\sum_i c_i\cdot\grad f(X_i)$. It annihilates polynomials of
degree at most two. For $c\ne0$ one has
\begin{equation}\label{eq:logpd}
 T_0^X T_0^Y k_4(X-Y)>0 .
\end{equation}
In fact, set $A(u)=T_0^X T_0^Y e^{-u|X-Y|^2}$. Gaussian inversion
as in \eqref{eq:pd} gives $A(u)>0$. We have $A(u)=O(u^3)$
at zero, since $T_0^X T_0^Y$ kills $1,|X-Y|^2,|X-Y|^4$,
and $A(u)=O(u)$ at infinity. For $2<l<4$ define
\begin{equation}
 C_l^{-1}=\int_0^\infty(e^{-u}-1+u)u^{-1-l/2}\ud u.
\end{equation}
For $l\uparrow4$,
\begin{equation}
 C_l^{-1}=\frac12\int_0^1u^{1-l/2}\ud u+O(1)=\frac1{4-l}+O(1).
\end{equation}
By the cancellations above and the change of variables $u\mapsto u|X-Y|^2$ in the scalar identity,
\begin{align}
 T_0^XT_0^Y\frac{|X-Y|^l-|X-Y|^4}{4-l}
 =\frac{C_l}{4-l}\int_0^\infty A(u)u^{-1-l/2}\ud u
 \longrightarrow\int_0^\infty A(u)u^{-3}\ud u>0 .
\end{align}
Dominated convergence follows from the two bounds on $A$ for $3\le l<4$. On the left we may take the limit after the mixed derivatives at each pair of sites, including coincident sites where these derivatives vanish. The limiting kernel is $-|X-Y|^4\log|X-Y|$, proving \eqref{eq:logpd}. If $P$ denotes the polynomial in the homogeneous system, pairing the gradient equations with $c_i$ gives
\begin{equation}
 0=T_0^XT_0^Y k_4(X-Y)+T_0P=T_0^XT_0^Y k_4(X-Y).
\end{equation}
Hence $c=0$.
An affine gradient vanishing at the three noncollinear sites vanishes
identically. This proves invertibility.

We set $a_i^\ep=o+\ep X_i$, and let $b$ be the fixed distant site.
With $b_\ep=\gamma\ep^{p-2}h_\ep$ define
\begin{equation}\label{eq:Ufull}
 U_\ep(X)=\mathcal D^Y L_\ep(X,Y)
       -b_\ep\big(L(o+\ep X,b)-L_\ep(X,X_1)\big).
\end{equation}
The extra mass at the first site compensates the mass at $b$. We claim that for small $\ep$ the
$c_i$ can be chosen so that
\begin{equation}\label{eq:firstforce}
 \grad U_\ep(X_i)=0,\qquad D^2 U_\ep(X_i)>0\qquad\text{for all } i .
\end{equation}

In the polynomial part of \eqref{eq:Ufull} use \eqref{eq:expansion}
at the nearby sites and Taylor expansion through order
$\lfloor p\rfloor$ at the distant site. Ignore constants in $X$.
The nonpolynomial part divided by $\gamma\ep^p$ tends in $C^2$
to $\mathcal D^Y k_p(X-Y)$, coefficientwise in the unknowns.
This uses the $C^3$ remainder because of the source derivatives.
The extra term involving $b_\ep k_p(X-X_1)$ tends to zero.

We introduce an auxiliary two-vector $v$ and require
$m_1=\ep^{p-3}h_\ep v$. In all polynomial coefficients substitute
this value of $m_1$. Require the linear observation coefficient to
be $\gamma\ep^p\ell$, with $\ell$ unknown. The resulting equation is
\begin{equation}\label{eq:linrow}
 G_{11}v+\frac{\ep^{4-p}}{h_\ep}G_{12}m_2+o(1)
   =\gamma l_1+\gamma\frac{\ep}{h_\ep}\ell.
\end{equation}
Indeed, the two displayed contributions before division are
$\ep^2 G_{11}m_1$ and $\ep^3 G_{12}m_2$.
The order-four polynomial contributes at most $O(\ep^4 h_\ep)$
when present. Replacing the source $o$ in the compensating term by
$a_1^\ep$ changes the linear coefficient by $O(b_\ep\ep^2)$.
Here and below errors in these affine systems tend to zero in
every coefficient, including the constant. In particular
\eqref{eq:linrow} fixes $v$ in the limit at $\gamma G_{11}^{-1}l_1$.

We divide the polynomial part by $\gamma\ep^p$.
For $p=4$ require the divided quadratic term to be $P_2(X)$,
an unknown homogeneous quadratic. Dividing this equation once more
by $h_\ep$ gives
\begin{equation}\label{eq:quadrow}
 \gamma^{-1}G_{21}v+X^\top J(m_2)X-l_2+o(1)=P_2/h_\ep.
\end{equation}
Indeed, the mixed terms of degrees $(2,2)$ give exactly the map $J$
at leading order. The limit of \eqref{eq:quadrow} prescribes
$m_2=J^{-1}(T)$. Terms of observation degree at least three
tend to zero after the original division by $\gamma\ep^4$.
The terms from nearby sites of source degree zero vanish by mass
cancellation and the mixed
cubic term is $O(h_\ep)m_1=O(\ep h_\ep^2)v$. The distant and
compensating cubic terms are $O(\ep h_\ep)$ or smaller.

Finally, impose the gradients of the divided potential at all $X_i$,
replacing the linear and quadratic coefficients by $\ell$ and $P_2$.
These substitutions are exact on solutions of the coefficient
equations. The limiting system fixes $v$ first and then gives
$m_1=0$, the stated $m_2$ and the invertible planar system
proved above using \eqref{eq:logpd}.
Thus, the square system remains invertible for all sufficiently small
$\ep$, and its solutions converge to the limiting solution.
The divided Hessians at the sites converge to the strictly positive
planar Hessians. This proves \eqref{eq:firstforce} for the exact kernel.
In \eqref{physD} the sites are $a_i^\ep$, the dipoles are $\ep c_i$,
the masses are $a_i+b_\ep\mathbf1_{i=1}$ and
$\Lambda=b_\ep\delta_b$. This completes the logarithmic case.

\section{A closed curve for the cubic kernel}\label[appendix]{cub:laurent}
We verify the hypothesis of \Cref{fr:result}. This is the only part of the proof of \Cref{thm:main} which uses a computer-assisted estimate. The computation is in two dimensions and is independent of $d$ and $q$. We specify the finite inequalities to be checked and prove the estimates controlling the truncation errors. The file \texttt{cubic.py} implements the finite computation using rational arithmetic.
\begin{lemma}\label[lemma]{cub:main}
Let $k(X)=|X|^3/3$ on $\R^2$. There is a smooth simple closed
curve $Y$ and a functional
\begin{equation}
 Df=\int\big(a(t)f(Y(t))+b(t)n(t)\cdot\nabla f(Y(t))\big)
                      \frac{dt}{2\pi}
\end{equation}
with smooth real densities and unit normal $n$, such that $D1=0$,
$DX=0$ and
\begin{equation}
 V(X)=\tfrac12 X_2^2+D^Z k(X-Z)
\end{equation}
is constant on the curve, has zero gradient there, and satisfies
$n^\top D^2 V n>1/1000$ everywhere on the curve.
\end{lemma}

\begin{proof}
Identify $\R^2$ with $\mathbb C$, write $z=e^{it}$, $w=e^{iu}$
and use normalized angular measure $dm$. We take
\begin{equation}
 Y(z)=z+\frac{8z^{-1}-4z^{-3}-3z^{-5}}{128},\qquad
 R(z,w)=\frac{Y(z)-Y(w)}{z-w}=1+r(z,w).
\end{equation}
The Laurent polynomial
\begin{equation}
 128r=-8 z^{-1}w^{-1}
 +4\sum_{j=1}^3 z^{-j}w^{j-4}
 +3\sum_{j=1}^5 z^{-j}w^{j-6}
\end{equation}
has coefficient sum in absolute value $35$. In particular
$|r|\le\rho=35/128$, so $Y$ is regular and injective.
We write $R^*=R(z^{-1},w^{-1})$. We define
\begin{equation}
 A=R^{1/2}(R^*)^{1/2},\quad
 B=R^{3/2}(R^*)^{-1/2},\quad
 U=R^{1/2}(R^*)^{-1/2}
\end{equation}
by the binomial series at one.

We seek a vector density $\pi C(w)$ with
$C(w)=\sum_{n\text{ odd}} c_n w^n$, $c_n\in\R$, such that
\begin{equation}
 Df=\pi\int C(w)\cdot\nabla f(Y(w))\ud m(w).
\end{equation}
This has the two desired moments. A smooth density gives the
stated form of $D$ by integrating the tangential part by parts.
For $Z\ne0$,
\begin{equation}
 D^2 k(Z)c=\tfrac32|Z|c+\tfrac12 Z^2|Z|^{-1}\bar c,
 \qquad \Delta k(Z)=3|Z|.
\end{equation}
Thus, the zero gradient condition is
\begin{equation}\label{cub:fo}
 (Mc)(z):=\pi\int |z-w|\big(3A C(w)-zw B\overline{C(w)}\big)
                      dm(w)=f(z):=Y(z)-\overline{Y(z)} .
\end{equation}
Indeed, $(z-w)^2/|z-w|^2=-zw$, and the quadratic polynomial has
gradient $iX_2$. On a solution the trace of the Hessian equals its
normal entry since the gradient vanishes on the curve. It is
\begin{equation}\label{cub:ho}
 H(c)(z)=1-3\pi\operatorname{Re}\int
       \frac{z-w}{|z-w|}U\overline{C(w)}\ud m(w).
\end{equation}
The second derivatives of the layer potential exist and are
continuous by dominated convergence, since $D^2 k$ is Lipschitz
and $D^3 k$ is continuous off zero.

\paragraph{The circle and perturbation estimates.}
We write $A_{ij}$ for the coefficient of $z^iw^j$, and similarly for
$B,U$. The multipliers for $\pi|z-w|$ and
$\pi(z-w)/|z-w|$ on $w^l$ are respectively
\begin{equation}
 d_l z^l,\qquad \frac{z^{l+1}}{l+1/2},\qquad
 d_l=-\frac{1}{l^2-1/4}.
\end{equation}
Indeed, writing $w=ze^{iu}$ and factoring out $z^l$ and $z^{l+1}$, respectively, we obtain
\begin{align}
 \pi\int |1-w|w^l\ud m(w)
 &=\int_0^{2\pi}\sin(u/2)e^{ilu}\ud u
 =\frac{1}{l+1/2}-\frac{1}{l-1/2}=d_l,\\
 \pi\int\frac{1-w}{|1-w|}w^l\ud m(w)
 &=-\frac{i}{2}\int_0^{2\pi}e^{i(l+1/2)u}\ud u
 =\frac{1}{l+1/2}.
\end{align}
Consequently, the entries of the matrix $M$ in column $n$
are obtained by adding, for all $i,j$,
\begin{equation}\label{cub:columns}
 3A_{ij}d_{n+j}\ \text{in row }n+i+j,\qquad
 -B_{ij}d_{1-n+j}\ \text{in row }2-n+i+j .
\end{equation}
All rows are odd since $i+j$ is even. For $A=B=1$ the resulting
matrix $M_0$ is $-8$ at index $1$, and on each other pair
$m,n=2-m$ its block is
\begin{equation}
 \begin{pmatrix}3d_m&-d_{m-1}\\-d_{m-1}&3d_n\end{pmatrix}.
\end{equation}
We use the norms
\begin{equation}
 \|c\|_- =\sum_{n\text{ odd}} |c_n|/|n|,\qquad
 \|g\|_+ =\sum_{n\text{ odd}} |n|\,|g_n| .
\end{equation}
We claim that $\|M_0^{-1}\|_{+\to-}\le1/2$. The index $1$ contributes $1/8$. On any other block write $k=m-1=1-n$, so $|k|\ge2$. Since
\begin{equation}
 (k^2-1/4)^2-\big((k+1)^2-1/4\big)\big((k-1)^2-1/4\big)
 =2k^2-1/2>0,
\end{equation}
we have $d_{m-1}^2<d_m d_n$. Inverting the block, we obtain for the coordinate vector $e_m$
\begin{align}
 \frac{\|M_0^{-1}e_m\|_-}{\|e_m\|_+}
 &=\frac{3|d_n|/|m|+|d_{m-1}|/|n|}{|m|(9d_md_n-d_{m-1}^2)}\notag\\
 &\le\frac{3}{8m^2|d_m|}
   +\frac{1}{8|mn|\sqrt{d_md_n}}
 \le\frac38+\frac18,
\end{align}
where we used $j^2|d_j|\ge1$ for $j\ne0$. Taking the supremum over $m$ proves the claim.

We use a subscript $20$ on an amplitude or operator to retain only
terms of total degree at most $20$ in $r,r^*$.
For later estimates put
\begin{equation}
 b_j=\sum_{l=0}^j\left(
  3\left|\binom{1/2}{l}\binom{1/2}{j-l}\right|
  +\left|\binom{3/2}{l}\binom{-1/2}{j-l}\right|\right).
\end{equation}
Then $b_j\le 9$, since individual binomial coefficients for
$1/2,-1/2$ have modulus at most one, and the sums of the
absolute coefficients for $1/2,3/2$ are respectively two and
three by evaluating the binomial series at $-1$.
At total degree $a$, the sum of the absolute coefficients of
$3A$ and $B$ is at most $b_a\rho^a$, and for $U$ it is at most
$2\rho^a$. All indices satisfy $|i|,|j|\le5a$,
$|i|+|j|\le6a$.

If $d_l$ occurs in row $m$, column $n$ in \eqref{cub:columns},
then $|m|,|n|\le |l|+5a+1$. Hence
$|mn d_l|\le4(5a+2)^2$. In particular
\begin{align}
 \|M-M_{20}\|_{-\to+}&\le
 \sum_{a>20}36(5a+2)^2\rho^a <10^{-6}.
 \label{cub:tail}
\end{align}
For the last inequality we wrote $a=21+j$ and summed the geometric series and its first two derivatives to obtain
\begin{equation}
 \sum_{a>20}(5a+2)^2\rho^a
 =\rho^{21}\left(\frac{107^2}{1-\rho}
  +\frac{1070\rho}{(1-\rho)^2}
  +\frac{25\rho(1+\rho)}{(1-\rho)^3}\right).
\end{equation}
For $|n|\ge160$ and $1\le a\le20$ we have
$|l|\ge159-5a$. The function
$(u+5a+1)^2/(u^2-1/4)$ decreases for $u>1/2$, so
the weighted sum in any such column of $M_{20}-M_0$ is at most
\begin{equation}
 \sum_{a=1}^{20} b_a\rho^a\frac{160^2}{(159-5a)^2-1/4}<\frac95.
\end{equation}
The finite sums below give the estimate for the other columns,
where $e_n$ denotes the $n$th coordinate vector,
\begin{equation}\label{cub:small}
 \max_{|n|<160,\ n\text{ odd}}
 |n|\,\|M_0^{-1} M_{20}e_n-e_n\|_- <\frac{63}{100}.
\end{equation}
Separating the two ranges of columns before adding the tail \eqref{cub:tail}, we find
\begin{align}
 \|I-M_0^{-1}M\|_{-\to-}
 &\le\sup_{n\text{ odd}}|n|\,\|M_0^{-1}(M_0-M_{20})e_n\|_-
  +\|M_0^{-1}\|_{+\to-}\|M-M_{20}\|_{-\to+}\notag\\
 &<\max\left\{\frac{63}{100},\frac12\cdot\frac95\right\}
 +\frac{10^{-6}}{2}<\frac{91}{100}.
\end{align}
Thus, \eqref{cub:fo} has a unique solution in the first space.
Its coefficients in fact decay exponentially. To see this,
insert an additional weight $b^{|n|}$ in each norm for $b>1$.
In the composition of \eqref{cub:columns} with $M_0^{-1}$, the
difference of the absolute values of the output and input indices
is at most $6a+4$. Thus, the operator norm of the change upon
conjugation by the weight is at most
\begin{equation}
 \tfrac12\sum_{a\ge0}36(5a+2)^2\rho^a(b^{6a+4}-1),
\end{equation}
which tends to zero as $b\downarrow1$. The inverse in the weighted
space therefore gives the same solution by uniqueness.

\paragraph{Finite polynomial estimates.}
We give the precise finite sums used to verify the estimates. All the operations below are over the rationals and may be reproduced with the accompanying file \texttt{cubic.py}. For each pair $a,b$ of exponents occurring in the three amplitudes we form
\begin{equation}
 \sum_{j=0}^{20}\sum_{k=0}^{20-j}
 \binom{a}{j}\binom{b}{k}r^j(r^*)^k .
\end{equation}
Their coefficients have common denominator $512^{20}$, since
$4^j\binom{a}{j}$ is integral for these half-integers, by the
central binomial coefficient formula for $a=-1/2$ and Pascal's
identity. We substitute the first two arrays in
\eqref{cub:columns} and apply the displayed two by two inverse
to obtain \eqref{cub:small} by summing the absolute entries
with weights $|n|/|m|$, subtracting the identity first.

For the approximation put $c^{(0)}=0$ and take sixteen steps
\begin{equation}
 c^{(j+1)}=P\left(c^{(j)}+
           M_0^{-1}(f-M_{20}c^{(j)})\right),
\end{equation}
where $P$ discards indices of modulus greater than $61$ and rounds
each remaining entry to the nearest multiple of $10^{-12}$,
with ties to even. With $v=c^{(16)}$ the sums give
\begin{equation}\label{cub:sums}
 \|v\|_-<\tfrac{54}{100},\qquad
 \|f-M_{20}v\|_+<10^{-7}.
\end{equation}
For the last array, start $h_0=1$, $h_l=0$ for $l>0$ and add
\begin{equation}
 \frac{-3v_n (U_{20})_{ij}}{j-n+1/2}
 \quad\text{to }h_{|i+j+1-n|/2}
\end{equation}
for each $i,j,n$. Thus, $H_{20}(v)=\sum_l h_l\cos(2lt)$.
Taking $g_l=0$ for $l>7$ and
\begin{equation}
 (g_0,\ldots,g_7)=(25295,-26722,-154,171,1677,302,-86,-188),
\end{equation}
the last rational bound is
\begin{equation}\label{cub:cosine}
 \sum_l|10^5h_l-g_l|<95 .
\end{equation}
Only the entries just specified occur in
\eqref{cub:small}, \eqref{cub:sums} and \eqref{cub:cosine}.
For instance, all multipliers in these sums can be evaluated with
common denominator $\operatorname{lcm}(1,3,5,\ldots,601)$ before
the circle inverse, since $2l-1$ and $2l+1$ are coprime.

For $x=\cos(2t)$ the polynomial $\sum_l g_l\cos(2lt)$ is
\begin{equation}
 27212-24409x-15272x^2-15884x^3+17544x^4
       +25888x^5-2752x^6-12032x^7 .
\end{equation}
It is at least $295$ on $[-1,1]$. Indeed, writing it on
$[-1,1/2]$ and $[1/2,1]$ as $\sum Q_j u^j$ with $u$ the
increasing affine coordinate from zero to one, the coefficients
$\sum_{j=0}^i Q_j\binom{i}{j}/\binom{7}{j}$ in the Bernstein
basis of degree seven are respectively at least $10972$ and
$295$, by expansion. Thus, $H_{20}(v)>0.002$.

\paragraph{Error in the normal derivative.}
From \eqref{cub:tail}, \eqref{cub:sums} and the inverse bound,
\begin{equation}
 \|c-v\|_-<
 \frac{1/2}{1-91/100}(10^{-7}+0.54\cdot10^{-6})
 <4\cdot10^{-6}.
\end{equation}
At degree $a$ the multiplier for the trace satisfies
$|n|/|j-n+1/2|\le 2(1+5a)$. Thus
\begin{equation}
 \|H(c)-H_{20}(v)\|_\infty
 \le \sum_{a\ge0}12(1+5a)\rho^a\|c-v\|_-
    +\sum_{a>20}12(1+5a)\rho^a\|v\|_-
 <0.0002.
\end{equation}
This proves the strict bound for the normal entry. The vanishing
gradient implies constancy on the curve, completing the proof.
\end{proof}

\section{\texorpdfstring{Equivalent formulations of the planar problem for $2<p<3$}{Equivalent formulations of the planar problem for 2<p<3}}\label[appendix]{di:section}
We return to the question raised in \Cref{scope}. For each fixed $2<p<3$, we define admissibility as in \Cref{fr:section}, with $k_p$ in place of $k_3$. We show that the following assertions are equivalent.
\begin{enumerate}
\item Every pair $(H,c)$ is admissible.
\item $(0,c)$ is admissible for some $c\ne0$.
\item $(\operatorname{diag}(0,-1),0)$ is admissible.
\end{enumerate}
By the last paragraph of the proof of \Cref{roots}, assertion~\textup{(i)} suffices for the construction of \Cref{prop:build} with $p=d-2+q$. We emphasize the sign in assertion~\textup{(iii)}. The hypothesis of \Cref{fr:result} involves the matrix $\operatorname{diag}(0,1)$.

\subsection{Removing the first moment}
We assume the second condition. The exponent is fixed, and all uses
of openness below are direct consequences of \Cref{lay:invert}.
We fix $2<p<3$ and a witness for $(0,c)$ with $c\ne0$.
By rotation and multiplication by a positive constant take
$c=e_1$. We use two translates of this fixed family of curves
and its exterior measure. The separation tends to infinity.
This makes the Hessian from the other family tend to zero,
although its first moment is nonzero.

For $i\in\{+1,-1\}$ set $z_i=i R e_1/2$, with $R$ large.
We write $D_i$ for a copy of the original functional in local
coordinates with variable densities and the original exterior
measure. Prescribe the original component masses in each copy,
so $D_i1=0$. Let $P$ be a fixed smooth probability on one
of the curves and put
\begin{equation}
 E_i=D_i-\frac{2i}{R} P,\qquad
 Tf=\sum_{i=\pm1} E_i^Y f(z_i+Y).
\end{equation}
The total mass vanishes, and $TX=0$ is exactly
\begin{equation}\label{di:moment}
 D_+ X+D_- X=2e_1.
\end{equation}
The two translates, including their exterior measures, are disjoint
for large $R$. Let $l\in\mathbb R^2$ be variable, and write
\begin{equation}
 B_i(X)=E_{-i}^Y k_p(z_i-z_{-i}+X-Y).
\end{equation}
With two more unknown vectors $l_i$, impose
\begin{equation}\label{di:gradient}
 l+R^{2-p}\nabla B_i(0)=R^{2-p}l_i .
\end{equation}
On each local family impose the constant traces and zero normal
derivatives of
\begin{equation}\label{di:trace}
 E_i^Y k_p(X-Y)+l_i\cdot X+
 B_i(X)-B_i(0)-\nabla B_i(0)\cdot X.
\end{equation}
In view of \eqref{di:gradient}, these are the equations for the
potential of $T$ with linear term $R^{p-2}l\cdot X$, up to
additive constants.

The following estimates hold on fixed neighborhoods of the
curves, uniformly on bounded sets of coefficients in the input
spaces of \Cref{lay:invert} with $s=2$. For the linear parts the bounds also hold in
operator norm on the subspaces preserving the component masses.
Taylor expansion in $Y$ gives
\begin{align}
 R^{2-p}\nabla B_i(0)
 &=2e_1-D^2 k_p(e_1)D_{-i}X+O(R^{-1}),\\
 B_i(X)-B_i(0)-\nabla B_i(0)\cdot X
 &=O(R^{p-3}).
\end{align}
Indeed, set $Z=iRe_1$. Since $E_{-i}1=2i/R$ and $E_{-i}Y=D_{-i}Y+O(R^{-1})$, Taylor's formula gives
\begin{align}
 \nabla B_i(0)
 &=\frac{2i}{R}\nabla k_p(Z)-D^2k_p(Z)E_{-i}Y+O(R^{p-3})\notag\\
 &=R^{p-2}\big(2e_1-D^2k_p(e_1)D_{-i}Y\big)+O(R^{p-3}).
\end{align}
For the remainder after subtraction of the affine part, we use
\begin{align}
 D^2B_i(X)
 &=\frac{2i}R D^2k_p(Z+X)\notag\\
 &\quad+E_{-i}^Y\big(D^2k_p(Z+X-Y)-D^2k_p(Z+X)\big).
\end{align}
The first term is $O(R^{-1}R^{p-2})$. For the second, the expression in parentheses and its first derivatives in $Y$ are $O(R^{p-3})$ on the fixed support by $|D^3 k_p|\le C R^{p-3}$ there. Each further $X$ derivative gains a factor $R^{-1}$. Thus the identity
\begin{equation}
 B_i(X)-B_i(0)-\nabla B_i(0)\cdot X
 =\int_0^1(1-t)X^\top D^2B_i(tX)X\ud t
\end{equation}
gives the asserted estimate in every fixed smooth norm. The contribution of $-2iP/R$ in the self-interaction tends to zero in the trace spaces by \Cref{lay:invert}.

Writing $H=D^2k_p(e_1)=\operatorname{diag}(p-1,1)$, we obtain from \eqref{di:gradient} and \eqref{di:moment} in the limit
\begin{equation}
 l+2e_1-HD_-X=l+2e_1-HD_+X=0,\qquad D_+X+D_-X=2e_1 .
\end{equation}
Subtracting the first two equations gives $D_+X=D_-X$ since $H$ is invertible. Consequently $D_\pm X=e_1$ and $l=He_1-2e_1$. The same subtraction and addition solve the system for arbitrary right-hand sides.
With the first moments thus prescribed, the two systems
\eqref{di:trace} are independent copies of the original
invertible trace problem with unknown linear terms $l_i$.
This also solves the limiting system with arbitrary right
sides. The mass constraints may be imposed first by subtracting
fixed smooth functions of the required integrals. Hence, this
is an invertible system on the fixed subspaces used in the
estimates above.

Since $R^{2-p}$ and $R^{p-3}$ both tend to zero, perturbation
of the bounded inverse gives exact solutions for large finite
$R$. Their normal Hessians converge uniformly to those of
the original witness by the third-derivative estimate above.
Smoothness follows from \Cref{lay:invert} on the actual
union of curves. The exterior measure is the sum of two
positive translates. We have proved admissibility of $(0,0)$.
Openness gives a neighborhood of this pair, and multiplication
of all coefficients, including the exterior measure, by the
same positive constant gives every pair. This proves
the implication from the second condition to the first.

\subsection{The negative rank-one matrix}
We set $\alpha=p-2\in(0,1)$. We prove the implication from the
third condition to the first.
\begin{proposition}\label[proposition]{mix-rankone}
If $(\operatorname{diag}(0,-1),0)$ is admissible at $p$, then
every pair $(H,c)$ is admissible at $p$.
\end{proposition}

The first moment issue in passing to small curves is avoided
by using only sites with zero dipoles. The main step is a
one-dimensional approximation. We give the details since
weak convergence of the approximation alone would give
no sign at the outermost sites.

\begin{proof}
Admissibility is open at fixed $p$ by the bounded inverse
for the trace equations in \Cref{lay:invert}.
It is invariant under orthogonal transformations and multiplication
of both entries by a common positive scalar. If $(H',0)$ is
admissible and
\begin{equation}
 H'=H-\sum_j b_j D^2 k_p(u_j),\qquad
 |u_j|=1,\quad b_j\ge0,
\end{equation}
then $(H,0)$ is admissible. Indeed, put a site at zero carrying
mass $\sum_j b_j$ and put mass $b_j/2$ at each of $\pm u_j$
in the exterior measure. The gradient is zero at the site
and the smooth Hessian is $H'$. We apply the one-site version of
\Cref{lay:promote}. In particular, the hypothesis gives
admissibility with zero first moment for
\begin{equation}\label{mix-matrix}
 H=\operatorname{diag}\left(h,\frac{h}{1+\alpha}-d\right),
 \qquad d>0,\quad h\ge-\epsilon d,
\end{equation}
for some $\epsilon>0$. For $-\epsilon d\le h\le0$ use openness
after division by $d$. For $h>0$ subtract
$h D^2 k_p(e_1)/(1+\alpha)$.

We consider the probability on the horizontal line given by
\begin{equation}
 \nu(\ud y)=C_p(1+y^2)^{-(p+2)/2}\ud y.
\end{equation}
It has finite $p$th moment. It satisfies
\begin{equation}\label{mix-student}
 \int|x-y|^p\ud\nu(y)=(1+x^2)^{p/2},\qquad
 \int y^2\ud\nu(y)=\frac1{p-1}.
\end{equation}
For the first identity put $x=\tan u$, $y=\tan v$,
$|u|,|v|<\pi/2$. The integral becomes
\begin{equation}
 C_p(\cos u)^{-p}\int_{-\pi/2}^{\pi/2}|\sin(u-v)|^p\ud v
 = C_p(\cos u)^{-p}\int_{-\pi/2}^{\pi/2}\cos^p v\ud v
 = (\cos u)^{-p}.
\end{equation}
For the second identity integrate the derivative of
$y(1+y^2)^{-p/2}$ on the real line.

For $N\ge1$ minimize
\begin{equation}
 \frac12\iint k_p(x-y)\ud(\eta-\nu)(x)\ud(\eta-\nu)(y)
 \quad\text{over}\quad
 \eta=\frac1{2N}\sum_{i=1}^N(\delta_{x_i}+\delta_{-x_i}).
\end{equation}
Here the same notation $k_p$ denotes its restriction to the line.
Repeated points are allowed. For a real signed measure $\zeta$
with zero mass, zero first moment and finite absolute $p$th
moment, the corresponding quadratic form is a positive constant
times
\begin{equation}
 \int_\R |\widehat\zeta(\xi)|^2|\xi|^{-1-p}\ud\xi .
\end{equation}
Indeed, integrate $\cos(\xi x)-1+(\xi x)^2/2$ against the same
weight, using nonnegativity, scaling and $2<p<4$. This gives
a positive multiple of $|x|^p$, and Fubini is justified by
the moment hypothesis. Both polynomial terms cancel in the
quadratic form. The form therefore vanishes only for $\zeta=0$
by uniqueness of the Fourier transform.

For fixed $N$ the minimum is attained. If
$R=\max_i|x_i|\to\infty$, divide all positions by $R$
and the objective by $R^p$. On a subsequence the rescaled
positions converge, at least one of them of absolute value one.
The rescaled $\nu$ tends to $\delta_0$ in $p$th mean.
Thus, the rescaled objective has a strictly positive limit by
the preceding identity, proving coercivity. The minimum tends
to zero as $N\to\infty$. For a direct bound use independent
samples from $\nu$ and their reflections as competitors.
In expectation the terms from distinct pairs cancel against the
corresponding fraction of the target interaction, leaving $O(1/N)$
by the finite $p$th moment.

We write $\eta_N$ for a minimizer. We define
\begin{equation}
 U(x,y)=\int k_p((x-t,y))\ud\eta_N(t)
       -\tfrac12\big(k_p((x,y-1))+k_p((x,y+1))\big).
\end{equation}
By \eqref{mix-student} its restriction to $y=0$ is the one-dimensional
discrepancy potential. The first variation in each $x_i$ gives
$U_x(x_i,0)=0$, and $U_y(x_i,0)=0$ by reflection. The second
variation gives
\begin{equation}\label{mix-pair}
 h_i:=U_{xx}(x_i,0)\ge-\frac{(1+\alpha)|2x_i|^\alpha}{2N}.
\end{equation}
Indeed, for an empirical energy the second derivative along
velocities $v_j$ of particles of masses $m_j$ is
\begin{equation}
 \sum_j m_j U_{xx}(x_j,0)v_j^2-
 \sum_{j,k}m_jm_k k_p''(x_j-x_k)v_jv_k .
\end{equation}
Only the two particles of the selected pair move, with velocities
$1,-1$. Their self terms vanish since $k_p''(0)=0$.
The formula remains valid at coincident positions.

Let $R=\max_i|x_i|$ for this minimizer. The case $R=0$ contradicts
\eqref{mix-pair}, since $U_{xx}(0,0)=-1$ then.
The equation $U_x(R,0)=0$, divided by $R^{1+\alpha}$, gives
\begin{equation}
 \int\frac{(1-t/R)^{1+\alpha}+(1+t/R)^{1+\alpha}}2\ud\eta_N(t)
       =(1+R^{-2})^{\alpha/2}\le1+\frac{\alpha}{2R^2}.
\end{equation}
For $|v|\le1$ the average of $(1\pm v)^{1+\alpha}$ is at least
$1+(1+\alpha)\alpha v^2/2$. Indeed, all higher even
coefficients are nonnegative, and continuity gives the endpoint
bounds. Consequently
\begin{equation}
 (1+\alpha)\int t^2\ud\eta_N(t)\le 1 .
\end{equation}
In particular, the minimizers are tight. Every weak limit equals
$\nu$ by the Fourier formula, Fatou's lemma and the vanishing
objective. Lower semicontinuity of the second moment and
\eqref{mix-student} now imply
\begin{equation}
 \int t^2\ud\eta_N(t)\longrightarrow\frac1{1+\alpha}.
\end{equation}
For $M>0$ the contribution from the outermost pair gives
\begin{equation}
 \frac{R^2}{N}
 \le \frac{M^2}{N}
      +\int t^2\ud\eta_N(t)-\int\min(t^2,M^2)\ud\eta_N(t).
\end{equation}
We take the upper limit in $N$, then send $M$ to infinity,
to get $R^2/N\to0$.

At every site the mixed derivative vanishes, and direct
differentiation yields
\begin{equation}
 U_{yy}(x_i,0)=\frac{h_i}{1+\alpha}-d_i,\qquad
 d_i=\frac{\alpha(2+\alpha)}{1+\alpha}(1+x_i^2)^{\alpha/2-1}.
\end{equation}
For the contribution from each point on the line the two
diagonal entries have ratio $1+\alpha$. For the exterior
pair the difference of the second entry and $1/(1+\alpha)$
times the first is $d_i$ before subtraction. By \eqref{mix-pair},
\begin{equation}
 \max_i\frac{(-h_i)_+}{d_i}\le C_p\frac{1+R^2}{N}\longrightarrow0 .
\end{equation}
Thus, for all sufficiently large $N$ every pair consisting of
a site Hessian and zero first moment is admissible by
\eqref{mix-matrix}. Combine repeated sites, which changes
none of the equations because $D^2 k_p(0)=0$. The functional
consisting of $\eta_N$ on the line minus the exterior pair
has zero mass, zero first moment and no dipoles.
\Cref{lay:promote} proves admissibility at $(0,0)$.
By openness a neighborhood of $(0,0)$ is admissible. Positive
homogeneity gives every pair.
\end{proof}

\subsection{A restriction on collinear sites}
\label{mix-collinear}

Here $2<p<3$ and $\alpha=p-2$. We include an obstruction
to improving the last argument using only sites on one line.
\begin{proposition}
Let a signed functional consist of real masses at finitely many
sites $(x_i,0)$ on a line, with no dipoles, minus a nonnegative
compactly supported measure. We assume it has mass and first moments
zero. Suppose also that the subtracted measure is invariant under
reflection about the line. Then at some site the Hessian of the
$k_p$-potential is negative semidefinite. In particular, for every
$\lambda>0$, if an incoming quadratic matrix $H$ satisfies
\begin{equation}
 \lambda_{\min}(H)+\lambda\lambda_{\max}(H)\le0,
\end{equation}
the same inequality holds for the resulting Hessian at some site.
No gradient assumption is needed.
\end{proposition}

\begin{proof}
For each subtracted mass at $(a,b)$ distribute it instead along
the line according to the law of $a+|b|Y$, where $Y$ has law
$\nu$ in \eqref{mix-student}. Formula \eqref{mix-student} shows that
the potential on the line is unchanged. The resulting signed
measure $D$ on the line still has mass and first moment zero,
and has finite absolute second moment. We put
\begin{equation}
 m(x)=\int|x-y|^\alpha\ud D(y).
\end{equation}
The Hessian of the original potential at $(x,0)$ has entries
\begin{equation}
 (1+\alpha)m(x),\qquad 0,\qquad
 m(x)-\frac{\alpha(2+\alpha)}{1+\alpha}
       \int b^2((x-a)^2+b^2)^{\alpha/2-1}\ud\eta(a,b)
\end{equation}
in the $11,12,22$ positions, where $\eta$ denotes the original
subtracted measure and the integrand is zero for $b=0$.
This follows by the same differentiation as in the preceding proof.
It suffices to show that $m(x_i)\le0$ for some $i$.

We supply the minimum principle in the required form.
The function $m$ is globally $\alpha$-H\"older and tends to zero
at infinity, by cancellation of mass and domination by $|y|^\alpha$
after subtracting $|x|^\alpha$. In fact, $m\in L^1(\R)$ and
$\int m=0$. To see this, integrate against $D$ the expression
\begin{equation}
 R(x,y)=|x-y|^\alpha-|x|^\alpha+
     \alpha y\operatorname{sgn}(x)|x|^{\alpha-1}.
\end{equation}
For $|x|\le2|y|$, scaling and $\alpha>0$ give $\int_{|x|\le2|y|}|R(x,y)|\ud x\le C|y|^{1+\alpha}$. On the complement, Taylor's formula gives
\begin{equation}
 \int_{|x|>2|y|}|R(x,y)|\ud x
 \le C|y|^2\int_{2|y|}^\infty x^{\alpha-2}\ud x\le C'|y|^{1+\alpha}
\end{equation}
for $y\ne0$. For $L>2|y|$ the odd term integrates to zero and
\begin{equation}
 \int_{-L}^L R(x,y)\ud x
 =\frac{(L+y)^{1+\alpha}+(L-y)^{1+\alpha}-2L^{1+\alpha}}{1+\alpha}
 =O(|y|^2L^{\alpha-1})\longrightarrow0 .
\end{equation}
Since $D$ has finite absolute second moment and $\alpha<1$, Fubini's theorem gives $m\in L^1$ and $\int m=0$.

Using $\widehat f(\xi)=\int e^{-ix\xi}f(x)\ud x$, the identity
\begin{equation}
 |x|^\alpha=c_\alpha\int_\R (1-\cos(x\xi))|\xi|^{-1-\alpha}\ud\xi,
 \qquad c_\alpha>0,
\end{equation}
gives $\widehat m=-2\pi c_\alpha |\xi|^{-1-\alpha}\widehat D$
almost everywhere. Indeed, the cosine formula can be integrated
against $D$ by absolute convergence for each $x$, and the resulting
Fourier integrand is integrable by
$\widehat D(\xi)=O(|\xi|^2)$ at zero.
For a smooth nonnegative mollifier $\chi_\epsilon$ supported on
$[-\epsilon,\epsilon]$, let $u=m*\chi_\epsilon$. Then
\begin{equation}
 \int_\R\frac{2u(x)-u(x+t)-u(x-t)}{|t|^{2+\alpha}}\ud t
 =-C_\alpha (D*\chi_\epsilon)(x),\qquad C_\alpha>0.
\end{equation}
In fact, insert the Fourier representation of $u$. The multiplier
on the left is a positive constant times $|\xi|^{1+\alpha}$ by
scaling, and absolute integrability after taking the symmetric
difference follows from rapid decay of $\widehat\chi_\epsilon$.

If $m>0$ at every site, the zero integral forces a negative
value somewhere. For all small $\epsilon$ the mollifications
are positive within distance $2\epsilon$ of each site and
have a strictly negative global minimum, since they converge
uniformly and vanish at infinity. At a point of minimum the
last integral is strictly negative. But the positive part of
$D$ is carried on the sites, so the right side is nonnegative
there, a contradiction. This proves the desired sign. For the
last assertion use monotonicity of both extremal eigenvalues
under addition of a negative semidefinite matrix.
\end{proof}

\section{Entropy estimates for Gaussian-type targets}\label[appendix]{gproof}
\subsection{Gaussian form coercivity}\label{sec:supp-gaussian-forms}

We prove \Cref{thm:gaussian-form-convergence,cor:gaussian-compact-perturbation,cor:gaussian-sobolev-perturbation}. Throughout this section,
\begin{equation}\label{eq:supp-gaussian-parameters}
 d\ge1,\qquad 0<q<2,\qquad d+q>2,\qquad
 s=2-q,\qquad \alpha=\frac{d+q}{2},\qquad \kappa_q=q(d+q-2).
\end{equation}
We use the Fourier transform with phase $e^{-2\pi i x\cdot\xi}$, and $\dm^\beta$ denotes the multiplier $|2\pi\xi|^\beta$. For a finite real signed measure of zero mass and finite $q$th absolute moment,
\begin{equation}\label{eq:supp-energy-fourier}
 \mathcal E_q(\eta)=-\frac12\iint|x-y|^q\ud\eta(x)\ud\eta(y)
 =C^{\mathrm E}_{d,q}\int|2\pi\xi|^{-d-q}|\widehat\eta(\xi)|^2\ud\xi,
\end{equation}
where
\begin{equation}
 C^{\mathrm E}_{d,q}
 =q2^{d+q-2}\pi^{d/2}\frac{\Gamma((d+q)/2)}{\Gamma(1-q/2)}.
\end{equation}
For a globally Lipschitz field $B$, set
\begin{equation}\label{eq:supp-form-definition}
 Q_B(\eta)=\frac12\iint(B(x)-B(y))\cdot\nabla K(x-y)\ud\eta(x)\ud\eta(y),
 \qquad K(x)=-|x|^q.
\end{equation}
The integrand has the continuous value zero on the diagonal and is bounded in absolute value by $q\operatorname{Lip}(B)|x-y|^q$.

The Riesz form has the normalization
\begin{equation}\label{eq:supp-riesz-fourier}
 \mathscr R_s(\eta)=C^{\mathrm R}_{d,s}\int|2\pi\xi|^{s-d}|\widehat\eta(\xi)|^2\ud\xi,
 \qquad C^{\mathrm R}_{d,s}=2^{d-s}\pi^{d/2}
 \frac{\Gamma((d-s)/2)}{\Gamma(s/2)}.
\end{equation}
When $\iint|x-y|^{-s}\ud|\eta|(x)\ud|\eta|(y)<\infty$, this equals the physical integral $\iint|x-y|^{-s}\ud\eta(x)\ud\eta(y)$. To check the constant, use
\begin{equation}
 |x|^{-s}=\frac1{\Gamma(s/2)}\int_0^\infty u^{s/2-1}e^{-u|x|^2}\ud u
\end{equation}
and $\widehat{e^{-u|\cdot|^2}}(\xi)=(\pi/u)^{d/2}e^{-\pi^2|\xi|^2/u}$. The substitution $v=\pi^2|\xi|^2/u$ gives \eqref{eq:supp-riesz-fourier}. For smooth compact tests, the physical absolute integrability justifies the Gaussian representation, and the nonnegative Fourier quadratic forms pass to the limit by monotone convergence. Approximation gives the same identity for the densities considered below. In particular,
\begin{equation}\label{eq:supp-normalization-identity}
 \kappa_q C^{\mathrm R}_{d,2-q}=2C^{\mathrm E}_{d,q},\qquad
 -\Delta K=\kappa_q|\cdot|^{-s}.
\end{equation}

\subsubsection{Relative entropy}

Let
\begin{equation}\label{eq:supp-potential}
 V(x)=\frac12(x-m)^TA(x-m)+W(x),\qquad
 \mu=Z^{-1}e^{-V},
\end{equation}
with the hypotheses of \Cref{thm:gaussian-form-convergence}. Positive definiteness of $A$, subquadraticity of $W$, and the Lipschitz bound for $\nabla W$ give
\begin{equation}\label{eq:supp-potential-bounds}
 c|x|^2-C\le V(x),\qquad |V(x)|\le C(1+|x|^2),\qquad
 |\nabla V(x)|\le C(1+|x|)
\end{equation}
for some $c>0$. Thus $0<Z<\infty$, the target belongs to every $L^p$, and it has all polynomial moments and a positive Gaussian exponential moment. Also $\nabla\mu=-\mu\nabla V$, and both $\mu$ and its gradient have Gaussian decay, with a linear factor allowed for the gradient.

Write
\begin{equation}
 \eta_t=\rho_t-\mu,\qquad E(t)=\mathcal E_q(\eta_t),\qquad
 v_t=-\nabla K*\eta_t,\qquad D(t)=\int|v_t|^2\ud\rho_t,
\end{equation}
and let $H(t)=\int\rho_t\log(\rho_t/\mu)\ud x$. The source satisfies the second-moment hypotheses of the main paper. In particular, for every finite $T$, a finite exponent $p_0>d/(d+q-2)$ can be chosen such that
\begin{equation}\label{eq:supp-finite-time-bounds}
 \sup_{0\le t\le T}\bigl(\|\rho_t\|_{L^{p_0}}+\mathcal M_2(\rho_t)\bigr)<\infty,
 \qquad \int_0^T D(t)\ud t<\infty.
\end{equation}
If the admissible exponent is infinity, the finite-exponent bound follows by interpolation with $L^1$. The last estimate is the energy identity of \cite[Proposition~3.8]{RSW}.

\begin{lemma}[Entropy identity]\label[lemma]{lem:supp-entropy-identity}
The relative entropy is finite and locally absolutely continuous, and
\begin{equation}\label{eq:supp-entropy-identity}
 H(t)+\int_0^t\bigl[\kappa_q\mathscr R_s(\eta_\tau)
                   +Q_{\nabla V}(\eta_\tau)\bigr]\ud\tau=H(0)
 \qquad(t\ge0).
\end{equation}
\end{lemma}

\begin{proof}
For $f\in L^1\cap L^{p_0}$, H\"older's inequality on the unit ball gives
\begin{equation}\label{eq:supp-riesz-potential-bound}
 \||\cdot|^{-s}*|f|\|_{L^\infty}
 \le C_{d,s,p_0}(\|f\|_{L^1}+\|f\|_{L^{p_0}}),
 \qquad sp_0'<d.
\end{equation}
The kernel is bounded outside the unit ball. Therefore all the inverse interactions below are absolutely convergent and locally bounded in time.

Put $F=-\nabla K=q x|x|^{q-2}$. Its distributional derivative agrees with the usual derivative off zero, since the boundary term on a sphere of radius $\varepsilon$ is $O(\varepsilon^{d+q-2})$. Hence
\begin{equation}
 DF(x)=q|x|^{q-2}I+q(q-2)|x|^{q-4}x\otimes x,
 \qquad \Div F=\kappa_q|x|^{-s}.
\end{equation}
The bound \eqref{eq:supp-riesz-potential-bound} makes $Dv_t$ bounded uniformly on finite time intervals. These derivatives are jointly continuous. Indeed, the contribution from $|x-y|<\varepsilon$ is uniformly bounded by $C_T\varepsilon^{d/p_0'-s}$, and the contribution from $|x-y|>R$ is bounded by $CR^{-s}$. Between these regions, smooth cutoffs and narrow continuity give the assertion. This also identifies the continuous convolution as the spatial derivative of $v_t$.

The velocity itself is bounded on finite intervals. When $q\le1$, use the local $L^{p_0}$ estimate for $F$ and its boundedness away from zero. When $q>1$, the elementary inequality
\begin{equation}
 |F(x)-F(y)|\le C_q|x-y|^{q-1}
\end{equation}
and zero mass give
\begin{equation}
 |v_t(x)|=\left|\int[F(x-y)-F(x)]\ud\eta_t(y)\right|
 \le C_q\int|y|^{q-1}\ud(\rho_t+\mu)(y).
\end{equation}
The right side is uniformly bounded by \eqref{eq:supp-finite-time-bounds}. The H\"older inequality for $F$ follows from its derivative bound when the segment remains away from zero, and from homogeneity otherwise. The same estimates give joint continuity of $v$.

The characteristic map $X_t$ is consequently a $C^1$ spatial diffeomorphism on each finite time interval. Its positive Jacobian satisfies
\begin{equation}\label{eq:supp-characteristic-jacobian}
 \log J_t(x)=\int_0^t\Div v_\tau(X_\tau(x))\ud\tau,
 \qquad \rho_t(X_t(x))J_t(x)=\rho_0(x)
\end{equation}
almost everywhere. The divergence is bounded on finite intervals. The initial Boltzmann entropy is absolutely integrable: its positive part is controlled by $\rho_0^{p_0}$, while
\begin{equation}
 f\log f\ge-|x|^2f-e^{-|x|^2}/e
\end{equation}
controls its negative part. This inequality follows from $z\log z\ge-e^{-1}$ with $z=f e^{|x|^2}$. Changing variables in \eqref{eq:supp-characteristic-jacobian}, with $0\log0=0$, now yields
\begin{equation}\label{eq:supp-boltzmann-balance}
 \operatorname{Ent}(\rho_t)-\operatorname{Ent}(\rho_0)
 =-\int_0^t\int\rho_\tau\Div v_\tau\ud x\ud\tau.
\end{equation}
It also proves absolute integrability of the entropy at every finite time.

The potential term is locally absolutely continuous. In fact, the chain rule along characteristics is integrable because
\begin{equation}
 \int_0^T\int|\nabla V|\,|v_t|\ud\rho_t\ud t
 \le C\left(\int_0^T(1+\mathcal M_2(\rho_t))\ud t\right)^{1/2}
       \left(\int_0^TD(t)\ud t\right)^{1/2}<\infty.
\end{equation}
For $I_s(f,g)=\iint|x-y|^{-s}f(x)g(y)\ud x\ud y$, we obtain
\begin{equation}\label{eq:supp-entropy-before-cancellation}
 H'(t)=-\kappa_q\bigl[I_s(\rho_t,\rho_t)-I_s(\rho_t,\mu)\bigr]
       +\int\nabla V\cdot v_t\ud\rho_t
\end{equation}
for almost every $t$.

Using $\nabla\mu=-\mu\nabla V$, integration by parts gives
\begin{equation}\label{eq:supp-target-cancellation}
 \int\nabla V\cdot v_t\ud\mu
 =\int\mu\Div v_t\ud x
 =\kappa_q\bigl[I_s(\rho_t,\mu)-I_s(\mu,\mu)\bigr].
\end{equation}
To justify this on the whole space, insert a cutoff at radius $R$; its error tends to zero by the Gaussian decay of $\mu$ and the finite-time velocity bound. Finally, oddness of $F$ gives
\begin{equation}\label{eq:supp-entropy-symmetrization}
 \int\nabla V\cdot v_t\ud\eta_t
 =\frac12\iint(\nabla V(x)-\nabla V(y))\cdot F(x-y)
     \ud\eta_t(x)\ud\eta_t(y)
 =-Q_{\nabla V}(\eta_t).
\end{equation}
The unsymmetrized integral is absolutely convergent. For $q\le1$, the convolution of $|F|$ with $\rho_t+\mu$ is bounded, and $\nabla V$ grows at most linearly. For $q>1$, use $|F(x-y)|\le C_q(|x|^{q-1}+|y|^{q-1})$ and the second moments. The symmetrized kernel is bounded by $q\operatorname{Lip}(\nabla V)|x-y|^q$. Thus Fubini is justified. Combining \eqref{eq:supp-entropy-before-cancellation}--\eqref{eq:supp-entropy-symmetrization} and integrating proves the lemma.
\end{proof}

\begin{lemma}[Extension of the form inequalities]\label[lemma]{lem:supp-form-approximation}
Either form inequality in \Cref{thm:gaussian-form-convergence}, assumed on real smooth compactly supported zero-mass densities, holds for $\rho_t-\mu$ at every finite time.
\end{lemma}

\begin{proof}
Fix a time. Approximate each probability density separately, first by its normalized restriction with a smooth compact cutoff and then by convolution with a nonnegative compactly supported smooth approximate identity. A diagonal sequence converges in $L^{p_0}$ and $L^1(1+|x|^q)$, with bounded $L^{p_0}$ norms. Subtracting the two approximations gives admissible zero-mass tests.

The energy and commutator integrals converge by the $|x-y|^q$ bound and weighted $L^1$ convergence. For the inverse interaction,
\begin{align}
 |I_s(f_n,g_n)-I_s(f,g)|
 &\le\|f_n-f\|_1\||\cdot|^{-s}*g_n\|_\infty\notag\\
 &\quad+\|g_n-g\|_1\||\cdot|^{-s}*f\|_\infty\longrightarrow0
\end{align}
by \eqref{eq:supp-riesz-potential-bound}. This applies to each self and cross term. Every term in the assumed form inequality therefore passes to the limit.
\end{proof}

\subsubsection{Moment bounds and decay}

\begin{proof}[Proof of \Cref{thm:gaussian-form-convergence}]
Under the first coercivity hypothesis, the preceding lemmas give
\begin{equation}\label{eq:supp-riesz-entropy-bound}
 H(t)+\gamma\int_0^t\mathscr R_s(\eta_\tau)\ud\tau\le H(0).
\end{equation}
Relative entropy is nonnegative, so $H(t)\le H(0)$ and the required inverse-energy integral is bounded by $H(0)/\gamma$.

Choose $\beta>0$ such that $B_\beta=\int e^{\beta|x|^2}\ud\mu<\infty$. Nonnegativity of relative entropy with respect to $B_\beta^{-1}e^{\beta|x|^2}\mu$ gives
\begin{equation}\label{eq:supp-entropy-moment-bound}
 \beta\mathcal M_2(\rho_t)\le H(t)+\log B_\beta.
\end{equation}
All terms are finite by \Cref{lem:supp-entropy-identity}. Hence
$\mathcal M_2(\rho_t)+\mathcal M_2(\mu)\le M$ for some fixed $M>0$.

For any two probabilities satisfying this moment bound, zero mass gives
\begin{equation}
 |\widehat{\rho-\mu}(\xi)|
 \le2\pi|\xi|\int|x|\ud(\rho+\mu)(x)
 \le C\sqrt M|\xi|.
\end{equation}
Split \eqref{eq:supp-energy-fourier} at $|2\pi\xi|=L$. On the two regions we have, respectively,
\begin{align}
 \int_{|2\pi\xi|\le L}|2\pi\xi|^{-d-q}|\widehat{\rho-\mu}(\xi)|^2\ud\xi
 &\le CM\int_0^L r^{1-q}\ud r=\frac{CM}{2-q}L^{2-q},\\
 \int_{|2\pi\xi|> L}|2\pi\xi|^{-d-q}|\widehat{\rho-\mu}(\xi)|^2\ud\xi
 &\le L^{-2}\int |2\pi\xi|^{s-d}|\widehat{\rho-\mu}(\xi)|^2\ud\xi .
\end{align}
Thus by \eqref{eq:supp-riesz-fourier},
\begin{equation}
 \mathcal E_q(\rho-\mu)
 \le C_{d,q}\left(ML^{2-q}+L^{-2}\mathscr R_s(\rho-\mu)\right).
\end{equation}
If $\mathscr R_s(\rho-\mu)>0$, take $L=(\mathscr R_s(\rho-\mu)/M)^{1/(4-q)}$. Then $ML^{2-q}=L^{-2}\mathscr R_s(\rho-\mu)$, which gives
\begin{equation}\label{eq:supp-energy-riesz-interpolation}
 \mathcal E_q(\rho-\mu)
 \le C_{d,q}M^{2/(4-q)}\mathscr R_s(\rho-\mu)^{(2-q)/(4-q)}.
\end{equation}
If the Riesz form vanishes, its Fourier representation and uniqueness of Fourier transforms give $\rho=\mu$, so the same conclusion holds.

Set $\theta=(2-q)/(4-q)$. Equations \eqref{eq:supp-riesz-entropy-bound} and \eqref{eq:supp-energy-riesz-interpolation} show that $E^{1/\theta}$ is integrable on the positive half-line. Since $E$ is nonincreasing,
\begin{equation}
 \frac t2E(t)^{1/\theta}\le\int_{t/2}^tE(\tau)^{1/\theta}\ud\tau\longrightarrow0.
\end{equation}
Thus $E(t)=o(t^{-\theta})$. The moment bound gives narrow compactness, and Fourier Fatou identifies every limit as $\mu$. Applying \cite[(A.11)]{RSW} proves the stated Wasserstein rates.

Under the second coercivity hypothesis, the same lemmas instead give
\begin{equation}\label{eq:supp-energy-entropy-bound}
 H(t)+c\int_0^tE(\tau)\ud\tau\le H(0).
\end{equation}
The moment bound \eqref{eq:supp-entropy-moment-bound} still applies. Nonnegativity and monotonicity yield
\begin{equation}
 \int_0^\infty E(t)\ud t\le H(0)/c,
 \qquad E(t)\le\min\{E(0),H(0)/(ct)\}\quad(t>0).
\end{equation}
Moreover $(t/2)E(t)\le\int_{t/2}^tE(\tau)\ud\tau\to0$. Narrow convergence and the Wasserstein rates follow as above.
\end{proof}

\subsubsection{Quadratic fields and perturbations}

\begin{lemma}[The anisotropic quadratic form]\label[lemma]{lem:supp-anisotropic-form}
Let $A$ be symmetric. For a real $\eta\in C_c^\infty(\R^d)$ with zero integral,
\begin{equation}\label{eq:supp-anisotropic-form}
 Q_{Ax}(\eta)=C^{\mathrm E}_{d,q}\int
 \left((d+q)\frac{\xi^TA\xi}{|\xi|^2}-\operatorname{tr}A\right)
 |2\pi\xi|^{-d-q}|\widehat\eta(\xi)|^2\ud\xi.
\end{equation}
Consequently $Q_{Ax}(\eta)\ge\lambda_A\mathcal E_q(\eta)$, where
$\lambda_A=(d+q)\lambda_{\min}(A)-\operatorname{tr}A$.
\end{lemma}

\begin{proof}
Push $\eta$ forward by $x\mapsto e^{tA}x$. Differentiating the physical energy at zero gives $Q_{Ax}(\eta)$. Its Fourier transform is $\widehat\eta(e^{tA}\xi)$, so differentiating the Fourier energy gives
\begin{equation}
 2C^{\mathrm E}_{d,q}\Real\int |2\pi\xi|^{-d-q}
 \overline{\widehat\eta(\xi)}(A\xi)\cdot\nabla\widehat\eta(\xi)\ud\xi.
\end{equation}
Integrate by parts between spheres of radii $\varepsilon$ and $R$. The inner boundary term is $O(\varepsilon^{2-q})$, since $\widehat\eta(\xi)=O(|\xi|)$; the outer term tends to zero by rapid decay. The differentiated integral is absolutely convergent by the same estimates. The divergence of $|2\pi\xi|^{-d-q}A\xi$ gives \eqref{eq:supp-anisotropic-form}. The lower bound follows from $\xi^TA\xi\ge\lambda_{\min}(A)|\xi|^2$.
\end{proof}

We will also need the commutator estimate on finite signed measures, with its physical interpretation.

\begin{lemma}[The physical form bound]\label[lemma]{lem:supp-physical-form-bound}
For a globally Lipschitz vector field $B$ with
$\dm^\alpha B\in L^{2d/(d+q-2)}$, one has
\begin{equation}\label{eq:supp-physical-form-bound}
 |Q_B(\nu)|\le C_{d,q}\left(\|DB\|_\infty+
 \|\dm^\alpha B\|_{L^{2d/(d+q-2)}}\right)\mathcal E_q(\nu)
\end{equation}
for every finite real zero-mass signed measure $\nu$ with finite $q$th absolute moment. Here the fractional derivative is an actual multiplier representative and $B$ is its globally Lipschitz representative.
\end{lemma}

\begin{proof}
For smooth compact zero-mass densities this is \cite[Proposition~4.15]{RSW}, together with \eqref{eq:supp-energy-fourier}; the factor $1/2$ is included in the constant. For a general signed measure, write $\nu=m(\rho-\sigma)$ using its Jordan decomposition, where $\rho,\sigma$ are probabilities in $\mathcal P_q$; the case $m=0$ is immediate. Approximate each probability by normalized compact restrictions and then compact smooth mollifications. The approximations converge narrowly with uniformly integrable $q$th moments. Both the energy kernel and the symmetrized commutator kernel are continuous and bounded by $C(|x|^q+|y|^q)$, the latter with its zero value on the diagonal. Their integrals therefore converge: first restrict to a bounded product, then control the complement by the uniform moment tails. Passing to the limit in the smooth estimate and multiplying by $m^2$ proves the assertion.
\end{proof}

\begin{lemma}[Compact finite regularity]\label[lemma]{lem:supp-compact-fractional-regularity}
If $B\in C_c^k(\R^d;\R^d)$ for an integer $k>\alpha$, then
$\dm^\alpha B\in L^{2d/(d+q-2)}$. For a family with fixed compact support and common bounds on derivatives through order $k$, this norm is uniformly bounded.
\end{lemma}

\begin{proof}
Write $\alpha=2j+\vartheta$, with $0\le\vartheta<2$, and set $g=(-\Delta)^jB$. If $\vartheta=0$, $g$ is continuous with compact support. Otherwise, $g\in C_c^1$ when $\vartheta<1$ and $g\in C_c^2$ when $\vartheta\ge1$. Componentwise,
\begin{equation}\label{eq:supp-fractional-difference}
 \dm^\vartheta g(x)=\frac{c_{d,\vartheta}}2
 \int\frac{2g(x)-g(x+h)-g(x-h)}{|h|^{d+\vartheta}}\ud h,
\end{equation}
where the positive constant is fixed by the Fourier multiplier $|2\pi\xi|^\vartheta$. The multiplier identity for smooth compact functions follows by applying the difference to Fourier exponentials, then rotating and scaling $h$.

For $|h|\le1$, the numerator is bounded by $C|h|$ if $\vartheta<1$ and by $C|h|^2$ if $\vartheta\ge1$. For $|h|>1$, boundedness of $g$ suffices. Thus \eqref{eq:supp-fractional-difference} is uniformly bounded. Outside twice a ball containing the support of $g$, it is bounded by $C\|g\|_1|x|^{-d-\vartheta}$. These estimates prove the claimed $L^r$ membership for $r=2d/(d+q-2)$ and its uniform version.

To identify the multiplier at finite regularity, mollify $B$ with compact smooth kernels. The derivatives used above converge uniformly and have common compact support. The same local and far bounds imply convergence of \eqref{eq:supp-fractional-difference} in $L^r$. The Fourier multiplier identities pass to distributions, so the resulting function is the required representative of $\dm^\alpha B$.
\end{proof}

\begin{proof}[Proof of \Cref{cor:gaussian-compact-perturbation}]
Apply \Cref{lem:supp-compact-fractional-regularity} to $B=\nabla W$. The hypothesis $k>1+\alpha$ gives the necessary regularity, and \Cref{lem:supp-physical-form-bound} yields
\begin{equation}
 |Q_{\nabla W}(\eta)|\le\mathcal C_{d,q}(W)\mathcal E_q(\eta).
\end{equation}
The constant field $-Am$ has zero form. Hence \Cref{lem:supp-anisotropic-form} gives
\begin{equation}\label{eq:supp-perturbation-gap}
 \kappa_q\mathscr R_s(\eta)+Q_{\nabla V}(\eta)
 \ge\kappa_q\mathscr R_s(\eta)
   +\bigl(\lambda_A-|\varepsilon|\mathcal C_{d,q}(W)\bigr)\mathcal E_q(\eta).
\end{equation}
If the last coefficient is nonnegative, the first part of \Cref{thm:gaussian-form-convergence} applies with $\gamma=\kappa_q$. If it is positive, the second part also applies with that coefficient as $c$.
\end{proof}

\begin{proof}[Proof of \Cref{cor:gaussian-sobolev-perturbation}]
Let $\ell>d/2+2$. Fourier Cauchy--Schwarz shows that $|\xi|^j\widehat W\in L^1$ for $j=0,1,2$, since $2\ell>d+2j$. Fourier inversion therefore gives the unique bounded $C^2$ representative and
\begin{equation}
 \|D^2W\|_\infty\le C_{d,\ell}\|W\|_{H^\ell}.
\end{equation}
In particular, $\nabla W$ is globally Lipschitz and boundedness implies $W=o(|x|^2)$.

Set $\beta=1-q/2\in(0,1)$. Then $d>2\beta$ and
\begin{equation}
 \alpha+1+\beta=d/2+2,\qquad
 \frac{2d}{d-2\beta}=\frac{2d}{d+q-2}.
\end{equation}
For $u=\dm^\alpha\nabla W$, the Fourier definition gives $u\in H^\beta$. The homogeneous Sobolev inequality, or equivalently the Hardy--Littlewood--Sobolev inequality \cite[Theorem~4.3]{LiebLoss}, gives
\begin{equation}
 \|\dm^\alpha\nabla W\|_{L^{2d/(d+q-2)}}
 \le C_{d,q}\|\dm^{\beta}u\|_2
 =C_{d,q}\|\dm^{d/2+2}W\|_2
 \le C_{d,q,\ell}\|W\|_{H^\ell}.
\end{equation}
The equality uses the Euclidean norm on the vector multiplier. The inequality extends from compact smooth approximations to $u$: approximation in $H^\beta$ makes the sequence Cauchy in the displayed $L^r$, and its $L^2$ limit identifies that $L^r$ limit as $u$. Plancherel identifies the resulting fractional derivative with its multiplier representative. Applying \Cref{lem:supp-physical-form-bound} proves the static form bound. Substituting it in \eqref{eq:supp-perturbation-gap} proves the convergence conclusions, with the stated non-strict threshold and strict gap.
\end{proof}

\subsection{The Gaussian-type small-energy basin}\label{sec:supp-gaussian-basin}

We now prove \Cref{thm:gaussian-type-energy-basin}. The main step is a compactness statement for normalized forces. Energy and inverse energy control these forces even when the moments and density norms vary with the sequence.

\subsubsection{Compactness of the force and localization of the form}

\begin{lemma}[Compact-field pairing]\label[lemma]{lem:supp-compact-field-pairing}
Assume \eqref{eq:supp-gaussian-parameters}. Let $\nu_n$ be finite real signed densities of zero mass and finite second absolute moment, with $\nu_n\in L^{p_n}$ for some $p_n>d/(d+q-2)$, where $p_n=\infty$ is allowed. Suppose
\begin{equation}\label{eq:supp-normalized-bounds}
 \sup_n\bigl(\mathcal E_q(\nu_n)+\mathscr R_s(\nu_n)\bigr)<\infty.
\end{equation}
Then the forces $u_n=-\nabla K*\nu_n$ are uniformly bounded and equicontinuous on $\R^d$ and have a locally uniformly convergent subsequence. If $u_n\to0$ locally uniformly, then
\begin{equation}\label{eq:supp-compact-form-limit}
 Q_B(\nu_n)\longrightarrow0\qquad
 \text{for every }B\in C_c^\infty(\R^d;\R^d).
\end{equation}
The same conclusion holds for every globally Lipschitz field in the closure of these compact fields in the seminorm \eqref{eq:gaussian-basin-seminorm}.
\end{lemma}

\begin{proof}
The Fourier representative of the physical force is
\begin{equation}\label{eq:supp-force-multiplier}
 \widehat u_n(\xi)
 =-2C^{\mathrm E}_{d,q}\,2\pi i\xi\,|2\pi\xi|^{-2\alpha}\widehat\nu_n(\xi).
\end{equation}
Here is a way to establish this identity without making a choice of polynomial representative. Polarization of \eqref{eq:supp-energy-fourier} gives, for a real smooth compact zero-mass test $f$,
\begin{equation}
 \int(K*\nu_n)f\ud x
 =2C^{\mathrm E}_{d,q}\Real\int
 |2\pi\xi|^{-2\alpha}\widehat\nu_n(\xi)\overline{\widehat f(\xi)}\ud\xi.
\end{equation}
Apply this with $f=\div\varphi$ for a compact smooth vector test. Integration by parts gives \eqref{eq:supp-force-multiplier} as an identity of distributions. All the physical pairings are integrable by the moment hypothesis; at frequency zero, both zero-mass Fourier transforms are $O(|\xi|)$ and $q<2$ gives integrability. At high frequencies the test decays rapidly. The convolution defining $u_n$ is continuous by the local $L^{p_n}$ bound and the moment bound at infinity.

The right side of \eqref{eq:supp-force-multiplier} is in $L^1$. Indeed, the exact weighted identities are
\begin{align}
 \int|2\pi\xi|^{2\alpha-2}|\widehat u_n|^2\ud\xi
 &=4C^{\mathrm E}_{d,q}\mathcal E_q(\nu_n),\label{eq:supp-force-energy-weight}\\
 \int|2\pi\xi|^{2\alpha}|\widehat u_n|^2\ud\xi
 &=\frac{4(C^{\mathrm E}_{d,q})^2}{C^{\mathrm R}_{d,s}}\mathscr R_s(\nu_n).
 \label{eq:supp-force-riesz-weight}
\end{align}
Cauchy--Schwarz with the first weight below frequency one and the second above it gives a uniform $L^1$ bound. The remaining radial integrals are
$\int_0^1r^{1-q}\ud r$ and $\int_1^\infty r^{-1-q}\ud r$, both finite. Thus Fourier inversion produces a bounded continuous force. The distributional identity and continuity identify it with the physical convolution everywhere.

More precisely, \eqref{eq:supp-force-riesz-weight} gives
\begin{equation}\label{eq:supp-force-high-frequency-tail}
 \int_{|\xi|>L}|\widehat u_n(\xi)|\ud\xi
 \le C L^{-q/2}\mathscr R_s(\nu_n)^{1/2}\qquad(L\ge1).
\end{equation}
In the Fourier expression for $u_n(x+h)-u_n(x)$, the part below $L$ is bounded by $CL|h|$, while the tail is bounded by $CL^{-q/2}$. First choose $L$, then $|h|$, to obtain a common modulus of continuity. Arzel\`a--Ascoli on an increasing sequence of balls gives the asserted subsequence.

Suppose now that $u_n\to0$ locally uniformly. Fix a scalar $b\in C_c^\infty$ and a component of $u_n$, and denote their product by $\phi_n$. Then $\phi_n\to0$ in $L^2$. On the other hand, Fourier convolution and
\begin{equation}
 (1+|\xi|)^\alpha\le C_\alpha\bigl((1+|\xi-\zeta|)^\alpha+|\zeta|^\alpha\bigr)
\end{equation}
give
\begin{equation}\label{eq:supp-localized-force-bound}
 \|\phi_n\|_{H^\alpha}
 \le C_b\bigl(\|\widehat u_n\|_1+\||\xi|^\alpha\widehat u_n\|_2\bigr)\le C_b.
\end{equation}
For the first convolution term, use the weighted Schwartz function $\widehat b$ in $L^2$ and $\widehat u_n$ in $L^1$; for the second, use $\widehat b$ in $L^1$ and $|\xi|^\alpha\widehat u_n$ in $L^2$. Young's inequality gives the estimate. Since $\alpha>1$, interpolation yields
\begin{equation}\label{eq:supp-localized-force-convergence}
 \|\phi_n\|_{H^{\alpha-1}}
 \le\|\phi_n\|_2^{1/\alpha}\|\phi_n\|_{H^\alpha}^{1-1/\alpha}
 \longrightarrow0.
\end{equation}
The Riesz bound controls $\|\nu_n\|_{H^{1-\alpha}}$, because
$(1+|\xi|^2)^{1-\alpha}\le C|\xi|^{2-2\alpha}$. Therefore the dual pairing of $\nu_n$ with $\phi_n$ tends to zero.

This dual pairing is the physical signed-measure integral. Indeed $\phi_n$ is continuous and compactly supported, and its $H^\alpha$ regularity with $\alpha>d/2$ implies $\widehat\phi_n\in L^1$. Fourier inversion holds everywhere. Fubini against the finite signed measure then gives
\begin{equation}
 \int\phi_n\ud\nu_n
 =\int\widehat\phi_n(\xi)\widehat\nu_n(-\xi)\ud\xi.
\end{equation}
The Fourier integral is also absolutely convergent by the weighted $L^2$ bounds. Summing components, and using the absolutely convergent pair symmetrization, gives
\begin{equation}
 Q_B(\nu_n)=-\int B\cdot u_n\ud\nu_n\longrightarrow0.
\end{equation}

Finally, if $B_j\to B$ in the stated seminorm, then
\begin{equation}
 |Q_B(\nu_n)-Q_{B_j}(\nu_n)|
 \le\|B-B_j\|_q\mathcal E_q(\nu_n).
\end{equation}
The right side tends to zero uniformly in $n$ as $j\to\infty$. For fixed $j$, the compact-field result applies. Taking the limits in this order proves the closure assertion. A zero-energy signed law is zero by \eqref{eq:supp-energy-fourier} and Fourier uniqueness, so it causes no exception.
\end{proof}

\subsubsection{The low-dissipation estimate}

Let $V=a|x-m|^2+W$ satisfy the hypotheses of \Cref{thm:gaussian-type-energy-basin}. The target is strictly positive everywhere and has a Gaussian exponential moment by \eqref{eq:supp-potential-bounds}. The approximation hypothesis and \Cref{lem:supp-physical-form-bound} give a constant $C_B\ge0$, depending only on the fixed target and $q$, such that
\begin{equation}\label{eq:supp-basin-rough-form}
 |Q_{\nabla W}(\rho-\mu)|\le C_B\mathcal E_q(\rho-\mu)
\end{equation}
for every admissible state. To see this, choose one compact smooth approximant with seminorm error at most one and add its finite form bound.

For a state $\rho$, write
\begin{equation}\label{eq:supp-basin-production}
 A(\rho)=-\kappa_q\mathscr R_s(\rho-\mu)
          -2aq\mathcal E_q(\rho-\mu)-Q_{\nabla W}(\rho-\mu).
\end{equation}
This is the relative-entropy derivative along the flow. The coefficient $2aq$ follows either by homogeneity or by \Cref{lem:supp-anisotropic-form} with $A=2aI$; the constant field from the center has zero form. Nonnegativity of the Riesz form gives the rough bound
\begin{equation}\label{eq:supp-basin-rough-production}
 A(\rho)\le(C_B-2aq)\mathcal E_q(\rho-\mu).
\end{equation}

\begin{lemma}\label[lemma]{lem:supp-low-dissipation}
There are $\varepsilon_*>0$ and $\delta>0$, depending only on the target and $q$, such that every $\rho\in\mathcal P_2\cap L^p$, with any $p>d/(d+q-2)$, satisfies
\begin{equation}\label{eq:supp-low-dissipation-claim}
 \begin{gathered}
 0<\mathcal E_q(\rho-\mu)\le\varepsilon_*,\qquad
 \int|\nabla K*(\rho-\mu)|^2\ud\rho\le\delta\mathcal E_q(\rho-\mu)\quad\Longrightarrow\\
 A(\rho)\le-aq\mathcal E_q(\rho-\mu).
 \end{gathered}
\end{equation}
The constants are independent of $p$ and $\rho$.
\end{lemma}

\begin{proof}
If the conclusion were false, choosing both candidate thresholds equal to $1/n$ would give admissible densities $\rho_n$, with exponents allowed to vary, for which
\begin{equation}\label{eq:supp-bad-states}
 E_n:=\mathcal E_q(\rho_n-\mu)>0,\qquad E_n\to0,\qquad
 D_n/E_n\to0,\qquad A(\rho_n)>-aqE_n.
\end{equation}
Here $D_n=\int|\nabla K*(\rho_n-\mu)|^2\ud\rho_n$. Define
$\nu_n=(\rho_n-\mu)/\sqrt{E_n}$. Then $\mathcal E_q(\nu_n)=1$. Equations \eqref{eq:supp-basin-rough-form}, \eqref{eq:supp-basin-production}, and \eqref{eq:supp-bad-states} give
\begin{equation}\label{eq:supp-bad-state-normalization}
 \mathscr R_s(\nu_n)\le C_B/\kappa_q,
 \qquad Q_{\nabla W}(\nu_n)<-aq.
\end{equation}
By \Cref{lem:supp-compact-field-pairing}, a subsequence of $u_n=-\nabla K*\nu_n$ converges locally uniformly to a continuous field $u$.

Also $\rho_n\rightharpoonup\mu$, without a common moment bound. In fact, Fourier Cauchy--Schwarz gives, for every $\varphi\in C_c^\infty$,
\begin{equation}
 \left|\int\varphi\ud(\rho_n-\mu)\right|
 \le(C^{\mathrm E}_{d,q})^{-1/2}\sqrt{E_n}\|\varphi\|_{\dot H^\alpha}\longrightarrow0.
\end{equation}
Thus $\rho_n$ converges vaguely to $\mu$. Since the limit is a probability measure, compact cutoff functions capturing arbitrarily much of its mass give tightness and hence narrow convergence.

For any nonnegative compactly supported continuous $\chi$, local uniform convergence and narrow convergence give
\begin{equation}
 \int\chi|u|^2\ud\mu
 =\lim_n\int\chi|u_n|^2\ud\rho_n
 \le\|\chi\|_\infty\lim_n D_n/E_n=0.
\end{equation}
Because $\mu$ is positive on every nonempty open set and $u$ is continuous, $u$ vanishes everywhere. The closure assertion of \Cref{lem:supp-compact-field-pairing} now gives $Q_{\nabla W}(\nu_n)\to0$, contradicting \eqref{eq:supp-bad-state-normalization}. This proves the lemma.
\end{proof}

\begin{proof}[Proof of \Cref{thm:gaussian-type-energy-basin}]
Take the constants of \Cref{lem:supp-low-dissipation} and set
\begin{equation}\label{eq:supp-dissipation-price}
 C_*:=\frac{\max\{C_B-aq,0\}}{\delta}.
\end{equation}
For every admissible state with $E=\mathcal E_q(\rho-\mu)\le\varepsilon_*$ and $D=\int|\nabla K*(\rho-\mu)|^2\ud\rho$,
\begin{equation}\label{eq:supp-priced-production}
 A(\rho)\le-aqE+C_*D.
\end{equation}
If $E>0$ and $D\le\delta E$, use \Cref{lem:supp-low-dissipation}. If $D>\delta E$, use \eqref{eq:supp-basin-rough-production} and \eqref{eq:supp-dissipation-price}. If $E=0$, then $\rho=\mu$ by Fourier positivity and all the forms vanish. Thus the estimate includes zero energy.

Once $E(T)\le\varepsilon_*$, energy monotonicity keeps the orbit below this threshold for all $t\ge T$. The entropy identity and $E'=-D$ integrate \eqref{eq:supp-priced-production} to give
\begin{equation}\label{eq:supp-basin-integrated}
 H(t)+aq\int_T^t E(\tau)\ud\tau
 \le H(T)+C_*\bigl(E(T)-E(t)\bigr),\qquad t\ge T.
\end{equation}
In particular $H(t)\le H(T)+C_*E(T)$. The entropy moment inequality \eqref{eq:supp-entropy-moment-bound} gives a second-moment bound depending only on the target and the entry state. With
\begin{equation}
 B_T=\frac{H(T)+C_*E(T)}{aq},
\end{equation}
nonnegativity and monotonicity give
\begin{equation}
 \int_T^\infty E(t)\ud t\le B_T,\qquad
 E(t)\le E(T),\qquad (t-T)E(t)\le B_T.
\end{equation}
Adding the last two inequalities proves
\begin{equation}\label{eq:supp-basin-explicit-rate}
 E(t)\le\frac{E(T)+B_T}{1+t-T}.
\end{equation}
Moreover,
\begin{equation}
 \frac{t-T}{2}E(t)
 \le\int_{T+(t-T)/2}^tE(\tau)\ud\tau\longrightarrow0.
\end{equation}
The uniform second moment and Fourier Fatou identify every narrow accumulation point as $\mu$. Finally \cite[(A.11)]{RSW} gives the asserted $W_b$ rates. All constants defining the threshold and \eqref{eq:supp-priced-production} were chosen before the source, its exponent, and the entry time. The constants in \eqref{eq:supp-basin-explicit-rate} and in the moment bound depend only on the target and $\rho_T$ through its energy and relative entropy.
\end{proof}

\subsection{Concrete perturbations for the basin theorem}\label{sec:supp-basin-classes}

We verify the two concrete perturbation classes stated after \Cref{thm:gaussian-type-energy-basin}. The seminorm is always the supremum over finite real signed zero-mass measures with finite $q$th absolute moment, as in \eqref{eq:gaussian-basin-seminorm}.

\begin{lemma}[Sublinear symbols]\label[lemma]{lem:supp-symbol-approximation}
Suppose $B\in C^\infty(\R^d;\R^d)$ and, for some $0\le\theta<1$,
\begin{equation}\label{eq:supp-symbol-bounds}
 |D^jB(x)|\le C_j\langle x\rangle^{\theta-j}\qquad(j\ge0).
\end{equation}
Let $\chi\in C_c^\infty$ equal one on the unit ball and vanish outside the ball of radius two. There is a finite $C$ such that
\begin{equation}\label{eq:supp-symbol-cutoff-estimate}
 \|B-\chi(\cdot/R)B\|_q\le CR^{\theta-1}\qquad(R\ge1).
\end{equation}
In particular $B$ is globally Lipschitz and is a limit of compact smooth fields in this seminorm.
\end{lemma}

\begin{proof}
The first derivative in \eqref{eq:supp-symbol-bounds} is bounded, so $B$ is globally Lipschitz. Set $\psi(y)=\chi(y/2)-\chi(y)$, supported in $1\le|y|\le4$. For $\lambda\ge1$, the fields
\begin{equation}
 B_\lambda(y)=\lambda^{-\theta}\psi(y)B(\lambda y)
\end{equation}
have common compact support and uniform bounds on derivatives of every order. Indeed, after differentiating, each term contains
$\lambda^{j-\theta}D^jB(\lambda y)$ multiplied by a fixed derivative of $\psi$; on this annulus it is uniformly bounded by \eqref{eq:supp-symbol-bounds}. By \Cref{lem:supp-compact-fractional-regularity,lem:supp-physical-form-bound},
\begin{equation}\label{eq:supp-annular-seminorm}
 \sup_{\lambda\ge1}\|B_\lambda\|_q<\infty.
\end{equation}

The seminorm has the exact scaling
\begin{equation}\label{eq:supp-seminorm-scaling}
 \|\lambda^\theta C(\cdot/\lambda)\|_q
 =\lambda^{\theta-1}\|C\|_q\qquad(\lambda>0).
\end{equation}
To verify this, push a signed source measure forward by $x\mapsto\lambda x$. Its energy is multiplied by $\lambda^q$ and the form of the displayed dilated field by $\lambda^{\theta+q-1}$. Dilation is a bijection on the defining signed-measure class, so taking the supremum proves the equality.

For $R\ge1$, let
\begin{equation}
 A_j(x)=\psi\left(\frac{x}{2^jR}\right)B(x),\qquad j\ge0.
\end{equation}
Equations \eqref{eq:supp-annular-seminorm}--\eqref{eq:supp-seminorm-scaling} give
\begin{equation}
 \|A_j\|_q\le C(2^jR)^{\theta-1}.
\end{equation}
The partial sums telescope:
\begin{equation}\label{eq:supp-annular-telescope}
 \sum_{j=0}^{N-1}A_j(x)
 =\left[\chi\left(\frac{x}{2^NR}\right)-\chi\left(\frac{x}{R}\right)\right]B(x).
\end{equation}
We must pass to the physical form before taking its supremum. The derivative bounds imply
\begin{equation}\label{eq:supp-symbol-lipschitz-tail}
 \|D[(1-\chi(\cdot/L))B]\|_\infty\le CL^{\theta-1}\qquad(L\ge1).
\end{equation}
Off the ball of radius $L$, this follows from the bound on $DB$; on the cutoff annulus, the additional term is bounded by $CL^{-1}L^\theta$. For a fixed finite signed source $\nu$ in the defining class, \eqref{eq:supp-symbol-lipschitz-tail} gives
\begin{equation}
 |Q_{(1-\chi(\cdot/L))B}(\nu)|
 \le\frac q2 CL^{\theta-1}
 \iint|x-y|^q\ud|\nu|(x)\ud|\nu|(y)\longrightarrow0.
\end{equation}
The double integral is finite. Thus \eqref{eq:supp-annular-telescope} converges in the actual form, and
\begin{align}
 |Q_{(1-\chi(\cdot/R))B}(\nu)|
 &\le C\sum_{j=0}^\infty(2^jR)^{\theta-1}\mathcal E_q(\nu)\notag\\
 &=\frac{C}{1-2^{\theta-1}}R^{\theta-1}\mathcal E_q(\nu).
\end{align}
Taking the defining supremum proves \eqref{eq:supp-symbol-cutoff-estimate}. The compact approximants are smooth, and $R^{\theta-1}\to0$.
\end{proof}

\begin{proof}[Verification of the concrete perturbation classes]
Apply \Cref{lem:supp-symbol-approximation} to $B=\nabla W$. The first derivative bound makes the gradient globally Lipschitz. Radial integration gives
\begin{equation}
 |W(x)|\le|W(0)|+\int_0^1|\nabla W(tx)|\,|x|\ud t
 \le|W(0)|+C|x|\langle x\rangle^\theta
 \le|W(0)|+C\langle x\rangle^{1+\theta}.
\end{equation}
Since $\theta<1$, this is subquadratic. The lemma supplies precisely the compact approximation required in \Cref{thm:gaussian-type-energy-basin}.

If $W=c+\psi$ with $\psi$ Schwartz, then $\nabla W=\nabla\psi$ satisfies \eqref{eq:supp-symbol-bounds} with $\theta=0$, since every derivative decays faster than the required power. It is smooth with bounded Hessian, and $W$ is bounded. The preceding argument therefore supplies all the required hypotheses for this class as well.
\end{proof}

\clearpage
\begingroup
\makeatletter
\let\sectionname\@empty
\makeatother
\setcounter{section}{0}
\setcounter{subsection}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{supp.\arabic{section}}
\crefalias{section}{section}
\providecommand{\dd}{\,\mathrm{d}}
\providecommand{\Sp}{\mathbb S^{d-1}}
\providecommand{\T}{\mathbb T}
\providecommand{\av}{\mathop{\rm av}}
\providecommand{\Z}{\mathbb Z}
\providecommand{\cP}{\mathcal P}
\newcommand{\MainEq}[2]{\eqref{#1}}
\allowdisplaybreaks[1]
\setlength{\emergencystretch}{1em}
\renewcommand\arraystretch{1}
\setlist[enumerate,1]{label=\arabic*.,leftmargin=\leftmargini}
\pdfbookmark[0]{Supplement: Critical measures and possible limits}{supplement}
\begin{center}
{\Large\bfseries Critical measures and possible limits\par}
\vspace{4pt}
{\normalsize Supplement\par}
\end{center}

\raggedbottom

We give further results on the geometry of a limiting measure and the concentration of a solution near its support. We then study two questions suggested by the proofs of convergence and failure of convergence. Does the critical point equation determine the sign of the mean divergence? Which supports permit the construction of a critical point with the requisite sign of the normal derivative? The last two sections give additional estimates for critical measures and for solutions, respectively.

References to the main text are to \emph{On convergence to the target for Wasserstein gradient flows of Maximum Mean Discrepancy with energy kernels}. For the static results we cite the accompanying revision of \cite{SuppRSW}. Unless otherwise specified, $U=|\cdot|^q*(\sigma-\mu)$ up to an additive constant, with $\nabla U=v_\sigma$.

\subsection*{Use of AI}
The statement on the use of OpenAI's ChatGPT in the introduction to the main text applies to this supplement as well.
\clearpage

\section{The geometry of a limiting measure}
\subsection{Free edges and junctions of critical surfaces}\label{part1}
\noindent We continue the discussion of Section~7.3 of the main text. Unless specified otherwise, $d=3$, $q=1$,
\begin{equation}
 U_\sigma(x)=\int (|x-y|-|y|)\dd(\sigma-\mu)(y),
 \qquad S=\supp\sigma .
\end{equation}
The dynamical conclusions below use Theorem~7.6 of the main text. There the initial and target densities belong to $\mathcal P_2\cap L^p$, $p>3/2$, the initial datum has full support, and all accumulation points belong to the orbit of $\sigma$ under a compact group of isometries preserving $\mu$.

\subsubsection{Free edges and junctions of critical surfaces}
The separation obstruction of the main text can be applied even
if the proposed support consists initially of patches with
boundary. We first give a static restriction, requiring no
condition on $\rho_0$.

\begin{theorem}\label[theorem]{ch4-edge}
Let $\mu\in L^2_{\rm loc}(\R^3)$ be a probability density.
Suppose $\sigma$ is a probability whose potential $U=U_\sigma$
is continuously differentiable near an open smooth curve
$\Gamma$, with $\nabla U=0$ on the support there. Locally
along $\Gamma$ let this support consist of finitely many
$C^2$ surfaces with common boundary $\Gamma$, disjoint away
from $\Gamma$. Assume that $\sigma$ there consists of area
densities extending continuously and strictly positively to
$\Gamma$, and that the inward tangent half-planes of the
different surfaces at each point of $\Gamma$ are distinct.
Then there are precisely two such surfaces, their tangent
half-planes are opposite, and their density traces coincide.
\end{theorem}

\begin{proof}
Let $\Gamma_0$ be a compact subarc of $\Gamma$. We claim that
\begin{equation}
 \lim_{r\downarrow0}\frac{\mu(B_r(x_0))}{r^2}=0
 \qquad\text{for }\mathcal H^1\text{-a.e. }x_0\in\Gamma_0.
\end{equation}
Indeed, fix $\epsilon>0$ and denote by $E_\epsilon$ the set of points of $\Gamma_0$ where $\limsup_{r\downarrow0}r^{-1}\int_{B_r(x_0)}\mu^2\dd x>\epsilon$. For every $\delta>0$ we can choose disjoint balls $B_{r_i}(x_i)$ centered on $E_\epsilon$, with $r_i<\delta$ and $\int_{B_{r_i}(x_i)}\mu^2\dd x>\epsilon r_i$, whose fivefold dilates cover $E_\epsilon$. By the local length bound on the arc,
\begin{align}
 \mathcal H^1(E_\epsilon)&\le C\sum_i r_i
 \le\frac C\epsilon\sum_i\int_{B_{r_i}(x_i)}\mu^2\dd x\notag\\
 &\le\frac C\epsilon\int_{\{\operatorname{dist}(x,\Gamma_0)<\delta\}}\mu^2\dd x
 \xrightarrow[\delta\downarrow0]{}0.
\end{align}
Taking $\epsilon=1/n$ and applying Cauchy--Schwarz gives the claim, since
\begin{equation}
 \frac{\mu(B_r(x_0))}{r^2}\le |B_1|^{1/2}
 \left(\frac1r\int_{B_r(x_0)}\mu^2\dd x\right)^{1/2}.
\end{equation}

Fix such a point and translate it to zero. Put
$\lambda=\sigma-\mu$, $K(x)=|x|$ and
$\lambda_r=r^{-2}(x\mapsto x/r)_\#\lambda$. If $\ell$ is the
tangent line and $n_j$ are the inward unit conormals, write
$P_j=\ell+[0,\infty)n_j$ and let $a_j>0$ be the density
traces. Then
\begin{equation}
 |\lambda_r|(B_R)\le C R^2,\qquad
 \lambda_r\rightharpoonup\lambda_*
   =\sum_j a_j\,\mathcal H^2\!\restriction P_j
      \quad\text{on compactly supported continuous tests}.
\end{equation}
Indeed, for the $j$th sheet take a chart $\Psi_j$ on a half-disk with $\Psi_j(0)=0$ and $D\Psi_j(0)$ an isometry onto the tangent plane taking the upper half-plane onto $P_j$. Write $f_j$ for the area density. For $\varphi\in C_c(\R^3)$, the contribution of this sheet after rescaling is
\begin{equation}
 \int_{u_2\ge0}\varphi\left(\frac{\Psi_j(ru)}r\right)
 f_j(\Psi_j(ru))J_{\Psi_j}(ru)\dd u
 \longrightarrow a_j\int_{P_j}\varphi\dd\mathcal H^2.
\end{equation}
The integrals are over a fixed bounded set in the rescaled coordinates for small $r$. The target contributes at most $\|\varphi\|_\infty r^{-2}\mu(B_{Rr})=o(1)$ for $\supp\varphi\subset B_R$. The area bound and the target estimate imply $|\lambda|(B_s)\le Cs^2$ for small $s$, and finiteness gives the same bound for larger $s$.

Locally $D^2U=D^2K*\lambda$ is continuous. Indeed, choose $r_0>0$ so that the description by finitely many sheets holds in $B_{2r_0}$. For $x\in B_{r_0}$ and $0<\delta<r_0$ we have
\begin{align}
 \int_{B_\delta(x)}\frac{\dd\sigma(y)}{|x-y|}
 &\le C\sum_{j\ge0}\frac{\sigma(B_{2^{-j}\delta}(x))}{2^{-j}\delta}\le C'\delta,\\
 \int_{B_\delta(x)}\frac{\dd\mu(y)}{|x-y|}
 &\le \|\mu\|_{L^2(B_{2r_0})}\left(4\pi\int_0^\delta\dd r\right)^{1/2}.
\end{align}
Since $|D^2K(z)|\le C/|z|$, we may remove a neighborhood of the singularity and then let its radius tend to zero uniformly in $x$.
Set $H=D^2U(0)$. Differentiating the zero gradient along
each sheet shows that $H$ annihilates the plane spanned by
each $P_j$.

Consider the rescaled functions
\begin{equation}
 W_r(X)=r^{-3}\big(U(rX)-U(0)-\tfrac12r^2 X\cdot H X\big).
\end{equation}
We have $W_r=L_r+Q_r$, where
\begin{align}
 Q_r(X)&=\frac16\int_{|y|>1} D^3 K(-y)[X,X,X]\dd\lambda_r(y),\\
 L_r(X)&=\int\Big(K(X-y)-K(-y)-DK(-y)X
    -\tfrac12 D^2K(-y)[X,X]\notag\\
 &\hspace{43mm}
    -\tfrac16\mathbf1_{|y|>1}D^3K(-y)[X,X,X]\Big)\dd\lambda_r(y).
\end{align}
Indeed, in the integral for $U(rX)-U(0)$, subtract the linear and quadratic terms at zero and use $\nabla U(0)=0$. Changing variables to $y$ in the rescaled measure contributes $r^2$, and $K(r(X-y))=rK(X-y)$ supplies the remaining factor of $r$. Since $|D^3K(-y)|\le C|y|^{-2}$, the coefficient norm of $Q_r$ satisfies
\begin{align}
 \|Q_r\|_{\rm coeff}
 &\le C\sum_{0\le j\le\log_2(1/r)}2^{-2j}|\lambda_r|(B_{2^{j+1}})
 +Cr^2|\lambda_r|(\R^3)\notag\\
 &\le C'(1+\log(1/r)),\qquad 0<r<1 .
\end{align}

The functions $L_r$ converge in $C^1_{\rm loc}$ to $L_*$
given by the identical formula with $\lambda_*$. To check
this on $|X|\le R$, $R\ge1$, the tail $|y|>2R$ of the
integrand is bounded by $C R^4|y|^{-3}$ by Taylor's theorem,
and its $X$ derivative by $C R^3|y|^{-3}$. Both tails are
uniformly integrable by dyadic summation. At $y=0$ the
singular terms cost at most $C_R(1+|y|^{-1})$, with integral
$O_R(\delta)$ on $|y|<\delta<1$. At $y=X$ the derivative
of the translated kernel is bounded. Its integral over
$|y-X|<\delta$ is $O(\delta^2)+o_r(1)$ uniformly on
$|X|\le R$, by the local area bound and
$r^{-2}\mu(B_{(R+1)r})=o_r(1)$. Away from these sets, truncate
smoothly and use a finite net in $X$. The cutoff at $|y|=1$
is harmless since the limiting area measure gives that
sphere zero mass and the rescaled target tends to zero there.
The same bounds give
\begin{equation}
 \sup_{|X|\le R}|L_*(X)|\le C R^3(1+\log R)\qquad(R\ge2).
\end{equation}
Indeed inside $|y|\le2R$ the terms of orders zero through
two cost $O(R^3)$ in total and the cubic subtraction costs
$O(R^3\log R)$.

Suppose first that two half-planes span different planes.
Then $H=0$. The cubic coefficients of $Q_r$ must be bounded.
Otherwise divide by a diverging coefficient norm and take
a subsequence converging to a nonzero homogeneous cubic $Q$.
Every point $X\in P_j$ is a limit of $X_r$ with $rX_r$ on
the corresponding sheet. Since $\nabla W_r(X_r)=0$,
$\nabla Q$ vanishes on each $P_j$. By polynomial identity and
homogeneity, $Q$ and its gradient vanish on both full planes.
It would be divisible by the squares of both distinct linear
equations, an impossibility in degree three.

Take a subsequential limit $W$ in $C^1_{\rm loc}$.
It grows at most as $C R^3(1+\log R)$ on $B_R$, $R\ge2$,
satisfies $\Delta^2W=-8\pi\lambda_*$ distributionally by
scaling, and is clamped on all $P_j$. The value trace is
zero by $W(0)=0$ and the vanishing gradients.
There is only one such solution. Indeed the difference of
two is globally biharmonic, hence a polynomial by Fourier
transformation, of degree at most three by the growth bound.
The same divisibility argument forces it to vanish. Dilation
$W(X)\mapsto b^{-3}W(bX)$, $b>0$, and translation along
$\ell$ preserve these properties. Thus $W$ is homogeneous
of degree three and independent of the edge variable.

On the perpendicular plane, write $W(r,\theta)=r^3 f(\theta)$. Using
\begin{equation}
 \Delta(r^\alpha f(\theta))=r^{\alpha-2}\big(\alpha^2 f(\theta)+f''(\theta)\big),
\end{equation}
we obtain $\Delta W=r(9f+f'')$ and $\Delta^2 W=r^{-1}(9f+10f''+f^{(4)})$. Thus between consecutive rays
\begin{equation}
 (\partial_\theta^2+1)(\partial_\theta^2+9)f=0 .
\end{equation}
Consequently $W$ on each sector is a homogeneous cubic
polynomial, using the first and third angular harmonics.
It is clamped on both bounding rays and hence zero whenever
the opening differs from $\pi$. In the nonparallel case
there is a ray with neither adjacent sector of opening $\pi$.
Indeed for two nonparallel rays both openings differ from
$\pi$, and for at least three rays at most one opening is
$\pi$. Thus $W$ vanishes in a neighborhood of an interior
point of that half-plane, contradicting its strictly positive
weight in $\lambda_*$.

All half-planes are therefore contained in one plane.
Fix one inward conormal $n$ and denote the traces on the
$n$ and $-n$ sides by $a_+$ and $a_-$, with zero for a
missing side. Taking $X_r\to n$ on the rescaled first sheet
yields $n\cdot\nabla W_r(X_r)=0$, since $Hn=0$.
The bounds for $Q_r,L_r$ and Euler's identity give
\begin{equation}
 \frac{3Q_r(n)}{\log(1/r)}\longrightarrow0 .
\end{equation}
On the other hand
\begin{equation}
 D^3K(-y)[n,n,n]
 =3\,\frac{(n\cdot y)(|y|^2-(n\cdot y)^2)}{|y|^5}.
\end{equation}
Let $e$ be a unit vector along $\ell$. Parametrizing the two half-planes by $y=\rho(\pm n\cos\theta+e\sin\theta)$ gives
\begin{align}
 \int_{1<|y|<2}D^3K(-y)[n,n,n]\dd\lambda_*(y)
 &=(a_+-a_-)\int_1^2\frac{\dd\rho}{\rho}
 \int_{-\pi/2}^{\pi/2}3\cos\theta\sin^2\theta\dd\theta\notag\\
 &=2(a_+-a_-)\log2.
\end{align}
Write $I_j$ for the same integral against $\lambda$ on $2^{-j-1}<|y|\le2^{-j}$. By homogeneity of degree $-2$, $I_j$ is the integral on $1<|y|\le2$ against $\lambda_{2^{-j-1}}$. The boundary circles have zero limiting area, so $I_j\to2(a_+-a_-)\log2$. For $2^{-N-1}<r\le2^{-N}$,
\begin{equation}
 \frac{3Q_r(n)}{\log(1/r)}
 =\frac{\sum_{j=0}^{N-1} I_j+O(1)}{2\log(1/r)}
 \longrightarrow a_+-a_- .
\end{equation}
The $O(1)$ accounts for the incomplete annulus, by the area bound, and $|y|\ge1$, by finiteness. The previous limit now gives $a_+=a_->0$.
The assertion at every point follows by continuity of the
planes and the traces.
\end{proof}

\begin{corollary}\label[corollary]{ch4-complex}
Under the assumptions of Theorem~7.6 of the main text, let
$\supp\mu=\R^3$ and $\mu\in L^2_{\rm loc}$.
Then $S$ cannot be a compact embedded finite simplicial
complex of pure dimension two with smooth faces satisfying
the assumptions of Theorem~\ref{ch4-edge} along every open edge.
The faces may be curved. No condition at the vertices other
than the prescribed topology is needed.
\end{corollary}

\begin{proof}
Every edge has exactly two incident faces. On any connected
component $A$ of this complex, the homomorphism on integral
simplicial $2$-cochains given by summing the coefficients
modulo two annihilates every coboundary, since each edge is
counted twice. It is nonzero, and there are no $3$-simplices.
Thus $H^2(A;\mathbb Z)\ne0$. By Alexander duality
\cite[Corollary~3.45]{ch4-Hatcher} the complement of $A$ in
the three-sphere is disconnected, hence so is its complement
in $\R^3$. This contradicts Corollary~7.7 of the main text.
\end{proof}

\subsubsection{Smooth densities which vanish at a free edge}
\label{ch4-sec:analytic}
We give a different argument that allows the surface density
to vanish to arbitrary order. Here the geometry and target
are assumed real analytic. The density on the surface is
only assumed smooth and nonnegative.

\begin{theorem}\label[theorem]{ch4-analytic}
Suppose a probability $\sigma$ has, near a simple closed
curve, support equal to a one-sided embedded collar
\begin{equation}
 \Phi(s,u),\qquad s\in\mathbb R/(2\pi\mathbb Z),\quad
 0\le u<\epsilon_0 ,
\end{equation}
where $\Phi$ extends as a real analytic embedding across $u=0$.
Assume $\sigma$ there is a nonnegative smooth density with
respect to area up to $u=0$, and $\mu$ is a probability
density real analytic near the curve. Then $U_\sigma$ cannot be
constant on the collar.
\end{theorem}

The assumed coordinate is available, for example, on a real
analytic embedded surface with real analytic boundary. Use
arclength on a boundary component and short geodesics normal
to it in the surface. The geodesic equation in analytic
charts gives analytic dependence, and compactness gives a
common embedded collar.

\begin{proof}
Let $f(s,u)\dd s\dd u$ be the surface measure with its
density, incorporating the area Jacobian. Consider the average
without normalization
\begin{equation}
 A(t)=\int_0^{2\pi} U_\sigma(\Phi(s,t))\dd s .
\end{equation}
The target contribution is analytic near zero. To see this
locally in space, split the target integral at a fixed small
ball $B_\delta(x_0)$ on which $\mu$ has a holomorphic extension
to a complex neighborhood of the closed ball. In the ball
integrate first along $y=x+r\theta$ up to
\begin{equation}
 b=(x_0-x)\cdot\theta+
 \sqrt{\delta^2-|x_0-x|^2+((x_0-x)\cdot\theta)^2}.
\end{equation}
After $r=bv$ the varying integral is the integral of
$b^4v^3\mu(x+bv\theta)$ over $0\le v\le1$ and the unit sphere,
analytic by uniform extension for $x$ near $x_0$.
Outside the ball the normalized kernel is uniformly analytic
there, by the convergent square-root expansion about $x_0$.
The same argument works for the source outside any smaller
collar. These assertions are uniform on the compact curve.

We claim that for sufficiently small $\epsilon>0$ there are
an analytic function $A_0$ and an analytic function $B(s,t,u)$
with $B(s,0,0)>0$ such that
\begin{equation}\label{ch4-log}
 A(t)=A_0(t)+\int_0^\epsilon\int_0^{2\pi}
 k(t-u)B(s,t,u)f(s,u)\dd s\dd u,\qquad
 k(z)=-z^2\log |z|,\quad k(0)=0.
\end{equation}
Indeed the averaged source kernel is the integral in $a$
over one period of the square root of
\begin{equation}
 d(a)=|\Phi(s+a,t)-\Phi(s,u)|^2.
\end{equation}
Outside a small interval about zero this is uniformly analytic
in the parameters by embeddedness. Inside, $d$ has a unique
nearby critical point $a_0$ depending analytically on the
parameters, since $d''(0)=2|\Phi_s(s,u)|^2>0$ at $t=u$.
Taylor expansion gives the analytic coordinate
\begin{equation}
 b=(a-a_0)
 \left(\int_0^1(1-v)d''(a_0+v(a-a_0))\dd v\right)^{1/2},
 \qquad d(a)=b^2+h,\qquad h=d(a_0).
\end{equation}
Here $h=(t-u)^2D(s,t,u)$ is analytic with $D>0$, because
the leading coefficient at $t=u$ is the squared length
of the component of $\Phi_u$ orthogonal to $\Phi_s$.
Write $J(b)=\partial a/\partial b>0$. All pieces outside
a fixed small symmetric interval $|b|\le l$ are analytic,
including the contributions from the varying endpoints,
by an affine change to fixed integration limits.

Expand $J(b)=\sum_{j\ge0}J_j b^j$ with uniform radius greater
than $2l$, shrinking $l$ if necessary. Only even terms survive.
For $I_j(h)=2\int_0^l b^{2j}\sqrt{b^2+h}\dd b$ direct integration
and differentiation of $b^{2j-1}(b^2+h)^{3/2}$ give
\begin{align}
 I_0(h)&=l\sqrt{l^2+h}+h\log(l+\sqrt{l^2+h})-\tfrac h2\log h,\\
 I_j(h)&=\frac{2l^{2j-1}(l^2+h)^{3/2}-(2j-1)hI_{j-1}(h)}{2j+2},
 \quad j\ge1 .
\end{align}
Thus $I_j$ is an analytic function plus $h\log h$ times
another analytic function. On $|h|\le l^2/4$ the two coefficients
are bounded by $C_l l^{2j}$ by the recurrence, so their sums
against $J_{2j}$ converge locally uniformly in complex parameter
neighborhoods. Using $\log h=2\log|t-u|+\log D$ proves
\eqref{ch4-log}, with $B(s,u,u)=D(s,u,u)J(0)>0$. The statements
at $h=0$ are interpreted by continuity.

Put $F(t,u)=\int_0^{2\pi}B(s,t,u)f(s,u)\dd s$ and
$T[F](t)=\int_0^\epsilon k(t-u)F(t,u)\dd u$.
If $A$ were constant for small positive $t$, $T[F]$ would
agree there with an analytic function near zero.
We first show that $f$ is flat along the entire edge.
Otherwise, let $m\ge0$ be the least order for which
$\partial_u^m f(s,0)$ is not identically zero. This derivative
is nonnegative by one-sided positivity. Write
$P=\partial_t+\partial_u$. For $0<t<\epsilon$ one has
\begin{equation}
 (T[F])'=T[PF]+k(t)F(t,0)-k(t-\epsilon)F(t,\epsilon)
\end{equation}
by changing variables to $u-t$. Induction gives, for every $N\ge1$,
\begin{align}
 \frac{\dd^N}{\dd t^N}T[F]
 &=T[P^NF]+\sum_{j=0}^{N-1}\partial_t^{N-1-j}\big(k(t)P^jF(t,0)\big)\notag\\
 &\quad-\sum_{j=0}^{N-1}\partial_t^{N-1-j}\big(k(t-\epsilon)P^jF(t,\epsilon)\big).
\end{align}
Take $N=m+3$. The last sum and $T[P^{m+3}F]$ are bounded near zero. In the first sum, $P^jF(t,0)=0$ for $j<m$. For $j>m$ there is at most one derivative on $k$. For $j=m$ the term is
\begin{equation}
 k''(t)P^mF(t,0)+2k'(t)\partial_t P^mF(t,0)+k(t)\partial_t^2P^mF(t,0),
\end{equation}
where
\begin{equation}
 P^mF(0,0)=\int_0^{2\pi}B(s,0,0)\partial_u^m f(s,0)\dd s>0.
\end{equation}
Thus the sole unbounded term is $k''(t)P^mF(t,0)$, with
$k''(t)=-2\log t-3$. This is a contradiction.

If $f$ is flat, the same iteration shows that every right
derivative of $T[F]$ at zero is the integral of the formal
derivative of the integrand at $t=0$. Indeed the formula
after iteration is continuous up to zero and all terms
arising at $u=0$ vanish. On $t<0$ the same formula holds by
ordinary differentiation and integration by parts. There
one may pass to zero under each differentiated integral
by flatness, since $|t-u|\ge u$.

For fixed $s,u$ consider the Taylor coefficients of
$k(t-u)B(s,t,u)$ at $t=0$. The coefficients of $k(t-u)$
alone are
\begin{equation}
 c_0=-u^2\log u,\quad c_1=u(2\log u+1),\quad
 c_2=-\log u-\tfrac32,\qquad
 c_n=\frac{2u^{2-n}}{n(n-1)(n-2)}\quad(n\ge3).
\end{equation}
Write $B(s,t,u)=\sum_{j\ge0} b_j(s,u)t^j$ with
$b_0\ge b_*>0$ and $|b_j|\le C R^{-j}$ for a fixed $R>0$.
Uniformly for $n\ge3$ and small $u>0$,
\begin{equation}
 \frac1{c_n}\sum_{j=1}^n |b_j c_{n-j}|
 \le C'\left(\sum_{j=1}^{n-3}(1+j)^3(u/R)^j
       +n^3(1+|\log u|)(u/R)^{n-2}\right)=o_{u\downarrow0}(1).
\end{equation}
Here each of the first ratios is bounded using
$n/(n-j)\le1+j$ and its two shifted versions. For the last
three terms use the explicit low coefficients. Shrink
$\epsilon$ so the bound is at most $b_*/2$ throughout the
integral, absorbing the discarded part into $A_0$.
The Taylor coefficient of order $n$ of $T[F]$ is at least
\begin{equation}
 \frac{b_*}{n(n-1)(n-2)}
  \int_0^\epsilon\int_0^{2\pi} u^{2-n} f(s,u)\dd s\dd u.
\end{equation}
For every $0<\delta<\epsilon$ the integral of $f$ on
$0<u<\delta$ is strictly positive by the support assumption.
The lower limit of the $n$th roots of the displayed bound is
at least $1/\delta$, for every such $\delta$. This contradicts
analyticity and proves the theorem.
\end{proof}

\begin{corollary}
For full-support data under the assumptions of
Theorem~7.6 of the main text, suppose the target density is real analytic.
Then $S$ cannot be a finite disjoint union of compact real analytic
embedded surfaces, with or without real analytic boundary, carrying
nonnegative smooth area densities up to the boundary.
\end{corollary}
\begin{proof}
A boundary component is impossible by Theorem~\ref{ch4-analytic}
since $U$ is constant on each connected component of $S$.
If all surfaces are closed, use Corollary~7.7 of the main text.
\end{proof}

\subsubsection{Analytic free edges for other powers}
For $0<q<2$, write $U_q=|\cdot|^q*(\sigma-\mu)$, assuming
both laws have finite $q$th absolute moment. The next statement
is static. It applies without any support or decay restriction
on the target beyond the indicated moment and its local
analyticity.

\begin{theorem}\label[theorem]{ch4-fractionaledge}
Let $m=1$ and $1<q<2$, or $m=2$ and $0<q<2$.
Let $d>m$ be the ambient dimension. Suppose $\sigma$ has an
isolated one-sided real analytic collar in its support,
parametrized as in Theorem~\ref{ch4-analytic} if $m=2$ and as
a real analytic regular arc $u\mapsto\Phi(u)$, $0\le u<\epsilon_0$,
extending across zero if $m=1$. Assume that on this collar the
measure has a nonnegative smooth density up to the edge with
respect to induced $m$-dimensional volume. Assume $\mu$ is
a density real analytic near the edge. Then $U_q$ cannot be
constant on the collar.
\end{theorem}

\begin{proof}
In the proof of Theorem~\ref{ch4-analytic}, replace the target
integrand in the ball by
\begin{equation}
 b^{d+q} v^{d+q-1}\mu(x+bv\theta).
\end{equation}
Here $b$ is positive and bounded away from zero for $x$ near
the center, and the weight in $v$ is integrable. For
$|y-x_0|\ge\delta$ the holomorphic expansion is that of
\begin{equation}
 |x_0-y|^q
 \left(1+\frac{2(x_0-y)\cdot z+z\cdot z}{|x_0-y|^2}\right)^{q/2},
 \qquad z=x-x_0 ,
\end{equation}
where the scalar product extends bilinearly. On $|z|<\delta/8$
the fraction has modulus less than $1/2$. The series is absolutely
dominated there by $C_q|x_0-y|^q$, integrable by the moment
assumption. This also handles all remote source terms. For
$q=1$ the use of the normalized potential in the preceding
section only changes a constant under this moment assumption.
Without the moment, the normalized exterior expansion there
is integrable since the order-zero difference is bounded
by $|x_0|$ and all higher terms sum absolutely to $O(|z|)$.

Put $\alpha=m-1+q$. The case $\alpha=2$ was proved above,
with the identical computation for a two-dimensional collar in
any higher ambient dimension. Hence assume
$\alpha\in(1,3)\setminus\{2\}$ and set
\begin{equation}
 k(z)=\begin{cases}
 |z|^\alpha,&1<\alpha<2,\\
 -|z|^\alpha,&2<\alpha<3.
 \end{cases}
\end{equation}
We verify the analogue of \eqref{ch4-log} with this $k$. If $m=1$,
there is no integration in $s$, and
\begin{equation}
 |\Phi(t)-\Phi(u)|^q=|t-u|^q B(t,u),\qquad
 B(t,u)=\left|\int_0^1\Phi'(u+v(t-u))\dd v\right|^q .
\end{equation}
The coefficient is positive and real analytic near $(0,0)$.

If $m=2$, use the same analytic coordinate $b$ as before,
set $a=q/2$ and replace the integrals $I_j$ by
\begin{equation}
 I_j(h)=2\int_0^l b^{2j}(b^2+h)^a\dd b,\qquad
 \beta=a+\tfrac12=\alpha/2 .
\end{equation}
Differentiating $b(b^2+h)^a$ in $b$ and integrating gives
\begin{equation}
 (\beta-h\partial_h) I_0(h)=l(l^2+h)^a.
\end{equation}
There is an analytic particular solution $P_0(h)$ obtained by
dividing the Taylor coefficient of order $j$ on the right by
$\beta-j$, which is nonzero and bounded away from zero.
Thus $I_0=P_0+C_a h^\beta$ for $h>0$. Moreover
\begin{equation}
 C_a\beta(\beta-1)
 =\lim_{h\downarrow0}h^{2-\beta}I_0''(h)
 =2a(a-1)\int_0^\infty(1+z^2)^{a-2}\dd z<0 .
\end{equation}
For $j\ge1$ differentiation of $b^{2j-1}(b^2+h)^{a+1}$
gives the recurrence
\begin{equation}
 I_j(h)=\frac{2l^{2j-1}(l^2+h)^{a+1}-(2j-1)h I_{j-1}(h)}
                     {2j+1+2a}.
\end{equation}
Its two analytic coefficients, of $1$ and $h^\beta$, obey
the same uniform convergence bounds as in the logarithmic
case on $|h|\le l^2/4$. In detail the first term is bounded
by $C_l l^{2j}$ and the multiplier of $I_{j-1}$ by $l^2/4$,
so induction bounds both coefficients by $C'_l l^{2j}$.
Substitution of $h=(t-u)^2D$ and summation against $J_{2j}$
give the required representation with
$B(s,u,u)=|C_a|D(s,u,u)^\beta J(0)>0$.

It remains to check the two endpoint arguments. If the
first density jet not identically zero has order $m_0$, apply
the differentiation formula for $T$ a total of
$m_0+\lceil\alpha\rceil+1$ times. The only unbounded term is
$k^{(\lceil\alpha\rceil)}(t)P^{m_0}F(t,0)$, because the lower
derivatives of $k$ are bounded at zero and the other endpoint
is away from zero. This again contradicts analyticity.

If the density is flat, the derivative interchange works as
before. Let $\epsilon_\alpha=1$ for $\alpha<2$ and $-1$ for
$\alpha>2$. The coefficients of $k(t-u)$ are
\begin{equation}
 c_n=\epsilon_\alpha(-1)^n\binom{\alpha}{n}u^{\alpha-n}.
\end{equation}
For $n\ge3$ these are positive and
\begin{equation}
 c_n\asymp_\alpha (1+n)^{-1-\alpha}u^{\alpha-n}.
\end{equation}
Indeed the absolute values of the binomial coefficients are
proportional to $\Gamma(n-\alpha)/\Gamma(n+1)$ for $n\ge3$
by the recurrence, and the bound follows from Stirling's
formula. The corresponding upper bound holds also for the
first three terms. With $b_j$ as before,
\begin{equation}
 \frac1{c_n}\sum_{j=1}^n |b_j c_{n-j}|
 \le C_\alpha\sum_{j=1}^n (1+j)^{1+\alpha}(u/R)^j
 =O_\alpha(u)
\end{equation}
uniformly for $n\ge3$ and small $u$. The same positive
coefficient lower bound argument gives zero Taylor radius of
convergence, a contradiction.
\end{proof}

\paragraph{Weaker moments.}
The same proof works with the normalized kernel
$|x-y|^q-|y|^q$, assuming only a finite $(q-1)$st absolute
moment when $q>1$, and no moments when $q\le1$. Indeed, for
$|y|>2|x_0|+1$ the order-zero difference is bounded by
$C_{x_0,q}|y|^{q-1}$ by the mean value theorem. In the exterior
binomial expansion the sum of the absolute values at positive
orders is bounded by $C_{q,\delta}|z|\,|x_0-y|^{q-1}$
for $|z|<\delta/8$. This follows since the fraction in that
expansion is bounded by $3|z|/|x_0-y|$ and the binomial
series with absolute coefficients is Lipschitz on $[0,1/2]$.
Normalization changes only terms analytic in the collar
parameter. The same moment assumptions control the remote
derivatives.

In particular this rules out free analytic arc endpoints
for $d=2$, $1<q<2$, and free analytic surface edges for
$d=3$, $0<q<2$, under the stated regularity. For a critical
law the required constancy on each collar follows from
vanishing velocity. Indeed near that collar one can
differentiate the potential continuously, since
$|z|^{q-1}$ is locally integrable against the smooth
$m$-dimensional density with uniformly vanishing integrals
on small balls. The target is locally bounded and the remote
derivatives are controlled as above. The gradient
therefore vanishes on the support by continuity. These are
local restrictions and do not exclude supports without such
edges.

\subsection{Transport on a planar critical arc}\label{part2}
\noindent We use the notation of Section~7.4 of the main text. Let $d=2$, $1<q<2$, $s=2-q$, $F(x)=qx|x|^{-s}$, $B=DF$ off zero, $N\nu=|\cdot|^{-s}*\nu$, $v_t=F*(\rho_t-\mu)$ and $D(t)=\int|v_t|^2\dd\rho_t$. We take $\rho_0,\mu\in\mathcal P_2\cap L^p$, $p>2/q$. For a limiting law $\sigma$ let $S=\supp\sigma$, $v=F*(\sigma-\mu)$ and $Z=\{v=0\}$. Theorem~7.9 of the main text separates the two sides of a critical arc by $Z$ when the entire trajectory converges. We first study the values of the potential on these two sides, and then give a condition under which $S$ itself separates them. References to equations numbered \MainEq{ch5-joint}{7.70}, \MainEq{ch5-matrix}{7.72}, \MainEq{ch5-mass}{7.78} and \MainEq{ch5-uniform}{7.80} are to the main text.

\subsubsection{Trapping from the two sides}
The next consequence uses positive initial mass in every open set.
It needs no regularity of the global separating set.
\begin{corollary}\label[corollary]{ch5-co:full}
Suppose in addition to the hypotheses of Theorem~7.9 of the main text that
$\supp\rho_0=\R^2$ and $\int |x|^q\dd\sigma(x)<\infty$. Put
\begin{equation}
 V(x)=\int |x-y|^q\dd(\sigma-\mu)(y),\qquad \nabla V=v.
\end{equation}
Then for $\sigma$-almost every $x_0\in S$ with $N\sigma(x_0)>N\mu(x_0)$,
\begin{equation}
 \sigma\{y: V(y)> V(x_0)\}>0 .
\end{equation}
In particular, when $S$ is connected there is no such set of
positive $\sigma$-measure.
\end{corollary}
\begin{proof}
First, $V(Z)$ has Lebesgue measure zero. We give details of the
critical-value argument for this particular regularity. On a fixed
bounded square consider the points of $Z$ where $H\ne0$. These
form a planar null set. Indeed at any such point $a$ the relation
$0=H(a)(y-a)+o(|y-a|)$ along $Z$ has the following consequence. For any nonzero row $w$ of $H(a)$ and every $\epsilon>0$, all sufficiently small $r>0$ satisfy
\begin{equation}
 Z\cap B_r(a)\subset\{y\in B_r(a):|w\cdot(y-a)|\le\epsilon|w|r\},
 \qquad |Z\cap B_r(a)|\le4\epsilon r^2 .
\end{equation}
Thus $a$ is not a density point of $Z$, and we apply the Lebesgue density theorem. If $a,b\in Z$, then
\begin{align}
 |V(b)-V(a)|&=\left|\int_0^1(v(a+t(b-a))-v(a))\cdot(b-a)\dd t\right|\notag\\
 &\le \tfrac12\Lip(v)|b-a|^2.
\end{align}
In particular, if squares $Q_i$ cover this null set, the measure of its image is at most $\sum_i\operatorname{diam}V(Z\cap Q_i)\le\Lip(v)\sum_i|Q_i|$. The latter sum can be made arbitrarily small.

Where $v=0$ and $H=0$, differentiability of $v$ gives
$V(a+h)-V(a)=o(|h|^2)$. For a fixed $\varepsilon>0$, restrict to
the compact subset of the square on which $v(a)=0$ and
$|V(a+h)-V(a)|\le\varepsilon |h|^2$ whenever $|h|\le 1/n$.
Cover the square by a mesh of side $1/(2n)$. The image of the
restricted set in each cell has diameter at most
$\varepsilon/(2n^2)$. Summation gives a bound $C\varepsilon$
independent of $n$. These compact sets increase in $n$, and
their union contains all the points in question. Send first
$n\to\infty$ and then $\varepsilon\downarrow0$, and exhaust the
plane by squares. This proves the critical-value assertion and
implies constancy of $V$ on every connected subset of $Z$.

Fix an $x_0$ as in Theorem~7.9 of the main text at which the conclusions
of that theorem hold. Write $c=V(x_0)$. The endpoints $a_+,a_-$
of a sufficiently short segment through $x_0$ in the positive
eigendirection belong to different components of $\R^2\setminus Z$
and have $V(a_\pm)>c$ by the quadratic expansion at $x_0$.
The segment meets $Z$ only at $x_0$.

We claim that for some
\begin{equation}
 c<\ell<\min(V(a_+),V(a_-)),\qquad \ell\notin V(Z),
\end{equation}
one endpoint lies in a bounded component of $\{V>\ell\}$.
We first describe the behavior at infinity. Put
$m=\int y\dd(\sigma-\mu)(y)$. If $m\ne0$, then
\begin{equation}
 v(x)=-B(x)m+o(|x|^{-s}) \qquad(|x|\to\infty).
\end{equation}
Indeed subtract $F(x)$ from the integrand. On bounded $y$ the
Taylor remainder times $|x|^s$ tends uniformly to zero. The
earlier difference bound on $F$ dominates the rescaled
integrand by $C|y|$. Since $B(x)$ has least eigenvalue
$q(q-1)|x|^{-s}$, $Z$ is compact. If $m=0$, we have
$V(x)\to0$ at infinity. Subtract $|x|^q-F(x)\cdot y$ from
the integrand, whose remainder is bounded by $C|y|^q$ by the
H\"older estimate on $F$, and tends to zero for fixed $y$.

Choose $\ell$ in the indicated interval with $\ell\notin V(Z)$
and $\ell\ne0$. If $m=0$ and $\ell>0$, the whole superlevel
is bounded. Otherwise choose $\ell'<c$ outside $V(Z)$,
and observe that
\begin{equation}
 K= Z\cap\{\ell'\le V\le \ell\}
\end{equation}
is compact. In fact either $Z$ is compact or $\ell<0$ and
$V\to0$. In both cases the same statement holds for a slightly
enlarged closed interval. Thus there are open intervals around
$\ell',\ell$ containing no critical values.
Choose a smooth real function $\chi$ supported in $(\ell',\ell)$,
equal to one near $c$, whose derivative is supported in those
two open intervals.

Let $O$ be the component of $\R^2\setminus Z$ containing $a_+$,
and mollify its indicator at scale $\varepsilon$ by a smooth unit
mass function supported on the ball of radius $\varepsilon$,
obtaining $f_\varepsilon$. Its gradient vanishes at distance more
than $\varepsilon$ from $\partial O\subset Z$. For all sufficiently
small $\varepsilon$, the $C^1$ field
\begin{equation}
 W=\chi(V)\nabla f_\varepsilon
\end{equation}
has compact support and vanishing curl. Indeed, when $Z$ is compact
the first property holds directly, and otherwise the support of
$\chi(V)$ is compact since $\ell<0$ and $V$ tends to zero.
On the compact region in question the support of
$\chi'(V)$ stays a positive distance from $Z$, so
$\chi'(V)\nabla f_\varepsilon=0$, giving the second property.
Consequently $W$ is the gradient of a function $G$ on $\R^2$
constant outside a large disk. Along the joining segment
$\chi(V)=1$ wherever $\nabla f_\varepsilon\ne0$, since the segment
meets $Z$ only at $x_0$. Hence
\begin{equation}
 G(a_+)-G(a_-)=f_\varepsilon(a_+)-f_\varepsilon(a_-)=1 .
\end{equation}
But $G$ is constant on each component of $\{V>\ell\}$, and has
one common value on all unbounded components. This proves the claim.

Denote the bounded component by $A$. Its compact boundary lies
in $\{V=\ell\}$, where $|v|>0$. Local uniform convergence now gives
$\nabla V\cdot v_t>0$ throughout a neighborhood of $\partial A$
at all sufficiently late times. Any characteristic in $A$ at such
a time $T$ stays in $A$ forever, since a first hit of its boundary
would require a nonpositive left derivative of $V$ along that
characteristic. The map $X_{0,T}$ is a homeomorphism onto the plane,
so $\rho_T(A)>0$. The closed-set bound in weak convergence gives
\begin{equation}
 \sigma\{V>c\}\ge \sigma(\overline A)
 \ge \limsup_{t\to\infty}\rho_t(\overline A)
 \ge \rho_T(A)>0 .
\end{equation}
The last assertion follows by constancy of $V$ on a connected $S$.
\end{proof}

\subsubsection{Separating by the support itself}
We give a version requiring a bound on the distance travelled over
some multiplicative time intervals. This version works with the
support, which can be appreciably smaller than the full critical set.
\begin{theorem}\label[theorem]{ch5-th:wind}
In the setting of Theorem~7.9 of the main text, assume that for every $A>1$
\begin{equation}\label{ch5-eq:wind}
 \liminf_{T\to\infty}\int_T^{AT}\sqrt{D(t)}\dd t<\infty .
\end{equation}
Then at $\sigma$-almost every point as in Theorem~7.9 of the main text
the two local sides lie in distinct components of $\R^2\setminus S$,
and at least one of those components is bounded. In particular
$S$ contains the entire local critical arc around the point.
If additionally $\supp\rho_0=\R^2$ and $S$ is connected, then
$N\sigma\le N\mu$ $\sigma$-almost everywhere. No moment assumption on
$\sigma$ beyond those inherited from the energy bound is needed.
\end{theorem}
For example, if $\liminf_{T\to\infty} T\int_T^\infty D(t)\dd t<\infty$, then \eqref{ch5-eq:wind} follows from
\begin{equation}
 \left(\int_T^{AT}\sqrt{D(t)}\dd t\right)^2
 \le (A-1)T\int_T^{AT}D(t)\dd t
 \le (A-1)T\int_T^\infty D(t)\dd t .
\end{equation}
\begin{proof}
Use the rectangle of Section~7.4.3 of the main text at an expanding point, and suppose
that either the sides communicate in $\R^2\setminus S$ or they
belong to two different unbounded components of that open set.
In the first case close the segment exactly as in Section~7.4.3 of the main text,
with $S$ in place of $Z$. In the second case take polygonal
arcs running from the positive and negative portions of the
vertical segment to outside a large disk, avoiding $S$. They
are disjoint because their components are distinct. Each can
be made simple, leaving the original segment for the last time at
a point of the same sign as its starting point. This follows by
a perturbation with finitely many intersections as in Section~7.4.3 of the main text,
since a meeting on the other half of the segment would connect
the two sides. The two paths may be continued to arbitrarily
large radii without changing the geometry near the origin.
Indeed, one may first choose simple polygonal paths from the two
horizontal faces of a fixed rectangle to the exterior of any disk,
and keep only the portion after their last visit to the rectangle.
Here one needs to ensure that these last visits occur on the
intended sides. In the case of distinct components, every point of
the rectangle except the graph is joined by a vertical segment to
the face on its own side. Every point of the graph belongs to $S$,
since a missing point would connect the sides. Hence the last
visits occur on the intended sides. Connect each last visit to
the central part of the corresponding horizontal face through
the same side in the rectangle, avoiding a fixed smaller rectangle.
For this last step follow the appropriate horizontal face and, if
necessary, a vertical side up to the visit. The two connecting paths
are disjoint and simple, and the exterior paths touch the rectangle
only at their initial points. The smaller rectangle about the origin
can now be fixed once and for all. In what follows use this smaller
rectangle, with $b=h$ as before.

In the second case fix $R$ large, take the two paths out to the
circle of radius $4R$ stopping at their first hits of that circle,
and join those hits on the circle. This gives a simple closed
curve as before. Its geometry in our fixed rectangle is independent
of $R$. Call the corresponding domain $O$ as before. If its interior
is locally on the right instead of the left, we may reflect
horizontally. This only interchanges the two mass bounds below.

Choose $p_\pm$ as in Section~7.4.4 of the main text. Let $\delta>0$ be smaller than
one tenth of each of the three positive projected masses used
there. Choose $A$ so large that
\begin{equation}
 \lambda(A-1)/2 > L_0\coloneqq\|\operatorname{tr}(B*\mu)\|_\infty ,
\end{equation}
and take $T_j\to\infty$ realizing
\eqref{ch5-eq:wind} with a common length bound $M<\infty$.

We check the modification of \MainEq{ch5-mass}{7.78} for
$T_j\le t\le AT_j$. In the first case the integral of all
fixed-gradient error terms is bounded by
\begin{equation}
 C\int_{T_j}^{AT_j}\int_K |v_u|\dd\rho_u\dd u
 \le CM\sup_{u\ge T_j}\rho_u(K)^{1/2}=o(1)
\end{equation}
where the compact neighborhood $K$ of Section~7.4.4 of the main text now avoids $S$.
In the second case apply the same cutoff construction in the disk
of radius $3R$, and multiply the resulting weights by a smooth
$0\le\psi_R\le1$ equal to one on $B_R$, zero outside $B_{2R}$,
with $|\nabla\psi_R|\le C/R$. The portion of the curve used in the
cutoff construction away from the central segment is compact there
and avoids $S$. Consequently all the preceding errors there are
$o(1)$ as $j\to\infty$ for fixed $R$, allowing constants to depend
on $R$. When the derivative falls on $\psi_R$, the error is bounded by
\begin{align}
 C\int_{T_j}^{AT_j}\int |\nabla\psi_R|\,|v_t|\dd\rho_t\dd t
 &\le\frac{C}{R}\int_{T_j}^{AT_j}
 \left(\int |v_t|^2\dd\rho_t\right)^{1/2}\dd t
 \le\frac{CM}{R}.
\end{align}
The endpoint cost of removing $\psi_R$ is bounded by
$2\sup_{t\ge T_j}\rho_t(\R^2\setminus B_R)$. Choose $R$ first so
large that $CM/R+2\sigma(\R^2\setminus B_R)<\delta/2$.
The closed-set bound gives total error less than $\delta$ for
large $j$. For \MainEq{ch5-uniform}{7.80} the closing arc on the circle
might charge $\sigma$. One can use the same cutoff $\psi_R$,
for which weak convergence is uniform over the graphs by the
previous argument, losing at most an additional
$\sup_{t\ge T_j}\rho_t(\R^2\setminus B_R)+\sigma(\R^2\setminus B_R)$.
Thus \MainEq{ch5-uniform}{7.80} holds with error less than $\delta$ for
large $j$.

The graph argument now keeps both graphs in the rectangle up to
$AT_j$ and retains at least $\delta$ mass between them.
Let $E_j$ be the set of initial points whose characteristics stay in the closed rectangle throughout $[T_j,AT_j]$. Following the points between the two graphs at time $AT_j$ backwards to $T_j$, we obtain $\rho_0(E_j)\ge\delta$. For $x\in E_j$, the global bound $\operatorname{div}v_t\ge-L_0$ and the bound in the rectangle give
\begin{align}
 \log\det D X_{0,AT_j}(x)
 &=\left(\int_0^{T_j}+\int_{T_j}^{AT_j}\right)
  \operatorname{div}v_t(X_{0,t}(x))\dd t\notag\\
 &\ge-L_0T_j+\frac{\lambda}{2}(A-1)T_j.
\end{align}
Consequently,
\begin{equation}
 e^{(\lambda(A-1)/2-L_0)T_j}|E_j|
 \le\int_{E_j}\det D X_{0,AT_j}(x)\dd x
 = |X_{0,AT_j}(E_j)|\le4bh .
\end{equation}
By our choice of $A$, $|E_j|\to0$. This contradicts $\delta\le\rho_0(E_j)$ since $\rho_0$ is absolutely continuous.
The two sides thus lie in distinct complementary components of
$S$ and one is bounded. As before, a missing point of the graph
would join the two sides.

Lastly define
\begin{equation}
 \widetilde V(x)=\int\big(|x-y|^q-|y|^q\big)\dd(\sigma-\mu)(y).
\end{equation}
This integral and its derivative are locally well-defined by the
moment of order $q-1$, and $\nabla\widetilde V=v$.
The critical-value argument of Corollary~\ref{ch5-co:full} applies
unchanged, giving a constant value $c$ on the connected support.
Let $U$ be the bounded complementary component just found.
Its boundary lies in $S$. At points in $U$ sufficiently near $x_0$
on the normal segment, the potential is strictly larger than $c$.
Take a regular level strictly between these two values. The
superlevel component containing the chosen point cannot leave $U$
since $\widetilde V=c$ on its boundary. The trapping argument
of Corollary~\ref{ch5-co:full} gives positive mass at a value above
$c$, a contradiction.
\end{proof}

\subsubsection{A single orbit of accumulation points}
Here we extend the conclusions by a rotating change of coordinates,
in the spirit of the moving trapping regions in Section~7.3 of the main text.
\begin{corollary}\label[corollary]{ch5-co:orb}
In Theorem~7.9 of the main text, Corollary~\ref{ch5-co:full} and
Theorem~\ref{ch5-th:wind}, the hypothesis of a full weak limit can
be replaced by the following. The probability $\sigma$ is a weak
accumulation point and every weak accumulation point is obtained
from it by an isometry preserving $\mu$.
\end{corollary}
\begin{proof}
Translate to the barycenter of $\mu$. Its group of isometries is
then a closed subgroup of $O(2)$. Its subgroup of rotations is
finite or contains all rotations, since an infinite closed subgroup
of the circle contains arbitrarily small nonzero rotations and thus
a dense set of rotations. The accumulation set is connected.
Indeed the trajectory is continuous and tight by Theorem~2.1 of the main text, so the accumulation set is the nested
intersection of its compact connected closed tails. If the group
is finite, the accumulation set must be a singleton. If the group
contains all rotations, the orbit is the union of the rotation orbit
and at most one other rotation orbit from a reflection. These two
compact sets are disjoint or coincide. Thus every accumulation
point lies in the rotation orbit of $\sigma$. The case where
$\sigma$ is itself invariant under all rotations again gives a
singleton. In the singleton cases tightness gives a full limit.

In the remaining case consider the complex observables
\begin{equation}
 Z_{n,a}(\nu)=\int a(|x|)e^{in\arg x}\dd\nu(x),
 \qquad n\ge1,\quad a\in C_c^\infty((0,\infty);\R).
\end{equation}
Let $k$ be the greatest common divisor of the positive integers $n$
for which some such observable of $\sigma$ is nonzero. This set
is nonempty by lack of rotation invariance. Indeed the observables
together with their conjugates and radial tests determine a
probability on the punctured plane by trigonometric approximation
on compact annuli, and total mass determines any remaining atom
at the origin. The stabilizer of $\sigma$ in the rotations
therefore consists exactly of rotations through multiples of
$2\pi/k$. Choose finitely many nonzero observables with indices
$n_j$ and integers $m_j$ such that $\sum_j m_j n_j=k$.
Write $R_\theta$ for rotation through $\theta$. The product
\begin{equation}
 \Gamma(\nu)=\prod_j
 \left(\frac{Z_{n_j,a_j}(\nu)}{Z_{n_j,a_j}(\sigma)}\right)^{m_j}
\end{equation}
is well-defined on a neighborhood of the compact orbit and
$\Gamma((R_\theta)_\#\sigma)=e^{ik\theta}$. For all sufficiently late
times its modulus and the moduli of the individual observables
are bounded away from zero by tightness and the orbit hypothesis.
On this time interval choose a continuous lift $\theta(t)$ of
the phase divided by $k$, so $e^{ik\theta(t)}=\Gamma(\rho_t)/|\Gamma(\rho_t)|$.
Differentiation along the characteristics gives
\begin{equation}
 |\theta'(t)|\le C\sqrt{D(t)},\qquad \theta'(t)\to0 .
\end{equation}
For the first bound, the test gradients are bounded, and
$k\theta'=\Ima(\Gamma'(\rho_t)/\Gamma(\rho_t))$ with the prime denoting time
differentiation. For the second assertion, take any late sequence
and a weakly convergent subsequence. The velocities converge
uniformly on compact sets to the force of that subsequential
limit. This force vanishes on its support. To see this, replace
each time $t_i$ by a time in $[t_i,t_i+1]$ where $D$ tends to zero.
For all bounded Lipschitz tests of Lipschitz constant at most one,
the change in expectation is bounded by
$(\int_{t_i}^{t_i+1}D(t)\dd t)^{1/2}$, so the weak limit is
unchanged. Now apply the compact-set argument in Section~2 of the main text.
Thus every observable derivative tends to zero on the original
subsequence by its compactly supported gradient.

The laws $\nu_t=(R_{-\theta(t)})_\#\rho_t$ converge weakly to
$\sigma$. Indeed along any subsequence one may take a further
subsequence with $\rho_t\rightharpoonup (R_\alpha)_\#\sigma$
and $R_{\theta(t)}\to R_\beta$. Then $e^{ik\alpha}=e^{ik\beta}$,
which gives the claim by the stabilizer description. In this
frame the transport field is
\begin{equation}
 u_t(x)=F*(\nu_t-\mu)(x)-\theta'(t)Jx,\qquad
 J(x,z)=(-z,x).
\end{equation}
It converges locally uniformly to $v$, its extra derivative is
skew-symmetric and tends to zero, and the original dissipation is
$D(t)=\int|F*(\nu_t-\mu)|^2\dd\nu_t$. Thus the estimates of
Section~7.4.2 of the main text hold for the symmetric derivative in the moving frame,
since the extra field drops out of the relative distance equation.
The global estimate on $N$ can equivalently be applied before the
rotation. The estimate \MainEq{ch5-matrix}{7.72} holds for the full derivative
of $u_t$ at late times after using a slightly smaller tolerance in
\MainEq{ch5-joint}{7.70}. The cone and Jacobian arguments are unchanged.

On each compact $K$ disjoint from $Z$, one has
$|u_t|\le2|F*(\nu_t-\mu)|$ at sufficiently late times, so the
estimate in Section~7.4.4 of the main text uses the same dissipation.
The strict inward speed at a bounded regular level in Section~S1.2.1
follows from the local uniform convergence of $u_t$. Finally,
on any compact $K$ disjoint from $S$, Cauchy--Schwarz and the bound
for $\theta'$ give
\begin{equation}
 \int_K |u_t|\dd\nu_t\le C_K\sqrt{D(t)}\nu_t(K)^{1/2}.
\end{equation}
In the estimate in Section~S1.2.2 use a radial $\psi_R$ centered at
the barycenter, taking $R$ large enough to contain the local
rectangle in $B_R$. Then $Jx\cdot\nabla\psi_R=0$, and the bound
$CM/R$ is unchanged. The global compression estimate also holds
by invariance of the divergence. These checks give all three
conclusions in the moving frame.
\end{proof}

\subsubsection{A necessary current along an expanding arc}
The same length assumption gives a quantitative restriction on the
mass distribution along the arc. Write $\mathcal H^1$ for length.
\begin{proposition}\label[proposition]{ch5-prop:current}
Under the hypotheses of Theorem~\ref{ch5-th:wind}, at $\sigma$-almost
every point in the expanding part there is a vector field
$w\in L^2(\sigma;\R^2)$ with
\begin{equation}
 \operatorname{div}(w\sigma)=0\quad\text{on }\R^2,
 \qquad
 w\sigma=a\,\tau\,\mathcal H^1
 \quad\text{on a local support arc through the point}.
\end{equation}
Here $a\ne0$ is a constant and $\tau$ is the oriented unit tangent.
Consequently if $\sigma=p\,\mathcal H^1+\sigma_{\rm sing}$
on this arc is the Lebesgue decomposition with respect to length,
then
\begin{equation}\label{ch5-eq:recip}
 \int\frac{1}{p}\dd\mathcal H^1<\infty .
\end{equation}
The reciprocal is understood to be infinite where $p=0$.
The conclusions also hold under the single orbit hypothesis in
Corollary~\ref{ch5-co:orb} with $w\in L^2_{\rm loc}(\sigma;\R^2)$.
\end{proposition}
\begin{proof}
Work first with a full limit, with the rectangle, the two initial
graphs and the times $T_j$ and $AT_j$ in the proof of
Theorem~\ref{ch5-th:wind}. The support fills the graph of $g$ there.
For any choice of $u_j\in[T_j,AT_j]$ consider the vector measures
\begin{equation}
 J_j=\int_{T_j}^{u_j}v_t\rho_t\dd t .
\end{equation}
After extraction these converge against all compactly supported
continuous tests to a vector measure $J=w\sigma$. Indeed they have
total variation at most $M$, and for every continuous compactly
supported vector field $b_0$ the estimate
\begin{equation}
 \left|\int b_0\cdot\dd J_j\right|
 \le M \sup_{t\ge T_j}\left(\int |b_0|^2\dd\rho_t\right)^{1/2}
 \longrightarrow M\|b_0\|_{L^2(\sigma)}
\end{equation}
on the right passes to the limit. The representation theorem on
$L^2(\sigma)$ gives the claim with $\|w\|_{L^2(\sigma)}\le M$.
The continuity equation gives $\operatorname{div}J=0$ because
both endpoint laws converge to $\sigma$.

Inside the rectangle any such current must have the claimed
form with a possibly zero $a$. In fact use a test equal to
$\phi(x)$ on a vertical neighborhood of the graph, with
$\phi\in C_c^1((-b,b))$, to see that the first component,
projected onto the horizontal coordinate, has derivative zero
and equals $a\dd x$. A further test equal to
$(z-g(x))\phi(x)$ near the graph gives the projection
$a g'(x)\dd x$ for the vertical component. These $C^1$ tests
are admissible by approximation. Thus the current on the graph
is the tangent times $a$ and length measure.

Suppose all choices and extractions have $a=0$.
Choose a smooth $0\le\psi\le1$ which is zero to the left of
$-3b/4$, one to the right of $-b/2$, and take the cutoff $\eta(z)$
of Section~7.4.4 of the main text. For each transported graph $f_t$ until its first
hit of $|f_t(0)|=b/5$, or $AT_j$ if earlier, use the weight
\begin{equation}
 W_{f_t}(x,z)=\eta(z)\psi(x)\mathbf1_{x<f_t(z)}
\end{equation}
in the rectangle, extended by zero outside it.
As in Section~7.4.4 of the main text differentiation of the indicator contributes
nothing. On the support of $\psi'$ the indicator is always one
because $|f_t|\le b/5+h/4<b/2$. The term with $\eta'$ contributes
$o(1)$ after time integration by the compact-set estimate away
from $S$ in Section~S1.2.2. It follows for any permitted $u_j$ that
\begin{equation}
 \int W_{f_{u_j}}\dd\rho_{u_j}
 -\int W_{f_{T_j}}\dd\rho_{T_j}
 =\int\eta(z)\psi'(x)\dd (J_j)_1(x,z)+o(1)=o(1).
\end{equation}
The last equality holds uniformly over the permitted endpoints,
since otherwise a violating sequence could be extracted to a
limit current nonzero in the rectangle.
Weak convergence for these moving weights is uniform by the
argument of \MainEq{ch5-uniform}{7.80}. Along the support, $\eta=1$ and
$\psi=1$ between the initial and possible final cuts. Thus neither
graph can reach the horizontal margin by the same positive
interval masses as in Section~7.4.4 of the main text. The difference of the two
weights has integral bounded below at $AT_j$, which again forces
a positive mass of labels to stay inside the rectangle. This
contradicts the volume estimate in Section~S1.2.2.

For a current with $a\ne0$, the identity $wp=a\tau$ holds
$\mathcal H^1$-almost everywhere on the arc, where the product
is zero wherever $p=0$. Consequently
$a^2\int p^{-1}\dd\mathcal H^1\le\int |w|^2\dd\sigma$,
proving \eqref{ch5-eq:recip}.
In the single orbit case replace $v_t,\rho_t$ by $u_t,\nu_t$
from Section~S1.2.3 in the definition of the current and in the
transported tests. On each compact set the length bound still
holds with a constant depending on that set since
$|\theta'|\le C\sqrt D$. A diagonal extraction gives the claimed
locally square integrable field, which suffices in the rectangle.
\end{proof}

\subsubsection{A geometric condition for a finite second moment}
The moment assumption in Corollary~\ref{ch5-co:full} is automatic if
the critical set reaches large radii in sufficiently many directions.
\begin{proposition}\label[proposition]{ch5-prop:bal}
Suppose $\mu$ has finite second moment and $\sigma$ has a finite
moment of some order $b$ satisfying
$2(q-1)/q<b<q/2$. With $Z=\{F*(\sigma-\mu)=0\}$, assume there are
radii $R_j\to\infty$ for which
\begin{equation}\label{ch5-eq:bal}
 \operatorname{dist}\big(0,\operatorname{conv}
        (Z\cap\partial B_{R_j})\big)\le C .
\end{equation}
Then $\sigma$ has finite second moment.
\end{proposition}
The interval for $b$ is nonempty since $q^2-4(q-1)=(2-q)^2>0$.
The moment bound in Section~2 of the main text applies to every weak accumulation
point with this $b$. The critical set in \eqref{ch5-eq:bal} may in
particular contain opposite points on arbitrarily large circles.

\begin{proof}
We first give a bound for a probability $\tau$ on the unit circle
whose first moment $m$ satisfies $|m|\le\varepsilon\le1$.
Write $a=q-1=1-s$. For $w\in\R^2$ set
\begin{equation}
 L_\tau(w)=1-\int (1-\omega\cdot w)|\omega-w|^{-s}\dd\tau(\omega),
\end{equation}
with the integrand interpreted as zero at $w=\omega$. Put
$t=|w|$. We claim that there are constants $c_1,C_1>0$ depending
only on $q$ such that
\begin{equation}\label{ch5-eq:meanforce}
 c_1\min(t^2,1)-C_1\varepsilon\min(t,t^a)
 \le L_\tau(w)\le
 C_1\min(t^2,1)+C_1\varepsilon\min(t,t^a).
\end{equation}

For $0\le t\le1$, put $u=\omega\cdot w$ and
$d=t^2-u^2\ge0$. One has
\begin{equation}
 (1-u)\big((1-u)^2+d\big)^{-s/2}
 \le 1-au-c_2 t^2 .
\end{equation}
Indeed, let $G(u,d)=(1-u)((1-u)^2+d)^{-s/2}$. For $-1\le u<1$,
\begin{align}
 G(u,d)&\le G(u,0)=(1-u)^a,\\
 \partial_u^2 G(u,0)&=-a(1-a)(1-u)^{a-2}\le-a(1-a)2^{a-2}.
\end{align}
Hence $G(u,d)\le 1-au-c_3 u^2$, also at $u=1$ by continuity. If $|u|\le1/2$ and $0\le d\le1$, then
\begin{equation}
 \partial_dG(u,d)=-\tfrac s2(1-u)((1-u)^2+d)^{-1-s/2}
 \le-\tfrac s4(13/4)^{-1-s/2}.
\end{equation}
Combining the bounds controls $u^2+d=t^2$. If $|u|>1/2$, use $t^2\le4u^2$. Averaging now gives $L_\tau(w)\ge c_2t^2+a m\cdot w$. Conversely, for $t\le1/2$,
\begin{equation}
 (1-u)(1-2u+t^2)^{-s/2}=(1-u)(1+su+O(t^2))=1-au+O(t^2).
\end{equation}
The remainder is also $O(t^2)$ on $1/2<t\le1$ by boundedness. This gives the upper bound.

For $t>1$, let $f(u)=(1-u)(1+t^2-2u)^{-s/2}$ on $[-t,t]$.
Then
\begin{equation}
 f''(u)=s(1+t^2-2u)^{-s/2-2}
       \big(s-2t^2+(2-s)u\big)<0
\end{equation}
since the bracket is at most $(1-t)(s+2t)$. Hence
$f(u)\le f(0)+u f'(0)$, where $f(0)\le2^{-s/2}$ and
$|f'(0)|\le C_2 t^{-s}$. This proves the lower bound.
For the upper bound the integrand is bounded when $1<t\le2$.
When $t>2$ one has $f(u)=-ut^{-s}+O(t^{-s})$ uniformly on
$[-t,t]$ by the mean value theorem. Integration proves the
upper bound and completes \eqref{ch5-eq:meanforce}.

Now take $R=R_j$ large and choose a probability $\tau$ supported
on the directions $\omega$ with $R\omega\in Z$ and satisfying
$|m|\le C/R$, which is possible by \eqref{ch5-eq:bal}. Dot the
force equation at $R\omega$ with $\omega$, divide by $qR^{q-1}$
and average in $\tau$. Since the two laws have the same mass,
\begin{equation}
 \int L_\tau(y/R)\dd\sigma(y)=\int L_\tau(y/R)\dd\mu(y).
\end{equation}
After multiplication by $R^2$ the right side is bounded above
by a constant independent of $R$, using \eqref{ch5-eq:meanforce},
$\min(t,t^a)\le t$ and the second moment. Put
$M_R=\int\min(|y|^2,R^2)\dd\sigma(y)$.
The lower bound on the left gives
\begin{align}
 c_1 M_R
 &\le C_3+C_3\int_{|y|\le R}|y|\dd\sigma(y)
       + C_3 R^{1-a}\int_{|y|>R}|y|^a\dd\sigma(y)\notag\\
 &\le C_3+C_3 M_R^{1/2}
       + C_4 R^{1-a}(M_R/R^2)^{1-a/b}.
\end{align}
For the last term we used H\"older with the finite $b$th moment
and $\sigma\{|y|>R\}\le M_R/R^2$.
The exponent $-1-a+2a/b$ of $R$ is negative by the choice of
$b$. Both exponents of $M_R$ on the right are less than one.
Thus $M_R$ stays bounded along the indicated radii, proving the
claim by monotone convergence along an increasing subsequence.
\end{proof}

\begin{corollary}\label[corollary]{ch5-co:bal}
Suppose $\sigma$ has finite first moment and the same barycenter as
$\mu$. For $R>0$ put
\begin{equation}
 \delta_R=\frac{\operatorname{dist}
  (0,\operatorname{conv}(Z\cap\partial B_R))}{R},
\end{equation}
setting $\delta_R=1$ for an empty section. If $\sigma$ has infinite
second moment then
\begin{equation}
 \int_1^\infty\delta_R\,\frac{\dd R}{R}=\infty .
\end{equation}
If in addition $\int |y|^{1+\gamma}\dd\sigma(y)<\infty$
for some $0<\gamma<1$, then
\begin{equation}
 \liminf_{L\to\infty}
 \frac1{\log L}\int_1^L\delta_R\,\frac{\dd R}{R}
 \ge c_q\gamma ,
\end{equation}
where $c_q>0$ depends only on $q$. Thus for a connected unbounded
critical support arising in this problem, an infinite second moment
requires a positive lower logarithmic density of radii where
the directions of the full critical set lie in a closed half-plane
at distance at least a fixed positive fraction of the radius from
the origin.
\end{corollary}

\begin{proof}
The last assertion follows from the first-moment and connected
support estimates of \cite[Theorem~6.3]{SuppRSW}, since an accumulation
point has finite energy by Fourier Fatou, and since $0\le\delta_R\le1$.
The half-plane follows by separating the origin from the compact
convex hull of the section. The function $\delta_R$ is measurable.
Indeed if $R_j\to R>0$ and $\liminf\delta_{R_j}<1$, pass to a
subsequence realizing this lower limit. Minimizing points are convex
combinations of at most three points in the sections. This follows
by eliminating affine dependencies among the points of any longer
combination. Passing to further subsequences in the points and
weights, use closedness of $Z$ to obtain $\delta_R\le\liminf\delta_{R_j}$.

To prove the estimates, first assume the section is nonempty and
choose $\tau$ as above with $|m|=\delta_R$. Replace $L_\tau(w)$ by
$L_\tau(w)-a m\cdot w$ in the force comparison. This leaves the
comparison valid by equality of the barycenters. The proof of
\eqref{ch5-eq:meanforce} shows that for $t\le1$ the corrected expression
is bounded above and below by positive multiples of $t^2$.
For $t>1$ its absolute value is bounded by $C(1+\delta_R t)$
and its lower bound is $c-C\delta_R t$. Therefore the target
contribution after multiplication by $R^2$ is bounded by
$C\int |y|^2\dd\mu(y)$ and
\begin{equation}
 M_R\le C\int |y|^2\dd\mu(y)
        +C\delta_R R\int_{|y|>R}|y|\dd\sigma(y).
\end{equation}
If the second moment is infinite, take $R_0$ so large that the
first term is at most $M_R/2$ for every $R\ge R_0$.

Set $B_0(R)=\int_R^\infty M_t t^{-2}\dd t$. Tonelli's theorem gives $B_0(R)=\int b_R(|y|)\dd\sigma(y)$, where
\begin{equation}
 b_R(r)=\int_R^\infty\frac{\min\{r^2,t^2\}}{t^2}\dd t
 =\begin{cases}
 r^2/R,&r\le R,\\
 \displaystyle\int_R^r\dd t+r^2\int_r^\infty t^{-2}\dd t=2r-R,&r>R.
 \end{cases}
\end{equation}
In particular $r\mathbf1_{\{r>R\}}\le b_R(r)\le2r$ and $b_R(r)\to0$ for fixed $r$. Thus $B_0(R)\to0$ by the first moment assumption and $B_0(R)\ge\int_{|y|>R}|y|\dd\sigma(y)$.
Consequently
\begin{equation}
 -\frac{R B_0'(R)}{B_0(R)}
   =\frac{M_R}{R B_0(R)}\le C\delta_R\qquad(R\ge R_0).
\end{equation}
At an empty section the same inequality holds because
$B_0(R)\ge M_R/R$ by monotonicity of $M_R$.
Integrating the logarithmic derivative on $[R_0,L]$ yields
\begin{equation}
 C\int_{R_0}^L\delta_R\,\frac{\dd R}R
 \ge\log B_0(R_0)-\log B_0(L)\longrightarrow\infty.
\end{equation}
If the moment of order $1+\gamma$ is finite, the two cases above give $b_L(r)\le2L^{-\gamma}r^{1+\gamma}$. Consequently,
\begin{equation}
 C\int_{R_0}^L\delta_R\,\frac{\dd R}R
 \ge\gamma\log L+\log\left(\frac{B_0(R_0)}{2\int |y|^{1+\gamma}\dd\sigma(y)}\right).
\end{equation}
Dividing by $\log L$ and taking the lower limit gives the second assertion.
\end{proof}

\section{Concentration near a critical set}
\subsection{Concentration near a circle}\label{part3}
\noindent Consider the ordinary planar energy-kernel flow with $1<q<2$.
If it has a $W_2$ accumulation point with continuous strictly positive
density on a circle, the average squared distance to this circle on $[T,2T]$
is bounded below by a constant times $T^{-2/((2-q)(q+1))}$.
No bounds on the angular projections of the evolving laws are assumed.
The proof uses tangential repulsion over a time interval depending
on the angular scale. A limiting one-dimensional critical law would
have to be both nonconstant and constant.
\par\medskip

\subsubsection{Statement}
Set $s=2-q$, $b=q-1=1-s$. Let $\mu,\rho_0$ be probability densities
in $\mathcal P_2(\R^2)\cap L^p(\R^2)$ with $p>2/q$.
Use the characteristic solution from \cite[Theorem 1.2, Proposition 3.8]{SuppRSW},
with
\begin{equation}
 F(x)=q|x|^{-s}x,\quad v_\rho=F*(\rho-\mu),\quad
 \partial_t\rho+\operatorname{div}(\rho v_\rho)=0.
\end{equation}
Write $N\rho=|\cdot|^{-s}*\rho$,
$D(t)=\int |v_{\rho_t}|^2\dd\rho_t$,
and $E_\mu(\rho)=-\frac12\iint|x-y|^q\dd(\rho-\mu)^{\otimes2}$.
Thus $E(t)=E_\mu(\rho_t)$ satisfies $E'=-D$.
For the unit circle define
\begin{equation}
 h(x)=\big||x|-1\big|,\qquad V(t)=\int h^2\dd\rho_t.
\end{equation}

\begin{theorem}\label[theorem]{ch7-main}
Suppose $\sigma=f(\theta)\dd\theta$ on the unit circle, where $f$
is continuous with $\min f>0$. Suppose $\sigma$ is either a weak
full limit or a $W_2$ accumulation point as $t\to\infty$.
Then, writing $p_*=2/[s(q+1)]$, one has
\begin{equation}
 \liminf_{T\to\infty}T^{p_*-1}\int_T^{2T} V(t)\dd t>0 .
\end{equation}
Translation and scaling give the assertion for any fixed circle.
\end{theorem}

The question is whether an ordinary density solution could approach
such a circle. This theorem rules out sufficiently rapid radial
concentration. Its conclusion does not exclude a slower approach.
Here we estimate the distance to the circle directly by controlling the angular concentration at small scales. We refer to Section~S2.2 for a related time estimate on surfaces in dimension three.

\subsubsection{Preliminaries}
We record
\begin{equation}\label{ch7-inv}
 \sup_{t\ge0}\|N\rho_t\|_{L^\infty(\rho_t)}<\infty .
\end{equation}
This is the inverse-potential bound of Section~2 of the main text.
The same section shows that the limiting force vanishes everywhere
on the circle, since the law is critical and has full support there.

In either case of Theorem~\ref{ch7-main},
\begin{equation}\label{ch7-unique}
 t_j\to\infty,\quad V(t_j)\to0
 \qquad\Longrightarrow\qquad
 \rho_{t_j}\to\sigma\ \text{in }W_2.
\end{equation}
Indeed the angular projections are precompact in $W_2$ and the
squared radial cost is $V(t_j)$, so it suffices to prove uniqueness
of any limit $\nu$ on this sequence. For a full weak limit this
is immediate. Otherwise the assumed $W_2$ accumulation gives
$E_\infty:=\lim_t E(t)=E_\mu(\sigma)$ by $q<2$.
Then $E_\mu(\nu)=E_\infty$. The function
$|\cdot|^q*(\sigma-\mu)$ is constant on the circle by criticality,
so $E_\mu(\nu)-E_\mu(\sigma)=E_\sigma(\nu)$. Strict definiteness
from the Fourier formula gives $\nu=\sigma$.

There is an occupied arc of strictly positive divergence.
Here is a direct proof. Let $\tau$ be uniform probability on the circle
and $I(r)=\int|\omega-r e_1|^{-s}\dd\tau(\omega)$.
On $0\le r<1$ the binomial series for the product
$(1-r e^{i\theta})^{-s/2}(1-r e^{-i\theta})^{-s/2}$
has mean $\sum_{n\ge0}((s/2)_n/n!)^2r^{2n}$, where $(a)_n$ is the
rising factorial. Thus $I$ increases strictly to $I(1)$ by integrability
and domination near one. For $r>1$ use $I(r)=r^{-s}I(1/r)$.
Consequently
\begin{equation}
 \int\operatorname{div}v_\sigma\dd\tau
 =q^2\left(I(1)-\int I(|y|)\dd\mu(y)\right)>0 .
\end{equation}
The potentials are continuous there. Truncating the source kernel
at a sufficiently high level and using weak convergence gives fixed
balls $B'\Subset B$ and constants $m,\kappa>0$ with
$\rho_t(B')>2m$ and $\operatorname{div}v_{\rho_t}>\kappa$ on $B$
whenever $\rho_t$ is sufficiently close to $\sigma$ in the
bounded Lipschitz metric.

We localize the volume estimate in the proof of Theorem~1.1 of the main text. Write
$E_\infty=\lim_{t\to\infty}E(t)$ and $e(t)=E(t)-E_\infty$.
There exist $c,\epsilon>0$ such that at every sufficiently large $t$,
\begin{equation}\label{ch7-budget}
 V(t)\le\epsilon\quad\Longrightarrow\quad e(t)\ge c/t .
\end{equation}
Indeed by \eqref{ch7-unique} these states lie in a smaller fixed
neighborhood of $\sigma$ for $\epsilon$ small and $t$ large.
For $A>1$ the root mean squared maximal displacement over
$[t,At]$ is bounded by $\sqrt{(A-1)t e(t)}$.
If this is sufficiently small, the state remains in the original
neighborhood throughout, since bounded Lipschitz distance is
bounded by root mean squared displacement. Taking the bound smaller
than $\sqrt m\operatorname{dist}(B',\partial B)$ also ensures that
at least $m$ mass stays inside $B$. Since the divergence is bounded
below by $-C$ globally, this cohort had initial area at most
$|B|\exp(Ct-\kappa(A-1)t)$. Fixing $A$ large contradicts absolute
continuity as $t\to\infty$ and proves \eqref{ch7-budget}.

\subsubsection{Angular forces and energy}
Let $\T=\R/(2\pi\mathbb Z)$ with arc distance $d$.
Use $\theta(x)=\arg x$ and $\omega(x)=x/|x|$, assigning arbitrary
values at zero. Let $m_t=\theta_\#\rho_t$ and
\begin{equation}
 k(u)=|2\sin(u/2)|^q,\quad g_t=k'*(m_t-f\dd\theta).
\end{equation}
Convolution here integrates against the displayed measure.
When $|x|\ge1/2$ define
$R_t(x)=v_{\rho_t}(x)\cdot\omega(x)^\perp/|x|-g_t(\theta(x))$,
where $\perp$ denotes counterclockwise rotation by $\pi/2$.
Set $R_t=0$ elsewhere. Uniformly in time,
\begin{equation}\label{ch7-error}
 \int R_t^2\dd\rho_t\le C V(t),\qquad
 |g_t(\theta(x))|\le C(|v_{\rho_t}(x)|+|R_t(x)|+h(x)).
\end{equation}
By criticality the tangential component at $\omega(x)$ of the force of $\omega_\#\rho_t-\mu$ equals $g_t(\theta(x))$. To compare the two forces, use
\begin{equation}
 |F(u+w)-F(u)|\le C|u|^{-s}|w|\qquad(u\ne0).
\end{equation}
For $|w|\le |u|/2$ this follows by integrating $\nabla F$ along the segment. For $|w|>|u|/2$ use $|F(u+w)|+|F(u)|\le C|w|^{1-s}$. Since $|\omega(x)-x|=h(x)$, the source error is bounded by
\begin{equation}
 A_t(x)=C\int |x-y|^{-s}(h(x)+h(y))\dd\rho_t(y).
\end{equation}
Cauchy--Schwarz, symmetry and \eqref{ch7-inv} give
\begin{align}
 \int A_t^2\dd\rho_t
 &\le C\int N\rho_t(x)\int\frac{h(x)^2+h(y)^2}{|x-y|^s}\dd\rho_t(y)\dd\rho_t(x)\notag\\
 &\le C'\int h(x)^2N\rho_t(x)\dd\rho_t(x)\le C''V(t).
\end{align}
The target error is at most $\Lip(F*\mu)h(x)$. Since $g_t$ is bounded and $||x|^{-1}-1|\le 2h(x)$ for $|x|\ge1/2$, this proves the first estimate. On $1/2\le |x|\le2$ the second follows by definition. Elsewhere $h(x)\ge1/2$ and we use boundedness of $g_t$.

The nonnegative circle discrepancy
$H(t)=-\frac12\iint k(u-v)\dd(m_t-f\dd\theta)^{\otimes2}$
satisfies
\begin{align}
 E(t)-E_\mu(\sigma)&\le C (H(t)+V(t)),\label{ch7-energy}\\
 H(t)&\le C\iint_{\T^2}
 \frac{|g_t(u)-g_t(v)|^2}{d(u,v)^{1+b}}\dd u\dd v .\label{ch7-semi}
\end{align}
Let $\bar\rho_t=\omega_\#\rho_t$, $G=|\cdot|^q$, and $U=G*(\sigma-\mu)$. Expanding the energy about $\sigma$, we find
\begin{align}
 E(t)-E_\mu(\sigma)
 &=\mmd_q^2(\rho_t,\sigma)-\int U\dd(\rho_t-\sigma),\\
 \left|\int U\dd(\rho_t-\sigma)\right|
 &=\left|\int(U(x)-U(\omega(x)))\dd\rho_t(x)\right|
 \le\tfrac12\|D^2U\|_\infty V(t).
\end{align}
We used constancy of $U$ and vanishing of $\nabla U$ on the circle. Its Hessian is bounded since $s<1$ and $f$ is bounded, and $N\mu$ is bounded.

To estimate the quadratic term, put $z=x-y$, $a=\omega(x)-x$, $c=y-\omega(y)$. Then
\begin{align}
 2\mmd_q^2(\rho_t,\bar\rho_t)
 =\iint\big(G(z+a)+G(z+c)-G(z)-G(z+a+c)\big)\dd\rho_t(x)\dd\rho_t(y).
\end{align}
For $z\ne0$ the force difference estimate gives
\begin{equation}
 |G(z+w)-G(z)-F(z)\cdot w|
 \le |w|\int_0^1|F(z+\theta w)-F(z)|\dd\theta
 \le C|z|^{-s}|w|^2.
\end{equation}
Applying this with $w=a,c,a+c$ cancels the three linear contributions. By \eqref{ch7-inv} we obtain
\begin{align}
 \mmd_q^2(\rho_t,\bar\rho_t)&\le C\iint|x-y|^{-s}(h(x)^2+h(y)^2)\dd\rho_t(x)\dd\rho_t(y)\le C'V(t),\\
 \mmd_q^2(\rho_t,\sigma)&\le 2\mmd_q^2(\rho_t,\bar\rho_t)+2\mmd_q^2(\bar\rho_t,\sigma)
 \le C V(t)+2H(t).
\end{align}
This proves \eqref{ch7-energy}.

With $k_n=(2\pi)^{-1}\int k(u)e^{-inu}\dd u$, one has
\begin{equation}\label{ch7-coeff}
 k_{n+1}/k_n=(n-q/2)/(n+1+q/2)\quad(n\ge0),\qquad
 -k_n\asymp n^{-1-q}\quad(n\ge1).
\end{equation}
Indeed, integrating the derivative of $\sin^{q+1}(u/2)e^{-i(n+1/2)u}$ from $0$ to $2\pi$ and writing the sine and cosine in exponentials gives
\begin{equation}
 0=(q+1)(k_n+k_{n+1})-(2n+1)(k_n-k_{n+1}).
\end{equation}
Thus $k_1<0$ and $\log(k_{n+1}/k_n)=-(q+1)/n+O(n^{-2})$ for $n\ge1$. Summation proves \eqref{ch7-coeff}. Set $\eta=m_t-f\dd\theta$ and $\eta_n=\int e^{-inu}\dd\eta(u)$. Since $\eta_0=0$ and $(g_t)_n=in k_n\eta_n$,
\begin{equation}
 H(t)=-\tfrac12\sum_{n\ne0}k_n|\eta_n|^2
 \asymp\sum_{n\ne0}|n|^{q-1}|(g_t)_n|^2.
\end{equation}
With $b=q-1$, Parseval's identity gives
\begin{align}
 \iint_{\T^2}\frac{|g_t(u)-g_t(v)|^2}{d(u,v)^{1+b}}\dd u\dd v
 &=2\pi\sum_{n\ne0}|(g_t)_n|^2\int_{-\pi}^\pi
 \frac{|e^{inh}-1|^2}{|h|^{1+b}}\dd h\notag\\
 &=4\pi\sum_{n\ne0}|n|^b|(g_t)_n|^2\int_{-\pi|n|}^{\pi|n|}
 \frac{1-\cos r}{|r|^{1+b}}\dd r.
\end{align}
The last integral is bounded below by its value on $[-\pi,\pi]$ and above by its value on $\R$. Both are finite and positive, which proves \eqref{ch7-semi}.

\subsubsection{An estimate on an interval of time}
For $T\ge1$ write $D^+(t)=\sup_{0<u\le T}u^{-1}\int_t^{t+u}D$,
and similarly for $V^+(t)$, including the value at $t$.
We will prove, for $t$ sufficiently large, $T$ sufficiently large
and $D^+(t)+V^+(t)$ sufficiently small, that
\begin{equation}\label{ch7-master}
 H(t)\le C\left(T^{-(q+1)/b}
   +D^+(t)^{(q+1)/(1+2q)} + V^+(t)^{s(q+1)/2}\right).
\end{equation}
All constants are independent of $t,T$. We suppress $t$ when there
is no risk of confusion. Write $I_r(z)=\{u:d(u,z)\le r\}$ and
\begin{equation}
 B_t(I)=\int_{\theta(x)\in I} (h^2+R_t^2)(x)\dd\rho_t(x).
\end{equation}
Choose $0<\eta<\min f$. Define $l(z)$ to be the largest $0<r\le1$
for which at least one of
\begin{equation}\label{ch7-bad}
 \left|m_t(I_r(z))-\int_{I_r(z)} f\right|\ge\eta r,\qquad
 B_t(I_r(z))\ge r^{1+2q}
\end{equation}
holds, with value zero if there is none. Both angular measures have
no atoms by absolute continuity. Thus $l$ is upper semicontinuous.
Its supremum goes to zero as $t\to\infty$ and $V^+(t)\to0$, since
by \eqref{ch7-unique} weak convergence to $f\dd\theta$ gives uniform convergence
on arcs by a finite partition, and $B_t(\T)\le CV(t)$.
Set
\begin{equation}
 L(x)=\max_{z\in\T}\frac{l(z)^2}{l(z)+d(x,z)},\qquad
 a=\max\{T^{-1/b},D^+(t)^{1/(1+2q)},V^+(t)^{s/2}\},\qquad r_x=\max\{a,L(x)\},
\end{equation}
with zero quotient when $l(z)=0$. The maximum exists and $L$ is
$1$-Lipschitz. Whenever $L(x)>0$, any maximizing $z$ satisfies
$L(z)=l(z)$. Indeed if $u=l(w)$ and $u^2/(u+d(w,z))>l(z)$ then
$u>l(z)$ and the triangle inequality gives a strictly larger quotient
at $x$. At a point $z$ with $r=L(z)=l(z)>0$, we have
\begin{equation}\label{ch7-growth}
 L(y)\le C r (1+d(y,z)/r)^{1/2}.
\end{equation}
For $w$ attaining $L(y)>0$, put $u=l(w)$.
From $u^2\le r(u+d(w,y)+d(y,z))$, either
$u^2\le2r(u+d(w,y))$ or $u^2\le2r d(y,z)$, giving the estimate.

We first show
\begin{align}
 |g_t(x)|&\le C r_x^q,\label{ch7-g1}\\
 |g_t(x)-g_t(y)|&\le C r_x d(x,y)^b
 \qquad(d(x,y)\le r_x).\label{ch7-g2}
\end{align}
Put $r=r_x$. At radii $R>r$ the angular mass of $I_R(x)$ is
bounded above and below by constant multiples of $R$ up to radius
one, and $B_t(I_R(x))\le R^{1+2q}$. Choose concentric annuli with
radii $[2r,Kr]$ and $[2Kr,K^2r]$ with $K$ sufficiently large
depending on $f$. Each has mass at least $cr$. By \eqref{ch7-error}
each contains a point with $|g_t|\le Cr^q$.
Split the source integral defining $g_t$ at distance $4K^2r$
from $x$. On $I_{2K^2r}(x)$ the near contribution is bounded by
$Cr^q$ with $b$-H\"older seminorm $Cr$, by the bounds on $k'$.
Make the same split for $f$. The far contribution has second
derivative bounded by $Cr^{-s}$, using $|k'''(u)|\le C d(u,0)^{-s-1}$
and summing over dyadic annuli. The two separated sample values
therefore bound the derivative of this far contribution by
$Cr^b$ throughout $I_{2K^2r}(x)$. This proves \eqref{ch7-g1}--\eqref{ch7-g2}.

In \eqref{ch7-semi}, take pairs with $r_y\le r_x$ by symmetry.
Using \eqref{ch7-g2} up to radius $r_x$ and \eqref{ch7-g1} farther away gives
\begin{equation}\label{ch7-length}
 H(t)\le C\int_\T r_x^{q+1}\dd x,
\end{equation}
since $2+b=2q-b=q+1$.

The following lemma is the main step. For $w\ge t$ let
$X_{t,w}$ denote the characteristic map, and let
\begin{equation}
 B_{t,w}(I)=\int_{\theta(x)\in I}
    (h^2+R_w^2)(X_{t,w}(x))\dd\rho_t(x).
\end{equation}
Thus $B_{t,t}=B_t$ and $B_{t,w}(\T)\le CV(w)$.
\begin{lemma}\label[lemma]{ch7-local}
There exist $A,C>1$ and $c>0$ such that, in the regime of
\eqref{ch7-master}, whenever $r=L(z)=l(z)>Ca$,
\begin{equation}\label{ch7-cost}
 B_t(I_{Ar}(z))+r^b\int_t^{t+r^{-b}} B_{t,w}(I_{Ar}(z))\dd w
 \ge c r^{1+2/s}.
\end{equation}
\end{lemma}

To deduce \eqref{ch7-master}, group the points $z$ in the lemma by
$u/2<l(z)\le u$ for dyadic $u$. Take a maximal $u$-separated
subfamily in each group, with $n_u$ members. Their arcs $I_{Au}(z)$
have bounded overlap for that group. The time windows are bounded
by $\min(T,2^b u^{-b})$ since $r>Ca$. Summing \eqref{ch7-cost} gives
\begin{equation}
 n_u u^{1+2/s}\le C' V^+(t).
\end{equation}
Also $n_u\le C'/u$. Every point attaining the maximum for $L(x)$
with $L(x)>Ca$ lies within distance $u$ of a selected $z$ in its
group. Therefore its quotient is bounded by
$C'u/(1+d(x,z)/u)$. Integrating its $(q+1)$st power and summing
in \eqref{ch7-length} gives
\begin{equation}
 H(t)\le C' a^{q+1}+C'\sum_{u}
 \min\{u^{q+1},V^+(t)u^{q+1-2/s}\}.
\end{equation}
The second exponent is strictly negative for $q>1$.
Splitting at $u=V^+(t)^{s/2}$ proves \eqref{ch7-master}, with the
zero case immediate.

\subsubsection{Proof of Lemma~\ref{ch7-local}}
Suppose it fails. Taking $A,C\to\infty$, $c\to0$, we obtain
a sequence $t,T\to\infty$, $D^+(t)+V^+(t)\to0$ with
$r=L(z)=l(z)\to0$, $a/r\to0$, and, for every fixed $M>0$,
\begin{equation}\label{ch7-small}
 B_t(I_{Mr}(z))+\av_w B_{t,w}(I_{Mr}(z))=o(r^{1+2/s}).
\end{equation}
Here $\av_w$ is the average over $J=[t,t+r^{-b}]$, and we omit
sequence indices. We also have
\begin{equation}\label{ch7-moving}
 \av_w D(w)\le D^+(t)=o(r^{1+2q}),\qquad
 \int\sup_{w\in J}|X_{t,w}(x)-x|^2\dd\rho_t(x)
 \le r^{-2b}D^+(t)=o(r^3).
\end{equation}
Since $1/s>q$, only the first alternative of \eqref{ch7-bad} holds at $z,r$.
Pass to a subsequence with $z\to z_0$. In lifted angular coordinates,
define the locally finite measures and functions
\begin{equation}
 \nu_r(H)=r^{-1}m_t(z+rH),\qquad G_r(u)=r^{-q}g_t(z+ru),
\end{equation}
using periodic extension of $m_t$ before rescaling.
We have $\nu_r([-M,M])\le C(1+M)$ for all $M$.
By \eqref{ch7-growth} and \eqref{ch7-g1},
$|G_r(u)|\le C(1+|u|)^{q/2}$.
The functions are locally uniformly $b$-H\"older.
Indeed the near and far splitting for \eqref{ch7-g2} applies on any
fixed multiple of $r$ about $z$ by increasing its cutoff and keeping
the same separated samples. After extraction $\nu_r\to\nu$ vaguely
and $G_r\to G$ locally uniformly. Equations \eqref{ch7-small},
\eqref{ch7-moving} and \eqref{ch7-error} imply
\begin{equation}
 \int_{[-M,M]}|G_r|^2\dd\nu_r
 \le C r^{-1-2q}\left(D(t)+B_t(I_{Mr}(z))\right)=o(1).
\end{equation}
Thus $G=0$ everywhere on $\supp\nu$.

\paragraph{Exclusion of atoms by expansion in angle}
Suppose $\nu$ has an atom of mass $m_0>0$ at $u_0$.
Fix $0<\delta<1/10$, to be decreased below independently of $r$.
By vague convergence and \eqref{ch7-moving} there is a set of labels
$P$ of $\rho_t$-mass $m$ with $m_0r/2\le m\le C r$ such that
all trajectories in $P$ have radii in $[1/2,3/2]$ and stay within
angular distance $\delta r$ of $z+r u_0$ throughout $J$.
In fact take the initial angles within $\delta r/2$ of the point,
discard radii outside $[3/4,5/4]$ by \eqref{ch7-small}, and discard
displacements greater than $\delta r/10$ by \eqref{ch7-moving}.
All constants below may depend on $m_0,u_0$ but are independent of
$\delta$.

For lifted angles $u<v$ in this small arc and $w\in J$ we claim
\begin{equation}\label{ch7-lower}
 g_w(v)-g_w(u)\ge
 c (v-u)^b m_w([u,v])-A_w(v-u),\qquad
 \av_w A_w\le C r^b,\quad A_w\ge0 .
\end{equation}
To verify this, use the two initial annuli in the proof of
\eqref{ch7-g1} about $z$. In each, labels of mass $\ge c r$ keep
radii in $[1/2,3/2]$ and change angles by at most $r/10$, by
\eqref{ch7-small} and \eqref{ch7-moving}. At time $w$ they furnish two
angles separated by at least $cr$ with
\begin{equation}
 |g_w|\le C r^{-1/2}(D(w)+B_{t,w}(I_{K^2r}(z)))^{1/2}
 =:Q_w,\qquad \av_w Q_w=o(r^q).
\end{equation}
For $r\le R\le1$ we have $m_w(I_R(z))\le C R$ uniformly:
labels initially of radius at least $1/2$ outside $I_{2R}(z)$
would have to move a distance $\ge cR$ to enter, costing at most
$o(r^3)/R^2$ mass. All labels initially of radius less than $1/2$ have
total mass at most $4V(t)\le4a^{2/s}=o(r)$.
Thus the far part of $g_w$ with cutoff $K'r$, for fixed $K'$
large depending on $K,|u_0|$, still has second derivative bounded
by $Cr^{-s}$ on the arc containing both sample points and the
cluster. Its first derivative is bounded by $C(r^b+Q_w/r)$ using
the two values, since the near contribution is bounded by $Cr^q$.
For the near target we use $\|f\|_\infty\int_{|h|\le C r}|k''(h)|\dd h\le C'r^{1-s}=C'r^b$. The near angular source contributes a nonnegative derivative since $k''(h)\ge c|h|^{-s}$ near zero. For $\theta\in[u,v]$,
\begin{equation}
 \int_u^v k''(x-\theta)\dd x\ge c\int_u^v|x-\theta|^{-s}\dd x
 \ge c(v-u)^{1-s}.
\end{equation}
Integrating this inequality against $m_w$ on $[u,v]$ proves \eqref{ch7-lower} with $A_w=C(r^b+Q_w/r)$, since $\av_w Q_w=o(r^q)$.

Use normalized probability on $P$ and take two independent labels
from it. Write $U,V$ for their angles at time $w$ in the same lift,
and let $\mathbb E$ denote expectation in these labels. Set
$\lambda=\epsilon r^{1/s}$ with $\epsilon>0$ fixed sufficiently
small. Consider
\begin{equation}
 \Phi(w)=\mathbb E\left[(|U-V|^s-\lambda^s)_+\right].
\end{equation}
The truncated power is Lipschitz. Absolute continuity of the flow
on $J$ justifies differentiating the expectation almost everywhere,
using the characteristic speeds and the positive lower bound on
radii. With $I(U,V)$ the interval between the angles, the angular
equation and \eqref{ch7-lower} give
\begin{align}
 \Phi'(w)\ge{}&
 c\mathbb E\left[\mathbf1_{|U-V|>\lambda}\,
                   m_w(I(U,V))\right]
 -C A_w (2\delta r)^s\notag\\
 &-C \lambda^{-b}
 \left(B_{t,w}(I_{Mr}(z))/m\right)^{1/2},
\end{align}
where $M>|u_0|+2$. Here $s-1+b=0$. By \eqref{ch7-small}, the average
of the last error is $o(r)$ since $(1-b)/s=1$.

Except at a fraction $o(1)$ of times in $J$, the mass of labels
in $P$ at radial distance $>\lambda$ from the circle is at most
$m/16$, by \eqref{ch7-small}. On each remaining time slice any interval
of angular length $\lambda$ contains at most $m/16+C\lambda^s$
mass of $P$. Indeed particles in that interval and within radial
distance $\lambda$ lie in a ball of radius $3\lambda$, so the bound
follows from \eqref{ch7-inv} by centering a doubled ball at an occupied
point. Choose $\epsilon$ so that this total is $\le m/8$. Then
one angle in the bottom quartile of the transported labels in $P$
and one in the top quartile are separated by $>\lambda$ with at
least $m/2$ mass between. The angle laws have no atoms. This event
has probability at least $1/16$, so the first term has time average
at least $c' r$ for a constant $c'>0$ independent of $\delta$.
It follows that
\begin{equation}
 (2\delta r)^s\ge\Phi(t+r^{-b})-\Phi(t)
 \ge r^{-b}(c'r-C\delta^s r-o(r)).
\end{equation}
Since $1-b=s$, taking $\delta$ small gives a contradiction. Thus
$\nu$ has no atoms.

\paragraph{The limiting angular equation}
We give details because remote mass can contribute an affine function
to $G$, even when the rescaled measures converge locally.
If $M\ge1$ is fixed, restrict $G_r$ to $[-M,M]$ and split the integral
at $|u|=2M$ in rescaled coordinates about $z$.
The near source converges uniformly there to
\begin{equation}
 \int_{[-2M,2M]} q\operatorname{sgn}(x-u)|x-u|^b\dd\nu(u)
\end{equation}
by continuity of the kernel, atomlessness at the endpoints and
uniform convergence of the rescaled kernels. The near subtracted
density converges to the corresponding term for $f(z_0)\dd u$.
The remaining part has uniformly bounded second derivatives on
$[-M,M]$, bounded by $CM^{-s}$ by summing dyadic annuli using
$m_t(I_R(z))\le CR$ for $R>r$. Therefore the limiting remainder
is $C^{1,1}$ there, with the same bound on the Lipschitz constant
of the first derivative, by compactness.

For $x\in\supp\nu$ in the interior, take other support points
approaching $x$, possible by atomlessness. The corresponding
difference quotients of $G$ vanish. For the near source all
difference quotients are nonnegative, the integrated near constant
density has bounded derivative locally, and the far limit is
$C^{1,1}$. Fatou's lemma gives
$\int_{[-2M,2M]} |x-u|^{-s}\dd\nu(u)<\infty$.
The difference quotient of the source kernel is dominated by
$C|x-u|^{-s}$, as follows by splitting at half the distance.
Consequently $G$ is differentiable there and $G'(x)=0$.

The support is unbounded in both directions. Indeed
the original sample annuli only give centered lower bounds, but
\eqref{ch7-growth} guarantees mass in an interval of radius
$C'(1+|y|)^{1/2}$ centered at any rescaled $y$, by choosing
$C'$ sufficiently large, applying the first test of \eqref{ch7-bad}
above the local scale, then passing to the limit on the closed
interval. Suppose $(u,v)$ is a gap in this support.
On each compact subinterval, $G$ has third derivative
\begin{equation}\label{ch7-third}
 G'''(x)=qb s(s+1)\int_{\R}|x-y|^{-s-2}\dd\nu(y)>0 .
\end{equation}
To justify this, take $M$ arbitrarily large in the preceding
decomposition. The third derivative of the integral of the kernel
against the constant density on $[-2M,2M]$ tends uniformly to zero
on compact sets by integration at the endpoints. The third derivative
of the far remainder tends to zero in distributions by the second
derivative bound $CM^{-s}$. The source contribution converges
locally uniformly by linear mass growth and the distance to the
support. This proves \eqref{ch7-third} first in distributions and then
classically. Hence $G'$ is strictly convex on the gap. At each
endpoint $G'$ tends to zero from inside by dominated convergence
in the near integral, using the integrability just proved on the
adjacent half-line and the separation from the other half-line.
It follows that $G'<0$ throughout the gap, contradicting
$G(u)=G(v)=0$. Therefore $\supp\nu=\R$ and $G=0$.

\paragraph{Recovery of the constant density}
It remains to recover the density itself, including its constant.
Let $\phi\in C_c^\infty(\R)$ and let $\phi_r$ be the periodization
of $\phi((\cdot-z)/r)$. Its $n$th Fourier coefficient is
$r e^{-inz}\widehat\phi(rn)/(2\pi)$, using phase $e^{-ix\xi}$.
There is a smooth function $P_r$ with zero mean such that
\begin{equation}
 \int\phi_r\dd(m_t-f\dd\theta)=\int_\T g_t(x)P_r(x)\dd x,\qquad
 |P_r(x)|\le C_\phi r^{-q}(1+d(x,z)/r)^{-2}.
\end{equation}
Indeed take $(P_r)_n=-(\phi_r)_n/(2\pi i n k_n)$ for $n\ne0$
and use $\int\dd(m_t-f\dd\theta)=0$.
For clarity write $a_n=1/(n k_n)$ for $n\ne0$ and $a_0=0$.
Equation \eqref{ch7-coeff} gives
$|\Delta^j a_n|\le C(1+|n|)^{q-j}$ for $j=0,1,2$ with
$\Delta a_n=a_{n+1}-a_n$. For $n>0$ the ratio is
$n(n+1+q/2)/((n+1)(n-q/2))$, differing from one by $O(n^{-1})$
with first difference $O(n^{-2})$. Negative indices follow by oddness.
For $c_n=r\widehat\phi(rn)a_n$, rapid decay and the product rule
give $\sum|c_n|\le C r^{-q}$ and
$\sum|\Delta^2c_n|\le C r^{2-q}$, since $q-2>-1$.
These two sums bound the series and its product with
$(e^{-i(x-z)}-1)^2$ respectively, proving the assertion.

Divide the pairing by $r$ and rescale. The right side tends to zero
by $G_r\to0$ locally uniformly and the integrable domination
$C(1+|u|)^{q/2-2}$ from \eqref{ch7-growth} and \eqref{ch7-g1}.
Thus $\nu=f(z_0)\dd u$. But the first condition of \eqref{ch7-bad}
at $z,r$ implies
$|\nu([-1,1])-2f(z_0)|\ge\eta$ since $\nu$ has no atoms.
This contradiction proves Lemma~\ref{ch7-local}.

\subsubsection{Completion of the proof of Theorem~\ref{ch7-main}}
Suppose a sequence $T\to\infty$ has
$\int_T^{2T}V=o(T^{1-p_*})$.
Choose $L\in[7T/4,2T]$ with $V(L)\to0$ along this sequence.
By \eqref{ch7-unique} and $q<2$, $E_\infty=E_\mu(\sigma)$.
Also $e(L)\ge c/L$ by \eqref{ch7-budget}.

Put $\alpha=(1+2q)/(q+1)\in(1,2)$. Since $e'=-D$, we have $(e^{1-\alpha})'=(\alpha-1)D/e^\alpha$. Consequently
\begin{equation}
 \int_T^L\frac{D(w)}{e(w)^\alpha}\dd w
 \le \frac{e(L)^{1-\alpha}}{\alpha-1}\le CT^{\alpha-1}=o(T).
\end{equation}
On $[T,5T/4]$ use forward maximal averages up to length $T/2$.
The weak $(1,1)$ bound gives times $t$ there with
\begin{equation}
 V^+(t)=o(T^{-p_*}),\qquad D^+(t)=o(e(t)^\alpha),
\end{equation}
where the horizon in \eqref{ch7-master} is now $T/2$.
Indeed, let $G_T=\mathbf1_{[T,L]}(T^{p_*}V+D/e^\alpha)$, extended by zero, and $\varepsilon_T=(\|G_T\|_1/T)^{1/2}+T^{-1}$. Then $\varepsilon_T\to0$, and the uncentered maximal function satisfies
\begin{equation}
 |\{MG_T>\varepsilon_T\}|\le 3\varepsilon_T^{-1}\|G_T\|_1=o(T).
\end{equation}
Choose a Lebesgue point $t\in[T,5T/4]$ outside this exceptional set. For $0<u\le T/2$ we have $t+u\le L$, so monotonicity of $e$ gives
\begin{equation}
 T^{p_*}\frac1u\int_t^{t+u}V(w)\dd w+
 \frac1{ue(t)^\alpha}\int_t^{t+u}D(w)\dd w
 \le\frac1u\int_t^{t+u}G_T(w)\dd w\le\varepsilon_T .
\end{equation}
For the maximal estimate, enlarge each interval of average greater than $\varepsilon_T$ slightly
to an open interval, cover an arbitrary compact subset by finitely
many of them, and select disjoint intervals in decreasing order of
length. Their triples cover the finite union. The same conclusion
for the values at Lebesgue points follows by differentiation.
Finally, $p_*s(q+1)/2=1$, $(q+1)/b>1$ and $\alpha(q+1)/(1+2q)=1$. Hence \eqref{ch7-master} with horizon $T/2$ gives
\begin{equation}
 H(t)\le C T^{-(q+1)/b}+o(e(t))+o(T^{-1})=o(e(t)),
\end{equation}
where we used $e(t)\ge e(L)\ge c/L$. Also $V(t)=o(e(t))$ since $p_*>1$.
This contradicts \eqref{ch7-energy} and proves the theorem.

\subsection{Projection onto a critical surface}\label{part8}
\subsubsection{Allowing holes in the projected density}\label{rs-surface}

We consider $d=3$ and $q=1$. Write
\begin{equation}
 K(x)=|x|,\quad F=\nabla K,\quad
 U_\rho=K*(\rho-\mu),\quad
 E(\rho)=-\tfrac12\int U_\rho\,d(\rho-\mu),\quad
 D(\rho)=\int |\nabla U_\rho|^2\,d\rho .
\end{equation}
Suppose $\mu$ is a probability density with finite second moment
in $L^p$ for some $p>3/2$. Let $S$ be a compact connected smooth
embedded surface without boundary and $dS$ its area measure.
Fix a critical probability $\sigma=b\,dS$ satisfying
\begin{equation}\label{rs-critical}
 0<m\le b\le M,\qquad \nabla U_\sigma=0\quad\text{on } S.
\end{equation}
For a probability density $\rho$ of finite second moment, write
$X$ for a random variable with law $\rho$ and $Z$ for a nearest
point on $S$ to $X$. Such a point is unique almost everywhere,
by differentiability almost everywhere of the distance function.
Write
\begin{equation}
 a=\mathbb E|X-Z|^2,\qquad e=E(\rho)-E(\sigma).
\end{equation}

\begin{theorem}\label[theorem]{rs-result}
Fix $M_1<\infty$. There are positive constants $c,\epsilon$ such
that if $0<e<\epsilon$, $a\le ce$, and the law of $Z$ is
$f\,dS$ with $f\le M_1$, then
\begin{equation}
 D(\rho)\ge c e^{4/3}.
\end{equation}
There is no lower bound required on $f$.
\end{theorem}

In particular, suppose $\sigma$ is a weak accumulation point of
the ordinary flow. For every fixed $M_1$ there exist $c,C>0$ such
that for all sufficiently large $T$ the times $t\in[T,2T]$ at
which
\begin{equation}\label{rs-times}
 \int\operatorname{dist}(x,S)^2\,d\rho_t(x)\le c/T
 \quad\text{and}\quad
 \text{the nearest point projection of }\rho_t
                  \text{ is bounded by }M_1\,dS
\end{equation}
have total length at most $CT^{1/3}$. To see this, let $e(t)=E(\rho_t)-E(\sigma)$. By Theorem~2.1 of the main text, $E_\infty=E(\sigma)>0$, where strict positivity follows from $\sigma\ne\mu$. We recall from the proof of Theorem~1.1 of the main text that, for some $b\in(0,1)$, the upper $b$-quantile $Q_b(t)$ of $\log^+\rho_t$ with respect to $\rho_t$ satisfies
\begin{equation}
 \frac{1}{1+Q_b(t)}\le C e(t),\qquad
 bQ_b(t)\le \int\rho_t\log^+\rho_t\le C(1+t)
\end{equation}
for all sufficiently large $t$. In particular, $e(t)\ge c_0/t$. Thus, on $[T,2T]$, the first condition of \eqref{rs-times} implies $a\le(2c/c_0)e(t)$. Choosing $c$ sufficiently small and $T$ sufficiently large, we may apply Theorem~\ref{rs-result} at each time satisfying \eqref{rs-times}. By the dissipation identity,
\begin{equation}
 \frac{d}{dt}e(t)^{-1/3}=\frac{D(\rho_t)}{3e(t)^{4/3}}\ge0
\end{equation}
for a.e.\ $t$, and the right-hand side is bounded from below by a positive constant on the indicated set of times. Integration over $[T,2T]$ gives the assertion since $e(2T)^{-1/3}\le CT^{1/3}$. The argument below uses only an upper bound on the density of the nearest point projection.

\paragraph{A planar observation}

Use $\Lambda=(-\Delta)^{1/2}$ on $\R^2$, with Fourier symbol
$|\xi|$ for the phase $e^{-ix\cdot\xi}$.
\begin{lemma}\label[lemma]{rs-plane}
Suppose $v\in C^1(\R^2;\R^2)$ is curl free and
$h=\operatorname{div}v$. Suppose
\begin{equation}
 |v(x)|\le C(1+|x|),\qquad |h(x)|\le C(1+|x|)^{1/2},\qquad
 \Lambda h=2\pi(f_*-b_*)
\end{equation}
in distributions, with $f_*,b_*$ bounded, $f_*\ge0$, $b_*\ge m>0$.
Assume $v=0$ on the support $A$ of $f_*\,dx$.
Suppose that for all large $R$, every ball of radius
$s=C_0\sqrt R$ centered in $B_R(0)$ meets $A$ in area at least
$c_0 s^2$. Then $v=0$ and $f_*=b_*$ almost everywhere.
\end{lemma}

\begin{proof}
At density points of $A$, $Dv=0$ by differentiability. These points
are dense in $A$, so $h=0$ there. In the complement $\Lambda h\le-2\pi m$.
Consequently $h\le0$. Here are details for the unbounded domain.
For $1/2<\gamma<1$, $w(x)=(1+|x|^2)^{\gamma/2}$ has bounded
$\Lambda w$. Indeed the symmetric second difference formula
\begin{equation}
 \Lambda w(x)=c\int_{\R^2}
 \frac{2w(x)-w(x+z)-w(x-z)}{|z|^3}\,dz,\qquad c>0,
\end{equation}
uses bounded second derivatives near zero and a uniform
$\gamma$-H\"older estimate at infinity. The formula follows on
test functions by Fourier transformation and scaling and extends
here by duality. If $h$ is positive somewhere, choose $\eta>0$
small so $h-\eta w$ has positive maximum and
$\eta\|\Lambda w\|_\infty<\pi m$. Its maximum set is compact
and disjoint from $A$. After mollifying $h$ by a compactly
supported smooth positive approximate identity, the maximum
points of $h_\delta-\eta w$ stay a positive distance from $A$
for small $\delta$. This follows from local uniform convergence
and the uniform bound at infinity. At such a maximum the formula
gives $\Lambda(h_\delta-\eta w)\ge0$, whereas convolution in the
equation gives $\Lambda(h_\delta-\eta w)<0$.

Put $W(R)=\int_{B_R}|v|$. We prove for each $\epsilon>0$ that
\begin{equation}\label{rs-l1}
 W(R)\le \epsilon W(2R)+C_\epsilon s\int_{B_{2R}}|h|
\end{equation}
for all large $R$. On a ball $B_s$ as in the statement put
\begin{equation}
 w_0=\nabla\big((2\pi)^{-1}\log|\cdot|\big)*
                              (\mathbf 1_{B_{2s}}h).
\end{equation}
By Tonelli's theorem,
\begin{equation}
 \int_{B_{2s}}|w_0(x)|\dd x
 \le\frac1{2\pi}\int_{B_{2s}}|h(y)|\int_{B_{2s}}\frac{\dd x}{|x-y|}\dd y
 \le 4s\int_{B_{2s}}|h(y)|\dd y .
\end{equation}
The vector $z=v-w_0$ is harmonic in $B_{2s}$ by its zero
divergence and curl. For any $\delta>0$,
\begin{equation}
 \int_{B_s}|z|\le \delta\int_{B_{2s}}|z|
                    +C_\delta\int_{A\cap B_s}|z|.
\end{equation}
Indeed otherwise scale to $s=1$, normalize the larger integral
to one and take an interior locally uniform limit. The limit
has positive integral on $B_1$ and vanishes on a set of area at
least $c_0$, by considering its sublevel sets. This contradicts
real analyticity of a nonzero harmonic component. Since $z=-w_0$ on $A$, the preceding inequalities imply
\begin{equation}
 \int_{B_s}|v|\le\delta\int_{B_{2s}}|v|+
 C'_\delta s\int_{B_{2s}}|h|.
\end{equation}
Cover $B_R$ by these balls with overlap of the doubles bounded by $N$ independently of $R$. Since $2s<R$ for large $R$, summing with $\delta=\epsilon/N$ gives \eqref{rs-l1}.

Take $0\le\chi\le1$ smooth, equal to one on $B_{2R}$ and supported in $B_{4R}$, with $|\nabla\chi|\le C/R$. Since $h\le0$,
\begin{equation}
 \int_{B_{2R}}|h|\le-\int\chi h=\int v\cdot\nabla\chi\le CR^{-1}W(4R).
\end{equation}
Thus $W(R)\le(\epsilon+C_\epsilon R^{-1/2})W(4R)$.
Fix $\epsilon$ such that $2\epsilon\,4^3<1$. For $R$ sufficiently large and any $n\ge1$, the growth assumption on $v$ now gives
\begin{equation}
 W(R)\le(2\epsilon)^nW(4^nR)\le CR^3(2\epsilon\,4^3)^n\longrightarrow0.
\end{equation}
Thus $v=0$ and $h=0$, so $f_*=b_*$ by the equation.
\end{proof}

\paragraph{Reduction to a scale on the surface}

Suppose the theorem fails. Along a sequence, suppressing indices,
\begin{equation}\label{rs-seq}
 e\downarrow0,\qquad a=o(e),\qquad D(\rho)=o(e^{4/3}),\qquad
 0\le f\le M_1 .
\end{equation}
Write $R_f=f\,dS$, $\delta=R_f-\sigma$ and
$\mathcal F=-\frac12\int K*\delta\,d\delta$. Denote by
$\|\nu\|_K$ the square root of this quadratic form with $\nu$
in place of $\delta$. The distance Fourier identity makes this
a Hilbert norm on zero-mass finite measures of finite first
moment. We use
\begin{equation}\label{rs-basic}
 \|\rho-R_f\|_K^2\le Ca,\qquad
 \|\rho-\sigma\|_K^2=e+O(a),\qquad \mathcal F\sim e.
\end{equation}
Indeed
\begin{equation}
 |K(z+w)-K(z)-F(z)\cdot w|\le C |w|^2/|z|,\qquad z\ne0.
\end{equation}
Let $(X',Z')$ be an independent copy of $(X,Z)$ and set $z=Z-Z'$, $u=X-Z$ and $u'=X'-Z'$. We have
\begin{align}
 2\|\rho-R_f\|_K^2
 &=\mathbb E\big[K(z+u)+K(z-u')-K(z+u-u')-K(z)\big]\notag\\
 &\le C\mathbb E\left[\frac{|u|^2+|u'|^2}{|Z-Z'|}\right]
 \le C'\mathbb E|u|^2=C'a .
\end{align}
The linear terms cancel, and in the last step we conditioned on $(X,Z)$ and used $\sup_z\int|z-y|^{-1}\dd R_f(y)\le C$. For the second assertion, $\nabla U_\sigma=0$ on $S$ and $U_\sigma$ is constant there. Its Hessian is bounded by \eqref{rs-critical} and H\"older's inequality for $\mu$. Hence
\begin{align}
 \left|\|\rho-\sigma\|_K^2-e\right|
 &=\left|\int U_\sigma\dd(\rho-\sigma)\right|
 =|\mathbb E(U_\sigma(X)-U_\sigma(Z))|
 \le\tfrac12\|D^2U_\sigma\|_\infty a,\\
 \left|\sqrt{\mathcal F}-\|\rho-\sigma\|_K\right|&\le\|\rho-R_f\|_K=O(\sqrt a)=o(\sqrt e).
\end{align}
This proves \eqref{rs-basic}. In particular $R_f\rightharpoonup\sigma$ by compactness and strict definiteness.

Write
\begin{equation}
 u=K*(\rho-\sigma)|_S,\qquad V=\nabla_S u.
\end{equation}
For $x\in S$, $|x-X|\ge |x-Z|/2$. Consequently the first two
derivatives of $K*(\rho-\sigma)$ at points of $S$ are classical
and continuous there. For the second derivative, the omitted
part within projected distance $s$ is bounded by $Cs$, uniformly
by the area bound. This also justifies differentiation by the
difference quotient bound
$|F(y+w)-F(y)|\le C |w|/|y|$.
Truncation and weak convergence yield
\begin{equation}\label{rs-c2}
 \|V\|_\infty+\|\nabla_S V\|_\infty=o(1),
 \qquad
 \sup_{x\in S} |D^2(K*(\rho-\sigma))(x)|\le C e^{1/5}.
\end{equation}
For the quantitative estimate the Fourier identity gives
$|\int \phi\,d(\rho-\sigma)|\le C\sqrt e\,\|D^2\phi\|_2$ for
smooth compactly supported ambient tests. Apply it to each entry
of $D^2K(x-\cdot)$ cut off inside radius $s$ and outside a large
ball. The norm of its second derivatives is $O(s^{-3/2})$ by
integration in spherical coordinates, uniformly as the outer
cutoff tends to infinity. The omitted part near $x$ is $O(s)$.
Take $s=e^{1/5}$.

Use balls in the ambient distance restricted to $S$. Fix
$c_*>0$ so small that $\sigma(B_s(x))\ge 4c_*s^2$ at every
$x\in S$ for $0<s\le s_*$, where $s_*$ is a fixed small radius.
Consider the following collection of pairs $(x,s)$:
\begin{enumerate}
\item $s=|V(x)|^{1/2}>0$ or $s=|\nabla_S V(x)|>0$,
\item $0<s\le s_*$ and $R_f(B_s(x))<c_*s^2$,
\item $s=e^{9/25}$.
\end{enumerate}
All radii tend uniformly to zero by \eqref{rs-c2}, weak convergence
and compactness of $S$. In the second case one may pass to a
limiting center and a limiting positive radius and test a slightly
smaller open ball. Define
\begin{equation}
 \ell(x)=\sup_{(y,s)}\frac{s^2}{s+|x-y|},
 \qquad L(x)=\sup_{(y,s):\,|x-y|<s}s.
\end{equation}
The first function is $1$-Lipschitz. We have
\begin{equation}\label{rs-scale}
 \ell(y)\le \ell(x)+\sqrt{\ell(x)|x-y|},
 \qquad \int_S\ell^3\,dS\le C\int_S L^3\,dS.
\end{equation}
Indeed, for a candidate $z=s^2/(s+|y-y_0|)$, the triangle inequality and $z\le s$ give
\begin{equation}
 \ell(x)\ge\frac{z}{1+z|x-y|/s^2}\ge\frac{z}{1+|x-y|/z}.
\end{equation}
Thus $z^2-\ell(x)z\le\ell(x)|x-y|$, and the positive root is bounded by $\ell(x)+\sqrt{\ell(x)|x-y|}$. Take the supremum in $z$.

Let $\mathcal M$ be the centered maximal operator for surface area. Since $L\ge s$ on $B_s(y)\cap S$, the area estimates give
\begin{equation}
 \mathcal M(L^2)(x)\ge
 \frac{\int_{B_s(y)\cap S}L^2\dd S}{|B_{s+|x-y|}(x)\cap S|}
 \ge c\frac{s^4}{(s+|x-y|)^2}.
\end{equation}
The fivefold covering lemma gives the weak $(1,1)$ inequality on this doubling surface. Applying it to $f\mathbf1_{\{f>u/2\}}$, where $f=L^2$, we find
\begin{align}
 \int_S\ell^3\dd S&\le C\int_S(\mathcal Mf)^{3/2}\dd S
 \le C'\int_0^\infty u^{-1/2}\int_{\{f>u/2\}} f\dd S\dd u\notag\\
 &\le C''\int_S f^{3/2}\dd S=C''\int_S L^3\dd S.
\end{align}
One can use countably many candidate balls here and below:
the continuous data in the first and third conditions can be
sampled on a dense subset, and the strict inequality in the second
condition is open in center and radius for small balls since their
boundaries have zero area. 

We claim that
\begin{equation}\label{rs-lower}
 e\le C\int_S L^3\,dS.
\end{equation}
Indeed, $|V|\le\ell^2$ and $|\nabla_S V|\le\ell$ give
\begin{equation}
 \|V\|_{H^{1/2}(S)}^2\le C\int_S\ell^3\,dS .
\end{equation}
Indeed, let $r=|x-y|$ and use the extrinsic vector $V$. On $r\le\ell(x)/2$, the Lipschitz bound on $\ell$ and local paths of length at most $Cr$ give $|V(x)-V(y)|\le C\ell(x)r$. Since surface balls have area $O(r^2)$,
\begin{equation}
 \int_{r\le\ell(x)/2}\frac{|V(x)-V(y)|^2}{r^3}\dd S_y
 \le C\ell(x)^2\int_{r\le\ell(x)/2}\frac{\dd S_y}{r}\le C'\ell(x)^3 .
\end{equation}
On the complement $\ell(y)\le\ell(x)+r<3r$. Bounding the numerator by $2|V(x)|^2+2|V(y)|^2$ and interchanging $x,y$ in the second term gives
\begin{equation}
 \iint_{r>\ell(x)/2}\frac{|V(x)-V(y)|^2}{r^3}\dd S_x\dd S_y
 \le C\int_S\ell(x)^4\int_{r>\ell(x)/3}r^{-3}\dd S_y\dd S_x
 \le C'\int_S\ell^3\dd S.
\end{equation}
At points with $\ell=0$ the corresponding numerator $|V|^2$ vanishes. The $L^2$ term is controlled by $\int_S\ell^4\dd S$.
On subtracting the surface mean $\bar u$, the $H^{3/2}$ norm
of $u-\bar u$ is controlled by this $H^{1/2}$ norm by Poincar\'e
and local coordinates. The trace estimate
\begin{equation}
 \left|\int u\,d\delta\right|
 \le C\sqrt{\mathcal F}\,\|u-\bar u\|_{H^{3/2}(S)}
\end{equation}
follows by extension and the Fourier identity of Section~2 of the main text. Indeed, on a flat patch let $\langle\xi\rangle=(1+|\xi|^2)^{1/2}$ and define $Eg$ by its tangential Fourier transform $\widehat{Eg}(\xi,z)=\widehat g(\xi)e^{-\langle\xi\rangle^2z^2}$. For $|\alpha|+j\le2$, Plancherel and $w=\langle\xi\rangle z$ give
\begin{align}
 \|\partial_x^\alpha\partial_z^j Eg\|_2^2
 &\le C_j\int |\widehat g(\xi)|^2 |\xi|^{2|\alpha|}\langle\xi\rangle^{2j-1}\dd\xi
 \le C'_j\|g\|_{H^{3/2}}^2.
\end{align}
Using a partition of unity and straightening the surface, we obtain an extension $G$ of $u-\bar u$ with $\|G\|_{H^2(\R^3)}\le C\|u-\bar u\|_{H^{3/2}(S)}$. Since $\delta$ has mass zero, Fourier inversion and Cauchy--Schwarz give
\begin{equation}
 \left|\int u\dd\delta\right|
 =\left|\int G\dd\delta\right|
 \le C\left(\int\frac{|\widehat\delta(\xi)|^2}{|\xi|^4}\dd\xi\right)^{1/2}
 \left(\int|\xi|^4|\widehat G(\xi)|^2\dd\xi\right)^{1/2}.
\end{equation}
The first factor is a constant times $\sqrt{\mathcal F}$ and the second is bounded by $C\|G\|_{H^2}$. Approximation in $H^2(\R^3)$ is legitimate since this space embeds into $C_b^0$.
By polarization and \eqref{rs-basic},
\begin{equation}
 \int u\,d\delta=-2\mathcal F+O(\sqrt{a\mathcal F}).
\end{equation}
Together with \eqref{rs-scale} this proves \eqref{rs-lower}.

Let $\alpha$ and $\beta$ be the measures on $S$ obtained by
weighting the law of $Z$ by $|X-Z|^2$ and $|\nabla U_\rho(X)|^2$,
respectively. Thus their total masses are $a$ and $D(\rho)$.
Choose $\eta_1\downarrow0$ sufficiently slowly that
$(D(\rho)/\eta_1)^{3/4}=o(e)$, possible by \eqref{rs-seq}.
Consider another family of pairs $(y,s)$, $0<s\le s_*$,
for which
\begin{equation}
 \alpha(B_s(y))>s^5\quad\text{or}\quad \beta(B_s(y))>\eta_1 s^6.
\end{equation}
Let $B(x)$ be the supremum of their radii for $|x-y|<3s$,
or zero if the family there is empty. Then
\begin{equation}\label{rs-upper}
 \int_S B^3\,dS\le C\big(a+(D(\rho)/\eta_1)^{3/4}\big)=o(e).
\end{equation}
Select disjoint balls by decreasing dyadic size with a maximal
disjoint selection at each size among the balls left. A rejected
ball of radius $s$ meets a selected ball of radius at least $s/2$,
so its triple is covered by a fixed enlargement of that selected
ball. Hence the integral is bounded by $C\sum_i s_i^5$ over the
selected balls. For the first class this is bounded by $Ca$.
For the second use
\begin{equation}
 \sum_i s_i^5\le
 (\sum_i s_i^6)^{3/4}(\sum_i s_i^2)^{1/4}\le C (D(\rho)/\eta_1)^{3/4}.
\end{equation}

By \eqref{rs-scale}--\eqref{rs-upper} we can choose $x$ with
$L(x)\ge e^{9/25}$, $\ell(x)\le C L(x)$,
$B(x)=o(L(x))$ and $e^{9/25}=o(L(x))$.
Indeed exclude first $\ell>C L$ for a sufficiently large fixed
$C$, then $B+e^{9/25}>\eta L$ for a sufficiently slowly vanishing
$\eta$, estimating the lost integrals of $L^3$.
Choose a pair $(y,r)$ from the first family with
$|x-y|\le r$ and $r\ge L(x)/2$. It is of the first or second
type. We have
\begin{align}
 &e^{9/25}=o(r),\qquad
 \ell(z)\le C r(1+|z-y|/r)^{1/2},\label{rs-control}\\
 &\alpha(B_s(y))\le s^5\quad(r\le s\le s_*).\label{rs-masscontrol}
\end{align}
We will need the stronger estimate
\begin{equation}\label{rs-dlocal}
 \beta(B_{Ar}(y))=o(r^6)\qquad\text{for each fixed }A>0 .
\end{equation}
Indeed $B(x)=o(r)$. Applying the definition at center $y$
and radius $\max(1,A)r$ gives an upper bound of
$\eta_1\max(1,A)^6 r^6$.
\paragraph{The rescaled velocity}

Use graph charts $\Phi$ centered at $y$, with orthonormal
coordinates in the tangent plane, so $\Phi(0)=y$ and
$\Phi(w)=y+(w,g(w))$ in the chosen frame with $g(0)=0$,
$\nabla g(0)=0$. The charts and their derivatives can be taken
uniform on a common small disk. Define
\begin{equation}
 v_r(t)=r^{-2}\nabla(u\circ\Phi)(rt),\qquad
 h_r(t)=\operatorname{div}v_r(t)=r^{-1}\Delta(u\circ\Phi)(rt).
\end{equation}
The gradient in the first expression is taken before evaluation.
By \eqref{rs-control}, on the rescaled chart
\begin{equation}
 |v_r(t)|\le C(1+|t|),\qquad
 |Dv_r(t)|\le C(1+|t|)^{1/2}.
\end{equation}
Here derivatives of the metric multiplying $V$ are harmless since
$\ell=o(1)$ uniformly.

These fields are precompact in $C^1_{\rm loc}$. To verify this
on a fixed rescaled disk, split the integrals defining $v_r$
according to whether $Z$ lies in a sufficiently large fixed
multiple of $B_r(y)$, using the same split for $\sigma$.
The near contribution is bounded in $C^1$. For its derivative
the difference at two rescaled points a distance $\tau<1/2$
apart is $O(\tau(1+|\log\tau|))$. In fact the part with
projected distance at most $C r\tau$ from either point is
$O(\tau)$ after division by $r$. On the remaining annuli use
$|D^2 F(w)|\le C|w|^{-2}$, the bound by twice the reciprocal
projected distance for $|w|^{-1}$, and the projected area
bound. Terms differentiated on the smooth chart have the same
or better bounds. For the far contribution the third derivatives
of the rescaled velocity are bounded, since in the original chart
\begin{equation}
 \int_{|Z-y|\ge C r}|Z-y|^{-3}\,d\mathbb P\le C/r
\end{equation}
and rescaling supplies a factor $r$. The far contribution itself
is bounded by subtraction. Centered second differences on a
slightly larger disk, with the third derivative remainder,
therefore bound its second derivatives. This proves the compactness.

After extraction $v_r\to v$ in $C^1_{\rm loc}$, with
$h_r\to h=\operatorname{div}v$ locally uniformly. Also the
coordinate densities $f(\Phi(rt))J_\Phi(rt)$ and
$b(\Phi(rt))J_\Phi(rt)$ converge weakly star locally in
$L^\infty$ to $f_*$ and $b_*$, where $J_\Phi$ is the area
factor and $b_*\ge m$. The density condition of
Lemma~\ref{rs-plane} holds. Indeed at any point $\Phi(rt)$
with $|t|\le R$, every radius greater than
$C r(1+R)^{1/2}$ and less than $s_*$ carries at least
$c_*$ times its square by \eqref{rs-control}. Pass to the limit
at a fixed $R$ and use the uniform upper bound on $f_*$.

We show $v=0$ on the support of $f_*$. We give the comparison
with the actual velocity explicitly because the width of the
layer need not be bounded pointwise. Write
\begin{equation}
 P(z)=\int |z-w|^{-2}\,d\mu(w).
\end{equation}
We claim that $P\in L^2(S)$. Indeed, choose
$3/2<p_0<\min(p,2)$. The function $\mu(B_s(\cdot))$ on $S$
has sup norm at most $Cs^{3-3/p_0}$ and $L^{p_0}$ norm at
most $Cs^{3-1/p_0}$ by H\"older's inequality, Fubini and
$|S\cap B_s|\le Cs^2$. Interpolation gives the $L^2$ bound
$Cs^{4-3/p_0}$, with exponent greater than two, and summation
over dyadic annuli proves the assertion.

For $z\in S$, $|w|\le1/2$, and orthogonal projection $P_z$
onto the tangent plane, we have
\begin{align}
 \left|P_z(\nabla U_\rho(z+w)-\nabla U_\rho(z))\right|
 &\le C e^{1/5}|w|
 +C|w|^2(1+|\log |w||+P(z)).
 \label{rs-eval}
\end{align}
The linear term follows from \eqref{rs-c2} because
$P_z D^2U_\sigma(z)=0$ by differentiating \eqref{rs-critical}
and using symmetry. The target remainder is bounded by
$C|w|^2P(z)$ using
$|F(l+w)-F(l)-DF(l)w|\le C |w|^2/|l|^2$.
For the source, the part at projected distance $\le4|w|$
is bounded by integrating $C(1+|w|/|z-Z'|)$, and the
rest uses the quadratic bound giving the logarithm in
\eqref{rs-eval}.

For $Z\in B_{Ar}(y)$ omit the event $|X-Z|>K_0r^{3/2}$,
of probability $\le C_A r^2/K_0^2$ by \eqref{rs-masscontrol},
enlarging $A$ to at least one. For fixed $K_0$ on the
remaining event the first term of \eqref{rs-eval} is $o(r^2)$,
since $e^{1/5}=o(\sqrt r)$. The same is true of the logarithmic
term. The integral of the term with $P$ over this event is at most
\begin{equation}
 C_{A,K_0}r^3\int_{B_{Ar}(y)\cap S}P\,dS
 \le C_{A,K_0} r^4 \|P\|_{L^2(B_{Ar}(y)\cap S)}=o(r^4).
\end{equation}
By \eqref{rs-dlocal} and Cauchy--Schwarz the integral of the
actual speed there is also $o(r^4)$. On the omitted event use
$|V(Z)|\le C_A r^2$ and then let $K_0\to\infty$. Since
$V(Z)=P_Z\nabla U_\rho(Z)$, this proves
\begin{equation}
 \int_{B_{Ar}(y)} |V(z)|\,dR_f(z)=o(r^4)
\end{equation}
and hence the required vanishing in the limit.

\paragraph{Identification of the fractional equation}

We verify $\Lambda h=2\pi(f_*-b_*)$. In this step one must
account for the contribution of projected points arbitrarily
far away in the rescaled variables. Let $\chi$ be smooth and
compactly supported in the chart and equal to one near zero.
Extend the following planar density by zero outside the chart:
\begin{equation}
 d_0(w)=\chi(w)(f-b)(\Phi(w))J_\Phi(w),\qquad
 H_0=|\cdot|^{-1}*d_0\quad\text{on }\R^2 .
\end{equation}
There is a common disk about zero on which
\begin{equation}\label{rs-diff}
 G(x)=\Delta(u\circ\Phi)(x)-H_0(x)
\end{equation}
satisfies $\|G\|_\infty=o(1)$. Indeed each potential tends
uniformly to zero by weak convergence and an $O(s)$ estimate
on the omitted singularity. This applies to the varying charts
by taking subsequences of centers and orthonormal frames.
The same argument gives $\|H_0\|_{L^\infty(\R^2)}=o(1)$, using
decay outside a fixed disk.

For $r\le s$ sufficiently small we claim
\begin{equation}\label{rs-rem}
 \sup_{|x|\le s}|G(x)-G(0)-l\cdot x|
 \le C(s^{5/4}+s a^{1/10})
\end{equation}
with a bounded vector $l$ independent of $s$.
First replace $X$ by $Z$ in \eqref{rs-diff}. For projected
positions in the chart the difference kernel near the origin is
\begin{equation}
 L(x,w)=\Delta_x|\Phi(x)-\Phi(w)|-|x-w|^{-1}.
\end{equation}
Writing $u_0=|x-w|$, we have
\begin{equation}
 |L(x,w)|\le C\big((|x|+|w|)^2/u_0+|x|+|w|\big).
\end{equation}
Indeed the correction to the planar distance is
\begin{equation}
 \frac{(g(x)-g(w))^2}
      {\sqrt{u_0^2+(g(x)-g(w))^2}+u_0}
\end{equation}
and $|g(x)-g(w)|\le C u_0(|x|+|w|)$,
$|\nabla g(x)|\le C|x|$. For $|x|\le |w|/2$,
the derivatives of $L$ in $x$ of orders $j=0,1,2$ are
bounded by $C|w|^{1-j}$. This follows also by scaling by
$|w|$ in the displayed quotient: the scaled height difference
divided by $|w|^2$ has bounded derivatives through order four.
Thus the linear coefficient obtained by integrating
$\nabla_x L(0,w)$ is bounded. On $|w|\le2s$ the integral of
the kernel and its affine approximation is $O(s^3)$ by the area
bound. On the rest the quadratic error integrates to $O(s^2)$.
The smooth part of the cutoffs and the points outside the chart
also have bounded second derivatives. This proves the required
estimate for the projected term, fixing $l$.

The remaining difference is the integral of
\begin{equation}
 \Delta_x|\Phi(x)-X|-\Delta_x|\Phi(x)-Z| .
\end{equation}
With $d=|\Phi(x)-Z|$ small its absolute value is bounded by
$C\min(d^{-1},|X-Z|d^{-2})$. For $|X-Z|<d/2$ use differentiation
in the source variable, and otherwise use
$|\Phi(x)-X|\ge d/2$. For $d$ bounded below the bound is
$C|X-Z|$. For $|Z-y|\le C_1s$ with $C_1$ fixed large, split
at $d=s^{5/4}$. The first part is $O(s^{5/4})$. For the rest
use Cauchy--Schwarz and \eqref{rs-masscontrol} to obtain
\begin{equation}
 C\left(\alpha(B_{C_1s}(y))\right)^{1/2}
 \left(\int_{d\ge s^{5/4}} d^{-4}\,dR_f(Z)\right)^{1/2}
 \le C s^{5/4}.
\end{equation}
On a dyadic annulus $|Z-y|\asymp t$ with $t\ge C_1s/2$,
the gradient in $x$ of the difference kernel is bounded by
$C|X-Z|/t^3$ for $|x|\le s$. The same two-case argument
applies to this derivative. Its integral there is at most
\begin{equation}
 C\min(t^{1/2},\sqrt a\,t^{-2}),
\end{equation}
using the area bound and the smaller of $C t^5$ and $a$ as
an upper bound on the second displacement moment. Beyond the
fixed small scales the derivative integral is $O(\sqrt a)$.
The geometric sums split at $t=a^{1/5}$ and give $O(a^{1/10})$.
This proves \eqref{rs-rem}.

For a smooth compactly supported test $\phi$ put
$\psi=\Lambda\phi$. We use $|\psi(t)|\le C(1+|t|)^{-3}$,
$\int\psi=0$, and
\begin{equation}\label{rs-moment}
 \left|\int_{|t|<R}t\psi(t)\,dt\right|\le C/R
 \qquad(R\ \text{large}).
\end{equation}
To clarify the last bound, the leading tail is radial but the
full first moment is a priori only conditionally convergent.
Subtract the radial part $\psi_{\rm rad}$ obtained by averaging
over rotations. The remainder is $O(|t|^{-4})$ by expanding
the kernel formula for $\Lambda$ outside the support of $\phi$.
Its Fourier transform is
$|\xi|(\widehat\phi(\xi)-\widehat{\phi_{\rm rad}}(\xi))$,
which has gradient zero at zero. Thus its first moment vanishes,
and its absolute first moment outside radius $R$ is $O(1/R)$,
proving \eqref{rs-moment}.

With $0<\delta$ fixed and small, integrate \eqref{rs-rem}
against $\psi(t)$ at $x=rt$ on $|t|<\delta/r$, dividing by $r$.
The constant term contributes $O(|G(0)|/\delta)=o(1)$,
and the linear term is $O(r/\delta)$ by \eqref{rs-moment}.
Taking $s=\max(r,|rt|)$, the remaining integral is bounded by
\begin{equation}
 C\delta^{1/4}+C a^{1/10}(1+|\log r|)+O(r^{1/4}).
\end{equation}
The middle term tends to zero by \eqref{rs-control}.
The part of $H_0(rt)/r$ outside this disk in the $t$ variables
contributes $o(1)$ for fixed $\delta$, by the uniform bound
on $H_0$. Since $|h_r(t)|\le C(1+|t|)^{1/2}$ on the chart,
first passing to the limit and then letting $\delta\downarrow0$
gives
\begin{equation}
 \int_{\R^2}h\Lambda\phi
 =\lim \int_{\R^2}r^{-1}H_0(rt)\Lambda\phi(t)\,dt
 =\lim 2\pi\int_{\R^2}d_0(rt)\phi(t)\,dt
 =2\pi\int_{\R^2}(f_*-b_*)\phi .
\end{equation}
Here the planar transform of $|x|^{-1}$ is $2\pi/|\xi|$,
obtained by integrating the Gaussian transform in
$|x|^{-1}=\pi^{-1/2}\int_0^\infty t^{-1/2}e^{-t|x|^2}\,dt$.
Scaling or convolution against the compactly supported bounded
density gives the middle equality.

Lemma~\ref{rs-plane} now gives $v=0$ and $f_*=b_*$. If the
chosen pair was of the first type, $|v_r(0)|=1$ or
$|Dv_r(0)|=1$ by the orthonormal graph coordinates, whose
metric has zero first derivatives at zero. Either contradicts
$C^1_{\rm loc}$ convergence. In the second case the rescaled
ball has limiting mass at most $c_*$, while its mass under
$b_*$ is at least $m\pi$. We took $c_*$ small enough for these
to be incompatible. This proves Theorem~\ref{rs-result}.

\section{Failure of the mean divergence criterion}
\subsection{Negative mean divergence on a sphere}\label{part4}
\noindent For every $3<d+q<4$ and $0<q<2$, we construct a non-target critical
probability whose support is the unit sphere and whose density there
is smooth and strictly positive. The velocity divergence is negative
on an arbitrarily large fraction of its mass and has negative mean
under this law, although its ordinary surface mean is positive.
The target can be a strictly positive Schwartz density. Both measures
have zero barycenter and trivial individual symmetry groups. This
obstructs a convergence argument by the entropy sign even on a single
connected critical level. The critical law is singular, and the
construction does not produce a nonconvergent density trajectory.
\par\medskip

\subsubsection{Result}
Put $U=|\cdot|^q*(\sigma-\mu)$ and $v=\nabla U$. With this sign,
the density equation in \cite{SuppRSW} is
$\partial_t\rho+\operatorname{div}(\rho v_{\rho})=0$,
where $v_\rho$ uses $\rho$ in place of $\sigma$. Write $\tau$ for
uniform probability on $\Sp$.

\begin{theorem}
Suppose $d\ge2$, $0<q<2$, $3<d+q<4$. Given any $0<\varepsilon<1$,
there exist a probability $\sigma=f\tau$ with $f$ smooth and strictly
positive on $\Sp$, and a strictly positive Schwartz probability
density $\mu$ on $\R^d$, such that $U$ is constant and $v=0$ everywhere
on $\Sp$, and
\begin{equation}
 \sigma\{\operatorname{div}v<0\}>1-\varepsilon,\qquad
 \int\operatorname{div}v\dd\sigma<0<
 \int\operatorname{div}v\dd\tau .
\end{equation}
Both laws have zero barycenter and trivial Euclidean symmetry groups.
The target may instead be chosen smooth with support the closed
ball of radius three and strictly positive throughout its interior.
\end{theorem}

This covers the full intervals $1<q<2$ in dimension two and
$0<q<1$ in dimension three. Here the key estimate is the
first nonconstant term of a spherical inverse potential as the
radius crosses one. Its exponent is strictly between zero and one.

\subsubsection{The spherical force identities}
Set $s=2-q$, $m=d-1$, and $\beta=m-s=d+q-3\in(0,1)$.
For $r>0$, let $P_n(r)$ and $I_n(r)$ denote the multipliers in
degree $n$ on spherical harmonics of the two integral operators
with kernels $|\omega-r\theta|^q$ and $|\omega-r\theta|^{-s}$
respectively, integrated against $\dd\tau(\theta)$.
Use $P_n,I_n$ without arguments for their values at radius one.
All multipliers are continuous near one since $s<m$.

If $Y$ is a degree-$n$ spherical harmonic with
$Y(\omega)=1$, averaging it over the orthogonal group fixing
$\omega$ gives $Z_n(\omega\cdot\theta)$, with $Z_n(1)=1$.
Indeed, the invariant harmonic polynomials of that degree are
one-dimensional, since the Laplace equation successively fixes
the coefficients of $(x\cdot\omega)^{n-2j}|x-(x\cdot\omega)\omega|^{2j}$
from the value at $\omega$. Thus spherical averaging of any harmonic
of degree $n$ gives this polynomial times its value at $\omega$.
The addition kernel of an orthonormal basis of these harmonics is
rotation invariant and has constant diagonal equal to the dimension.
Cauchy--Schwarz therefore gives $|Z_n|\le1$.
Orthogonality to lower degrees and the normalization give, with
$w(t)=(1-t^2)^{m/2-1}$ and $(a)_n=a(a+1)\cdots(a+n-1)$, $(a)_0=1$,
\begin{equation}
 w(t)Z_n(t)=\frac{(-1)^n}{2^n(m/2)_n}
 \frac{d^n}{dt^n}(1-t^2)^{n+m/2-1}.
\end{equation}
Indeed the quotient by $w$ on the right is a polynomial of degree
at most $n$, is orthogonal under $w$ to lower degrees by integration
by parts, and equals one at $t=1$. The law of $\omega\cdot\theta$
for uniform $\theta$ is proportional to $w(t)\dd t$, also for $m=1$.

Integration by parts and a beta integral give
\begin{equation}\label{ch8-rat}
 \frac{I_n}{I_0}=\frac{(s/2)_n}{(m-s/2)_n},\qquad
 \frac{P_n}{P_0}=\frac{(-q/2)_n}{(m+q/2)_n},\qquad
 \frac{P_0}{I_0}=\frac{4(m-s)}{2m-s}.
\end{equation}
To verify the formulas, set $J_n(\lambda)=\int_{-1}^1(2-2t)^{-\lambda/2}Z_n(t)w(t)\dd t$ for $\lambda=s,-q$. Substituting the formula for $wZ_n$ and integrating by parts $n$ times gives
\begin{align}
 J_n(\lambda)&=\frac{2^{-\lambda/2}(\lambda/2)_n}{2^n(m/2)_n}
 \int_{-1}^1(1-t)^{(m-\lambda)/2-1}(1+t)^{m/2+n-1}\dd t,\\
 \frac{J_n(\lambda)}{J_0(\lambda)}
 &=\frac{(\lambda/2)_n}{(m/2)_n}
 \frac{\mathrm B((m-\lambda)/2,m/2+n)}{\mathrm B((m-\lambda)/2,m/2)}
 =\frac{(\lambda/2)_n}{(m-\lambda/2)_n}.
\end{align}
The boundary terms at $1$ are $O((1-t)^{(m-\lambda)/2})$, and those at $-1$ are $O((1+t)^{m/2})$. Both vanish. The last identity in \eqref{ch8-rat} follows from $q=2-s$ and
\begin{equation}
 \frac{P_0}{I_0}=\frac{J_0(s-2)}{J_0(s)}
 =4\frac{\mathrm B((m-s)/2+1,m/2)}{\mathrm B((m-s)/2,m/2)}
 =\frac{4(m-s)}{2m-s}.
\end{equation}
In particular all $P_n$ are nonzero, and $I_n$ are strictly positive
and strictly decreasing with $n$.

For a target in polar variables $y=r\theta$ write
$M_\mu(\omega)=\int(1-r^2)|\omega-y|^{-s}\dd\mu(y)$ and put
\begin{equation}
 L(r)=P_0(r)-P_0+(1-r^2)I_0(r).
\end{equation}
Suppose that the angular dependence of $\mu$ consists of finitely
many spherical harmonics. For a harmonic $Y$ in an orthonormal basis,
define the radial signed measure $\mu_Y$ by integrating $Y(\theta)$
against $\mu$ at each radius. A sufficient set of equations for the
force balance of $\sigma=f\tau$ is
\begin{align}
 &\int L(r)\dd\mu_1(r)=0,\label{ch8-eqmean}\\
 &\int (1-r^2)I_n(r)\dd\mu_Y(r)=0,\qquad
 \langle f,Y\rangle_{L^2(\tau)}
   =\frac{\int P_n(r)\dd\mu_Y(r)}{P_n}\quad(n\ge1).
 \label{ch8-eqnon}
\end{align}
Indeed, choose the constant coefficient of $f$ equal to one. For every harmonic $Y$ of degree $n\ge1$,
\begin{align}
 \langle U,Y\rangle_{L^2(\tau)}
 &=P_n\langle f,Y\rangle_{L^2(\tau)}-\int P_n(r)\dd\mu_Y(r)=0,\\
 \langle M_\mu,Y\rangle_{L^2(\tau)}
 &=\int(1-r^2)I_n(r)\dd\mu_Y(r)=0.
\end{align}
Both functions are constant on the sphere. Their values coincide by \eqref{ch8-eqmean}, since
\begin{equation}
 C=P_0-\int P_0(r)\dd\mu_1(r)=\int(1-r^2)I_0(r)\dd\mu_1(r).
\end{equation}
Thus the tangential gradient vanishes. Writing $r=|y|$ and using $2(1-\omega\cdot y)=|\omega-y|^2+1-r^2$, we also have
\begin{align}
 \omega\cdot\nabla U(\omega)
 &=\frac q2\int\left(|\omega-y|^q+(1-r^2)|\omega-y|^{-s}\right)\dd(\sigma-\mu)(y)\notag\\
 &=\frac q2(C-M_\mu(\omega))=0.
\end{align}

For targets composed of smooth angular densities on finitely many
spheres and a bounded smooth volume density with finite moments,
the Hessians are continuous around radius one. Indeed the singular
part is bounded by a multiple of the inverse power of exponent $s$,
whose integral within distance $\ell$ is $O(\ell^{m-s})$ by ball
growth on the spheres and boundedness of the density. This also
justifies the derivative formulas by distributional differentiation.
At a critical configuration as above,
\begin{equation}\label{ch8-trace}
 \operatorname{div}v(\omega)
 =\frac{qs(d+q-2)}{4(d+q-3)}
   \left[C+\int(1-r^2)^2|\omega-y|^{-s-2}\dd\mu(y)\right].
\end{equation}
To see this, put $N=\int|\omega-y|^{-s}\dd(\sigma-\mu)(y)$
and $J=\int(1-r^2)^2|\omega-y|^{-s-2}\dd\mu(y)$, assigning zero
to the last integrand on $r=1$. Then $\Delta U=q(d+q-2)N$.
For the radial second derivative the same decomposition, now squared, gives
\begin{align}
 4\int\frac{(1-\omega\cdot y)^2}{|\omega-y|^{s+2}}\dd(\sigma-\mu)(y)
 &=U(\omega)-2M_\mu(\omega)-J=-C-J,\\
 \omega\cdot D^2U(\omega)\omega
 &=qN-qs\int\frac{(1-\omega\cdot y)^2}{|\omega-y|^{s+2}}\dd(\sigma-\mu)(y)\notag\\
 &=qN+\tfrac{qs}4(C+J).
\end{align}
Differentiating $\nabla U=0$ tangentially shows that the Hessian annihilates the tangent plane. Consequently its trace equals its radial entry, so
\begin{equation}
 q(d+q-3)N=\tfrac{qs}4(C+J).
\end{equation}
Substitution in $\Delta U=q(d+q-2)N$ gives \eqref{ch8-trace}.

\subsubsection{Four perturbed shells}
Fix a unit vector $e$ and two nonnegative probability densities on
the sphere
\begin{equation}
 f_n(\theta)=1-Z_n(e\cdot\theta),\qquad n=2,4 .
\end{equation}
They vanish to at least second order at both $e$ and $-e$.
For any fixed $n$,
\begin{equation}\label{ch8-cup}
 I_n(1+h)=I_n-\gamma |h|^\beta+o(|h|^\beta),\qquad
 P_0(1+h)=P_0+\tfrac q2 P_0h+O(h^2),
\end{equation}
with the same $\gamma>0$ for all $n$. For the first formula use
$u=|e-\theta|$, whose probability density is
$c_m u^{m-1}(1-u^2/4)^{m/2-1}$ on $(0,2)$, and the kernel
$(h^2+(1+h)u^2)^{-s/2}$. Denote the product of the chord density and $Z_n(1-u^2/2)$ by $w_n(u)$. By the mean value theorem, replacing $1+h$ by one in the kernel costs at most
\begin{equation}
 C|h|\int_0^2u^2(h^2+u^2)^{-1-s/2}|w_n(u)|\dd u
 \le C|h|\int_0^2u^{-s}|w_n(u)|\dd u=O(|h|).
\end{equation}
On $1<u<2$ the remaining difference is $O(h^2)$ after integration. On $0<u\le1$, setting $u=|h|z$ gives
\begin{align}
 \frac{I_n-I_n(1+h)}{|h|^\beta}
 &=c_m\int_0^{1/|h|}\big(z^{-s}-(1+z^2)^{-s/2}\big)z^{m-1}\notag\\
 &\quad\cdot (1-h^2z^2/4)^{m/2-1}Z_n(1-h^2z^2/2)\dd z+O(|h|^{1-\beta}).
\end{align}
Since $0<\beta<1$, dominated convergence gives
\begin{equation}
 \gamma=c_m\int_0^\infty
       (z^{-s}-(1+z^2)^{-s/2})z^{m-1}\dd z>0 .
\end{equation}
The integrand in the limit is $O(z^{\beta-1})$ at zero and $O(z^{\beta-3})$ at infinity. The two additional factors are uniformly bounded on the integration interval and converge to one for fixed $z$. This explains the independence of $\gamma$ from $n$. For $P_0$, symmetry and homogeneity give
\begin{equation}
 P_0(r)=r^qP_0(1/r),\qquad P_0'(1)=qP_0-P_0'(1)=\tfrac q2 P_0.
\end{equation}
The bounded Hessian gives the quadratic remainder.

Write
\begin{equation}
 a=1-\frac{q(m-s)}{2m-s}
   =\frac{s(d+q-2)}{2m-s}\in(0,1),\qquad
 b_n=\frac{a I_0}{I_n}-1 .
\end{equation}
By \eqref{ch8-rat}, $a I_0/I_1=d+q-2>1$, whence $b_4>b_2>0$.
With $M_n(r)=(1-r^2)I_n(r)$, \eqref{ch8-cup} yields
\begin{align}
 L(1+h)&=-2aI_0 h+2\gamma h|h|^\beta+o(|h|^{1+\beta}),\notag\\
 M_n(1+h)&=-2I_n h+2\gamma h|h|^\beta+o(|h|^{1+\beta}).
 \label{ch8-exp}
\end{align}
Define the remainders
\begin{equation}
 B_n=L-\frac{aI_0}{I_n}M_n,\qquad
 C_n=M_0-\frac{I_0}{I_n}M_n .
\end{equation}
Then at radius $1+h$ they are respectively
\begin{equation}
 -2\gamma b_n h|h|^\beta+o(|h|^{1+\beta}),\qquad
 2\gamma(1-I_0/I_n)h|h|^\beta+o(|h|^{1+\beta}).
\end{equation}

For small $h>0$ put $k=h^2$, $\epsilon_2=1$, $\epsilon_4=-1$.
For each $n=2,4$ use a pair of shells of angular law $f_n\tau$
at radii
\begin{equation}
 r_n=1+\epsilon_n h,\qquad r'_n=1-\epsilon_n k,
 \qquad \text{with weights}\quad 1,\quad
 w_n=-M_n(r_n)/M_n(r'_n).
\end{equation}
These weights are positive and $w_n\sim h/k$. In each pair the
nonconstant part of $M_\mu$ vanishes identically. The residual of
\eqref{ch8-eqmean} for that pair is
\begin{equation}
 D_n=L(r_n)+w_n L(r'_n)=B_n(r_n)+w_n B_n(r'_n)
    =-2\gamma b_n\epsilon_n h^{1+\beta}+o(h^{1+\beta}).
\end{equation}
Indeed $w_n k^{1+\beta}=O(hk^\beta)=o(h^{1+\beta})$.
Combine pair 2 and pair 4 with weights $1$ and $t=-D_2/D_4$
respectively. Then $t\to b_2/b_4<1$ and both \eqref{ch8-eqmean}
and the first condition in \eqref{ch8-eqnon} hold after division by the
total mass $W=1+w_2+t(1+w_4)$. Denote the resulting probability
by $\mu^*$ and the signed density given by \eqref{ch8-eqnon} by $f^*$.
It is a polynomial in $e\cdot\theta$, with mean one.

The constant $C$ for this pair satisfies
\begin{equation}
 \begin{split}
 WC&= C_2(r_2)+w_2 C_2(r'_2)
       +t\big(C_4(r_4)+w_4 C_4(r'_4)\big)\\
 &=2\gamma h^{1+\beta}
 \left[1-\frac{I_0}{I_2}
     -\frac{b_2}{b_4}\left(1-\frac{I_0}{I_4}\right)+o(1)\right]\\
 &=-2\gamma h^{1+\beta}
      \left[\frac{1-a}{a}\left(1-\frac{b_2}{b_4}\right)+o(1)\right].
 \end{split}
\end{equation}
At $\omega=\pm e$, the estimate $f_n(\theta)\le C|\omega-\theta|^2$ implies, uniformly for $1/2\le r\le3/2$,
\begin{equation}
 \int\frac{f_n(\theta)}{|\omega-r\theta|^{s+2}}\dd\tau(\theta)
 \le C\int\frac{|\omega-\theta|^2}{((1-r)^2+r|\omega-\theta|^2)^{(s+2)/2}}\dd\tau(\theta)
 \le C'I_0.
\end{equation}
It follows that $WJ(\pm e)\le C(h^2+(h/k)k^2)=o(h^{1+\beta})$. Since $WC$ has a strictly negative leading coefficient at order $h^{1+\beta}$, \eqref{ch8-trace} implies $g^*(\pm e)<0$, where $g^*$ is the divergence for $f^*\tau-\mu^*$.

The spherical average of $g^*$ is strictly positive. Keeping only the first shell, for every $\theta$ we integrate over $|\omega-\theta|<h$, where $|\omega-r_2\theta|\le2h$. Thus
\begin{align}
 W\int J\dd\tau
 &\ge c h^2(2h)^{-s-2}\int f_2(\theta)\tau\{|\omega-\theta|<h\}\dd\tau(\theta)\notag\\
 &\ge c'h^{m-s}=c'h^\beta .
\end{align}
This dominates $|WC|=O(h^{1+\beta})$. Fix such a small $h$.

\subsubsection{Passage to strictly positive densities}
Choose small closed caps around the poles where $g^*$ is
strictly negative. There is a strictly positive polynomial density
$H$ on the sphere assigning them combined mass greater than
$1-\varepsilon/2$ and satisfying $\int H g^*\dd\tau<0$. Indeed,
normalized $(e\cdot\theta)^{2N}$ converges in law against $\tau$
to the equally weighted poles, by comparing its geometric decay
off slightly smaller caps, and we can mix in a small positive
constant density. This $H$ has zero first moment. We can also
require its second moment matrix to be diagonal in coordinates
with first axis $e$, with distinct diagonal entries, and its third
moments along every coordinate nonzero. Add small multiples of
$\theta_i^2-1/d$ and $\theta_i^3-3\theta_i/(d+2)$. The former
vary the diagonal differences independently since their Gram
matrix is positive definite on the zero-sum coefficient subspace.
The latter are nonzero degree-three harmonics, odd in their own
variable, orthogonal to every degree-one harmonic. They vary
each corresponding third moment independently since the pairing
with $\theta_i^3$ is the squared norm of that harmonic.
These perturbations preserve the strict inequalities if small.

Take
\begin{equation}
 \sigma=(1-\delta) H\tau+\delta f^*\tau,\qquad
 \mu=(1-\delta) H\tau+\delta\mu^*
\end{equation}
with $\delta>0$ sufficiently small. Since $\min H>0$ and $f^*$ is bounded with mean one, both measures are probabilities and the source density is strictly positive. The field is multiplied by $\delta$, and hence
\begin{equation}
 \int\Div v\dd\sigma=\delta\left((1-\delta)\int g^*H\dd\tau+
 \delta\int g^* f^*\dd\tau\right)<0
\end{equation}
for small $\delta$. If $A$ is the union of the two caps, then
\begin{equation}
 \sigma\{\Div v<0\}\ge\sigma(A)\ge(1-\delta)(1-\varepsilon/2)-\delta\|f^*\|_\infty
 >1-\varepsilon.
\end{equation}
Both laws have zero first moment, diagonal covariance with distinct
entries and nonzero third moments in those coordinates. An isometry
preserving either law must fix its mean, preserve each covariance
eigenline, and fix its sign by the third moment. Thus it is the identity.

It remains to regularize the target while preserving exact force
balance. Fix $h,k$ as above. Replace each of the four radial atoms
in the two pairs by a smooth radial probability density supported
in an interval of width tending to zero around that atom. Replace
$L(r_n),M_n(r_n)$ and their primed counterparts by the corresponding
averages, redefining $w_n$ as before. The two pairs still cancel all
nonconstant modes of $M_\mu$, and their individual mean residuals
$D_2,D_4$ still have opposite strict signs. Normalize each pair
independently, dividing its residual by $1+w_n$.

For the common angular component $H$ on the target side take an
average of pairs at $r,1/r$, with relative weights $1,r^q$, against
a smooth probability law of radii $r$ supported just above one.
Let these intervals shrink to one as well. Each pair has
$M_\mu=0$ pointwise, since $I_n(1/r)=r^s I_n(r)$ and hence
$M_n(1/r)=-r^{-q}M_n(r)$. Its mean residual in \eqref{ch8-eqmean}
tends to zero. Retain its mass $1-\delta$. Also include a radial
background of mass $\eta>0$ tending to zero, either a centered
Gaussian or a smooth radial density with support the closed ball
of radius three and positive throughout its interior. This creates
no nonconstant modes. Divide the remaining mass $\delta-\eta$
between the normalized pairs so that \eqref{ch8-eqmean} holds.
Let $d_n=D_n/(1+w_n)$ be the smoothed residuals and let $B$ denote the combined residual from the common component and the radial background, including their masses. The two unknown weights solve
\begin{equation}
 \alpha_2+\alpha_4=\delta-\eta,\qquad d_2\alpha_2+d_4\alpha_4=-B .
\end{equation}
In particular,
\begin{equation}
 \alpha_2=\frac{-B-(\delta-\eta)d_4}{d_2-d_4},\qquad
 \alpha_4=\frac{B+(\delta-\eta)d_2}{d_2-d_4}.
\end{equation}
As $B,\eta\to0$ and the shells shrink to their original radii, the denominator stays bounded away from zero since the limiting residuals have opposite signs. Both weights therefore converge to their original strictly positive values.

All radial averages away from the origin give smooth volume densities
by the polar Jacobian. The background gives the stated positivity.
Define the final source density by the last equation of
\eqref{ch8-eqnon}, with constant term one. Its finitely many coefficients
converge to those of the preceding source, and its first harmonic
vanishes identically. Its density thus stays positive, and the
force equations hold exactly. The trace formula via
$\Delta U=q(d+q-2)N$ and continuity of each $I_n(r)$ give uniform
convergence of the divergence on the sphere. The target background
has finite bounded inverse potential and vanishing weight here.
All strict signs and the mass requirement persist. The moment
conditions persist as well, since reflection parity and harmonic
degree keep both covariance matrices diagonal and both means zero
throughout the construction. This proves the theorem.

\subsection{Negative mean divergence in dimension three}\label{part5}
\noindent A single smooth closed connected surface can support a strictly
positive smooth critical density with negative source-averaged
velocity divergence for a strictly positive Schwartz target.
The discrepancy potential is constant on the surface.
The construction uses two adjacent slabs and a correction in a thin
collar on either side of their common face.
This is a static obstruction to an entropy argument. It gives
no nonconvergent trajectory starting from a volume density.
\par\medskip

\subsubsection{Statement}
For a probability $\sigma$ and target $\mu$ of finite first moment set
\begin{equation}
 U=|\cdot|*(\sigma-\mu),\qquad v=\nabla U.
\end{equation}
The velocity has the sign of the ordinary density flow of
Rosenzweig, Slep\v cev and Wang \cite{SuppRSW}.
\begin{theorem}\label[theorem]{ch9-main}
There are a closed connected smooth embedded surface $S\subset\R^3$,
a probability $\sigma$ of strictly positive smooth density with
respect to area on $S$, and a strictly positive Schwartz probability
density $\mu$ on $\R^3$, such that
\begin{equation}
 U|_S=\text{constant},\qquad v|_S=0,\qquad
 \int \operatorname{div}v\dd\sigma<0.
\end{equation}
The trace $\operatorname{div}v|_S$ is smooth and takes both signs.
For every $\varepsilon>0$ one can require
$\sigma\{\operatorname{div}v<0\}>1-\varepsilon$.
\end{theorem}

By \cite[Proposition~6.1]{SuppRSW}, every Lagrangian critical point in this class distinct from the target has strictly positive velocity divergence on a set of positive mass. We show that its integral may nevertheless be strictly negative, even on a connected critical level. The difficulty is to match the interior and exterior problems while preserving positivity of the ambient target. Here we solve the two boundary problems on domains sharing a
large flat boundary disk, then match their second normal
derivatives. The resulting surface is topologically a sphere.
Only ordinary clamped boundary regularity is needed. All sign
calculations are analytic.

\subsubsection{A slab with a negative boundary trace}
In the slab $\Omega=\R^2\times(0,1)$, write $(x,z)$ for the two
tangential coordinates and the vertical coordinate. Consider
\begin{equation}
 \Delta^2 u=f,\qquad u=\partial_n u=0\quad\text{on }\partial\Omega,
 \qquad u\in H^2_0(\Omega).
\end{equation}
The unique solution for $f\in C_c^\infty(\Omega)$ exists by
Lax--Milgram with form $\int\Delta u\,\Delta v$. Indeed on
$H^2_0$ the form norm equals $\|D^2 u\|_2$ by integration by
parts, and controls the lower norms by Poincar\'e in $z$.
We claim that $f$ may be chosen nonnegative with
$\partial_{zz}u(x_*,0)<0$ at some $x_*\in\R^2$.

Take $f(x,z)=g(x)b(z)$ with smooth compactly supported
probability densities, and with $b$ symmetric about $1/2$.
Use the Fourier phase $e^{-ix\cdot\xi}$ in $x$.
For $p=|\xi|$,
\begin{equation}
 (\partial_{zz}-p^2)^2\widehat u=\widehat g(\xi)b,
 \qquad \widehat u=\partial_z\widehat u=0\quad(z=0,1).
\end{equation}
This follows by Plancherel and the weak equation. Write $s=z-1/2$.
The homogeneous solution with zero endpoint values and first
derivatives $1,-1$ at $0,1$ respectively is
\begin{equation}
 W_p(z)=\frac{\sinh(p/2)\cosh(ps)-2s\cosh(p/2)\sinh(ps)}
                  {p+\sinh p}.
\end{equation}
The numerator is a linear combination of $\cosh(ps)$ and $s\sinh(ps)$ and is annihilated by $(\partial_{zz}-p^2)^2$. It vanishes at $s=\pm1/2$. Its derivative at $s=1/2$ is
\begin{equation}
 p\sinh^2(p/2)-2\cosh(p/2)\sinh(p/2)-p\cosh^2(p/2)=-p-\sinh p.
\end{equation}
Thus $W_p'(1)=-1$ and, by symmetry, $W_p'(0)=1$. At $p=0$ we take $W_0(z)=z(1-z)$. Write $L_p=\partial_{zz}-p^2$. The clamped conditions and two integrations by parts give
\begin{align}
 \widehat g(\xi)\int_0^1 W_p b\dd z
 &=\int_0^1(W_p L_p^2\widehat u-\widehat u L_p^2 W_p)\dd z\notag\\
 &=\big[W_p(L_p\widehat u)'-W_p'L_p\widehat u+
 (L_p W_p)\widehat u'-(L_p W_p)'\widehat u\big]_0^1\notag\\
 &=\widehat u''(\xi,1)+\widehat u''(\xi,0)=2\widehat u''(\xi,0).
\end{align}
In the last equality we used symmetry of $b$ and uniqueness. We conclude that
\begin{equation}
 \widehat{\partial_{zz}u(\cdot,0)}(\xi)
   =\frac{\widehat g(\xi)}2\int_0^1 W_p(z)b(z)\dd z.
\end{equation}
For the trace calculation, testing by $\overline{\widehat u}$ and using the clamped conditions gives
\begin{align}
 \|\widehat u''\|_2^2+2p^2\|\widehat u'\|_2^2+p^4\|\widehat u\|_2^2
 &\le|\widehat g(\xi)|\|b\|_2\|\widehat u\|_2
 \le C_b|\widehat g(\xi)|\|\widehat u''\|_2,\\
 \|\widehat u^{(4)}\|_2
 &\le|\widehat g(\xi)|\|b\|_2+2p^2\|\widehat u''\|_2+p^4\|\widehat u\|_2
 \le C_b(1+p^4)|\widehat g(\xi)|.
\end{align}
These bounds justify the endpoint traces in the Sobolev formulation. The displayed
Fourier transform is Schwartz, since $W_p$ is even analytic in
$p$ near zero, and for $z$ on the compact support of $b$ all
derivatives decay exponentially as $p\to\infty$ up to polynomial
factors.

Shrink the supports of $g,b$ to zero and $1/2$, respectively.
Through four derivatives at the origin on the first frequency axis
the transforms converge to
\begin{equation}
 \frac{\sinh(p/2)}{2(p+\sinh p)}
 =\frac18-\frac{p^2}{192}-\frac{p^4}{46080}+O(p^6).
\end{equation}
Indeed, after cancellation of $p$, the quotient has the expansion
\begin{equation}
 \frac18\left(1+\frac{p^2}{24}+\frac{p^4}{1920}+O(p^6)\right)
 \left(1+\frac{p^2}{12}+\frac{p^4}{240}+O(p^6)\right)^{-1}.
\end{equation}
The derivatives through order four converge by joint continuity of the differentiated integrands on compact sets. Therefore, for sufficiently small fixed supports,
\begin{equation}
 \int_{\R^2}x_1^4\partial_{zz}u(x,0)\dd x
 =\left.\partial_{\xi_1}^4\widehat{\partial_{zz}u(\cdot,0)}\right|_{\xi=0}
 =-\frac{4!}{46080}+o(1)<0 .
\end{equation}
The boundary trace must be strictly negative at some point $x_*$. Fix $f$ and $x_*$ henceforth.

\subsubsection{Two adjacent slabs}
Choose a bounded smooth domain $D_H$ with connected boundary $S_H$
such that in the vertical cylinder $|x|<H$ it consists of the two
layers $-1<z<0$ and $1<z<2$. For example, take the
solid cylinder $|x|<H+3$, $-1<z<2$ with the central closed cylinder
$|x|\le H+1$, $0\le z\le1$ removed, and smooth the four circular
edges within distance $1/4$. More precisely, in the $(|x|,z)$
half-plane replace the corners by arcs tangent to the straight
segments to all orders. Such arcs result by taking nonnegative
smooth curvature supported in the interior of a short interval,
symmetric about its midpoint, of integral $\pi/2$, with the
appropriate sign for the orientation of the turn. The tangent
segments are shortened by equal lengths by symmetry. Rotation
about the axis is smooth since the remaining faces are flat
near the axis. The removed central cylinder leaves an enclosed cavity, so to make
the boundary connected, remove a narrow vertical cylindrical
channel from the cavity through the top layer, centered at
$x=(H+1/2,0)$, of radius $1/10$, smoothing the two rims inside
distance $1/40$ by the same procedure about the channel axis.
The boundary now consists of the two original spheres joined
by a tube after deletion of a disk in each. The channel leaves
the required layers intact.

On $D_H$ use the reflected load $f(x,-z)$ on the lower layer,
zero elsewhere. On the exterior $E_H=\R^3\setminus\overline D_H$
use $f(x,z)$ on the middle slab, zero elsewhere. Here $H$ is
larger than the horizontal extent of $\supp f$. On each side solve
the clamped equation in the completion of smooth compactly supported
functions in the norm $\|\Delta u\|_2$, with zero extension to
the other side. The solutions $u_H^-,u_H^+$ are obtained by
Lax--Milgram. On either side this completion embeds into continuous
functions with locally square integrable second derivatives. Indeed
for smooth compactly supported $u$ Fourier inversion and
Cauchy--Schwarz give
\begin{equation}\label{ch9-morrey}
 |u(y)-u(w)|\le C|y-w|^{1/2}\|\Delta u\|_2
\end{equation}
since $\int |e^{i(y-w)\cdot\xi}-1|^2|\xi|^{-4}\dd\xi=C|y-w|$.
Taking $w$ at the origin on the common face controls the values
and makes the load functional bounded uniformly in $H$.
Control of $H^2$ on compacta for the zero extensions follows
from this bound and the global $L^2$ bound on the Hessian.
For the first derivatives one may integrate by parts against a
fixed squared cutoff and absorb the cross term. Both clamped
traces vanish by local $H^2$ convergence of the approximants.

We detail the local regularity used below. For a smooth side
with smooth load, the weak solution is smooth up to the boundary.
One can use ordinary interior elliptic regularity followed by
the clamped Dirichlet estimate of \cite[Corollary~2.21]{ch9-GGS} on
a bounded domain. For the exterior, cut off outside a ball
containing the boundary, using a larger ball as the artificial
outer boundary. The commutator is smooth by interior regularity
on the cutoff annulus. The cutoff satisfies the clamped data,
and uniqueness of the bounded-domain weak solution identifies it
with the solution in every $H^k$, $k\ge4$. This applies also to
the smooth loads added later.

We claim that
\begin{equation}
 \partial_{zz}u_H^\pm(x_*,0)\longrightarrow
 \partial_{zz}u(x_*,0)<0.
\end{equation}
The Hessian norms are uniformly bounded by \eqref{ch9-morrey}
and the variational identities. On compact subsets of the fixed
slab including its two faces, the local bounds on the zero
extensions yield subsequential weak $H^2$ convergence.
The reflected interior case is identical after changing $z$ to
$-z$. The restriction of each limit to the slab is in $H^2_0$.
Indeed, it has zero clamped traces on both faces, its Hessian
is globally square integrable on the slab by exhaustion, and
vertical Poincar\'e yields the global bounds on all lower
derivatives. To approximate by compactly supported functions,
cut off at large tangential radii, extend by zero across the faces,
compress slightly in $z$ into the slab and mollify. The weak
equation and uniqueness identify the limit with $u$.

For clarity, convergence of the required boundary derivatives
follows from a flat-boundary estimate. Near $(x_*,0)$ the equation
is homogeneous in a fixed half-ball. If $w$ solves it with the
clamped traces and $\chi$ is a smooth cutoff in the ball, testing
with $\chi^4 w$ gives
\begin{equation}
 \|\chi^2 D^2w\|_2^2
 \le C_\chi\big(\|\nabla w\|_2^2+\|w\|_2^2\big).
\end{equation}
Indeed, the clamped traces make $\chi^4w$ an admissible test. By the product rule,
\begin{align}
 \int\chi^4|D^2w|^2
 &=-\int D^2w:\big(\nabla\chi^4\otimes\nabla w+\nabla w\otimes\nabla\chi^4+wD^2\chi^4\big)\notag\\
 &\le C_\chi\|\chi^2D^2w\|_2(\|\nabla w\|_2+\|w\|_2).
\end{align}
Here $|\nabla\chi^4|+|D^2\chi^4|\le C_\chi\chi^2$. Division and squaring give the estimate. The same estimate applies to tangential difference quotients,
whose $H^1$ norm is controlled by the preceding $H^2$ bound.
Iterating on smaller half-balls gives uniform $H^2$ bounds on
every fixed tangential derivative. The identity
$\partial_z^4w=-2\Delta_x\partial_z^2w-\Delta_x^2w$ now controls
four vertical derivatives in $L^2$ on a smaller half-cylinder.
The third derivative is controlled by one-dimensional interpolation
in $z$. Repeated vertical differentiation gives bounds at every
fixed order. Compact Sobolev embedding gives convergence in $C^2$
on still smaller closed half-balls. This proves the claim.

Fix such an $H$, and abbreviate its two sides by $D,E$ and
the common surface by $S$. Add the same small load
$\eta e^{-|y|^2}$, $\eta>0$, on both sides. Its variational
functional is bounded by \eqref{ch9-morrey} and its response is smooth
up to $S$. By linearity the two traces
$h_-=\Delta u^-|_S$, $h_+=\Delta u^+|_S$ are still strictly
negative on a common open patch around $(x_*,0)$.
\subsubsection{Matching the two sides and prescribing the surface weight}
Choose a smooth function $h$ on $S$ strictly larger than both
$h_-,h_+$, strictly negative on a smaller patch and strictly
positive on another open patch. Use a small negative constant
on the smaller patch and smoothly interpolate within the common
negative region to a sufficiently large positive constant.
On each side we must raise the old trace by the smooth strictly
positive function $H_*=h-h_\pm$.

Use collar coordinates $(y,r)$ with $y\in S$ and $r$ distance
into the relevant side. Fix a smooth nonnegative cutoff $\chi(r)$
equal to one near zero and supported in the collar.
For any strictly positive smooth $H_1$ on $S$, the correction
\begin{equation}\label{ch9-collar}
 H_1(y)\chi(r)\big[\delta r-\delta^2(1-e^{-r/\delta})\big]
\end{equation}
has zero value and first derivative at the face. Indeed, writing $P_\delta(r)=\delta r-\delta^2(1-e^{-r/\delta})$, we have
\begin{equation}
 P_\delta'=\delta(1-e^{-r/\delta}),\qquad
 P_\delta''=e^{-r/\delta},\qquad P_\delta'''=-\delta^{-1}e^{-r/\delta},\qquad
 P_\delta^{(4)}=\delta^{-2}e^{-r/\delta}.
\end{equation}
With $\Delta=\partial_r^2+b(y,r)\partial_r+\Delta_{S_r}$, the outward derivative is $-\partial_r$ at zero. Thus, setting $W=H_1\chi P_\delta$,
\begin{equation}
 \partial_r^2 W|_{r=0}=H_1,\qquad
 -\partial_r\Delta W|_{r=0}=H_1/\delta-b(y,0)H_1 .
\end{equation}
On the plateau of $\chi$ we have
\begin{align}
 \Delta^2 W
 &\ge H_1\delta^{-2}e^{-r/\delta}-C(1+\delta^{-1})e^{-r/\delta}-C\delta\notag\\
 &\ge\delta^{-2}e^{-r/\delta}\big(\min_S H_1-C(\delta+\delta^2)\big)-C\delta
 \ge-C\delta .
\end{align}
Here the terms with two or three normal derivatives give the middle error in the first line. All other terms except $\partial_r^4 W$ contain $P_\delta$ or $P_\delta'$, both $O(\delta)$ on the collar. On the support of the cutoff derivatives $r$ is bounded below, so the exponential and its derivatives through order four are $O(\delta)$. Taking $\delta$ small absorbs the negative error in half the minimum of the Gaussian load on the collar.

Fix $0<\varepsilon<1$. On the interior side split $H_*$ into
$H_1+H_2$, both smooth and strictly positive, so that
\begin{equation}
 \int_S h H_1\dd S<0,\qquad
 \int_{\{h<0\}} H_1\dd S>(1-\varepsilon/2)\int_S H_1\dd S.
\end{equation}
Indeed take a nonnegative nonzero bump supported in $\{h<0\}$
smaller than $H_*/2$ and add a sufficiently small constant.
Use \eqref{ch9-collar} for $H_2$ on the interior side and for
$H_*$ on the exterior side at fixed sufficiently small widths.
Then use it for $H_1$ on the interior side with width $\delta$
tending to zero. Retain strict positivity of both volume loads.
The sum of the two outward derivatives of the corrected Laplacians is
\begin{equation}
 s_\delta=H_1/\delta+O(1).
\end{equation}
Choose $\delta$ so small that $s_\delta>0$ everywhere and the
last two integral inequalities for $H_1$ hold with $s_\delta$
and with $\varepsilon$ replacing $\varepsilon/2$.

We may arrange the two volume loads to be smooth across $S$ without
changing any trace through order three. Here are details on each
side. The current load $f_*$ is smooth up to the boundary and
strictly positive. Choose a constant $A$ larger than both boundary
maxima. First add
\begin{equation}
 (A-f_*(y,0))\,\frac{r^4}{24}\,
     \zeta\big(\log(r/r_0)/L\big),
\end{equation}
with $0\le\zeta\le1$ equal to one for arguments below $-1$ and
zero above zero. Fix $r_0$ inside the collar. This raises the
boundary load to $A$. Its biharmonic operator is the nonnegative
term $(A-f_*(y,0))\zeta$ plus an error bounded by
$C(r_0+1/L)$, since every derivative of the cutoff of positive
order $k\le4$ is bounded by $C_k r^{-k}/L$ for $L\ge1$.
Take $r_0$ small and $L$ large to preserve strict positivity.
For $j\ge1$ successively add
\begin{equation}
 b_j(y)\frac{r^{j+4}}{(j+4)!}\chi_j(r)
\end{equation}
where $\chi_j$ equals one near zero and is a rescaling of a fixed
cutoff to a sufficiently small radius. Choose $b_j$ to cancel
the current $j$th normal derivative of the load at the boundary.
This is possible since the coefficient of $\partial_r^4$ is one
and all lower load jets are unchanged. Each term can have
$C^{j+3}$ norm as small as desired by shrinking its support.
Require this norm to be less than $2^{-j}$ times a sufficiently
small fixed constant. Then the sum converges in every smooth norm,
and positivity is preserved by its small $C^4$ norm. All boundary
jets of the resulting load agree with those of the constant $A$,
as required.

Let $V$ be the function on the two sides obtained in this way,
and $f_\mathrm{vol}$ the resulting positive Schwartz load. The
two traces of the Hessian agree since all tangential and mixed
entries vanish by differentiating the clamped data and the two
normal entries are both $h$. In distributions,
\begin{equation}
 \Delta^2 V=f_\mathrm{vol}-s_\delta\,dS.
\end{equation}
Indeed, the clamped traces eliminate boundary terms in the first Laplacian. Writing $\Omega_\pm$ for the two sides and $\nu_\pm$ for their outward unit normals, for $\varphi\in C_c^\infty(\R^3)$ we obtain
\begin{align}
 \langle\Delta^2V,\varphi\rangle
 &=\sum_\pm\int_{\Omega_\pm}\Delta V\Delta\varphi\dd x\notag\\
 &=\int f_{\rm vol}\varphi\dd x+
 \sum_\pm\int_S\big(h\partial_{\nu_\pm}\varphi-\varphi\partial_{\nu_\pm}\Delta V\big)\dd S\notag\\
 &=\int f_{\rm vol}\varphi\dd x-\int_S\varphi s_\delta\dd S .
\end{align}
The two terms containing $\nabla\varphi$ cancel since $\nu_+=-\nu_-$. By \eqref{ch9-morrey} and compactness of the additions, $|V(x)|\le C(1+|x|^{1/2})$. Take a smooth cutoff $\varphi_R(x)=\varphi(x/R)$ equal to one on $B_R$ and supported in $B_{2R}$. For large $R$,
\begin{equation}
 \left|\int f_{\rm vol}\varphi_R\dd x-\int_S s_\delta\dd S\right|
 =\left|\int V\Delta^2\varphi_R\dd x\right|
 \le CR^{-4}R^3(1+R^{1/2})\longrightarrow0 .
\end{equation}
Consequently,
\begin{equation}
 M:=\int_S s_\delta\dd S=\int_{\R^3}f_\mathrm{vol}\dd x.
\end{equation}

Put $\sigma=M^{-1}s_\delta\,dS$, $\mu=M^{-1}f_\mathrm{vol}$.
Since $\Delta^2|x|=-8\pi\delta_0$, the difference
$U-(8\pi/M)V$ is biharmonic on all of $\R^3$ and sublinear.
Here $U$ is bounded by mass cancellation and finite first moments.
The Fourier transform of the difference is supported at zero, so
it is a polynomial, hence constant. Thus $U$ is constant and
$\nabla U=0$ on $S$, while
\begin{equation}
 \operatorname{div}v|_S=\frac{8\pi}{M} h,\qquad
 \int\operatorname{div}v\dd\sigma
    =\frac{8\pi}{M^2}\int_S hs_\delta\dd S<0.
\end{equation}
These identities give the theorem, including the specified mass
bound. The expanding part remains occupied. No assertion is made
that such a critical law can occur as the limit of a density
trajectory.

\section{Obstructions to the construction of counterexamples}
\subsection{Perturbed spheres and closed sets of radii}\label{part6}
\noindent For $4<d+q\le5$ a positive dual weight excludes attractive contact on any finite family of concentric spheres with arbitrary distinct positive radii. The conclusion persists for independent small smooth deformations. The logarithmic radius and two quadratic identities give strict positivity of every pressure coefficient. For round spheres a compactness argument treats arbitrary closed sets of positive radii, including accumulation at both ends.
\par\medskip
\subsubsection{Expansion on hypersurfaces close to a round sphere}
\label{ch11-near:section}

The following obstruction is stable under arbitrary small smooth changes
of the hypersurface. The proof uses a dual potential which vanishes to
first order on the hypersurface and is strictly positive everywhere else.

Let $0<q<2$, $4<d+q\le5$, $m=d-1$ and $s=2-q$. Thus
\begin{equation}
 m\in\{2,3\},\qquad 1<m-s\le2.
\end{equation}
Write $\tau$ for uniform probability on $\mathbb S^m$, and
$L(x,y)=-|x-y|^q$. For a smooth embedding $F$ of the unit sphere in
$\mathbb R^d$, let $S=F(\mathbb S^m)$, and denote its outward normal at
$F(\omega)$ by $n(\omega)$. Write $\iota(\omega)=\omega$.

\begin{proposition}\label[proposition]{ch11-near:main}
For every such $d,q$ there is a neighborhood of $\iota$ in the
$C^\infty$ topology with the following property. For $F$ in this
neighborhood let
\begin{equation}
 Df=\int_{\mathbb S^m}\big(
 a(\omega) f(F(\omega))
 + b(\omega)n(\omega)\cdot\nabla f(F(\omega))\big)\,d\tau(\omega)
 -\int f\,d\mu,
 \qquad D1=0,
\end{equation}
where $a,b$ are bounded real functions and $\mu$ is a finite positive
measure of finite $q$th moment with $\mu(\mathbb R^d\setminus S)>0$.
Let $\Phi(x)=D^y L(x,y)$. Suppose its trace is constant and its normal
derivative vanishes on $S$, both almost everywhere with respect to
surface measure. The traces here and below are obtained by applying the
indicated observation derivatives to the kernel. Then
\begin{equation}
 \Delta\Phi<0\quad\text{on a set of positive surface measure in }S .
\end{equation}
\end{proposition}

For instance, suppose the critical law has a bounded density on $S$
with full support there and the target is a bounded probability density
of finite $q$th moment in the ambient space. The potential is $C^2$
near $S$ by local integrability of the second derivatives, uniformly
after removing a small ball about each observation point.
Stationarity then gives the trace hypotheses, by continuity and
connectedness. The open subset with negative Laplacian has positive
critical mass. Since the tangential second derivatives vanish there,
the limiting velocity $-\nabla\Phi$ expands in the normal direction.
The proposition also applies to translated and dilated copies of
the indicated surfaces, by homogeneity.

\paragraph{The dual equations}
For real densities $A,B$ on the parameter sphere and $v\in\mathbb R^d$
put
\begin{align}
 Qf={}&\int_{\mathbb S^m}
 \big((1+v\cdot\omega)\Delta f(F(\omega))
      +A(\omega) f(F(\omega))
      +B(\omega)n(\omega)\cdot\nabla f(F(\omega))\big)\,d\tau(\omega),\\
 G(y)={}&Q^x L(x,y)-C .
\end{align}
The scalar $C$ is unknown. We impose
\begin{equation}\label{ch11-near:conditions}
 G|_S=0,\qquad \partial_n G|_S=0,\qquad
 Q1=0,\qquad Qx=0 .
\end{equation}
The last vector equation means that $Q$ annihilates the coordinate
functions. It prevents a term of order $|y|^{q-1}$ at infinity, which
would be particularly problematic when $q>1$.

We will show solvability with $A,B$ uniformly bounded,
$|v|<1/2$, and
\begin{equation}\label{ch11-near:gap}
 G(y)>0\qquad (y\notin S).
\end{equation}
These facts imply Proposition~\ref{ch11-near:main}. Indeed,
\begin{align}
 -\int G\,d\mu
 &=D G=Q\Phi\notag\\
 &=\int_{\mathbb S^m}(1+v\cdot\omega)\Delta\Phi(F(\omega))\,d\tau(\omega).
\end{align}
The first expression is strictly negative. For the last equality use
$\int A\,d\tau=0$ and the trace hypotheses. For the exchange of the
functionals the worst singularity is bounded by a multiple of
$|x-y|^{q-3}$, locally integrable over $S$ uniformly in the other
variable because $m+q>3$. Integration over a ball of radius $r\le1$
costs at most $Cr^{m+q-3}$ by local graphs and dyadic summation.
At infinity the $q$th moment suffices. These estimates also justify
the trace integrals almost everywhere, and show that $G$ is $C^1$
by cutting out small balls and differentiating the regularized kernel.
For example one can replace $|z|^q$ inside $|z|<r$ by $r^q$
times a fixed smooth extension from the unit sphere agreeing with the
power near the boundary of the unit ball.

\paragraph{Solving the equations at a sphere}
Here we give the details of the spherical harmonic computation.
Let $Z=\int |\omega-e|^{-s}\,d\tau(\omega)$ and
$D_q=\int |\omega-e|^q\,d\tau(\omega)$ for a unit vector $e$.
For $\alpha=q,-s$ the operator of kernel
$|\omega-\eta|^\alpha$ relative to $d\tau$ has eigenvalue in degree $j$
\begin{equation}\label{ch11-near:eig}
 M_j(\alpha)=M_0(\alpha)
       \frac{(-\alpha/2)_j}{(m+\alpha/2)_j},
 \qquad (z)_j=\prod_{i=0}^{j-1}(z+i).
\end{equation}
For clarity, the average of a degree $j$ spherical harmonic over
$\omega\cdot\eta=t$ is its value at $\eta$ times
\begin{equation}
 P_j(t)=
 \frac{(-1)^j(1-t^2)^{-a}}{2^j(a+1)_j}
 \frac{d^j}{dt^j}(1-t^2)^{j+a},\qquad a=(m-2)/2.
\end{equation}
Indeed the average is a polynomial of degree at most $j$, by expanding
at $t\eta+\sqrt{1-t^2}\,\zeta$ and averaging the orthogonal unit vector
$\zeta$. It is orthogonal to all lower degrees for the weight
$(1-t^2)^a$, by orthogonality of the spherical harmonics. The displayed
polynomial has the same orthogonality by integration by parts and
has value one at $t=1$ by the product rule. The requisite elementary
harmonic decomposition follows by successively subtracting multiples
of $|x|^{2k}$ times homogeneous harmonic polynomials, using
$\Delta(|x|^{2k}H_j)=2k(2j+d+2k-2)|x|^{2k-2}H_j$ for harmonic
homogeneous $H_j$. Orthogonality follows from the spherical
Laplacian eigenvalues $-j(j+m-1)$ and completeness from density
of polynomial restrictions. Inserting $P_j$ and integrating by
parts $j$ times against $(2-2t)^{\alpha/2}$ gives
\eqref{ch11-near:eig} by the beta integral. Boundary terms vanish since
$a+1+\alpha/2>0$. More explicitly, the remaining integral divided
by that for degree zero is
\begin{equation}
 \frac{(-\alpha/2)_j}{2^j(a+1)_j}
 \frac{\int_{-1}^1 (1-t)^{a+\alpha/2}(1+t)^{a+j}\,dt}
      {\int_{-1}^1(1-t)^{a+\alpha/2}(1+t)^a\,dt}.
\end{equation}
The same beta integral gives $D_q=4(m-s)Z/(2m-s)$.

Take $F=\iota$. Put $L_j=-M_j(q)$, $Z_j=M_j(-s)$, and let
$\rho=1+v\cdot\omega$. On the coefficients of each degree $j$
the contributions of $A,B$ to the trace and normal derivative are
given by the matrix
\begin{equation}\label{ch11-near:block}
 \begin{pmatrix}
 L_j & q L_j/2\\
 q L_j/2 & q^2 L_j/4+q Z_j
 \end{pmatrix}.
\end{equation}
To compute the mixed entry, set $D=|\omega-\eta|^2$ and $P(R,T)=(R-T)^2+RTD$. At $R=T=1$ we have $P=P_R=P_T=D$ and $P_{RT}=D-2$. Hence, off the diagonal,
\begin{align}
 \partial_R(-P^{q/2})&=-\tfrac q2D^{q/2},\\
 \partial_R\partial_T(-P^{q/2})
 &=-\tfrac q2\left((\tfrac q2-1)D^{q/2-2}D^2+D^{q/2-1}(D-2)\right)\notag\\
 &=-\tfrac{q^2}4D^{q/2}+qD^{-s/2}.
\end{align}
These are precisely the kernels in the first derivative and mixed derivative entries of \eqref{ch11-near:block}.
The Laplacian term of $Q$ adds the column
\begin{equation}
 -q(m+1-s) Z_j\binom{1}{-s/2}\rho_j.
\end{equation}
All these calculations are justified by the preceding integrability
estimates. In particular the column for the Laplacian uses
$\Delta_x L=-q(m+1-s)|x-y|^{-s}$.

The zeroth degree of $A$ is prescribed by $Q1$. The remaining
two scalar unknowns of degree zero are $C$ and the constant part
of $B$. The lower right entry of \eqref{ch11-near:block} at $j=0$ is
\begin{equation}
 q Z-\tfrac{q^2}4 D_q=\frac{q s (m+1-s)}{2m-s} Z>0.
\end{equation}
Thus this system is invertible. In degree one $Qx$ prescribes the
degree-one part of $A+B$, because
$\int\omega_i\omega_j\,d\tau=\delta_{ij}/d$.
For zero data, $B_1=-A_1$, and subtracting $q/2$ times the first
trace row from the second gives
$B_1=-(m+1-s)\rho_1$. The first row then implies
\begin{equation}
 (m+1-s)(sL_1/2-qZ_1)\rho_1=0 .
\end{equation}
Here
$L_1=q D_q/(2m+q)$ and $Z_1=sZ/(2m-s)$, whence
\begin{equation}
 \frac{s L_1}{2q Z_1}=\frac{2(m-s)}{2m+q}<1.
\end{equation}
This proves invertibility in degree one, including the variable $v$.
For all $j\ge2$ the matrix is invertible by \eqref{ch11-near:eig},
with $|L_j|\asymp (1+j)^{-m-q}$ and
$Z_j\asymp(1+j)^{-m+s}$, by taking logarithms of the products.
Consequently, writing $H^a$ for the space defined by the $L^2$
norm of the harmonic blocks weighted by $(1+j)^a$, the linear part
of \eqref{ch11-near:conditions} is an isomorphism on
\begin{equation}\label{ch11-near:space}
 H^5\times H^6\times\mathbb R\times\mathbb R^d
 \longrightarrow H^{5+m+q}\times H^{4+m+q}\times
 \mathbb R\times\mathbb R^d ,
\end{equation}
with inputs $A,B,C,v$. Indeed, if $f_j,g_j$ denote the two outputs in degree $j\ge2$, the inverse is
\begin{equation}
 B_j=\frac{g_j-q f_j/2}{q Z_j},\qquad A_j=\frac{f_j}{L_j}-\frac q2 B_j .
\end{equation}
Writing $w=1+j$ and using $m-s=m+q-2$, we obtain on each such block
\begin{align}
 w^6\|B_j\|_2&\le C w^{4+m+q}(\|g_j\|_2+\|f_j\|_2),\\
 w^5\|A_j\|_2&\le C w^{5+m+q}\|f_j\|_2+C w^5\|B_j\|_2.
\end{align}
Squaring and summing gives the inverse bound. The forward bound follows from the same multiplier estimates applied to \eqref{ch11-near:block}.

For the particular system \eqref{ch11-near:conditions} the answer at
the identity embedding is
\begin{equation}\label{ch11-near:sol}
 v=0,\qquad A=0,\qquad B=-(2m-s)/2,\qquad C=-q Z.
\end{equation}
Indeed, at $v=0$ the only forcing is in degree zero. Since $A_0=0$, the normal equation reads
\begin{equation}
 \frac{qs(m+1-s)}{2m-s}Z B_0+\frac{qs(m+1-s)}2Z=0.
\end{equation}
Thus $B_0=-(2m-s)/2$. The value equation then gives
\begin{equation}
 C=-\tfrac q2D_q B_0-q(m+1-s)Z=q(m-s)Z-q(m+1-s)Z=-qZ.
\end{equation}

\paragraph{Strict positivity for the sphere}
For $t=|y|$ let
$U(R,t)=\int |R\omega-y|^q\,d\tau(\omega)$ and put
\begin{equation}
 H(t)=\left.(\partial_R^2+\tfrac s2\partial_R)U(R,t)\right|_{R=1}.
\end{equation}
The averaged Laplacian at $R=1$ is $\partial_R^2+m\partial_R$.
Thus \eqref{ch11-near:sol} gives $G(y)=qZ-H(t)$.
We have $H(1)=qZ$, $H'(1)=0$ by \eqref{ch11-near:conditions}.
For $t<1$ and $t>1$ respectively,
\begin{equation}
 U(1,t)=\sum_{j\ge0} c_j t^{2j},
 \qquad U(1,t)=\sum_{j\ge0}c_j t^{q-2j},
 \qquad
 c_j=\frac{(-q/2)_j((2-d-q)/2)_j}{j!(d/2)_j}.
\end{equation}
Indeed $(1-2t\omega\cdot e+t^2)^{q/2}$ is analytic for $|t|<1$
since the two roots have modulus one, using the branch equal to
one at zero. Its spherical average is even. Applying $\Delta_y^j$
at zero gives the displayed coefficients by
$\Delta |y|^a=a(a+d-2)|y|^{a-2}$ and translation.
The exterior series follows by homogeneity.
Since $-q/2\in(-1,0)$ and $(2-d-q)/2\in[-3/2,-1)$,
\begin{equation}
 c_0=1,\qquad c_1>0,\qquad c_j<0\quad(j\ge2).
\end{equation}
By homogeneity the coefficients of the interior series for $H$ are
$c_j(q-2j)(q-2j-1+s/2)$. For $j\ge1$ the extra factor is positive.
Hence $H'(t)/t$ is strictly decreasing on $(0,1)$, with limit zero
at one. The exterior series has coefficients
$c_j(2j)(2j-1+s/2)$, so the degree-zero term drops out and
$t^{3-q}H'(t)$ is strictly decreasing on $(1,\infty)$, with limit
zero at one. Here the limits use the $C^1$ property already proved,
and termwise derivatives are only taken off the sphere.
Thus $H$ has its strict maximum at one. This proves
\eqref{ch11-near:gap} for $F=\iota$.

\paragraph{Continuity of the equations under perturbation}
We provide the operator estimates, since pointwise perturbation of
the traces alone does not suffice for solving the equations.

First, the harmonic definition of $H^a$ for $a\ge0$ is equivalent
to the sum of the corresponding local Fourier norms after smooth
localization to finitely many coordinate cubes, each placed inside
a torus. For integer $k$ this follows using the rotation derivatives
$X_{ij}=x_i\partial_j-x_j\partial_i$.
Indeed $\sum_{i<j}X_{ij}^2=\Delta_{\mathbb S^m}$ by expanding the
squares, and the $X_{ij}$ are skew-adjoint and commute with the
Laplacian. Thus the sum of squared norms of all ordered products of
length $k$ on degree $j$ equals $[j(j+m-1)]^k$ times the squared
norm of that block. The rotation fields span the tangent spaces, so
local derivatives on compact coordinate patches are smooth linear
combinations of these fields and conversely. The product rule proves
boundedness of both localization and reconstruction with auxiliary
cutoffs equal to one on the localized supports. For $0<\theta<1$
the norms defined spectrally satisfy
\begin{equation}
 \|f\|_{H^{k+\theta}}^2\asymp
 \int_0^\infty t^{-2\theta}
 \inf_{f=f_0+f_1}\big(\|f_0\|_{H^k}^2+t^2\|f_1\|_{H^{k+1}}^2\big)
 \frac{dt}{t}.
\end{equation}
Indeed, on a block of weight $w=1+j$ or $1+|j|$ with coefficient $a$, completing the square gives
\begin{equation}
 |a-a_1|^2+t^2w^2|a_1|^2
 =(1+t^2w^2)\left|a_1-\frac a{1+t^2w^2}\right|^2
 +\frac{t^2w^2}{1+t^2w^2}|a|^2 .
\end{equation}
The minimizing decomposition belongs to the required spaces for fixed $t>0$. By Tonelli's theorem and $u=tw$, the contribution of the block to the integral of the infimum is
\begin{equation}
 w^{2k}|a|^2\int_0^\infty t^{-2\theta}\frac{t^2w^2}{1+t^2w^2}\frac{\dd t}t
 =w^{2(k+\theta)}|a|^2\int_0^\infty\frac{u^{1-2\theta}}{1+u^2}\dd u.
\end{equation}
The integral is finite and positive for $0<\theta<1$.
Every map bounded at both integer endpoints is therefore bounded
at the intermediate exponent. This proves the local norm equivalence.

In a coordinate patch set $h=t-u$, where $t,u$ are observation and
source coordinates. A localized kernel $K(t,h)$ satisfying
\begin{equation}
 |\partial_t^a\partial_h^b K(t,h)|\le C_{ab}|h|^{\gamma-|b|},
 \qquad \gamma>-m,
\end{equation}
and smooth off $h=0$ has Fourier matrix bounded by
\begin{equation}
 |K_{jr}|\le C_M(1+|j-r|)^{-M}(1+|r|)^{-m-\gamma}.
\end{equation}
Indeed, the phase in the matrix entry is $-(j-r)\cdot t-r\cdot h$. Integrating by parts in $t$ gives the first factor. For a smooth dyadic partition in $h$ we estimate the piece $|h|\sim l$ first directly and then by $N>m+\gamma$ integrations by parts in a direction of maximal frequency. With $R=1+|r|$, the sum over dyadic $l\le1$ is bounded, up to the first factor, by
\begin{align}
 C\sum_{l\le R^{-1}} l^{m+\gamma}
 +C R^{-N}\sum_{R^{-1}<l\le1}l^{m+\gamma-N}
 \le C R^{-m-\gamma}.
\end{align}
Both geometric series converge in the indicated directions since $0<m+\gamma<N$. For $a\ge0$ we now use $1+|j|\le(1+|r|)(1+|j-r|)$ to write
\begin{equation}
 (1+|j|)^{a+m+\gamma}|(Kf)_j|
 \le C_M\sum_r (1+|j-r|)^{-M+a+m+\gamma}(1+|r|)^a|f_r|.
\end{equation}
Taking $M>a+2m+\gamma$, the first weight on the right belongs to $\ell^1(\mathbb Z^m)$. Young's inequality gives the bound from $H^a$ to $H^{a+m+\gamma}$. Only finitely many kernel estimates are needed. Away from $h=0$ one integrates by parts in both variables.

For the value and normal derivative rows and the two density columns,
the powers $\gamma$ in this argument are respectively
\begin{equation}
 \begin{pmatrix}q&q\\ q&q-2\end{pmatrix}.
\end{equation}
To see the cancellations, put $Z=F(t)-F(t-h)$ and write $n_t,n_{t-h}$ for the corresponding normals. By Taylor's formula and orthogonality,
\begin{align}
 Z&=\int_0^1 DF(t-uh)h\,du,\\
 n_t\cdot Z&=-\int_0^1(1-u)n_t\cdot D^2F(t-uh)[h,h]\,du,\\
 n_{t-h}\cdot Z&=\int_0^1u\,n_{t-h}\cdot D^2F(t-uh)[h,h]\,du.
\end{align}
In particular $|Z|\asymp |h|$ and both scalar products vanish to second order in $h$. Thus a single normal derivative of $-|Z|^q$ has order $|h|^{q-2}|h|^2=|h|^q$. For the mixed derivative we have
\begin{align}
 \partial_{n_x}\partial_{n_y} L(x,y)
 &=q|Z|^{q-2}n_t\cdot n_{t-h}
 +q(q-2)|Z|^{q-4}(n_t\cdot Z)(n_{t-h}\cdot Z)
\end{align}
at $x=F(t)$, $y=F(t-h)$. The two orders are $q-2$ and $q$, respectively. Since $\Delta_y L=-q(d+q-2)|Z|^{q-2}$, the Laplacian column and its observation normal derivative both have order $q-2$.

More precisely, substituting $h=r\theta$ in the three Taylor formulas writes each kernel as $r^\gamma$ times a smooth function of $(t,r,\theta)$ up to $r=0$. Each $h$ derivative thus costs at most $r^{-1}$. Replace $F$ by $\iota+v(F-\iota)$ for $0\le v\le1$. The same formulas hold for every $v$, with $|Z|/r$ uniformly bounded away from zero. Differentiating the smooth factors once in $v$ bounds each of their fixed $C^j$ norms by $C_j\|F-\iota\|_{C^{j+2}}$. Integrating in $v$ proves that the constants in the kernel estimates for the difference tend to zero. Smooth cutoffs and the fixed coordinate density of $\tau$ preserve these estimates.

Thus the linear operators converge in norm in \eqref{ch11-near:space}.
For the Laplacian terms the inputs are smooth functions $1,\omega_i$,
so one uses the same bound with a larger input exponent. The
moment rows converge directly. By perturbing a bounded isomorphism
we obtain solutions of \eqref{ch11-near:conditions} converging in
\eqref{ch11-near:space} to \eqref{ch11-near:sol}. In particular the
coefficients converge uniformly, since on the coordinate tori
$H^5$ controls the sum of the absolute Fourier coefficients by
Cauchy--Schwarz. Hence $1+v\cdot\omega\ge1/2$.

\paragraph{The sign near the hypersurface}
On bounded sets separated from the unit sphere the dual potentials
converge uniformly to their value for the identity embedding.
At infinity the moment equations give
\begin{equation}
 G(y)=-C+O(|y|^{q-2})
\end{equation}
uniformly, by Taylor's formula in $x$ through degree one and the
bounds on the first two derivatives of the remainder on the fixed
compact set containing all the surfaces. In view of $C\to-qZ<0$,
only a uniform neighborhood of the hypersurface remains to be treated.

Write $y_0=F(\eta)$, $n_0=n(\eta)$, $y=y_0+z n_0$,
$r=|y_0-F(\omega)|$, $b=n_0\cdot(y_0-F(\omega))$.
Uniformly in the indicated neighborhood of the identity,
$r\asymp|\eta-\omega|$ and $|b|\le C_0 r^2$.
For all sufficiently small $|z|$,
\begin{align}
 &(r^2+z^2+2zb)^{-s/2}-r^{-s}+sz b r^{-s-2}\notag\\
 &\hspace{10mm}=(r^2+z^2)^{-s/2}-r^{-s}+E,\notag\\
 &|E|\le C_1\big(z^2r^{-s}
       +|z|r^{-s}\min(1,z^2/r^2)\big).
\end{align}
Indeed expand in $2zb$ about $r^2+z^2$ to first order, using
$|2zb|\le(r^2+z^2)/2$, and compare the first derivative there
to the one at $r^2$. Since $\min(1,z^2/r^2)\le |z|/r$ and
$m>s+1$, the error integrates to $O(z^2)$.
On $r\ge |z|$,
\begin{equation}
 r^{-s}-(r^2+z^2)^{-s/2}\ge c z^2 r^{-s-2}.
\end{equation}
This difference is nonnegative also for $r<|z|$. The contribution
of the Laplacian column to
$G(y)-G(y_0)-z\partial_n G(y_0)$ is therefore bounded below by
\begin{equation}
 c_1 z^2\int_{c_2 |z|}^{c_3} t^{m-s-3}\,dt-C_2 z^2 ,
\end{equation}
with positive constants independent of the embedding. Here we used
the negative coefficient $-q(m+1-s)$, the positive density
$1+v\cdot\omega$, and spherical shells about $\eta$.
The contributions of $A,B$ are $O(z^2)$ by the uniform bound on
their second observation derivatives after integration, since
$m+q>3$. As $m-s\le2$ the integral tends to infinity. The two
zero traces give $G(y)>0$ for all sufficiently small nonzero $z$,
uniformly. Every point sufficiently close to $S$ admits this normal
representation by taking a nearest point. Together with positivity
on the remaining compact region and at infinity, this proves
\eqref{ch11-near:gap} and completes the proof of
Proposition~\ref{ch11-near:main}.

\subsubsection{Adding small hypersurfaces away from the existing ones}
\label{ch11-near:multiple}

The obstruction of Proposition~\ref{ch11-near:main} persists for certain
disconnected supports. The potential may take a different constant on
each component. In particular there is no requirement that the
critical law give comparable masses to different components.

\begin{proposition}\label[proposition]{ch11-near:insert}
Start with a round sphere in the range $4<d+q\le5$, $0<q<2$.
At any point outside the current union of surfaces one may add a
round sphere of sufficiently small positive radius centered at that
point. The permissible radius may depend on the existing surfaces
and the point. After any finite number of such steps the following
statement holds for the resulting surfaces and for all sufficiently
small smooth perturbations of them, independently on each component.

Replace the single surface term of $D$ in
Proposition~\ref{ch11-near:main} by a sum of such terms. Require $D1=0$
only for the complete functional, require positive target mass off
the union, and impose the trace assumptions separately on each
component. Then $\Delta\Phi<0$ on a set of positive surface measure
on at least one component.
\end{proposition}

Thus the centers need not coincide, and a new sphere may lie in any
connected component of the complement.

\begin{proof}
Represent the components by $c_i+r_i F_i(\omega)$, with $r_i>0$
and each $F_i$ near $\iota$. Use local functionals
\begin{equation}
 Q_i f=\int_{\mathbb S^m}\big(
 (h_i+v_i\cdot\omega)\Delta f(F_i)
    + A_i f(F_i)+ B_i n_i\cdot\nabla f(F_i)
 \big)\,d\tau ,
 \quad Q_i1=0,\quad Q_i x=0.
\end{equation}
Here $h_i$ are also unknown and the argument $\omega$ has been
suppressed. Set
\begin{equation}
 P_i(z)=Q_i^x L(x,z),\qquad
 G(y)=1+\sum_i P_i\big((y-c_i)/r_i\big).
\end{equation}
Each summand equals the potential of
$f\mapsto r_i^{-q} Q_i[f(c_i+r_i\,\cdot)]$ by homogeneity.

The unknowns in the trace system are the tuples
$(A_i,B_i,h_i,v_i)$ in the input spaces of \eqref{ch11-near:space}.
Impose the two local moment conditions for each $i$. On each
component impose zero value and zero normal derivative of $G$,
using the scaled local coordinates for the derivative.
The output spaces are the corresponding products in
\eqref{ch11-near:space}. We claim the linear part is invertible, the
solutions have $h_i>|v_i|$ for every $i$, and $G>0$ off the union.

For one round sphere the trace problem has exactly this property.
To check invertibility with the changed scalar unknown, first let
$h$ be fixed and introduce the unknown additive constant of
\eqref{ch11-near:conditions}. The system for all prescribed trace and
moment data then has the invertible linear part already proved.
The dependence of $C$ on $h$ has derivative $-qZ\ne0$ by
\eqref{ch11-near:sol}. Thus one may prescribe $C$ and solve for $h$.
For $C=-1$ and zero trace and moment data one gets
$h=1/(qZ)>0$ with $v=0$, and the previous positive potential
divided by $qZ$.

For fixed surfaces one may equivalently study the linear map from
the subspace with all moments zero onto the trace spaces. Indeed
the moment maps admit bounded right inverses on each component.
Use only the $A_i$ terms and invert the Gram matrix of
$1,F_i^1,\ldots,F_i^d$ in $L^2(d\tau)$, nonsingular near $\iota$.
Subtracting the resulting particular solution reduces general
moment data to the zero moment case.

Suppose the claim has been proved on the existing union and denote
the corresponding potential by $G_0$. Let $p$ be off that union.
Add a round sphere centered at $p$ of radius $\epsilon$. On the
subspaces of zero moments the linear maps converge in operator norm
to a block lower triangular map as $\epsilon\downarrow0$.
The two diagonal blocks are the existing map and the one-sphere map.
Here are the cross terms. For $|z|$ sufficiently large, any fixed
order of derivatives satisfies
\begin{equation}
 |\partial_z^a P_i(z)|\le C_a |z|^{q-2-|a|}
 \|(A_i,B_i,h_i,v_i)\|
\end{equation}
by the two moment conditions. Indeed, $Q_i$ annihilates the first two terms in
\begin{align}
 L(x,z)&=L(0,z)+x\cdot\nabla_x L(0,z)\notag\\
 &\quad+\int_0^1(1-t)x^{\mathsf T}\nabla_x^2 L(tx,z)x\,dt .
\end{align}
On a fixed ball containing the image of $F_i$, the $C_x^2$ norm of $\partial_z^a$ of the last term is $O(|z|^{q-2-|a|})$, by homogeneity and $|tx-z|\ge |z|/2$ for large $|z|$. Thus if $P$ is the new summand in its own coordinates and the input has norm at most one, then on a fixed neighborhood of the old surfaces
\begin{equation}
 \left|\partial_y^a\left[P\left(\frac{y-p}{\epsilon}\right)\right]\right|
 \le C_a\epsilon^{-|a|}
 \left|\frac{y-p}{\epsilon}\right|^{q-2-|a|}
 \le C_{a,p}\epsilon^{2-q}.
\end{equation}
Conversely, write $H$ for the sum of the old potentials for an input in the unit ball. The positive separation gives uniform bounds for all derivatives of $H$ near $p$. In the new coordinates,
\begin{equation}
 H(p+\epsilon\omega)-H(p)
  =\epsilon\int_0^1\omega\cdot\nabla H(p+t\epsilon\omega)\,dt,\qquad
 \partial_r H(p+\epsilon r\omega)|_{r=1}
  =\epsilon\omega\cdot\nabla H(p+\epsilon\omega).
\end{equation}
Both terms are $O(\epsilon)$ in every fixed $C^k(\mathbb S^m)$ norm. Choosing $k$ larger than the two trace orders in \eqref{ch11-near:space}, we conclude that the trace map converges in operator norm to
\begin{equation}
 \begin{pmatrix}
  \mathcal A_{\rm old}&0\\
  \mathcal E_p&\mathcal A_{\rm sph}
 \end{pmatrix},
 \qquad \mathcal E_p\colon (A_i,B_i,h_i,v_i)_i\longmapsto (H(p),0),
\end{equation}
where the diagonal entries denote the old and unit sphere maps. Both are invertible. For zero traces of $G$, the first row gives the old solution and the second row gives the datum $(-G_0(p),0)$ on the unit sphere. In particular the new limiting pressure is $G_0(p)/(qZ)>0$. By continuity of inversion, the solutions converge in the input spaces. Hence $h_i>|v_i|$ on every component for $\epsilon$ sufficiently small.

We check the global sign. Near the old surfaces use the normal
estimate proving \eqref{ch11-near:gap}. All contributions from the
other components have uniformly bounded derivatives through order
two there, and the two zero traces hold exactly. The same argument
applies near the new sphere in its own coordinates. On compact
sets of those coordinates the full potential
$G(p+\epsilon z)$ converges uniformly to $G_0(p)$ times the
one-sphere potential. Indeed the coefficients converge uniformly
and the singular kernels are uniformly integrable over the parameter
sphere as in the proof of Proposition~\ref{ch11-near:main}. Thus for any
fixed $R>2$ there is strict positivity throughout
$|y-p|\le R\epsilon$ off the sphere for small $\epsilon$.
Choose a fixed closed ball about $p$ disjoint from the old surfaces
on which $G_0\ge G_0(p)/2$. In that ball but outside
$|y-p|\le R\epsilon$, the old terms together with the constant
converge uniformly to $G_0$, and the new term is bounded by
$C R^{q-2}$. Choosing $R$ large first proves positivity there.
On the remaining compact regions separated from the old surfaces
there is uniform convergence to $G_0$. At infinity the potentials
tend uniformly to one by the same moment estimate. This establishes
the induction step.

For any fixed resulting configuration the augmented operator with
all the moment rows is continuous under small smooth perturbations
of each $F_i$ by the estimates of Section~\ref{ch11-near:section},
the cross terms being smooth. Invertibility and strict positivity
of the pressure densities persist. The proof of the uniform gap
near each component and the bounds away from the components apply
again. This proves all parts of the claim.

Finally $D G=-\int G\,d\mu<0$. Exchanging the order of the two
functionals as before, the constant traces of $\Phi$ contribute
nothing since $Q_i1=0$ individually, and the normal terms vanish.
Thus
\begin{equation}
 0>\sum_i r_i^{2-q}
 \int_{\mathbb S^m}(h_i+v_i\cdot\omega)
 \Delta\Phi(c_i+r_iF_i(\omega))\,d\tau(\omega),
\end{equation}
which proves the assertion.
\end{proof}

\subsubsection{Arbitrary finite families of concentric spheres}
\label{ch11-pair:sec}\label{ch11-finite:sec}
In this section let $0<q<2$ and $d+q>4$. There is no upper
restriction on $d+q$ in the radial interpolation argument.
Let $K(r,R)$ be the average of $|r\omega-Re|^q$ over uniform
probability on the unit sphere in $\mathbb R^d$, with any unit
vector $e$.

\begin{proposition}\label[proposition]{ch11-finite:main}
Let $0<r_1<\cdots<r_n$ be any finite list, $n\ge1$. Suppose
$D$ acts on radial tests by
\begin{equation}
 Df=\sum_{i=1}^n(a_i f(r_i)+b_i f'(r_i))-\int_{[0,\infty)} f\,d\nu,
 \qquad D1=0 ,
\end{equation}
where $a_i,b_i$ are real and $\nu$ is a positive finite measure of
finite $q$th moment giving positive mass to the complement of
$\{r_1,\ldots,r_n\}$. If $\Phi(r)=-D^R K(r,R)$ satisfies
$\Phi'(r_i)=0$ for all $i$, then $\Phi''(r_i)<0$ for at least one $i$.
\end{proposition}

In particular the critical law and target need not be radial.
If the law is supported on the concentric spheres, take its masses
as $a_i$, put $b_i=0$ and let $\nu$ be the radial image of the target.
Then $\Phi$ is the spherical average of the physical potential.
When that potential is $C^2$ near the spheres and its gradient
vanishes there, the conclusion gives expansion on a nonempty
relatively open piece of one of them. This gives positive critical
mass if the support is their full union.

\paragraph{The kernel in logarithmic radius}
Write
\begin{equation}
 h=q/2,\qquad A=2-h,\qquad
 N=d+2,\qquad \lambda=(d+q-2)/2>1,
\end{equation}
\begin{equation}
 J(r,R)=\int_{\mathbb S^{N-1}}|r\omega-Re|^{2\lambda-N}\,d\tau_N(\omega),
\end{equation}
where $\tau_N$ is uniform probability. Thus $2\lambda-N=q-4$.
We have
\begin{equation}\label{ch11-pair:mixed}
 -\partial_r\partial_R K(r,R)=
 \frac{q(2-q)(d+q-2)}{d}\, r R J(r,R).
\end{equation}
For $r<R$ this follows by termwise differentiation of the series
for $K$ derived in Section~\ref{ch11-near:section}, by the same Laplacian calculation in these dimensions. Explicitly the
coefficient of $r^{2j-1} R^{q-2j-1}$ is
\begin{equation}
 2j(2j-q)\frac{(-q/2)_j((2-d-q)/2)_j}{j!(d/2)_j}.
\end{equation}
The first coefficient is the prefactor in \eqref{ch11-pair:mixed}
and the ratio of the coefficient for $j=\ell+1$ to the first
is
\begin{equation}
 \frac{(A)_\ell((4-d-q)/2)_\ell}{\ell!((d+2)/2)_\ell}.
\end{equation}
These are the coefficients of the power average in dimension $N$
with exponent $q-4$, by the same computation using the Laplacian
at zero. Use symmetry for $r>R$ and continuity on the diagonal.
In fact $K$ is $C^3$ for positive radii by angular integrability
of third derivatives since $d+q>4$.

Let
\begin{equation}
 B(t)=\frac{e^{At}J(e^t,1)}{J(1,1)}.
\end{equation}
This is an even $C^1$ function with $B(0)=1$, strictly positive.
For $t\ne0$ the same expansion gives
\begin{equation}\label{ch11-all:series}
 B(t)=\sum_{j\ge0} c_j e^{-(A+2j)|t|},\qquad
 c_j=\frac{(A)_j(1-\lambda)_j}{J(1,1)j!((d+2)/2)_j}.
\end{equation}
For noninteger $\lambda$ all coefficients are nonzero and
$|c_j|\asymp (1+j)^{-2\lambda}$ by the product ratios.
For integer $\lambda$ the sum stops at $j=\lambda-1$.
For a smooth radial function $\psi$ let
$g_\psi(t)=e^{-ht}\frac{d}{dt}\psi(e^t)$.
By \eqref{ch11-pair:mixed},
\begin{equation}\label{ch11-pair:g}
 g_{K(\cdot,R)}(t)
 =c_*\int_{\log R}^{\infty}e^{hz}B(t-z)\,dz ,
 \qquad c_*=\frac{q(2-q)(d+q-2)}d J(1,1)>0.
\end{equation}
Indeed integrate the mixed derivative in $R$ to infinity,
using $\partial_r K(r,R)=O(R^{q-2})$ for fixed $r$ there,
then use $J(e^t,e^z)=J(1,1)e^{-A(t+z)}B(t-z)$.
\paragraph{A sign for the Fourier transform on a horizontal line}
We use the Fourier transform with phase $e^{-it\xi}$ and the
even kernel $B$ from Section~\ref{ch11-pair:sec}. We claim
\begin{equation}\label{ch11-finite:phase}
 \widehat B(\xi)>0\quad(\xi\in\mathbb R),\qquad
 \xi\operatorname{Im}\widehat B(\xi-ih)>0\quad(\xi\ne0).
\end{equation}
The transform is defined on the strip $|\operatorname{Im}\zeta|<A$
by exponential decay. In that strip
\begin{equation}\label{ch11-finite:symbol}
 \widehat B(\zeta)
 =c\frac{\Gamma((A-i\zeta)/2)\Gamma((A+i\zeta)/2)}
 {\Gamma((A+2\lambda-i\zeta)/2)\Gamma((A+2\lambda+i\zeta)/2)}
 \qquad (c>0).
\end{equation}
Here is a direct verification. The change of variables $r=e^t$
and polar coordinates in $\mathbb R^N$ identify the transform,
up to a positive fixed constant, with
\begin{equation}
 \int_{\mathbb R^N}
  |x|^{-(N-A+i\zeta)} |x-e|^{-2A}\,dx ,
\end{equation}
where $N-2A=2\lambda$. Both singular exponents have real parts
strictly between zero and $N$ and their sum has real part larger
than $N$. For such exponents $a,b$ the integral equals
\begin{equation}
 \frac{\pi^{N/2}\Gamma((N-a)/2)\Gamma((N-b)/2)
       \Gamma((a+b-N)/2)}
      {\Gamma(a/2)\Gamma(b/2)\Gamma((2N-a-b)/2)} .
\end{equation}
Indeed, represent the powers by Gaussian integrals with parameters $u,v>0$. We may use Fubini's theorem by the same integrability conditions with the real parts of $a,b$. Completing the square gives
\begin{equation}
 u|x|^2+v|x-e|^2=(u+v)\left|x-\frac{v}{u+v}e\right|^2+\frac{uv}{u+v}.
\end{equation}
Put $w=u+v$, $t=u/(u+v)$ and $\gamma=(a+b-N)/2$. The Jacobian is $w$. After integration in $x$, multiplying the desired integral by $\Gamma(a/2)\Gamma(b/2)/\pi^{N/2}$ leaves
\begin{align}
 &\int_0^1t^{a/2-1}(1-t)^{b/2-1}
 \int_0^\infty w^{\gamma-1}e^{-wt(1-t)}\dd w\dd t\notag\\
 &\qquad=\Gamma(\gamma)\int_0^1t^{(N-b)/2-1}(1-t)^{(N-a)/2-1}\dd t
 =\Gamma(\gamma)\mathrm B((N-b)/2,(N-a)/2).
\end{align}
This proves the formula. Substituting $a=N-A+i\zeta$ and $b=2A$ and using $N=2A+2\lambda$ gives \eqref{ch11-finite:symbol}.

For real frequencies the factors are paired by conjugation.
For $\xi>0$ a phase of $\widehat B(\xi-ih)$ is
\begin{equation}\label{ch11-finite:angles}
 \sum_{k\ge0}\int_{A+2k}^{A+2k+2\lambda}
 \left(\frac{\xi}{(u-h)^2+\xi^2}
       -\frac{\xi}{(u+h)^2+\xi^2}\right)\,du.
\end{equation}
Indeed Euler's limit formula for each gamma ratio gives the
factors $(z+\lambda+k)/(z+k)$ up to positive real normalizations,
for $z=(A-h-i\xi)/2$ and $(A+h+i\xi)/2$.
Integrating the derivative of the argument of each factor's
linear terms gives \eqref{ch11-finite:angles}. The limit formula
itself follows by multiplying
$\int_0^1 t^{z-1}(1-t)^k\,dt$ by $k^z$, substituting $kt=v$,
and applying dominated convergence and the beta identity.
For the phase and two further estimates put
\begin{equation}
 B_x(t)=e^{xt} B(t),\qquad m_x(\xi)=
 \frac{\widehat B(\xi+ix)}{h-x+i\xi}\quad(x\ne h),
 \qquad \langle\xi\rangle=(1+\xi^2)^{1/2}.
\end{equation}
For any $0<x<1$ the same sum with $h$ replaced by $x$ in the
integrands gives the phase $\theta_x(\xi)$ of
$\widehat B(\xi-ix)$ at $\xi>0$. Writing
$f(u)=\xi/(u^2+\xi^2)$ and $a_j=A+2j$,
\begin{equation}
 \theta_x=\sum_{j\ge0}\left(
  \int_{a_j-x}^{a_j+x} f(u)\,du
  -\int_{a_j+2\lambda-x}^{a_j+2\lambda+x} f(u)\,du\right).
\end{equation}
Each summand is strictly positive. If $x<1$ the first intervals
are disjoint, whence
$0<\theta_x<\int_{A-x}^\infty f(u)\,du<\pi/2$.
Since $h<1$, this proves \eqref{ch11-finite:phase} by conjugation.
For the quantitative bound, write
\begin{align}
 \theta_x(\xi)
 &=\int_{-x}^x\sum_{j\ge0}\int_{a_j}^{a_j+2\lambda}(-f'(u+t))\dd u\dd t\notag\\
 &\le M\int_{-x}^x\int_A^\infty(-f'(u+t))\dd u\dd t
 = M\int_{A-x}^{A+x} f(u)\dd u.
\end{align}
Here $-f'\ge0$ on the range of integration and the intervals have multiplicity at most $M=\lceil\lambda\rceil$ almost everywhere. It follows that
\begin{equation}\label{ch11-weighted:smallangle}
 \theta_x(\xi)\le M\int_{A-x}^{A+x}f(u)\,du
 \le M\min\left(\frac{2x\xi}{(A-x)^2},\frac{2x}{\xi},\frac{x}{A-x}\right).
\end{equation}
For the last estimate use $f(u)\le 1/(2u)$.

\paragraph{Two exponentially weighted estimates}
\label{ch11-weighted:phase}
For all sufficiently small $\alpha,\kappa>0$ we have
$0<\kappa<h<h+\alpha<1<A$, and for some $c,C>0$,
\begin{equation}\label{ch11-weighted:bounds}
 \begin{aligned}
 -\operatorname{Re} m_{h+\alpha}(\xi)&\ge
 c\langle\xi\rangle^{-2-2\lambda},\qquad
 \operatorname{Re}m_\kappa(\xi)\ge
 c\langle\xi\rangle^{-2-2\lambda},\\
 |m_{h+\alpha}(\xi)|+|m_\kappa(\xi)|&\le
 C\langle\xi\rangle^{-1-2\lambda}.
 \end{aligned}
\end{equation}
The constants are allowed to depend on the fixed choices of the two
weights.

For the modulus, formula~\eqref{ch11-finite:symbol} gives
\begin{equation}
 |\widehat B(\xi+ix)|\asymp\langle\xi\rangle^{-2\lambda}
\end{equation}
uniformly on compact subintervals of $0\le x<A$. Indeed for each
gamma ratio use $w=(A\pm x)/2$. Relative to frequency zero the
logarithm of its squared modulus, by Euler's product, equals
\begin{equation}
 -\int_0^\lambda \sum_{j\ge0} f(w+j+t)\,dt,
 \qquad f(u)=\frac{2(\xi/2)^2}{u(u^2+(\xi/2)^2)}.
\end{equation}
Since $f$ is decreasing the sum differs from
$\int_{w+t}^\infty f(u)\,du=\log(1+(\xi/2)^2/(w+t)^2)$
by at most $f(w+t)$. Thus the logarithm is
$-\lambda\log(1+\xi^2)+O(1)$, proving the assertion and the
upper bound in \eqref{ch11-weighted:bounds}.

The phase of $\widehat B(\xi+ix)$ is $-\theta_x(\xi)$ for $\xi>0$.
The real part of the multiplier is
\begin{equation}
 \frac{|\widehat B(\xi+ix)|}{(h-x)^2+\xi^2}
 \big((h-x)\cos\theta_x(\xi)-\xi\sin\theta_x(\xi)\big).
\end{equation}
At $x=\kappa$ sufficiently small the expression in parentheses
is bounded below by $(h-\kappa)/2-2M\kappa>0$.
At $x=h+\alpha<1$, $\cos\theta_x(\xi)$ has a strictly
positive lower bound by continuity, the strict bound $\pi/2$
and the estimates at zero and infinity in \eqref{ch11-weighted:smallangle}.
Thus the expression in parentheses is bounded above by a strictly
negative constant. This proves \eqref{ch11-weighted:bounds}, including
the remaining frequencies by continuity and conjugation.

\paragraph{A nondegeneracy property of logarithmic derivatives}
Let $t_1<\cdots<t_n$, $r_i=e^{t_i}$ and consider an arbitrary
functional of the form
\begin{equation}
 Tf=\sum_{i=1}^n(a_i f(r_i)+b_i f'(r_i)),\qquad \sum_i a_i=0.
\end{equation}
Put $\psi(r)=T^R K(r,R)$, $g=g_\psi$ as in
Section~\ref{ch11-pair:sec}, and
\begin{equation}
 M(t)=\sum_{t_i\le t}a_i,\qquad
 \mathcal D=e^{ht}M(t)\,dt+\sum_i\beta_i\delta_{t_i},
 \qquad \beta_i=-e^{(h-1)t_i} b_i.
\end{equation}
This is a compactly supported real signed measure. By
\eqref{ch11-pair:g}, differentiating the lower endpoint for the
$b_i$ terms,
\begin{equation}\label{ch11-finite:conv}
 g=c_* B*\mathcal D .
\end{equation}
Suppose $T\ne0$ and $g(t_i)=0$ at all the nodes. Then
$\mathcal D\ne0$, since its atoms determine the $b_i$ and the jumps of $M$ determine the $a_i$. On the interval $(t_i,t_{i+1})$ let $M_i$ be the constant value of $M$. For each choice of sign,
\begin{align}
 \int_\R e^{\pm ht}M(t)(g'(t)\pm h g(t))\dd t
 &=\sum_{i=1}^{n-1} M_i[e^{\pm ht}g(t)]_{t_i}^{t_{i+1}}=0.
\end{align}
Thus the following two pairings only see the atoms of $\mathcal D$,
\begin{align}
 \sum_i\beta_i g'(t_i)
 &=\int(g'+h g)\,d\mathcal D
 =\frac{c_* h}{2\pi}\int_{\mathbb R}
      \widehat B(\xi)|\widehat{\mathcal D}(\xi)|^2\,d\xi>0,
 \label{ch11-finite:positive}\\
 \sum_i e^{-2ht_i}\beta_i g'(t_i)
 &=\int e^{-2ht}(g'-h g)\,d\mathcal D\notag\\
 &=-\frac{c_*}{2\pi}\int_{\mathbb R}
    \xi\operatorname{Im}\widehat B(\xi-ih)
    \big|\widehat{e^{-h\cdot}\mathcal D}(\xi)\big|^2\,d\xi<0 .
 \label{ch11-finite:negative}
\end{align}
For the first Fourier identity, the real part of $(i\xi+h)\widehat B(\xi)$ is $h\widehat B(\xi)$ since $B$ is real and even. For the second, put $\nu=e^{-h\cdot}\mathcal D$. By \eqref{ch11-finite:conv},
\begin{align}
 e^{-ht}g(t)&=c_*((e^{-h\cdot}B)*\nu)(t),\\
 \int e^{-2ht}(g'-hg)\dd\mathcal D
 &=\int(e^{-ht}g)'\dd\nu\notag\\
 &=\frac{c_*}{2\pi}\int_\R\operatorname{Re}\big(i\xi\widehat B(\xi-ih)\big)
 |\widehat\nu(\xi)|^2\dd\xi .
\end{align}
Here $\operatorname{Re}(i\xi z)=-\xi\operatorname{Im}z$. Fourier inversion for the kernels and their derivatives is
justified by the preceding integrability bounds, and the measure
transforms are bounded and continuous. Strictness follows from
\eqref{ch11-finite:phase} and uniqueness of Fourier transforms of
finite measures.

In particular if $g(t_i)=0$ at all nodes and $g'(t_i)=0$
at every node except possibly one, then $T=0$. Otherwise one
and the same product would have strictly opposite signs in
\eqref{ch11-finite:positive} and \eqref{ch11-finite:negative}.

\paragraph{The weights and the global sign}
The space of $T$ under consideration has dimension $2n-1$.
The preceding paragraph shows that the map
\begin{equation}
 T\longmapsto ((g(t_i))_i,(g'(t_i))_i)
\end{equation}
becomes an isomorphism upon deletion of any one derivative
coordinate. Hence the space of linear relations among its
$2n$ coordinates is one-dimensional. In any nonzero relation
\begin{equation}
 0=\sum_i (u_i g'(t_i)+v_i g(t_i))
\end{equation}
all the $u_i$ must be nonzero. Normalize $u_1=1$. The coefficients
are continuous functions of the ordered nodes by invertibility.
Define $Q$ by the same linear combination of the $g_\psi$ traces
for arbitrary radial tests $\psi$. Testing the relation with
$T$ equal to differences of point evaluations and then derivatives
of single evaluations shows that
\begin{equation}
 P(R)=Q^r K(r,r_1)-Q^r K(r,R)
 \quad\text{satisfies}\quad P(r_i)=P'(r_i)=0\quad(1\le i\le n).
\end{equation}

In terms of $p(t)=P(e^t)$ the formula \eqref{ch11-pair:g} gives
\begin{equation}\label{ch11-pair:P}
 p'(t)=c_*e^{ht}\sum_i\big(-u_iB'(t-t_i)+v_iB(t-t_i)\big).
\end{equation}
Both endpoint limits exist since $B,B'$ decay at least as fast as
$e^{-A|t|}$ and $A>h$.

\paragraph{A reference configuration}
We first check that $B$ is strictly decreasing on $(0,\infty)$.
At real frequencies Euler's product gives
\begin{equation}
 \frac{\widehat B(\xi)}{\widehat B(0)}
 =\frac{1}{1+\xi^2/A^2}
  \prod_{j\ge0}
  \frac{1+\xi^2/(A+2\lambda+2j)^2}
       {1+\xi^2/(A+2+2j)^2}.
\end{equation}
The first factor is the transform of $(A/2)e^{-A|t|}$.
Each succeeding factor is the transform of a convex combination
of a point mass at zero and a centered exponential density.
Indeed for $0<a<b$,
\begin{equation}
 \frac{1+\xi^2/b^2}{1+\xi^2/a^2}
 =\frac{a^2}{b^2}+\left(1-\frac{a^2}{b^2}\right)
                         \frac{1}{1+\xi^2/a^2}.
\end{equation}
To check that convolution preserves monotonicity in this setting, for $a,b>0$ and $x\ge0$ compute
\begin{equation}
 (\mathbf1_{[-a,a]}*\mathbf1_{[-b,b]})(x)
 =|[-a,a]\cap[x-b,x+b]|=\min\{2a,2b,(a+b-x)_+\}.
\end{equation}
This function is nonincreasing. Representing both nonnegative even decreasing densities by their superlevel intervals and using Tonelli's theorem proves the assertion for densities. A point mass at zero leaves the other factor unchanged.
The finite products therefore have even decreasing inverse
transforms. They converge uniformly after inversion, by domination
in frequency by the first factor. Since $B$ is analytic on
$(0,\infty)$, positive and tends to zero there, the decrease is
strict. For $\lambda>3/2$ we have
\begin{equation}
 B''(0)=-\frac{1}{2\pi}\int\xi^2\widehat B(\xi)\,d\xi<0.
\end{equation}
For $1<\lambda\le3/2$, $c_j<0$ for $j\ge1$ in
\eqref{ch11-all:series}, and $\sum j^2|c_j|=\infty$.
Hence $B''(t)\to-\infty$ as $t\to0$ off zero, by differentiating
the series on either half-line.
Define
\begin{equation}
 F(t)=\int_t^\infty e^{hz}(-B'(z))\,dz,\qquad
 H(t)=\int_t^\infty e^{hz}B(z)\,dz .
\end{equation}
The function $F$ has its unique strict maximum $F_0=F(0)$ at
zero, $F(+\infty)=0$, and $F''$ is bounded above by a
strictly negative constant on a punctured neighborhood of zero,
since $F'(z)=e^{hz} B'(z)$.
Also $F_-=F(-\infty)=h\int e^{hz}B(z)\,dz$ lies in $(0,F_0)$.
Take nodes $t_i=iL$ for $1\le i\le n$ and solve for
$\widetilde u_i,\widetilde v_i$ so that
\begin{equation}
 p(t)=1-\sum_i\big(\widetilde u_i F(t-t_i)
                  +\widetilde v_i H(t-t_i)\big)
 \quad\text{satisfies}\quad p(t_i)=p'(t_i)=0.
\end{equation}
By \eqref{ch11-pair:g} this is precisely $1-Q^r K(r,e^t)$ with
$\widetilde u_i=c_*e^{ht_i}u_i$ and
$\widetilde v_i=c_*e^{ht_i}v_i$. As $L\to\infty$ the derivative
rows give $\widetilde v_i=0$ since $H'(0)=-1$. The value rows
then reduce to
\begin{equation}
 F_0\widetilde u_i+F_-\sum_{j>i}\widetilde u_j=1.
\end{equation}
This is invertible with solution
$\widetilde u_i^*=(1-F_-/F_0)^{n-i}/F_0>0$.
Consequently the systems are invertible for large $L$ and
the solutions converge to these limiting values.
On fixed compact sets about each translated node, $p(t_i+z)$
tends uniformly to
$\widetilde u_i^* (F_0-F(z))$.
On a fixed small punctured neighborhood of each node, $p''$
is uniformly positive for large $L$. Indeed $H''$ is bounded there,
the other components have derivatives through order two tending
uniformly to zero, and $F''$ has the strict upper bound just proved.
The exact zero traces now give positivity off the node on
these compact sets. Outside
neighborhoods of a sufficiently large fixed radius the values
are uniformly close to
$1-F_-\sum_{j>i}\widetilde u_j^*$
on $t_i<t<t_{i+1}$, with the same convention on the two
exterior intervals. All these constants are positive, their
minimum being $(1-F_-/F_0)^n$. This proves the reference claim.

\paragraph{Preservation of the strict inequalities}
By connectedness and nonvanishing, with normalization $u_1=1$
all the $u_i$ are positive for all ordered tuples. The potential
$p$ cannot have a further double zero away from these nodes.
Otherwise the same $Q$ would give a nonzero relation for the
enlarged set of $n+1$ nodes since its potential has equal
values and zero derivatives there. Both new coefficients
would be zero, contradicting the nonvanishing of every derivative
coefficient just proved.

The values at $\pm\infty$ cannot vanish either. For $x=\kappa$
or $x=h+\alpha$ put $T=e^{x t}Q$, identifying the relation
with $Q=\sum_i(-u_i\delta'_{t_i}+v_i\delta_{t_i})$.
For the respective choices of $x$ let $p_*$ be $p(-\infty)$
or $p(+\infty)$. Then
\begin{equation}
 R(t)=e^{(x-h)t}(p(t)-p_*),\qquad
 \widehat R=c_*m_x\widehat T.
\end{equation}
Indeed the choice of the endpoint constant makes $R$ square
integrable by exponential decay of $B,B'$, and the identity
follows by differentiating. If $p_*=0$, the two zero traces
give $\langle T,R\rangle=0$, contradicting
\eqref{ch11-weighted:bounds}. Indeed the pairing equals
$c_*\int \operatorname{Re} m_x |\widehat T|^2\,d\xi/(2\pi)$
by Fourier inversion. The integral is absolutely convergent since
$\widehat T=O(1+|\xi|)$ and $1-2\lambda<-1$.

For $1<\lambda\le3/2$ the second derivative of $p$ tends to
positive infinity near each node, locally uniformly in the
ordered nodes, by \eqref{ch11-pair:P} and $u_i>0$.
For $\lambda>3/2$ we claim that $p\ge0$ forces $p''(t_i)>0$.
Suppose first $3/2<\lambda\le2$. In \eqref{ch11-all:series}
put $b_j=-J(1,1)c_j$ for $j\ge1$. All $b_j$ are positive when
$\lambda<2$. At $\lambda=2$ only $b_1>0$ remains.
The second derivative series converges absolutely up to zero.
For $z>0$ it gives
\begin{equation}
 B''(z)-B''(0)=\frac{1}{J(1,1)}
 \left[\sum_{j\ge1} b_j(A+2j)^2(1-e^{-(A+2j)z})
             -A^2(1-e^{-Az})\right].
\end{equation}
For $\lambda<2$, $b_j\asymp j^{-2\lambda}$, so this difference
divided by $z$ tends to positive infinity by Fatou's lemma.
At $\lambda=2$ the quotient tends to a positive constant, since
$B'(0)=0$ gives $b_1(A+2)=A$.
If $p''(t_i)=0$, differentiating \eqref{ch11-pair:P} and using evenness of $B$ gives
\begin{equation}
 \frac{p''(t_i+z)+p''(t_i-z)}2
 =-c_* e^{ht_i}u_i\big(B''(z)-B''(0)\big)+O(z^2).
\end{equation}
Indeed the other nodes give smooth terms, $B'$ is odd and
$O(z)$ near zero, and $B''$ is bounded. Integration twice
would make the average of $p(t_i+z)$ and $p(t_i-z)$ negative,
a contradiction.

Now let $\lambda>2$, so $B\in C^3$ by the Fourier bound.
We show $p''(t_i)\ne0$ without assuming a sign of $p$.
Otherwise extend the $2n-1$ dimensional space of functionals
$T$ of Section~\ref{ch11-finite:sec} by one term $b f''(r_i)$,
with free real coefficient $b$. The relation $Q$ would still
annihilate all the resulting data $(g(t_j),g'(t_j))_j$ because
$P''(r_i)=0$ and $P'(r_i)=0$. Hence some nonzero extended
functional $T$ would give $g(t_j)=g'(t_j)=0$ at all nodes,
by equality of the dimensions. Formula~\eqref{ch11-finite:conv}
still holds, with $\mathcal D$ now including a multiple of
$\delta_{t_i}$ and a multiple $\gamma$ of $\delta'_{t_i}$
from the new term. Indeed twice differentiating the lower
endpoint in \eqref{ch11-pair:g} gives
$\gamma=b e^{(h-2)t_i}$ and an additional mass
$-(h-1)b e^{(h-2)t_i}$. Thus $\mathcal D\ne0$.
The Fourier evaluations in \eqref{ch11-finite:positive} and
\eqref{ch11-finite:negative} remain absolutely convergent, since
their integrands are $O((1+|\xi|)^{3-2\lambda})$ at infinity.
The two pairings in those equations now equal, respectively,
\begin{equation}
 -\gamma g''(t_i),\qquad -\gamma e^{-2h t_i}g''(t_i),
\end{equation}
because all values and first derivatives vanish. This
contradicts their strictly opposite signs.

Consequently the nonnegative configurations again form an open
and closed subset of the ordered tuples. Indeed $p$ varies
continuously in the uniform norm on the compactified line by
\eqref{ch11-pair:g}. For a nonnegative configuration the endpoint
values and the values off the nodes are strictly positive by
the two nonvanishing arguments. At the nodes use the uniform
positive curvature on punctured neighborhoods for
$1<\lambda\le3/2$, and the strict sign of the jointly continuous
$p''$ when $\lambda>3/2$. These estimates and the exact zero
traces imply openness, while uniform convergence gives closedness.
This proves the strict sign at every configuration.
Finally apply $D$ to $P$. Since $D1=0$ and $P=P'=0$ at the
nodes,
\begin{equation}
 0>-\int P\,d\nu=DP=Q\Phi
 =\sum_i u_i r_i^{2-h}\Phi''(r_i).
\end{equation}
The last step uses stationarity, and the exchanges follow from
\eqref{ch11-pair:g} and local $C^3$ regularity for positive radii.
This proves Proposition~\ref{ch11-finite:main}.

\paragraph{Independent smooth changes of the spheres}

\begin{corollary}\label[corollary]{ch11-pair:perturb}
In the range $4<d+q\le5$ the conclusion of
Proposition~\ref{ch11-near:insert} holds for all sufficiently small
independent smooth perturbations of any finite family of concentric
spheres of distinct positive radii. One may then continue the construction
by adding sufficiently small spheres at arbitrary points of the complement.
\end{corollary}
\begin{proof}
Use the dual construction of Section~\ref{ch11-near:multiple}, making
one change for the initial components. Keep the individual
mass equations but impose only the vanishing of the \emph{total}
first moment of the scaled functionals on these components.
We will allow $d$ independent scalar variations among the $nd$
coefficients of the linear pressure terms $v_i\cdot\omega$.
We verify invertibility of this modified system at the given family.

In degree zero, after fixing the $n$ mass coefficients, the
$2n$ scalar unknowns are the $n$ pressures and the $n$ normal
densities. Their functional on radial tests is exactly the general
$Q$ of the preceding proof, up to an invertible change of coordinates.
Indeed the spherical average of the Laplacian at radius $r$ is
$(\partial_r^2+(d-1)r^{-1}\partial_r)$ of the average, and the
coefficient of the second derivative in $Q$ is $u_i r_i^{2-h}$.
The $n$ derivative equations and $n-1$ differences of values
determine $Q$ up to a scalar by the one-dimensional relation just
proved. The normalization is nonsingular since
$Q^r K(r,r_1)=P(\infty)>0$ by \eqref{ch11-pair:g}.
Dividing by this number gives the potential with constant one at
infinity, strict positivity off the union, and positive pressures.

It remains to verify invertibility on nonconstant harmonics.
Work in physical coordinates, absorbing the fixed positive scaling
factors into the density coefficients and derivative rows. With
no pressure variations, the map of the charge and normal
densities to the value and normal derivative traces, each restricted
to nonconstant harmonics, is an isomorphism. Indeed each kernel
block preserves the degrees, by the averaging argument giving
\eqref{ch11-near:eig}. The diagonal blocks are isomorphisms by
\eqref{ch11-near:block} and scaling, and the cross terms are compact
since their kernels are smooth at positive separation. To check
injectivity write $T$ for the functional of the charge and normal
densities, so $T1=0$. Pairing with the traces gives
$E=T^xT^y L(x,y)=0$, and this form is strictly positive for
nonzero $T$. Here is the justification. Up to a positive factor
the kernel is
\begin{equation}
 \int_0^\infty (e^{-t|x-y|^2}-1)t^{-1-q/2}\,dt .
\end{equation}
For $0<t\le1$, the $C^2$ norm of $e^{-t|x-y|^2}-1$ on a fixed compact set is $O(t)$. For $t\ge1$, let $dS$ denote surface measure on the union of the spheres. Splitting into $j\le\sqrt{t}|x-y|<j+1$ and using $S(B(x,r))\le Cr^m$, we obtain for each derivative of total order $k\le2$
\begin{align}
 \int |D^k_{x,y} e^{-t|x-y|^2}|\,dS(y)
 &\le C t^{k/2}\int e^{-t|x-y|^2/2}\,dS(y)\notag\\
 &\le C t^{k/2}\sum_{j\ge0}e^{-j^2/2}
  \left(\frac{j+1}{\sqrt t}\right)^m
 \le C t^{(k-m)/2}.
\end{align}
These bounds also hold with $x,y$ interchanged. The densities are bounded, and
\begin{equation}
 \int_0^1 t^{-q/2}\,dt
 +\int_1^\infty\big(1+t^{(2-m)/2}\big)t^{-1-q/2}\,dt<\infty
\end{equation}
since $q<2$ and $m+q>2$. Thus we may pass $T^xT^y$ through the integral. Since $T1=0$, Fourier inversion now gives, for a constant $c_q>0$,
\begin{align}
 E&=c_q\int_0^\infty T^xT^y e^{-t|x-y|^2}\,\frac{dt}{t^{1+q/2}}\notag\\
 &=c_q\int_0^\infty\int_{\R^d}
 e^{-|\xi|^2/(4t)}|\widehat T(\xi)|^2
 \frac{d\xi}{(4\pi t)^{d/2}}\,\frac{dt}{t^{1+q/2}} .
\end{align}
Here $\widehat T(\xi)=T(e^{-ix\cdot\xi})$ has at most linear growth, so the inversion is valid also after differentiation for fixed $t$. If $E=0$, continuity gives $\widehat T=0$ everywhere, whence $T=0$. Prescribing the value and normal derivative independently in each surface chart shows that every density vanishes. The Fredholm alternative proves the isomorphism.

For degree one we must also prescribe the first moment. Vary the
linear pressures on all the spheres and adjust the degree-one charge
and normal densities by the preceding isomorphism to keep their
combined value and derivative traces fixed. We claim the resulting
linear moment map has range $\mathbb R^d$. Otherwise some nonzero
$e$ annihilates its range. Use the same isomorphism to choose a
degree-one functional $T$ of charges and normal derivatives whose
potential $\Psi=L*T$ agrees with $e\cdot x$ in value and normal
derivative on all the spheres, where $L*T$ means $T^y L(x,y)$.
For each linear pressure variation $R$ acting by integration
against the Laplacian, let $S$ be its correcting functional of
charges and normal derivatives. Symmetry of $L$ and the vanishing
of the combined traces give
\begin{equation}
 0=(R+S)\Psi=R\Psi+S(e\cdot x)=R\Psi .
\end{equation}
Indeed $R(e\cdot x)=0$ and the combined first moment pairs to
zero with $e$. The explicit test densities of $R$ run through all
degree-one harmonics independently on each sphere. Since
$\Delta\Psi$ has degree one there, it vanishes on every sphere. The
potential is $C^2$ near the spheres by $m+q>3$.
Its gradient equals $e$ there, hence its Hessian annihilates
all tangent vectors, and the trace condition forces the full
Hessian to vanish. In particular $x\cdot\nabla\Psi$ agrees with
$\Psi$ in value and gradient there. Consequently
\begin{equation}
 E=T\Psi=T(x\cdot\nabla\Psi)
   =\tfrac12 T^x T^y
      \big((x\cdot\nabla_x+y\cdot\nabla_y)L(x,y)\big)
   =\tfrac q2 E .
\end{equation}
The derivatives in this identity are absolutely integrable by
$m+q>3$. This contradicts strict positivity since $q<2$ and
$T\ne0$. The moment map is therefore onto, so one may restrict
the pressure variables to a $d$-dimensional subspace on which
it is bijective. This finishes the proof of invertibility.

The perturbation and positivity arguments of
Section~\ref{ch11-near:multiple} now apply. At infinity use the
vanishing total first moment for the grouped family, so that
its combined contribution and its derivatives obey the same
decay estimates. For the induction with new spheres the restricted
moment map on the family has a bounded right inverse by use of the
charges alone, as in that section. Thus the grouped family serves
as the initial configuration throughout the construction.
\end{proof}
\subsubsection{Arbitrary closed sets of occupied radii}
\label{ch11-inf:section}
A compactness argument for the positive tests gives the following
extension of the finite result. The set of radii need not have any
isolated points, and we impose no separation from zero or infinity.
We assume $d+q>4$ throughout this section and use
$A=2-h$, $h=q/2$, $\lambda=(d+q-2)/2$ and the kernel $B$
of Section~\ref{ch11-pair:sec}.

\begin{theorem}\label[theorem]{ch11-inf:radial}
Let $\eta,\nu$ be probabilities on $(0,\infty)$.
Assume $\nu$ is the image under the radius map of a probability
density in $\mathcal P_2\cap L^p(\mathbb R^d)$,
$p>d/(d+q-2)$, and $\eta$ has a finite moment of some
order strictly larger than $h$. Let
\begin{equation}
 U(r)=\int \big(K(r,R)-K(1,R)\big)\,d(\eta-\nu)(R).
\end{equation}
If $U'(r)=0$ on the relative support of $\eta$ in $(0,\infty)$,
then either $\eta=\nu$ or some isolated point $r$ of this support
satisfies $U''(r)>0$.
\end{theorem}

The key step is to normalize the finite tests by two different
Sobolev norms, one to the left of a fixed missing interval and the
other to its right. A single normalization by the sum of the
positive coefficients need not keep the tests away from zero.

\paragraph{The setup in logarithmic radius}
Let $S$ be the relative support in the theorem expressed in the
variable $t=\log r$, a closed subset of $\mathbb R$. Write
$\eta_*,\nu_*$ for the two logarithmic images, $M$ for the cumulative
distribution function of their difference and $D(t)=e^{ht}M(t)$.
We have $D\in L^1\cap L^2$ from the moment hypothesis at infinity
and boundedness of $M$ at the left end. By \eqref{ch11-pair:g},
\begin{equation}
 g(t)=e^{-ht}\frac d{dt}U(e^t)=c_* (B*D)(t).
\end{equation}
In fact the formula for the radial kernel is bounded uniformly
in $R$ for fixed $t$ since $A>h$, and likewise for its first
$t$ derivative. The subtracted potential is thus well defined and
$C^2$ on every compact interval of positive radii. The exchange
follows by absolute integrability. In particular $g,g'$ are bounded.
Assume henceforth $\eta\ne\nu$ and $U''\le0$ on the occupied
radii. Then $g=0$ and $g'\le0$ on $S$.

If $\nu_*$ is supported on $S$, integrate by parts to obtain
\begin{equation}
 0=-\int e^{ht}g\,d(\eta_*-\nu_*)
   =\int D(g'+hg)\,dt
   =\frac{h c_*}{2\pi}\int\widehat B\,|\widehat D|^2\,d\xi>0 .
\end{equation}
The endpoint terms vanish by decay of $D$, and the derivative
term is zero by oddness of $B'$. Strict positivity follows from
\eqref{ch11-finite:phase} and $D\ne0$. We may thus fix a compact
interval $[a,b]\subset\mathbb R\setminus S$ of positive
$\nu_*$-mass with $a<b$. The measure $\nu_*$ is absolutely
continuous by polar coordinates.

We will need a small inverse moment of $\eta$. Let
$\overline\eta,\overline\nu$ be the mixtures of uniform spheres
with these radius laws. The second derivatives of their potentials
at each positive radius are given by differentiating the kernel.
Indeed the small angular caps have uniformly vanishing contribution
from $|x-y|^{q-2}$ for radii in a compact interval away from zero,
by $d-1>2-q$. The remaining radii are separated or can be included
in a slightly larger interval. The potentials here may always be
defined by subtracting their values at a fixed point. At occupied
radii, taking the radial Laplacian gives
\begin{equation}
 q(d+q-2)(N\overline\eta-N\overline\nu)=U''\le0,\qquad
 N\alpha=|\cdot|^{q-2}*\alpha.
\end{equation}
Since $N\overline\nu$ is bounded by H\"older's inequality and
rotation averaging, for either radius law $\omega=\eta,\nu$,
\begin{equation}\label{ch11-inf:small}
 \omega((0,r])\le C r^{2-q},\qquad 0<r<1 .
\end{equation}
For $\eta$, if the mass on the left is positive choose an occupied
point in this ball and bound its potential below using $(2r)^{q-2}$.
For $\nu$ use the center. In particular all inverse moments of
orders strictly below $2-q$ are finite.

\paragraph{Compactness after splitting at a gap}
Use the weights just obtained, decreasing $\alpha$ if necessary
so $0<\alpha<2-q$. Set
\begin{equation}
 x_-=h+\alpha,\qquad x_+=\kappa\in(0,h).
\end{equation}
Take an increasing sequence of finite nonempty subsets $S_n$
with dense union in $S$. At these points use the positive tests of
Proposition~\ref{ch11-finite:main}, writing the corresponding measures
and derivatives of measures as
\begin{equation}
 Q_n=\sum_{t_j\in S_n}(-u_j\delta'_{t_j}+v_j\delta_{t_j}),
 \qquad u_j>0.
\end{equation}
Here $Q_n$ acts directly on the logarithmic derivatives $g_f$.
Write $P_n(t)$ for the associated nonnegative function $P(e^t)$.
We have
\begin{equation}\label{ch11-inf:test}
 P_n'=c_*e^{ht}(B*Q_n),\qquad P_n=P_n'=0\ \text{on }S_n,
 \qquad \int P_n\,d(\eta_*-\nu_*)=-Q_n(g)\ge0 .
\end{equation}
The last identity follows from the definition of $P$ and the equal
total masses. All these integrals exist by the uniform-in-$R$
bound on the differentiated kernel in \eqref{ch11-pair:g}.

Decompose $Q_n=Q_{n,-}+Q_{n,+}$ according as $t_j\le a$
or $t_j\ge b$. Normalize the common positive factor by
\begin{equation}
 \sum_{\epsilon\in\{-,+\}}\|T_{n,\epsilon}\|_{H^{-1-\lambda}}^2=1,
 \qquad T_{n,\epsilon}=e^{x_\epsilon t}Q_{n,\epsilon}.
\end{equation}
This is possible since point masses and their first derivatives
belong to the indicated space. For each sign let $R_{n,\epsilon}$
be defined by
\begin{equation}\label{ch11-inf:R}
 \widehat R_{n,\epsilon}(\xi)
 =c_*\frac{\widehat B(\xi+i x_\epsilon)}
               {h-x_\epsilon+i\xi}\widehat T_{n,\epsilon}(\xi),
 \qquad
 P_{n,\epsilon}=e^{(h-x_\epsilon)t}R_{n,\epsilon}.
\end{equation}
The multiplier bound gives $\|R_{n,\epsilon}\|_{H^\lambda}\le C$.
These functions are bounded and equicontinuous, by Fourier inversion
and Cauchy--Schwarz with the integrable weight $(1+\xi^2)^{-\lambda}$.
Differentiating gives
$P_{n,\epsilon}'=c_*e^{ht}B*Q_{n,\epsilon}$.
Consequently
\begin{equation}
 P_n=P_{n,-}+P_{n,+}+C_n .
\end{equation}
The constants are bounded by evaluating at any fixed point of $S_1$.
We get the uniform estimate
\begin{equation}\label{ch11-inf:dom}
 0\le P_n(t)\le C(1+e^{-\alpha t}+e^{(h-\kappa)t}).
\end{equation}
Pass to a subsequence on which $T_{n,\epsilon}$ converge weakly in
$H^{-1-\lambda}$ to $T_\epsilon$ and $C_n\to C_\infty$. The
functions $R_{n,\epsilon}$ converge weakly in $H^\lambda$, hence
locally uniformly, to $R_\epsilon$ given by \eqref{ch11-inf:R} with
$T_\epsilon$. In particular $P_n$ converges locally uniformly to
a nonnegative $P_\infty$ vanishing on $S$. By \eqref{ch11-inf:small}
and the positive moments, \eqref{ch11-inf:dom} is integrable for both
logarithmic laws. Thus \eqref{ch11-inf:test} gives
\begin{equation}\label{ch11-inf:zero}
 \int P_\infty\,d\nu_*=0 .
\end{equation}

We record a lower bound to be used at the end of the proof. The real pairings
obey
\begin{equation}\label{ch11-inf:coercive}
 \big|\langle T_{n,\epsilon},R_{n,\epsilon}\rangle\big|
 \ge c\|T_{n,\epsilon}\|_{H^{-1-\lambda}}^2
\end{equation}
by the real-part bounds and Plancherel. For fixed $n$ these
pairings are well defined: the multiplier in \eqref{ch11-inf:R}
is $O((1+|\xi|)^{-2\lambda-1})$ and $\widehat T_{n,\epsilon}$
is $O_n(1+|\xi|)$, so $R_{n,\epsilon}$ has an absolutely
convergent differentiated Fourier integral.
The Fourier expression for the
pairing with finitely many point evaluations and first derivatives
is absolutely integrable by $1-2\lambda<-1$.

\paragraph{Separation across a gap in the logarithmic radii}
\label{ch11-weighted:gap}
We separate the two contributions for distributions with different
exponential bounds at the two ends. As before
$A=2-q/2$, $h=q/2$, $\lambda=(d+q-2)/2$,
$0<\kappa<h<h+\alpha<A$, and $B$ is the normalized even kernel
of Section~\ref{ch11-pair:sec}.

\begin{lemma}\label[lemma]{ch11-weighted:nonzero}
Let $a<b$ and let $Q=Q_-+Q_+$ be a distribution on the line with
\begin{equation}
 \operatorname{supp}Q_-\subset(-\infty,a],\qquad
 \operatorname{supp}Q_+\subset[b,\infty),\qquad
 e^{(h+\alpha)t}Q_-,\ e^{\kappa t}Q_+\in H^{-1-\lambda}(\mathbb R).
\end{equation}
Then $B*Q$ is real analytic on $(a,b)$. If it vanishes on a
nonempty open subinterval of $(a,b)$, then
\begin{equation}
 B*Q_-=0\quad\text{on }(a,\infty),\qquad
 B*Q_+=0\quad\text{on }(-\infty,b).
\end{equation}
\end{lemma}

\begin{proof}
Write $x_-=h+\alpha$, $x_+=\kappa$, $U_\pm=e^{x_\pm t}Q_\pm$,
$A_j=A+2j$. The expansion in Section~\ref{ch11-pair:sec} reads
\begin{equation}
 B(t)=\sum_{j\ge0} c_j e^{-A_j|t|}\qquad(t\ne0),
\end{equation}
where the $c_j$ are bounded. If $\lambda$ is an integer this is
a finite sum, with the remaining coefficients set to zero. Define
\begin{equation}
 M_j^-=\langle U_-,e^{(A_j-x_-)t}\rangle,\qquad
 M_j^+=\langle U_+,e^{-(A_j+x_+)t}\rangle .
\end{equation}
In the first pairing insert a smooth cutoff equal to one on a
neighborhood of $(-\infty,a]$ and zero for $t\ge a+\varepsilon$.
In the second use one equal to one near $[b,\infty)$ and zero
for $t\le b-\varepsilon$. Since $A>x_-$ and $A+x_+>0$ these
are Sobolev pairings, independent of the cutoffs by the supports.
For any fixed integer $k>1+\lambda$ the $H^k$ norms of the
cutoff exponentials give
\begin{equation}
 |M_j^-|\le C_\varepsilon (1+j)^k e^{A_j(a+\varepsilon)},\qquad
 |M_j^+|\le C_\varepsilon (1+j)^k e^{-A_j(b-\varepsilon)} .
\end{equation}
For instance, put $\gamma_j=A_j-x_->0$ and let $\chi$ denote the first cutoff. For $0\le l\le k$ the product rule yields
\begin{align}
 \|\partial_t^l(\chi e^{\gamma_j t})\|_2^2
 &\le C_{\varepsilon,k}(1+\gamma_j)^{2l}\int_{-\infty}^{a+\varepsilon}e^{2\gamma_j t}\dd t\notag\\
 &=C_{\varepsilon,k}(1+\gamma_j)^{2l}\frac{e^{2\gamma_j(a+\varepsilon)}}{2\gamma_j}.
\end{align}
Since $\gamma_j\ge A-x_->0$, the first bound follows by duality. For the second use $\gamma_j=A_j+x_+$ and integrate $e^{-2\gamma_j t}$ on $[b-\varepsilon,\infty)$.

On the complex strip $a<\operatorname{Re} z<b$, the series
\begin{equation}\label{ch11-weighted:series}
 \sum_{j\ge0} c_j\big(M_j^- e^{-A_j z}+M_j^+ e^{A_j z}\big)
\end{equation}
converges absolutely and uniformly on every closed vertical
substrip strictly inside the given strip. Take $\varepsilon$ smaller
than the distances to both edges. The same bounds on the $H^k$
norms before pairing justify the termwise evaluation on the real
interval, where \eqref{ch11-weighted:series} represents $B*Q$.
Equivalently one may use the weighted convolutions
$e^{-x_\pm t}(e^{x_\pm\cdot}B)*U_\pm$ on the two summands.
To verify this equivalence distributionally, test against a smooth
function compactly supported in the gap. The adjoint convolution
on the test function is smooth with exponential tails. On the
support of $U_\pm$ its kernel is separated from the diagonal and
the same series converges in $H^k$ after cutoff. Thus the two
evaluations agree.

If the convolution vanishes on an open subinterval, the
holomorphic function \eqref{ch11-weighted:series} vanishes throughout
the strip. Denote this function by $H$, fix $a<r<b$, and observe that
\begin{equation}
 \frac1{2T}\int_{-T}^Te^{i\lambda y}\dd y=
 \begin{cases}1,&\lambda=0,\\ \sin(T\lambda)/(T\lambda),&\lambda\ne0.\end{cases}
\end{equation}
The frequencies $\pm A_\ell$ are distinct. Absolute summability on the vertical line allows us to pass to the limit term by term, giving
\begin{align}
 0&=\lim_{T\to\infty}\frac1{2T}\int_{-T}^Te^{iA_jy}H(r+iy)\dd y=c_jM_j^-e^{-A_jr},\\
 0&=\lim_{T\to\infty}\frac1{2T}\int_{-T}^Te^{-iA_jy}H(r+iy)\dd y=c_jM_j^+e^{A_jr}.
\end{align}
Thus
$c_j M_j^-=c_j M_j^+=0$ for all $j$. The same expansion of the
left-hand term alone converges on $\operatorname{Re}z>a$,
and that of the right-hand term on $\operatorname{Re}z<b$.
Both sums vanish there, as claimed.
\end{proof}

\paragraph{End of the proof of Theorem~\ref{ch11-inf:radial}}
Put $Q_\pm=e^{-x_\pm t}T_\pm$. Their supports lie respectively in
$(-\infty,a]$ and $[b,\infty)$ by weak convergence. Differentiating the limiting versions of
\eqref{ch11-inf:R} in distributions gives
\begin{equation}
 P_\infty'=c_* e^{ht}B*(Q_-+Q_+),
\end{equation}
using exactly the two weighted convolutions in the proof of
Lemma~\ref{ch11-weighted:nonzero}. Hence $P_\infty$ is analytic on
$(a,b)$. By \eqref{ch11-inf:zero} it vanishes on a set of positive
Lebesgue measure in this interval. It vanishes identically there.
The lemma therefore gives
$B*Q_-=0$ on $(a,\infty)$ and $B*Q_+=0$ on $(-\infty,b)$.
It follows that the limiting functions $P_-,P_+$ in
\eqref{ch11-inf:R} are constant on the respective half-lines. They
vanish there by the bounds $|P_-|\le C e^{-\alpha t}$ and
$|P_+|\le C e^{(h-\kappa)t}$. In particular $C_\infty=0$.

Since $P_n,P_n'$ vanish at the knots,
\begin{align}
 \langle T_{n,-},R_{n,-}\rangle
 &=-\langle T_{n,-},e^{\alpha t}(P_{n,+}+C_n)\rangle ,\\
 \langle T_{n,+},R_{n,+}\rangle
 &=-\langle T_{n,+},e^{-(h-\kappa)t}(P_{n,-}+C_n)\rangle .
\end{align}
Multiply the test on the first right hand side by a smooth function
equal to one on a neighborhood of $(-\infty,a]$ and vanishing
for $t\ge (a+b)/2$. Use the reverse cutoff, one near $[b,\infty)$,
in the second. For any fixed integer $k>1+\lambda$, both cut-off tests
tend strongly to zero in $H^k$, hence in $H^{1+\lambda}$. Here are details.
On the left half $t\le(a+b)/2$,
\begin{equation}
 \partial_t^j (B*Q_{n,+})(t)
  =\langle T_{n,+}(u),\,e^{-\kappa u}\partial_t^j B(t-u)\rangle ,
 \qquad 0\le j\le k-1.
\end{equation}
Insert a smooth cutoff in $u$ equal to one near $[b,\infty)$
and zero for $u\le(a+3b)/4$. The $H^k$ norm in $u$ is at most
$C e^{At}$ by the exponentially convergent series for $B$ away
from zero. Thus the displayed quantities obey the same bound and
converge pointwise to zero by weak convergence, since
$B*Q_+$ vanishes on this half-line. On the right half the analogous
quantities for $Q_{n,-}$ converge to zero since $B*Q_-=0$
there. Their absolute values are bounded by $Ce^{-At}$, since
$A>x_-$. For $P_{n,\pm}$ use the uniform zeroth order bound
$C e^{(h-x_\pm)t}$ and the derivative formula following
\eqref{ch11-inf:R}. These estimates give square integrable dominating
functions for all derivatives through order $k$ after the indicated
cutoffs and weights, proving the strong convergence. Thus both
left hand pairings would tend to zero, contradicting
\eqref{ch11-inf:coercive} and normalization.

This proves that
$U''>0$ at some occupied radius. Since $U'=0$ on the relative
support, this radius is isolated and carries positive mass.

\paragraph{Spherical supports with arbitrary angular distributions}
\begin{corollary}
For $d+q>4$ let $\sigma$ be an accumulation point of a density flow
as in Section~1 of the main text. Assume only that its support is
invariant under rotations about some point. Then $\sigma=\mu$ or
$\sigma\{x:\operatorname{div}v_\sigma(x)>0\}>0$, where we use the
integral representative of the divergence. In the latter case the
spherical mean of the potential has positive second derivative at
some isolated occupied radius.
\end{corollary}
\begin{proof}
Center at the given point. By Section~2 of the main text the law is
atomless and critical, with continuous velocity. It has a moment
of order strictly above $q/2$. For $q>1$ use \cite[Theorem~6.3]{SuppRSW}, for $q=1$
the estimate on the exterior mass in Section~2 of the main text,
and for $q<1$ \cite[Appendix~F]{SuppRSW} with the small-ball bound in Section~2 of the main text.
Thus Theorem~\ref{ch11-inf:radial} applies to the radius laws
of $\sigma$ and $\mu$. Indeed,
\begin{equation}
 V(x)=\int (|x-y|^q-|y|^q)\dd(\sigma-\mu)(y)
\end{equation}
has gradient zero on every occupied sphere. Averaging $V$ over the
sphere of radius $r$ gives $U(r)$ up to a constant. Differentiation
under the angular average follows from $C^1$ regularity.
If the two radius laws coincide, both measures have a second
moment and $V$ is constant on each occupied sphere by criticality.
Thus $-2\mathcal E_\mu(\sigma)=\int V\dd(\sigma-\mu)=0$.

Otherwise the radial theorem gives $U''(r)>0$ at an isolated
occupied radius, with $U'(r)=0$. The angular average of the integral
representative of $\operatorname{div}v_\sigma$ there equals
$U''(r)+(d-1)U'(r)/r>0$. To see this, integrate first over the
sphere, using the power bound for second derivatives and the angular
cap bound $C_r l^{d-1}$ for balls of radius $l<r/2$. The absolute
contribution of distances below $l$ is at most $C_r l^{d-1+q-2}$
uniformly in the other variable and locally uniformly in $r$.
Smooth truncation therefore justifies the formula and Fubini.
Strict positivity holds at a point of this sphere and hence in a
neighborhood by lower semicontinuity. Every point of the sphere
belongs to the support, giving the claim.
\end{proof}

\subsection{Constant exterior potential}\label{part7}
\subsubsection{A stationary exterior and an interior sphere}
\label{diffuse-ball-section}

Let $0<q<2$, $4<d+q\le5$, and let $\mu$ be a probability
density with finite second moment. Let $\sigma$ be a probability
with finite moment of order $(q-1)_+$. We use the potential
\begin{equation}
 U(x)=\int\big(|x-z|^q-|z|^q\big)\dd(\sigma-\mu)(z).
\end{equation}
It is continuous, by the mean value inequality off a large ball
when $q>1$ and by the $q$-H\"older inequality when $q\le1$.
We do not assume that $\sigma$ is a density or that its restriction
to a sphere has a density with respect to area.

\begin{theorem}\label[theorem]{diffuse-ball-main}
Suppose $U$ is constant outside a ball $B$.
\begin{enumerate}
\item If $\sigma\restriction B$ is carried by an affine hyperplane,
then $\sigma=\mu$.
\item Suppose $\sigma\restriction B$ is carried by a sphere
$S\Subset B$ of positive radius. If $U$ is $C^1$ near $S$
and $\nabla U=0$ on $S$, then $\sigma=\mu$.
\end{enumerate}
In particular, a critical law with $C^1$ potential whose support
contains the entire exterior of $B$ cannot have a single occupied
sphere in $B$, even if the sphere is off center. Here a single
occupied sphere means that the part of the support in $B$ consists
of the entire sphere.
\end{theorem}

The argument uses a consequence of the two extra integer Laplacians
in the equation for the potential. They impose two moment constraints
on the signed measure in the ball. After we divide the radial Green
function by the weight in these constraints, a linear combination of
its value and first derivative is strictly convex in the squared
source radius.

\paragraph{Tests on larger balls}

Translate and dilate so $B$ is the open unit ball. Subtract the
constant exterior value from $U$ and denote the result by $V$.
Write
\begin{equation}
 a=\frac{d+q-4}{2},\quad s=2+a,\quad b=\frac d2,
 \qquad g=c_{d,q}(\mu-\sigma),
\end{equation}
where $c_{d,q}>0$ is chosen so that
\begin{equation}\label{diffuse-eq}
 (-\Delta)^s V=g.
\end{equation}
We give the justification, including the issue at infinity.
In distributions,
$\Delta^2V=q(d+q-2)(2-q)(d+q-4)|\cdot|^{2a-d}*(\mu-\sigma)$.
Indeed, integration by parts off a ball of radius $r$ at the pole
has error $O(r^{d+q-j})$ at differentiation $j\le4$.
Testing the anchored integral on a compact set justifies the
interchanges at infinity. The Fourier transform of
$|x|^{2a-d}$ is a positive constant times $|\xi|^{-2a}$
for the phase $e^{-ix\cdot\xi}$. This follows by inserting
\begin{equation}
 |x|^{2a-d}=\frac1{\Gamma(b-a)}
 \int_0^\infty t^{b-a-1}e^{-t|x|^2}\dd t
\end{equation}
and applying the Gaussian transform. For $\xi\ne0$, setting $u=|\xi|^2/(4t)$ gives
\begin{align}
 \frac{\pi^b}{\Gamma(b-a)}\int_0^\infty t^{-a-1}e^{-|\xi|^2/(4t)}\dd t
 &=\frac{4^a\pi^b}{\Gamma(b-a)}|\xi|^{-2a}\int_0^\infty u^{a-1}e^{-u}\dd u\notag\\
 &=\frac{4^a\pi^b\Gamma(a)}{\Gamma(b-a)}|\xi|^{-2a}.
\end{align}
The formula against Schwartz tests is absolutely convergent on both sides since $0<2a<d$.
It also holds after convolution with a finite measure, by
integrating translates against the measure. Multiplying by
$|\xi|^{2a}$ gives \eqref{diffuse-eq}.

In fact $\sigma$ has finite second moment. For $|x|>2$,
the singular integral for $(-\Delta)^a$ applied away from the
support of $\Delta^2 V$ gives
\begin{equation}
 g(x)=-C_{d,a}\int V(z)\Delta_z^2 |x-z|^{-d-2a}\dd z
      =O(|x|^{-d-2s}).
\end{equation}
To see this, test against a smooth function supported in $\{|x|>2\}$,
apply the fractional Laplacian to the test, and move the two
Laplacians onto its smooth kernel on $\overline B$.
Thus the unanchored potential is defined. Its exterior value is
zero. Indeed the mean over $|x|=R$ of $|x-z|^q-R^q$ tends to zero
for fixed $z$ and is bounded by $C|z|^q$, using the averaged
second-order Taylor bound $CR^{q-2}|z|^2$ for $2|z|\le R$.
By equal masses and dominated convergence,
\begin{equation}\label{diffuse-raw}
 V(x)=\int |x-z|^q\dd(\sigma-\mu)(z).
\end{equation}

We record consequences of \eqref{diffuse-eq} valid for any
continuous $V$ supported in $\overline B$ and any finite signed
measure $g$ satisfying that equation.
For $R>1+|z|$ and an integer $n\ge0$, test with
$(R^2-|x-z|^2)_+^{a+n}$. On $|x-z|<R$ its fractional
Laplacian of order $a$ is
\begin{equation}\label{diffuse-dyda}
 4^a\frac{\Gamma(b+a)\Gamma(a+n+1)}{\Gamma(b)n!}
 R^{2n}{}_2F_1\left(b+a,-n\,;b\,;\frac{|x-z|^2}{R^2}\right).
\end{equation}
This is Dyda's formula \cite[Theorem 1, formula (5)]{diffuse-dyda-ref}
with $\alpha=2a$, the positive-operator convention, and scaling.
The test is justified by mollification. The mollified functions
converge uniformly, and their $(-\Delta)^s$ on $\overline B$
converges uniformly to the result of applying $\Delta^2$ to
\eqref{diffuse-dyda}, since the formula holds on a neighborhood
of $\overline B$.

For $n=0,1$ the resulting polynomial vanishes, so
\begin{equation}\label{diffuse-mom}
 \int_B (1-|x|^2)^a\dd g(x)=
 \int_B (1-|x|^2)^a |x|^2\dd g(x)=0
\end{equation}
by taking $z=0$ and $R\downarrow1$.
More generally, for every biharmonic polynomial $P$,
\begin{equation}\label{diffuse-biharmonic}
 \int_B (1-|x|^2)^a P(x)\dd g(x)=0.
\end{equation}
Indeed, let $H$ be harmonic homogeneous of degree $k$. The symmetric coefficient tensor of $H$ is trace free. In differentiating $f(|x-z|^2)$ with $H(\partial_z)$, each term in which two derivatives hit the same quadratic factor contracts two indices and therefore vanishes. Thus
\begin{align}
 H(\partial_z) f(|x-z|^2)\big|_{z=0}&=(-2)^kH(x)f^{(k)}(|x|^2),\\
 H(\partial_z)(R^2-|x-z|^2)_+^{a+n}\big|_{z=0}
 &=2^k\frac{\Gamma(a+n+1)}{\Gamma(a+n-k+1)}
  H(x)(R^2-|x|^2)_+^{a+n-k}.
\end{align}
Take $n=k,k+1$ successively. For fixed $R>1$ the tests are $C^k$ in $z$. On the side containing $V$, applying $\Delta^2$ to \eqref{diffuse-dyda} leaves a polynomial in $|x-z|^2$ of degree at most $n-2<k$, so the differentiated expression vanishes. On the side containing $g$, let $R\downarrow1$ by dominated convergence to obtain
\begin{equation}
 \int_B H(x)(1-|x|^2)^a\dd g(x)
 =\int_B H(x)(1-|x|^2)^{a+1}\dd g(x)=0 .
\end{equation}
Subtracting gives the assertion for $|x|^2H(x)$. Finally, if $\Delta^2 P=0$ and $\Delta P=\sum_k H_k$ is the decomposition into homogeneous terms, then
\begin{equation}
 \Delta(|x|^2 H_k)=(2d+4k)H_k,\qquad
 P-\sum_k\frac{|x|^2H_k}{2d+4k}\quad\text{is harmonic}.
\end{equation}
This proves \eqref{diffuse-biharmonic}.

If $\sigma\restriction B$ lies in an affine hyperplane,
take $P$ equal to the squared distance to the hyperplane.
Absolute continuity gives $\mu(B)=0$, then
\eqref{diffuse-mom} gives $\sigma(B)=0$.
Whenever $g\restriction B=0$ we have $V=0$.
Here are details of the latter fact. The Fourier equation and
finiteness of $g$ show that
$\int|\xi|^{2s}|\widehat V(\xi)|^2\dd\xi<\infty$,
since $2s>d$ at infinity and $V\in L^1$ near frequency zero.
Testing with even smooth approximate identities convolved with
$V$ and taking the limit by dominated convergence gives
\begin{equation}
 (2\pi)^{-d}\int|\xi|^{2s}|\widehat V(\xi)|^2\dd\xi
   =\int V\dd g=0,
\end{equation}
since $V$ vanishes on $\partial B$ as well. This gives $V=0$
and $g=0$, proving the first assertion.

\paragraph{The radial Green function and strict convexity}

Let $m$ be the image of $g\restriction B$ by $z\mapsto |z|^2$.
Write $v(x)$ for the mean of $V$ on the sphere of radius
$\sqrt x$ centered at zero. For $0<x<1$ we claim
\begin{align}
 v(x)&=C\int_{[0,1)} F(x,y)\dd m(y),
 \qquad C=\frac{2}{|\mathbb S^{d-1}|4^s\Gamma(s)^2},
 \label{diffuse-radial}\\
 F(x,y)&=\int_{\max(x,y)}^1
     (u-x)^{s-1}(u-y)^{s-1}u^{1-b-s}\dd u .
 \label{diffuse-green}
\end{align}
We derive this representation directly to avoid any assumption
on a boundary trace of order greater than one.
Take $n=j+2$ in \eqref{diffuse-dyda}, $z=0$, and let
$R\downarrow1$ after applying $\Delta^2$. Using
$\Delta |x|^{2k}=4k(b+k-1)|x|^{2k-2}$ gives
\begin{align}
 \int (1-y)^{s+j}\dd m(y)
 &=\frac{|\mathbb S^{d-1}|}{2}
  \frac{4^s\Gamma(b+s)\Gamma(s+j+1)}{\Gamma(b)j!}
  \int_0^1 v(x)P_j(x)x^{b-1}\dd x,\\
 P_j(x)&={}_2F_1(b+s,-j\,;b\,;x).
\end{align}
On the other hand, termwise beta integration gives
\begin{equation}
 \int_0^u (u-x)^{s-1}x^{b-1}P_j(x)\dd x
   =\mathrm B(b,s)u^{b+s-1}(1-u)^j .
\end{equation}
Indeed, expanding the polynomial before integrating gives
\begin{align}
 &\sum_{k=0}^j\frac{(b+s)_k(-j)_k}{(b)_k k!}
 u^{b+s+k-1}\mathrm B(b+k,s)\notag\\
 &\qquad=\mathrm B(b,s)u^{b+s-1}\sum_{k=0}^j\frac{(-j)_k}{k!}u^k
 =\mathrm B(b,s)u^{b+s-1}(1-u)^j.
\end{align}
On reversing the order of integration in \eqref{diffuse-green}, the factor $u^{1-b-s}$ cancels. The remaining integral is
\begin{equation}
 \mathrm B(b,s)\int_y^1(u-y)^{s-1}(1-u)^j\dd u
 =\mathrm B(b,s)(1-y)^{s+j}\int_0^1t^{s-1}(1-t)^j\dd t,
\end{equation}
so that
\begin{equation}
 \int_0^1 F(x,y)P_j(x)x^{b-1}\dd x
 =\mathrm B(b,s)\mathrm B(s,j+1)(1-y)^{s+j}.
\end{equation}
The case $j=0$ and boundedness of the polynomials justify the
interchanges against $|m|$. Thus the proposed expression
\eqref{diffuse-radial} has the required integrals for all $P_j$.
Their degrees are exactly $j$, so polynomial density gives
equality almost everywhere. Local continuity gives equality
for every $0<x<1$. Differentiating once in $x$ is also valid
by local domination, since $s>2$.

For fixed $0<x<1$ and $\gamma\ge0$, the function
\begin{equation}\label{diffuse-convex}
 y\longmapsto
 \frac{(-\partial_x+\gamma)F(x,y)}{(1-y)^a}
\end{equation}
is strictly convex on $[0,1)$.
Indeed it is an integral, with strictly positive weight for
$x<u<1$, of the functions
$(u-y)_+^{a+1}/(1-y)^a$. These are $C^1$, vanish for $y\ge u$,
and have second derivative
\begin{equation}
 a(a+1)\frac{(u-y)^{a-1}(1-u)^2}{(1-y)^{a+2}}
 \quad(0<y<u).
\end{equation}
Strictness follows by integrating over $u$ larger than both
arguments and $x$.

Consequently, if the negative part of $m$ is carried by one
point $x_0\in(0,1)$ and $m\ne0$, then
\begin{equation}\label{diffuse-force}
 -v'(x_0)+\gamma v(x_0)>0\qquad(\gamma\ge0).
\end{equation}
Indeed, by \eqref{diffuse-mom}, $(1-y)^a m^-$ is of the form $M\delta_{x_0}$ with $M>0$ and
\begin{equation}
 \dd\nu(y)=M^{-1}(1-y)^a\dd m^+(y),\qquad
 \int\dd\nu=1,\qquad\int y\dd\nu(y)=x_0,\qquad\nu(\{x_0\})=0.
\end{equation}
Write $\varphi(y)$ for \eqref{diffuse-convex} at $x=x_0$. By \eqref{diffuse-radial} and strict Jensen,
\begin{equation}
 -v'(x_0)+\gamma v(x_0)
 =CM\left(\int\varphi(y)\dd\nu(y)-\varphi\left(\int y\dd\nu(y)\right)\right)>0 .
\end{equation}
All integrals are finite since $F(x_0,\cdot)$ and its first $x$-derivative are bounded.

\paragraph{Moving the center of the interior sphere}

For a concentric sphere, take $\gamma=0$ and $x_0$ its squared
radius. If $m=0$, absolute continuity forces both laws to
give zero mass to $B$, which was already treated. Otherwise
\eqref{diffuse-force} contradicts stationarity.

After a rotation let the off-center sphere have center $te_1$
and radius $r$, with $0<t<1$ and $0<r<1-t$.
Choose $p>1$ solving
\begin{equation}
 t p^2-(1+t^2-r^2)p+t=0 .
\end{equation}
Such a root exists since the polynomial is negative at one.
Put $P=pe_1$, $L=\sqrt{p^2-1}$ and
\begin{equation}
 T(x)=P+L^2\frac{x-P}{|x-P|^2},\qquad
 \lambda(x)=\frac L{|x-P|}.
\end{equation}
The inversion preserves $B$ because
$|T(x)|^2-1=\lambda(x)^2(|x|^2-1)$.
Completing the square shows that the image of the smaller sphere
has center $P+L^2(t e_1-P)/((p-t)^2-r^2)=0$.
Write $x_0\in(0,1)$ for its squared radius.

The function $\widetilde V(x)=\lambda(x)^{-q}V(T(x))$ is zero
outside $B$, with the value zero assigned at $P$. From
$|T(x)-T(y)|=\lambda(x)\lambda(y)|x-y|$ and
\eqref{diffuse-raw},
\begin{equation}
 \widetilde V(x)=\int |x-y|^q \lambda(y)^q
                \dd T_\#(\sigma-\mu)(y).
\end{equation}
There is no atom at the pole before inversion because $g$
is smooth away from $\overline B$, by the same integral formula
used for its tail, and $\mu$ is a density. The transformed signed
measure is finite with finite $q$th moment, since
$\lambda(T(z))^q=|z-P|^q/L^q$ and
$|T(z)|\,|z-P|\le |P|\,|z-P|+L^2$.
Its mass is $L^{-q}V(P)=0$. Thus the preceding argument applies
with $\widetilde g=\lambda^q T_\#g$. Inside $B$ its negative
part is carried by the centered sphere and its positive part
is absolutely continuous. If its radial image vanishes,
both laws give zero mass to $B$ and we are done.

Finally $V$ is constant, say $c$, on the original sphere by
connectedness. Its gradient is zero there. If $\widetilde v$
is the mean of $\widetilde V$ in squared radius, set
\begin{equation}
 G(x)=L^{-q}\int_{\mathbb S^{d-1}}
       |\sqrt x\,\omega-P|^q\dd\tau(\omega)
\end{equation}
for normalized area $\tau$. The chain rule gives
$\widetilde v(x_0)=cG(x_0)$ and
$\widetilde v'(x_0)=cG'(x_0)$. We have $G>0$ and $G'>0$
in $(0,1)$, since the derivative of the spherical mean in
radius is the integral of the Laplacian over the enclosed ball
divided by its surface area, and
$\Delta|z-P|^q=q(d+q-2)|z-P|^{q-2}>0$ there.
Taking $\gamma=G'(x_0)/G(x_0)$ contradicts
\eqref{diffuse-force}, completing the proof.

\subsubsection{Several interior spheres with a common center after inversion}
\label{diffuse-multiple}

Keep the hypotheses of Section~\ref{diffuse-ball-section}, including
constancy of $U$ outside $B$. Suppose the part of the support in
$B$ is a nonempty finite union of entire spheres which can be
made concentric with $\partial B$ by one inversion preserving $B$,
or are already concentric. We again take $B$ to be the unit ball.
The inversion has the form in the last subsection, with $P$ any
point of the exterior and $L^2=|P|^2-1$. Let
\begin{equation}
 \mathcal L(x)=q(d+q-2)\int |x-y|^{q-2}\dd(\sigma-\mu)(y).
\end{equation}
Assume the target inverse potential is continuous, as follows from
the strict $L^p$ assumption in the question.

\begin{theorem}\label[theorem]{diffuse-multiple-main}
If $U$ is $C^1$ near the spheres and $\nabla U$ vanishes on
them, then $\mathcal L>0$ on a relatively open nonempty part
of one of the spheres, hence on a set of positive $\sigma$-measure.
No symmetry of the target or the source is assumed.
\end{theorem}

The two quadratic forms below replace the logarithmic Fourier
calculation of Section~S4.1. The change in the argument is that the
mean potential must now be divided by the spherical mean of a
power of the distance to the pole. This introduces a variable
coefficient in both forms.

\paragraph{Two inequalities for the integral in squared radius}

Use $F$ from \eqref{diffuse-green} and put
\begin{equation}
 h=q/2=s-b,\qquad c=b+s-1,\qquad A(u)=u^{-c}.
\end{equation}
For $0\le t<1$ let
\begin{equation}
 G(x)={}_2F_1(-h,1-s\,;b\,;t x),\qquad
 Df(x)=G(x)f'(x)-G'(x)f(x).
\end{equation}
For $t=|P|^{-2}$ this $G$ equals the spherical mean of
$|\sqrt{x}\omega-P|^q/|P|^q$. This follows from the spherical
power expansion in Section~S4.1 or by using
$\Delta |x|^\beta=\beta(\beta+d-2)|x|^{\beta-2}$
in the Taylor series at zero. For the identity map take $t=0$.

Let $m$ be any linear combination of evaluations and first
derivatives at finitely many points in $(0,1)$, allowing also
evaluation at zero. Use the notation
\begin{equation}
 W(x)=m^y F(x,y),\qquad Q(u)=m^y(u-y)_+^{s-1}.
\end{equation}
Thus $W(x)=\int_x^1(u-x)^{s-1}A(u)Q(u)\dd u$.
We claim that for $m\ne0$,
\begin{align}
 m(DW)&<0 &&\text{if there is no evaluation at zero},
 \label{diffuse-minus}\\
 m(xDW)&>0 &&\text{if }Q(1)=0.
 \label{diffuse-plus}
\end{align}
In the second line use $(xDW)(0)=0$. Indeed
$Q(u)=O(u^{s-1})$ near zero and direct integration gives
$W=O(1)$ and $W'=O(x^{h-1})$ there.

Here are the details of the estimates. Expand
\begin{equation}
 G(x)=1+B_1x-\sum_{n\ge2}C_n x^n,\qquad
 B_1=t h(s-1)/b\le1,\qquad C_n\ge0.
\end{equation}
The signs follow from $0<h<1$ and $1<s-1<2$.
With $\delta=a(1-h)/(1+2a)$,
\begin{equation}\label{diffuse-tail}
 \sum_{n\ge2}n(n-1)C_n\le B_1\delta,\quad
 \sum_{n\ge2}n^2 C_n\le2 B_1\delta,\quad
 G'\ge B_1(1-\delta).
\end{equation}
Indeed $G'(x)=B_1 H(tx)$,
$H(z)={}_2F_1(1-h,-a\,;b+1\,;z)$.
Indeed, for $U$ with beta law of parameters $1-h,b+h$, we have
\begin{align}
 \mathbb E(1-zU)^a
 &=\sum_{j\ge0}\frac{(-a)_j}{j!}z^j\frac{(1-h)_j}{(b+1)_j}=H(z),\\
 -H'(1)&=a\frac{\mathrm B(2-h,b+h+a-1)}{\mathrm B(1-h,b+h)}
 =\frac{a(1-h)}{b+h+a-1}H(1)\le\delta .
\end{align}
Here $b+h=s=2+a$ and $H(1)\le1$. Since $C_n\ge0$, the series for $-H'$ has nonnegative coefficients when $B_1>0$. Consequently,
\begin{align}
 \sum_{n\ge2}n(n-1)C_n&=-G''(1)=-t B_1 H'(t)\le B_1\delta,\\
 \sum_{n\ge2}n^2C_n&\le 2\sum_{n\ge2}n(n-1)C_n,\qquad
 G'(x)\ge B_1-\sum_{n\ge2}nC_n\ge B_1(1-\delta).
\end{align}
For $B_1=0$ the function $G$ is constant. This proves \eqref{diffuse-tail}.
In dimension three $\delta\le1/16$ since $h=1/2+a$.
In dimension four $\delta=a(1-a)/(1+2a)\le 7/50$,
as is seen by completing the square.

For a polynomial $f$ write
$Q_f(u)=m^y[f(y)(u-y)_+^{s-1}]$. Let $J_0$ be the identity and
$J_k f(u)=\int_0^u(u-v)^{k-1}f(v)\dd v/(k-1)!$ for $k\ge1$.
We use the identity
\begin{equation}\label{diffuse-product}
 Q_f=\sum_{k\ge0}(-1)^k\binom{s}{k}J_k(f^{(k)}Q).
\end{equation}
To check it, first take evaluation at $y$ and $f(v)=v^n$.
Expand $v^{n-k}$ about $y$ in the $k$th integral.
After division by $(u-y)^{s-1}$ for $u>y$, the coefficient of
$(u-y)^j y^{n-j}$ is
\begin{equation}
 \frac{n!}{(n-j)!}\sum_{k=0}^j(-1)^k\binom{s}{k}
                         \frac{(s)_{j-k}}{(j-k)!}.
\end{equation}
The sum is the $j$th coefficient of $(1-z)^s(1-z)^{-s}$.
Differentiation with respect to $y$ is permitted since $s>2$.
This proves \eqref{diffuse-product}.

For $w=1$ or $x$ put $f=wG$, $l=wG'$. Interchanging the
evaluation and differentiation operations with the integral
gives
\begin{equation}
 m(wDW)=-\int_0^1 A Q\big((Q_f)'+Q_l\big)\dd u .
\end{equation}
The worst behavior at a positive node $x_i$ is a constant times
$(u-x_i)_+^{s-3}$ on its right, which is integrable.
First use polynomial truncations of $G$. Applying
\eqref{diffuse-product} and integrating the $fQ'Q$ term gives
\begin{align}
 m(wDW)
 &=-\tfrac12 f(1)Q(1)^2+
 \int_0^1 A\left(-\frac{cf}{2u}+(s-\tfrac12)f'-l\right)Q^2\dd u
  +\int_0^1 AQ E\dd u ,\label{diffuse-form}\\
 E&=\sum_{k\ge1}(-1)^k J_k\left(
 \left[\binom{s}{k+1} f^{(k+1)}-
       \binom{s}{k} l^{(k)}\right]Q\right).
\end{align}
There is no term at zero in either stated case, since either
$Q$ vanishes near zero or $u A Q^2=O(u^h)$ there.

For $w=1$ a monomial $x^n$ of $G$, $n\ge2$, contributes to
$E$ an integral against $Q(v)$, $0<v<u$, with kernel bounded by
$3n(n-1)u^{n-2}$. Indeed
$|\binom{s}{k+1}-\binom{s}{k}|\le3$ for $k\ge1$,
and the sum after removing these coefficients and signs is
\begin{equation}
 n(n-1)\sum_{k=1}^{n-1}
  \binom{n-2}{k-1}v^{n-k-1}(u-v)^{k-1}=n(n-1)u^{n-2}.
\end{equation}
Neither of the lower two monomials contributes. For $w=x$
the constant contributes zero, while the linear term contributes
$-s a B_1 J_1 Q$. For $n\ge2$ the bound on the kernel is now
$2n^2 u^{n-1}$. Indeed the coefficient before
$J_k((x^n)^{(k)}Q)$, up to sign, is
\begin{equation}
 (n+1)\binom{s}{k+1}-n\binom{s}{k},
\end{equation}
of absolute value at most $2n$ for $1\le k\le n$.
For $k=1$ divide by $ns$ and use
$1/2\le(1+1/n)(s-1)/2\le9/8$.
For $k=2$ use $0\le (1+1/n)(s-2)/3\le1/4$ and
$\binom{s}{2}\le15/8$. For $k\ge3$ the absolute binomial
coefficients are at most $\binom{s}{3}\le5/16$.
Summing the remaining factors gives $nu^{n-1}$ by the binomial
formula. These bounds justify passage to $G$ in \eqref{diffuse-form}
and give
\begin{equation}
 |E|\le
 \begin{cases}
  3 B_1\delta J_1|Q|,& w=1,\\
  B_1(sa+4\delta) J_1|Q|,& w=x .
 \end{cases}
\end{equation}

Finally
\begin{equation}
 \int_0^1 A|Q|J_1|Q|\dd u
 \le\frac2c\int_0^1 u A Q^2\dd u.
\end{equation}
Indeed integrate $u^{-c-1}(J_1|Q|)^2$ by parts to bound its
integral by $2/c$ times the left side, then use Cauchy--Schwarz.
For $w=1$, $uG'\le G$ by concavity, so the coefficient of
$AQ^2$ in \eqref{diffuse-form} is at most
$-(1-h/2)G/u\le-1/2$. Since
$6B_1\delta/c\le 6(7/50)/(5/2)<1/2$ we get
\eqref{diffuse-minus}. For $w=x$ the coefficient is
\begin{equation}
 \tfrac h2G+(a+\tfrac12)uG'
 \ge \tfrac h2+(a+\tfrac12)uB_1(1-\delta).
\end{equation}
When $B_1>0$ use $h/(2B_1)\ge b/(2(1+a))$.
The coefficient dominates $2B_1(sa+4\delta)u/c$ strictly.
In dimension three it suffices to check
\begin{equation}
 \tfrac12+(a+\tfrac12)\tfrac{15}{16}
 >\tfrac45(\tfrac52 a+\tfrac14),
\end{equation}
and in dimension four it suffices to check
\begin{equation}
 \tfrac23+(a+\tfrac12)\tfrac{43}{50}
 >\tfrac23(\tfrac52 a+\tfrac{14}{25}).
\end{equation}
Both follow at the two endpoints of $[0,1/2]$.
The case $B_1=0$ is immediate. Since $Q$ cannot vanish identically
for $m\ne0$, by inspecting the interval just to the right of the
first nonzero node, this proves \eqref{diffuse-plus}.

\paragraph{A strictly positive test off the occupied radii}

Fix nodes $0<x_1<\cdots<x_n<1$. Consider all functionals $m$
as above on these nodes, without evaluation at zero, subject to
$m((1-y)^{s-1})=0$. This space has dimension $2n-1$.
The map into the $2n$ coordinates
$DW(x_i),(DW)'(x_i)$ becomes invertible on deleting any one
derivative coordinate. Indeed if all remaining coordinates
vanish, the left sides of \eqref{diffuse-minus} and
\eqref{diffuse-plus} are multiples of the same number by
the positive factors $1,x_i$, with $i$ the omitted index.
Thus $m=0$. There is a unique relation up to scale
\begin{equation}
 \tau(DW)=0,\qquad
 \tau(f)=\sum_i\big(u_i f'(x_i)+v_i f(x_i)\big),
\end{equation}
and every $u_i$ is nonzero. In particular there is a constant
$C$ such that
\begin{equation}
 P(y)=C(1-y)^{s-1}+\tau^x D_x F(x,y)
\end{equation}
vanishes together with its derivative at each node. This follows
since the annihilator of the constraint on $m$ is its span
in the space of values and first derivatives.

One has $C\ne0$. Otherwise pairing $P$ with $\tau$ contradicts
\eqref{diffuse-minus} for $m=\tau$.
Normalize $C=1$. Then $P(0)\ne0$. Otherwise choose
$m(f)=\tau(f(x)/x)+k f(0)$, with $k$ giving $Q(1)=0$.
We would have $0=m(P)=\tau(DW)=m(xDW)$, contrary to
\eqref{diffuse-plus}. Also $P$ cannot have a further double zero
in $(0,1)$, since this would give the same relation on the
enlarged set of nodes with one derivative coefficient zero.
Finally $P(y)/(1-y)^{s-1}\to1$ as $y\uparrow1$ by direct
integration, locally uniformly over the ordered nodes and $t$.

To determine signs it suffices to use $t=0$ and nodes
$x_i=\epsilon z_i$ for fixed distinct positive $z_i$ and
small $\epsilon$. We give the details of this reduction.
Let $K(r,R)$ denote the spherical power mean of Section~S4.1.
For bounded $x,y\ge0$,
\begin{equation}\label{diffuse-local}
 F(\epsilon x,\epsilon y)
 =\frac1h-c_0\epsilon^h K(\sqrt x,\sqrt y)+O(\epsilon),
 \qquad
 c_0=\frac{s-1}{h}\mathrm B(1-h,s-1).
\end{equation}
The error is smooth with the same bound through any fixed
number of derivatives. Indeed subtract $u^{2s-2}$ inside
the integral with weight $u^{-c}$ and extend the difference
to $u=\infty$. The part for $u>1$ has the stated error bound
by the convergent binomial expansion. Rescaling the extended
integral gives $\epsilon^h$ times
\begin{equation}
 J(x,y)=\int_0^\infty
 \big((u-x)_+^{s-1}(u-y)_+^{s-1}-u^{2s-2}\big)u^{-c}\dd u .
\end{equation}
For $x>0$, integration by parts gives
$J(x,0)=-c_0 x^h$. For $0<y<x$ put $v=x/u$ after
differentiation to get
\begin{equation}
 \partial_y J=-(s-1)x^{h-1}\mathrm B(1-h,s)
 {}_2F_1(1-h,2-s\,;b+1\,;y/x).
\end{equation}
This is the $y$ derivative of
$-c_0 x^h {}_2F_1(-h,1-s\,;b\,;y/x)$,
which gives \eqref{diffuse-local} by symmetry and continuity.

Use the finite-node test in Section~S4.1 in squared-radius coordinates.
In these coordinates it says that the linear combination
\begin{equation}
 1-\sum_i(U_i\partial_x^2+V_i\partial_x)
            K(\sqrt x,\sqrt y)\big|_{x=z_i}
\end{equation}
having double zeros at $z_i$ exists uniquely, has $U_i>0$,
and is positive elsewhere on $[0,\infty)$. The change of variables
only multiplies the leading derivative coefficients by positive
factors. The strict positivity at the large-radius endpoint in
Section~S4.1 permits normalization of the constant to one, and its
one-dimensional relation gives invertibility at fixed constant.
Therefore, by \eqref{diffuse-local} and continuity of matrix
inversion,
\begin{equation}
 c_0\epsilon^{h-2}u_i\longrightarrow U_i,\qquad
 c_0\epsilon^{h-1}v_i\longrightarrow V_i.
\end{equation}
Here the terms from the constant $1/h$ disappear by differentiation.
In particular all $u_i$ are positive. Also $P(\epsilon y)$ tends
uniformly on compact sets to the displayed test. On a fixed small
punctured neighborhood of every $z_i$ its second derivative in $y$
is positive for small $\epsilon$. Indeed the mixed derivative
$F_{xxyy}$ off the diagonal has a positive constant times the integral
\begin{equation}
 \int_{\max(x,y)}^1
 (u-x)^{s-3}(u-y)^{s-3}u^{-c}\dd u .
\end{equation}
It tends to positive infinity at the diagonal since $2s-6\le-1$.
The same is true for $J_{xxyy}$ with upper endpoint infinity,
while all terms of total order at most three stay bounded locally
at positive diagonal points. These facts follow directly by
differentiation in the integrals, using $s-3>-1$ and $2s-5>-1$
for the third derivatives. Thus the double zeros give strict
positivity off the nodes in these neighborhoods as well.

For $y\ge M\epsilon$ with $M>2\max_i z_i$, the bound
\begin{equation}
 \frac{|\partial_x^k F(\epsilon z_i,y)|}{(1-y)^{s-1}}
 \le C_k y^{h-k},\qquad k=1,2,
\end{equation}
follows by using $u-\epsilon z_i\ge u/2$ and
$(u-y)/(1-y)\le u$ in the integral. It gives strict positivity
on this last range by taking $M$ large. We have proved positivity
for the reference nodes.

The normalized coefficients vary continuously on the connected
parameter set of ordered nodes and $0\le t<1$. All $u_i$ remain
positive by nonvanishing. Near each node the second derivative
of $P$ still tends to positive infinity, locally uniformly in
parameters, since the coefficient of $F_{xxyy}$ there is
$u_i G(x_i)>0$. The endpoint observations and absence of an
additional double zero now give
\begin{equation}\label{diffuse-dual}
 P(y)>0 \quad(0\le y<1,\ y\notin\{x_1,\ldots,x_n\}).
\end{equation}
Indeed along a compact path the local estimates exclude loss
of positivity close to any node or endpoint. Elsewhere a first
loss would be an additional double zero.

\paragraph{Application to the law}

Use the inversion in Section~\ref{diffuse-ball-section} or the
identity map, writing $\widetilde V,\widetilde g$ for the
transformed objects. Let $x_i$ be the squared transformed radii,
and let $m$ now denote the image of $\widetilde g\restriction B$
in squared radius. By \eqref{diffuse-mom}, the negative part
on the nodes forces positive mass off the nodes. The negative
part is nonzero because each sphere is a component of the support
separated from the others and the exterior, and $\mu$ is a density.
As in the one-sphere argument, for the mean function $\widetilde v$
we have $D\widetilde v(x_i)=0$ at every node. By
\eqref{diffuse-radial}, \eqref{diffuse-mom} and \eqref{diffuse-dual},
\begin{equation}
 \sum_i u_i (D\widetilde v)'(x_i)=
 \frac{2}{|\mathbb S^{d-1}|4^s\Gamma(s)^2}\int P\dd m>0.
\end{equation}
The two derivatives of $F$ in its first variable can pass through
this integral. The second derivative on the positive diagonal is
continuous by the same estimates used above.
Thus $(D\widetilde v)'(x_i)>0$ for some $i$.

For clarity, let $c_i$ be the value of $V$ on the corresponding
original sphere and set $Z=\widetilde V-c_i\lambda^{-q}$,
using $\lambda=1$ for the identity. Write $\bar Z(x)=\int Z(\sqrt x\,\omega)\dd\tau(\omega)$ for its spherical mean. Since the mean of $\lambda^{-q}$ is a constant multiple of $G$, we have $D\bar Z=D\widetilde v$. Both $Z$ and $\nabla Z$ vanish on the transformed sphere. Thus
\begin{align}
 0<(D\widetilde v)'(x_i)
 &=G(x_i)\bar Z''(x_i)-G''(x_i)\bar Z(x_i)=G(x_i)\bar Z''(x_i),\\
 \int \Delta Z(\sqrt{x_i}\,\omega)\dd\tau(\omega)
 &=4x_i\bar Z''(x_i)+2d\bar Z'(x_i)
 =\frac{4x_i}{G(x_i)}(D\widetilde v)'(x_i)>0 .
\end{align}
In the second line we used $\partial_r=2r\partial_x$ for $x=r^2$.

We justify the second line without assuming the Hessian is continuous. For $R$ in a compact subinterval of $(0,\infty)$, the area of a cap cut out of $\partial B_R$ by a ball of radius $r<1$ is at most $Cr^{d-1}$. Splitting into annuli about $y$ gives
\begin{align}
 \int_{|R\omega-y|<r}|R\omega-y|^{q-2}\dd\tau(\omega)
 &\le C\sum_{j\ge0}(2^{-j-1}r)^{q-2}(2^{-j}r)^{d-1}
 \le C' r^{d+q-3}.
\end{align}
Since $d+q>3$, truncation and Fubini show that the mean of the integrated Laplacian is continuous in $R$. It agrees with the radial Laplacian of the mean in distributions, hence also on the sphere in question.
The same cap estimate on the original sphere shows that the
absolute inverse potentials are finite at area-almost every point.
In fact for all $0<q<2$
\begin{equation}
 \big||z+w|^q-|z|^q-q|z|^{q-2}z\cdot w\big|
 \le C_q|w|^2 |z|^{q-2}\quad(z\ne0).
\end{equation}
This follows by Taylor expansion for $2|w|\le |z|$ and direct
bounds otherwise. Dominated convergence thus gives the second-order
expansion with integrated Hessian, both before and after inversion.
Using the vanishing of the value and gradient of $V-c_i$,
and that $DT$ is $\lambda^2$ times an orthogonal map, gives
\begin{equation}
 \Delta Z(x)=\lambda(x)^{4-q}\mathcal L(T(x))
\end{equation}
at area-almost every point of this sphere, with traces interpreted
by these expansions. The positive mean gives strict positivity
of $\mathcal L$ somewhere on the original sphere. Lower
semicontinuity gives the desired open part and concludes the proof.

\section{Two inequalities for measures}
\subsection{A sharp inequality for radial test fields}\label{part9}

\noindent In the dilation test, how far can the weight depart from a
constant while retaining the sign for arbitrary differences of laws?
The force kernel in this part is
$F(x)=x|x|^{q-2}$ with value zero at zero, omitting the prefactor
$q$ used in the main text. Let $d\ge2$, $0<q<2$.
\subsubsection{Statement}
Put
\begin{equation}\label{range}
     u_-=\min\left(2-q,\frac{q}{d+q-1}\right),\qquad
     u_+=\min(2-q,q).
\end{equation}
Both numbers are positive for every fixed power.
For $u>-1$ set $B_u(x)=|x|^u x$ for $x\ne0$, $B_u(0)=0$, and
\begin{equation}
 L_u(x,y)=(B_u(x)-B_u(y))\cdot F(x-y),\qquad
 \mathcal T_u(w)=-\tfrac12\iint L_u(x,y)\dd w(x)\dd w(y).
\end{equation}
Use zero on the diagonal. In particular $\mathcal T_0(\rho-\mu)=\mathcal E_\mu(\rho)$.
\begin{theorem}\label[theorem]{thm:sharp}
For $u>-1$ the following two assertions are equivalent.
\begin{enumerate}
 \item $\mathcal T_u(w)\ge0$ for every finite linear combination of point
 masses with real coefficients of sum zero.
 \item $-u_-\le u\le u_+$.
\end{enumerate}
Within this interval the asserted inequality holds also for compactly
supported finite signed measures of mass zero.
\end{theorem}

The sharpness concerns the sign of this particular form. An exponent
excluded by Theorem~\ref{thm:sharp} is not thereby a counterexample
to convergence.
\subsubsection{The kernel in logarithmic polar coordinates}\label{sec:symbol}
First suppose
\begin{equation}\label{ab}
 a=(q-u)/2,\qquad b=(q+u)/2,\qquad 0<a,b<1.
\end{equation}
For $x=r\omega$, $y=R\theta$, with $r,R>0$ and unit directions, put
$t=\log(R/r)$, $c=\omega\cdot\theta$ and
\begin{equation}
 D(t,c)=(1-2e^t c+e^{2t})^{q/2},\qquad
 G(t,c)=e^{-bt}\big(1-q^{-1}(q-\partial_t)D(t,c)\big).
\end{equation}
Holding $R$ fixed, differentiate $|r\omega-R\theta|^q=r^qD(\log(R/r),c)$ with respect to $r$. For $x\ne y$ this gives
\begin{align}
 q\,\omega\cdot F(r\omega-R\theta)&=r^{q-1}(q-\partial_t)D(t,c),\\
 B_u(x)\cdot(F(x)-F(x-y))
 &=r^{q+u}\big(1-q^{-1}(q-\partial_t)D(t,c)\big).
\end{align}
Since $q+u=2b$ and $R=re^t$, we obtain
\begin{equation}\label{H}
 H_u(x,y):=B_u(x)\cdot(F(x)-F(x-y))=r^bR^bG(t,c).
\end{equation}
Define $G(0,1)=1$. If $G_e$ denotes the even part in $t$, then
\begin{equation}
 2r^bR^bG_e(t,c)=r^{2b}+R^{2b}-L_u(x,y).
\end{equation}
In particular $G_e$ is bounded continuous on the cylinder, including
at coincidence, by the Lipschitz bound for $B_u$ on compact annuli.
For $|t|\le1$ the bound on $G$ itself is
$C(1+(|t|+|\omega-\theta|)^{q-1})$ off coincidence. At $+\infty$
and $-\infty$ it is respectively $O(e^{-\min(b,1-a)t})$ and
$O(e^{(1-b)t})$. These estimates follow by the mean value theorem
for $F$ away from zero and by its homogeneity.

For a signed measure $w$ with compact support and zero total mass,
let $\lambda_b$ denote the pushforward of $|x|^b\dd w(x)$ off zero by
$x\mapsto(\log |x|,x/|x|)$. Then
\begin{equation}\label{repr}
 \mathcal T_u(w)=\iint G_e(t-v,\omega\cdot\theta)
                \dd\lambda_b(t,\omega)\dd\lambda_b(v,\theta).
\end{equation}
The two subtracted powers integrate to zero, and $G_e$ with its
weights gives zero at an argument equal to the origin. Conversely,
every compactly supported signed measure on the cylinder arises
this way by undoing the weight and balancing mass at the origin.

\begin{lemma}\label[lemma]{lem:mult}
Use the Fourier transform with phase $-it\xi$ and surface area measure
on the unit sphere. On a spherical harmonic of degree $n\ge0$, the
multiplier of $G$ is
\begin{equation}\label{mult}
 \begin{gathered}
 C_{d,q}(a-i\xi)
 \frac{\Gamma((n-b-i\xi)/2)\Gamma((n-a+i\xi)/2)}
 {\Gamma((n+d+a-i\xi)/2)\Gamma((n+d+b+i\xi)/2)},\\
 C_{d,q}=\frac{-\pi^{d/2}\Gamma((d+q)/2)}{q\Gamma(-q/2)}>0 .
 \end{gathered}
\end{equation}
The multiplier of $G_e$ is its real part.
\end{lemma}

\begin{proof}
We use the Mellin integral in \cite[Appendix~F]{SuppRSW}. We include the passage from that integral to \eqref{mult}, since we will need the formula for both orderings of $a,b$. Let $Y$ be a spherical harmonic of degree $n$ and write $w=-b-i\xi$. Set
\begin{equation}
 D_0(t,c)=D(t,c)-\mathbf1_{\{t<0\}}-e^{qt}\mathbf1_{\{t\ge0\}},
 \qquad A_Y=\int_{\Sp}Y(\theta)\dd\theta .
\end{equation}
At the two ends we have $D_0=O(e^t)$ as $t\to-\infty$ and $D_0=O(e^{(q-1)t})$ as $t\to\infty$, uniformly in $c$. Thus $-1<\Re w$ and $\Re(w+q)<1$ suffice for convergence. With surface area measure, the continued Mellin identity reads
\begin{align}
 &\int_{\R}\int_{\Sp}e^{wt}D_0(t,\omega\cdot\theta)Y(\theta)\dd\theta\dd t
 +\left(\frac1w-\frac1{w+q}\right)A_Y=M_n(w)Y(\omega),\notag\\
 &M_n(w)=\frac{\pi^{d/2}\Gamma((d+q)/2)}{\Gamma(-q/2)}
 \frac{\Gamma((n+w)/2)\Gamma((n-q-w)/2)}
 {\Gamma((n+d-w)/2)\Gamma((n+d+q+w)/2)} .
\end{align}
Here the rational terms are the continuations of the integrals of the two subtracted functions. The traces of the subtraction agree at $t=0$, so no point mass appears on differentiating. We have
\begin{equation}
 e^{bt}G(t,c)=\mathbf1_{\{t\ge0\}}-q^{-1}(q-\partial_t)D_0(t,c).
\end{equation}
The derivative is locally integrable even at coincidence since $q>0$. Integration by parts therefore gives
\begin{align}
 &\int_\R\int_{\Sp}e^{-it\xi}G(t,\omega\cdot\theta)Y(\theta)\dd\theta\dd t\notag\\
 &\quad=-\frac{A_Y}{w}
 -\frac{q+w}{q}\left(M_n(w)Y(\omega)-\left(\frac1w-\frac1{w+q}\right)A_Y\right)\notag\\
 &\quad=-\frac{q+w}{q}M_n(w)Y(\omega).
\end{align}
Substitution of $q+w=a-i\xi$ proves \eqref{mult}. Averaging the multipliers at $\xi$ and $-\xi$ gives its real part.
\end{proof}
\subsubsection{The sign and its sharp range}\label{sec:sign}
Fix $\xi>0$ and put $h(x)=\arctan(\xi/x)$ for $x>0$, with
$h(0)=\pi/2$. For $n\ge1$ a phase of \eqref{mult} by Euler's
product for $\Gamma$ is
\begin{equation}\label{phase}
 -h(a)+\sum_{j\ge0}\big[h(n+2j-b)-h(n+2j-a)
              -h(n+2j+d+a)+h(n+2j+d+b)\big].
\end{equation}
In fact the imaginary powers in the limit formula cancel, and the
terms displayed are the arguments of the linear factors. For $n=0$
use the recurrence to replace the prefactor by $4/(b+i\xi)$ and
the two numerator factors by $\Gamma((2-b-i\xi)/2)$ and
$\Gamma((2-a+i\xi)/2)$. The phase is then \eqref{phase} with
$-h(b)$ in front, $n=2$ in the first two summands and $n=0$ in
the last two.

For $b\ge a$ every summand in brackets is nonnegative, by monotonicity
of $-h'$ and equal lengths of the two intervals. For $n\ge1$ the
sum is bounded by $h(n-b)$, since the first intervals are disjoint.
For $n=0$ the corresponding bound is $h(2-b)$, using
$2-a\le d+a$. The phases are strictly between $-\pi/2$ and $\pi/2$.
This proves positivity in this range under \eqref{ab}.

When $a>b$, all the brackets change sign. We need a precise upper
bound on their absolute sum. Here is the elementary comparison which
will be used twice.

\begin{lemma}\label[lemma]{lem:angle}
Let $0<l<1/2$, $s>0$, $y>s+l$ and define
\begin{equation}
 C_s=|1-s^2|+l^2,\qquad
 J_s(t)=\arctan\frac{2sl\xi}{t^2+\xi^2-C_s}
                        \quad(t\ge\sqrt{C_s}).
\end{equation}
If $y-1\ge\sqrt{C_s}$, then
\begin{align}
 0&\le h(y-s-l)-h(y-s+l)-h(y+s-l)+h(y+s+l)\notag\\
  &\le J_s(y-1)-J_s(y+1).
\end{align}
\end{lemma}
\begin{proof}
Both differences are in $[0,\pi/2)$. The first claim follows from
the decrease of $-h'$. For the upper bound take tangents. Their
common numerator is $8sly\xi$, with respective denominators
\begin{align}
 D_1&=(y^2+\xi^2)^2+2(s^2+l^2)(\xi^2-y^2)+(s^2-l^2)^2,\\
 D_2&=(y^2+\xi^2)^2-2(1+C_s)y^2
                +2(1-C_s+2s^2l^2)\xi^2+(1-C_s)^2 .
\end{align}
For example the first difference of two $h$'s has tangent
$2l\xi/((y-s)^2+\xi^2-l^2)$. Both denominators are positive.
Subtraction gives
\begin{equation}
 D_1-D_2=
 \begin{cases}
    4(1-s^2)(y^2+l^2\xi^2),&s\le1,\\
    4(s^2-1)(1-l^2)(1+\xi^2),&s\ge1 .
 \end{cases}
\end{equation}
This proves the comparison.
\end{proof}

Suppose $a>b$ and $(a-b)(d+q-1)\le q$. Write
\begin{equation}
          l=(a-b)/2,\qquad s=(d+q-2)/2.
\end{equation}
Then $2sl\le b$ and $l<q/2\le s$. For $n=0$ the absolute sum in
the phase is the sum of the left side in Lemma~\ref{lem:angle}
with $y=1+d/2+2j$. In fact $y-s-l=2+2j-a$.
Here $C_s\le d^2/4$. For $s\le1$ this uses $l<s$, and for $s\ge1$
it uses $s<d/2$ and $l<1/2$. Thus telescoping gives an upper bound
\begin{equation}
 J_s(d/2)\le\arctan(2sl/\xi)\le\arctan(b/\xi)=\pi/2-h(b).
\end{equation}
For $n\ge1$ first separate the interval $[n-a,n-b]$ by shifting the
index in the first two terms of the sum. The absolute sum becomes
\begin{align}
 h(n-a)-h(n-b)+
 \sum_{j\ge0}\big[&h(n+2+2j-a)-h(n+2+2j-b)\notag\\
                   &-h(n+d+2j+b)+h(n+d+2j+a)\big].
\end{align}
All the remaining brackets are nonnegative. The first difference is
at most $\int_0^{2l}(-h'(x))\dd x$. The remaining sum is bounded by
$J_s(n+d/2)$ by applying the lemma with $y=n+1+d/2+2j$.
Since $(n+d/2)^2-C_s\ge1>a^2$, it is at most
\begin{equation}
      \frac{2sl\xi}{a^2+\xi^2}\le\int_{2l}^{a}(-h'(x))\dd x .
\end{equation}
We used $a-2l=b\ge2sl$. Thus the entire absolute sum is at most
$\pi/2-h(a)$. The multipliers have nonnegative real parts in all
cases, also at zero by continuity and at negative frequencies by
conjugation.

The quadratic form is nonnegative by Parseval first for smooth
compactly supported densities on the cylinder. The convolution
operator is bounded on $L^2$ by the absolute integrability estimates
of Section~\ref{sec:symbol} and the Schur test. Approximation by finite
sums of spherical harmonics therefore suffices. Bounded continuity
of $G_e$ extends the conclusion to finite signed measures by cutoff
and mollification. The parameter endpoints follow by continuity
on every finite sum of point masses, approximating $u$ by interior
parameters at fixed $q$. On each compact set the kernel $L_u$
is continuous including the diagonal. For $u<0$ use the global
$(1+u)$-H\"older bound on $B_u$ by homogeneity and the mean value
theorem, and $q+u>0$. This proves sufficiency in
Theorem~\ref{thm:sharp}.

\paragraph{Necessity}
For a symmetric kernel $L$ vanishing on the diagonal, nonpositivity
on the signed square of every zero-mass measure supported on
finitely many points implies that
\begin{equation}
                    K(x,y)=\tfrac12(L(x,0)+L(y,0)-L(x,y))
\end{equation}
is positive semidefinite. Indeed, for $w=\sum_i c_i\delta_{x_i}$ and $w_0=w-w(\R^d)\delta_0$,
\begin{equation}
 \sum_{i,j}c_ic_jK(x_i,x_j)
 =w(\R^d)\int L(x,0)\dd w(x)-\tfrac12\iint L\dd w^{\otimes2}
 =-\tfrac12\iint L\dd w_0^{\otimes2}\ge0 .
\end{equation}
Next fix a unit vector $e$ and put $x=e+\varepsilon X$, $y=e+\varepsilon Y$. Since $DB_u(e)=I+u\,e\otimes e$,
\begin{equation}
 \varepsilon^{-q} L_u(x,y)
 =\frac{B_u(e+\varepsilon X)-B_u(e+\varepsilon Y)}{\varepsilon}
 \cdot F(X-Y).
\end{equation}
Taking the limit for each pair of points of a finite configuration preserves the sign. The limiting kernel is
\begin{equation}
             (X-Y)\cdot A F(X-Y),\qquad A=I+u\, e\otimes e.
\end{equation}
For such a linear field the necessary inequality is
\begin{equation}\label{linear}
       (d+q)\lambda_{\min}(A)\ge\operatorname{tr}A .
\end{equation}
To see this, let $w$ be a real smooth compactly supported density of zero mass, $w_t=(e^{tA})_\# w$, and $\mathcal E(w)=\mathcal T_0(w)$. By homogeneity and differentiation under the integral,
\begin{equation}
 \left.\frac{\dd}{\dd t}\right|_{t=0}\mathcal E(w_t)
 =-\frac q2\iint (X-Y)\cdot A F(X-Y)\dd w(X)\dd w(Y)\ge0.
\end{equation}
The sign passes from discrete measures by approximating the two parts of $w$ separately on their common compact support, since the limiting kernel is continuous there. For our Fourier convention,
\begin{equation}\label{fourier}
 \mathcal E(w)=c_{d,q}\int|\widehat w(\zeta)|^2|\zeta|^{-d-q}\dd\zeta ,
 \qquad c_{d,q}>0 .
\end{equation}
This follows by integrating $1-\cos(x\cdot\zeta)$ against the weight and using cancellation of the mass. Since $A$ is symmetric, $\widehat w_t(\zeta)=\widehat w(e^{tA}\zeta)$. Changing variables in \eqref{fourier} gives
\begin{align}
 \mathcal E(w_t)&=c_{d,q}e^{-t\tr A}
 \int|\widehat w(\zeta)|^2|e^{-tA}\zeta|^{-d-q}\dd\zeta,\\
 \left.\frac{\dd}{\dd t}\right|_{t=0}\mathcal E(w_t)
 &=c_{d,q}\int\frac{|\widehat w(\zeta)|^2}{|\zeta|^{d+q}}
 \left((d+q)\frac{\zeta\cdot A\zeta}{|\zeta|^2}-\tr A\right)\dd\zeta .
\end{align}
Indeed, $\widehat w(\zeta)=O(|\zeta|)$ near zero and is rapidly decreasing at infinity, so the differentiated integral is absolutely convergent with a common majorant for $|t|\le1$.

If the expression in parentheses were negative in some direction, choose a nonzero smooth real even Fourier test supported in a small cone about that direction and its reflection, in $1<|\zeta|<2$. Its inverse transform $w$ is real, Schwartz and of mass zero. With $\chi_R$ a smooth cutoff increasing to one and $\varphi\in C_c^\infty$ of integral one, put
\begin{equation}
 w_R=\chi_R w-\varphi\int\chi_R w,\qquad
 \int(1+|x|^q)|w_R-w|(x)\dd x\longrightarrow0.
\end{equation}
The physical derivative for $w_R$ tends to that for $w$ since the kernel is bounded by $C(|X|^q+|Y|^q)$. The Fourier calculation for $w$ makes this limit strictly negative, a contradiction. Minimizing over directions gives \eqref{linear}. Since $\tr A=d+u$ and $\lambda_{\min}(A)=\min(1,1+u)$, we obtain
\begin{equation}
 u\le q\quad(u\ge0),\qquad (d+q-1)(-u)\le q\quad(u<0).
\end{equation}

Finally take $x=re$ and $y=e$, $r\to\infty$. For $u\ne0$,
\begin{equation}
 2K(re,e)=r^{q+u}+1-(r^{1+u}-1)(r-1)^{q-1}.
\end{equation}
If $|u|>2-q$ under the restrictions just proved, then $q>1$. Expanding $(1-1/r)^{q-1}$ gives
\begin{equation}
 2K(re,e)=(q-1)r^{q+u-1}+r^{q-1}+1+O(r^{q+u-2}+r^{q-2}).
\end{equation}
By positive semidefiniteness, $|K(re,e)|^2\le K(re,re)K(e,e)=r^{q+u}$. However, the excess of the leading exponent over $(q+u)/2$ is
\begin{equation}
 \begin{cases}
 q+u-1-(q+u)/2=(q+u-2)/2,&u>0,\\
 q-1-(q+u)/2=(q-u-2)/2,&u<0,
 \end{cases}
\end{equation}
strictly positive in either case. This contradicts the determinant inequality.
This proves Theorem~\ref{thm:sharp}.

\subsection{Static coercivity in the subunit range}
\label{sec:subunit-static-coercivity}

We give a second proof of the inverse-energy bound used in Section~2 of the main text, in a smaller range of powers but with a lower bound in terms of a triple integral. A weighted extension expresses the force pairing as a quadratic form; averaging in the center cancels its source term. In dimensions two and three,
it is expressed by a first-order square. In higher dimensions, a weighted
polyharmonic extension gives a positive Mellin multiplier. The
density-difference theorem of Chousionis, Prat, and Tolsa then supplies
the required coercivity.

\begin{lemma}[Subunit static coercivity]\label[lemma]{lem:subunit-static-coercivity}
Let $d\ge2$, $0<q<1$, $s=2-q$, and
\begin{equation}\label{eq:subunit-static-range}
 \max\{1,2s-2\}<b<s.
\end{equation}
For a probability density $\rho$ on $\R^d$, suppose that
\begin{equation}
 \bigl\||\cdot|^{-s}*\rho\bigr\|_{L^\infty}<\infty.
\end{equation}
Set $B_s(x)=x|x|^{-s}$ and define
\begin{align}
 I_b(\rho)&:=\iint|x-y|^{-b}\ud\rho(x)\ud\rho(y),\\
 J_b(\rho)&:=\frac12\iint\frac{x-y}{|x-y|^{b+2}}\cdot
 \bigl((B_s*\rho)(x)-(B_s*\rho)(y)\bigr)
 \ud\rho(x)\ud\rho(y),\label{eq:subunit-static-J}\\
 W_{b+s}(\rho)&:=\iiint
 \operatorname{diam}\{x,y,z\}^{-b-s}
 \ud\rho(x)\ud\rho(y)\ud\rho(z).
\end{align}
The field difference in \eqref{eq:subunit-static-J} is kept grouped.
There are positive constants depending only on $d,b,s$ such that
\begin{equation}\label{eq:subunit-static-conclusion}
 J_b(\rho)\ge c_{d,b,s}W_{b+s}(\rho)
 \ge c'_{d,b,s}I_b(\rho)^{1+s/b}.
\end{equation}
In particular, the conclusion applies whenever
$\rho\in\mathcal P(\R^d)\cap L^p(\R^d)$ and
$d/(d-s)<p\le\infty$.
\end{lemma}

We first prove the estimate for a nonnegative
$\rho\in C_c^\infty(\R^d)$ of mass one. The passage to the stated class
is given at the end of the proof. Throughout, put
\begin{equation}
 \delta=s-b,\qquad \kappa=\frac{s-b}{2},\qquad k=\frac{b+s}{2}.
\end{equation}
Thus $0<\kappa<1/2$ and $1<k<2\le d$. For $z\in\R^d$ let
\begin{equation}\label{eq:subunit-ball-functions}
 m_z(r):=\rho(B_r(z)),\qquad D_z(t):=e^{-kt}m_z(e^t),\qquad
 \mathcal W:=\int\|D_z\|_{L^2(\R)}^2\ud\rho(z).
\end{equation}
These quantities are finite for the smooth density under consideration:
$m_z(r)=O(r^d)$ at zero, uniformly in $z$, and $m_z(r)\le1$ at infinity.
Theorem~1.1 of \cite{ChousionisPratTolsa2016}, applied at the noninteger
exponent $k\in(1,2)$, gives
\begin{equation}\label{eq:subunit-CPT}
 \mathcal W\le C_{d,k}\int
 \|D_z(\cdot+\log2)-D_z\|_{L^2(\R)}^2\ud\rho(z).
\end{equation}
The integration over the centers against $\rho$ is part of this
inequality.

\subsubsection{Dimensions two and three}

Assume $d\in\{2,3\}$ and set
\begin{equation}
 \gamma=b+1-d\in(-1,1),\qquad
 w(x,y)=|y|^\gamma,\qquad
 h(x,y)=\int(|x-z|^2+y^2)^{-b/2}\ud\rho(z).
\end{equation}
We use the normalization
\begin{equation}\label{eq:subunit-spherical-constant}
 \mathcal A_\gamma:=\int_{\mathbb S^d}|\omega_y|^\gamma\ud\omega
 =\frac{2\pi^{d/2}\Gamma((\gamma+1)/2)}
 {\Gamma((d+1+\gamma)/2)},\qquad c=b\mathcal A_\gamma.
\end{equation}
The extension satisfies the weighted weak equation
\begin{equation}\label{eq:subunit-low-green}
 -\operatorname{div}(w\nabla h)=c\rho\,\delta_{\{y=0\}}.
\end{equation}
Indeed, $|X|^{-b}$ is weighted harmonic off the origin. On the two
sides of the source plane, the sum of its normal fluxes after
convolution is
\begin{equation}
 2b\varepsilon^{\gamma+1}
 \int(|x-z|^2+\varepsilon^2)^{-(b+2)/2}\rho(z)\ud z.
\end{equation}
The substitution $z=x+\varepsilon\zeta$ identifies an approximate
identity of total mass $b\mathcal A_\gamma$. Its defining integral is
finite because $b>d-2$. This proves \eqref{eq:subunit-low-green} with
the constant in \eqref{eq:subunit-spherical-constant}.

For $X\in\R^{d+1}$ write $r_z=|X-(z,0)|$ and
$e_z=(X-(z,0))/r_z$, and define
\begin{equation}
 u(X)=\int r_z^{1-s}e_z\ud\rho(z),\quad
 U(X)=\int r_z^{-s}\ud\rho(z),\quad
 T(X)=\int r_z^{-s}e_z\otimes e_z\ud\rho(z).
\end{equation}
Direct differentiation gives
\begin{equation}
 Du=U\operatorname{Id}-sT,\qquad
 \operatorname{div}(wu)=(b+2-s)wU.
\end{equation}
Testing \eqref{eq:subunit-low-green} against $u\cdot\nabla h$ and
integrating the term containing $D^2h$ by parts therefore yields
\begin{equation}\label{eq:subunit-low-stress}
 bcJ_b=-\frac\delta2\mathsf A+s\mathsf T,
\end{equation}
where
\begin{equation}
 \mathsf A:=\int_{\R^{d+1}}wU|\nabla h|^2\ud X,
 \qquad
 \mathsf T:=\int\!\int_{\R^{d+1}}
 wr_z^{-s}|\partial_{r_z}h|^2\ud X\ud\rho(z).
\end{equation}
More explicitly, the resulting bulk expression for $bcJ_b$ is
\begin{equation}
 \int\left(\frac12\operatorname{div}(wu)|\nabla h|^2
 -wDu:\nabla h\otimes\nabla h\right)\ud X,
\end{equation}
whose coefficient of $wU|\nabla h|^2$ is
$(b+2-s)/2-1=-\delta/2$.

Here and below the source-plane integration can first be carried out on
$|y|>\varepsilon$. Tangential derivatives of $h$ are bounded on compact
sets. If $\gamma\ge0$, then
$|h_y|\le C(1+|y|^{-\gamma})$; if $\gamma<0$, the full gradient is
bounded. Since $U$ is bounded and $u_y=yU$, the additional plane
boundary terms in the stress computation are
$O(\varepsilon^{1-|\gamma|})$. They tend to zero, while the normal
flux retained in \eqref{eq:subunit-low-green} gives the source pairing.
At infinity, $h=O(|X|^{-b})$, $\nabla h=O(|X|^{-b-1})$, and
$u=O(|X|^{1-s})$, so the outer boundary terms also vanish. On the
source plane, $\nabla_xh=-b(x|x|^{-b-2})*\rho$, with odd cancellation
when needed. Pair symmetrization identifies its pairing with $u$ with
the grouped integral in \eqref{eq:subunit-static-J}. Thus no ungrouped
singular integral is used in \eqref{eq:subunit-low-stress}.

Fix $z$ and put $f_z(X)=h(X)-h(z,0)$. Since, away from $(z,0)$,
\begin{equation}
 \operatorname{div}(w\nabla r_z^{-s})
 =s\delta wr_z^{-s-2},
\end{equation}
the test $r_z^{-s}f_z$ in \eqref{eq:subunit-low-green}, with inner and
outer radial cutoffs, gives
\begin{align}\label{eq:subunit-low-cancellation}
 \int wr_z^{-s}|\nabla h|^2\ud X
 &=c\int|x-z|^{-s}(h(x,0)-h(z,0))\ud\rho(x)\notag\\
 &\quad+\frac{s\delta}{2}\int wr_z^{-s-2}f_z^2\ud X.
\end{align}
We record the estimates which justify this pairing at the center. Set
$\alpha=2-b$ if $d=2$ and $\alpha=1$ if $d=3$. Uniformly for $z$ in
the compact source support and $0<r\le1$,
\begin{align}\label{eq:subunit-low-center}
 |f_z((z,0)+r\omega)|&\le Cr^\alpha,
 &|\partial_rf_z((z,0)+r\omega)|&\le Cr^{\alpha-1},\notag\\
 \int_{\mathbb S^d}|\omega_y|^\gamma
 |\nabla h((z,0)+r\omega)|^2\ud\omega
 &\le Cr^{2\alpha-2}.
\end{align}
For $d=2$, tangential derivatives are bounded and
$|h_y(x,y)|\le C|y|^{1-b}$. The factor $\omega_y$ in the radial
derivative gives the second pointwise estimate. In the last estimate
the possible singular angular factor is $|\omega_y|^{1-b}$, which is
integrable since $b<2$. Integrating the normal derivative gives the
first estimate. For $d=3$, all these estimates follow from boundedness
of the gradient and $\gamma>-1$.

The two inner boundary terms in
\eqref{eq:subunit-low-cancellation} are consequently
$O(\varepsilon^{2\alpha-\delta})$. Their exponents are $4-b-s>0$ in
dimension two and $2-(s-b)>0$ in dimension three. At infinity $f_z$
is bounded, and the squared-difference term has radial weight
$r^{-1-\delta}$. The source trace converges at the center because
$h(\cdot,0)$ is smooth and $h(x,0)-h(z,0)=O(|x-z|)$. These estimates
prove \eqref{eq:subunit-low-cancellation} as a convergent paired
identity. In particular, in dimension two they do not require the
singular test itself to have finite homogeneous first-order energy.

The source term in \eqref{eq:subunit-low-cancellation} vanishes after
integration in $z$ by exchanging $x$ and $z$. Thus, with
\begin{equation}
 \mathsf Q:=\int\!\int wr_z^{-s-2}f_z^2\ud X\ud\rho(z),
\end{equation}
we have $\mathsf A=s\delta\mathsf Q/2$. In weighted polar coordinates
about $(z,0)$, integration of the cross term gives
\begin{equation}
 \int_0^\infty r^{1-\delta}|\partial_rf|^2\ud r
 -\frac{\delta^2}{4}\int_0^\infty r^{-1-\delta}|f|^2\ud r
 =\int_0^\infty r^{1-\delta}
 \left|\partial_rf-\frac\delta{2r}f\right|^2\ud r.
\end{equation}
The endpoint term $r^{-\delta}f(r)^2$ vanishes by
\eqref{eq:subunit-low-center} and boundedness at infinity. Together
with \eqref{eq:subunit-low-stress}, this proves the identity
\begin{equation}\label{eq:subunit-low-square}
 J_b=\frac{s}{bc}\int\!\int_{\mathbb S^d}|\omega_y|^\gamma
 \int_0^\infty r^{1-\delta}
 \left|\partial_rf_z-\frac\delta{2r}f_z\right|^2
 \ud r\ud\omega\ud\rho(z).
\end{equation}

Let $H_z$ be the normalized weighted spherical mean of $h$ about $(z,0)$. We derive the flux formula in a form that also applies in higher dimensions. Suppose that $-\operatorname{div}(w\nabla V)=c\rho\,\delta_{\{y=0\}}$ and write $\overline V_z$ for the corresponding mean and $N=d+1+\gamma$. Given $\psi\in C_c^\infty((0,\infty))$, set
\begin{equation}
 \varphi(r)=\int_r^\infty\psi(v)\ud v,\qquad
 \overline V_z(r)=\frac1{\mathcal A_\gamma}
 \int_{\mathbb S^d} V((z,0)+r\omega)|\omega_y|^\gamma\ud\omega .
\end{equation}
The function $\varphi(r_z)$ is smooth, including at the center, since it is constant there. By the weak equation and Fubini's theorem,
\begin{align}
 -\mathcal A_\gamma\int_0^\infty r^{N-1}\overline V_z'(r)\psi(r)\ud r
 &=\int w\nabla V\cdot\nabla(\varphi(r_z))\ud X\notag\\
 &=c\int\varphi(|x-z|)\ud\rho(x)
 =c\int_0^\infty m_z(r)\psi(r)\ud r .
 \label{eq:weighted-radial-test}
\end{align}
The first equality follows by weighted polar coordinates, with the derivative of the mean understood weakly on compact subintervals of $(0,\infty)$. Since $\psi$ is arbitrary, the flux is determined without an additive constant.

Taking $V=h$ in \eqref{eq:subunit-low-green} gives $N=b+2$ and $c=b\mathcal A_\gamma$. Thus, using continuity at the center and $m_z(r)=O(r^d)$ there, we have
\begin{equation}
 H_z'(r)=-bm_z(r)r^{-b-1},\qquad
 H_z(r)-h(z,0)=-b\int_0^r m_z(v)v^{-b-1}\ud v.
\end{equation}
Putting $r=e^t$ and recalling $b+\kappa=k$, we obtain
\begin{align}
 r^{1-\kappa}\left(H_z'(r)-\frac{\kappa}{r}(H_z(r)-h(z,0))\right)
 &=-bD_z(t)+b\kappa r^{-\kappa}\int_0^r m_z(v)v^{-b-1}\ud v\notag\\
 &=-b\left(D_z(t)-\kappa\int_{-\infty}^t e^{-\kappa(t-u)}D_z(u)\ud u\right).
\end{align}
Jensen's inequality for the normalized angular measure in \eqref{eq:subunit-low-square}, together with $\ud t=\ud r/r$, $\delta=2\kappa$ and $sb^2\mathcal A_\gamma/(bc)=s$, now gives
\begin{equation}\label{eq:subunit-low-log-square}
 J_b\ge s\int\|D_z-\mathcal LD_z\|_{L^2(\R)}^2\ud\rho(z),
 \qquad
 (\mathcal LD)(t)=\kappa\int_{-\infty}^t e^{-\kappa(t-u)}D(u)\ud u.
\end{equation}
For Fourier transforms on this logarithmic line only, use
$\widehat g(\xi)=\int_\R e^{-it\xi}g(t)\ud t$, with Plancherel measure
$\ud\xi/(2\pi)$. The multiplier of $1-\mathcal L$ is
$i\xi/(\kappa+i\xi)$, and
$|1-e^{i\xi\log2}|\le\min\{2,|\xi|\log2\}$. Consequently,
\begin{equation}
 \|D(\cdot+\log2)-D\|_2^2
 \le\bigl(4+(\kappa\log2)^2\bigr)\|D-\mathcal LD\|_2^2.
\end{equation}
Combining this inequality with \eqref{eq:subunit-CPT} and
\eqref{eq:subunit-low-log-square} proves
\begin{equation}\label{eq:subunit-W-lower}
 J_b\ge c_{d,b,s}\mathcal W
\end{equation}
in dimensions two and three.

\subsubsection{The weighted extension in higher dimensions}

Assume $d\ge4$. Define
\begin{equation}
 m=\lfloor d/2\rfloor,\qquad
 \gamma=b+2m-1-d\in(-1,1),\qquad N=d+1+\gamma=b+2m,
\end{equation}
and retain $w=|y|^\gamma$ and
$h(X)=\int|X-(z,0)|^{-b}\ud\rho(z)$. On functions even in $y$, write
\begin{equation}
 \Delta_\gamma=\Delta_x+\partial_{yy}+\frac\gamma y\partial_y,
 \qquad A=-\Delta_\gamma.
\end{equation}
For radial powers,
\begin{equation}
 \Delta_\gamma r^{-a}=a(a+2-N)r^{-a-2}.
\end{equation}
It follows that, for $0\le j\le m-1$,
\begin{equation}\label{eq:subunit-iterated-potential}
 A^jh=a_j\int|X-(z,0)|^{-b-2j}\ud\rho(z),\qquad
 a_j=\prod_{i=0}^{j-1}(b+2i)(2m-2-2i),
\end{equation}
where the empty product equals one. The final weighted weak equation is
\begin{equation}\label{eq:subunit-high-green}
 wA^mh=c\rho\,\delta_{\{y=0\}},\qquad
 c=2^{m-1}(m-1)!\prod_{j=0}^{m-1}(b+2j)\mathcal A_\gamma,
\end{equation}
with $\mathcal A_\gamma$ defined by
\eqref{eq:subunit-spherical-constant}. For $j<m-1$,
$b+2j+2<d$, so $y^{-1}\partial_yA^jh$ is bounded on compact sets after
convolution. Its conormal flux is $O(|y|^{\gamma+1})$ and vanishes at
the plane. At the last step, $b+2m-2=N-2$, and the two normal fluxes
form an approximate identity of mass $(N-2)\mathcal A_\gamma$.
Multiplication by $a_{m-1}$ gives exactly the constant in
\eqref{eq:subunit-high-green}. There are no earlier source-plane terms.

The associated bilinear form is
\begin{equation}\label{eq:subunit-high-form}
 \mathcal E_m(u,v)=
 \begin{cases}
 \displaystyle\int w(A^{m/2}u)(A^{m/2}v)\ud X,&m\text{ even},\\[2mm]
 \displaystyle\int w\nabla A^{(m-1)/2}u\cdot
 \nabla A^{(m-1)/2}v\ud X,&m\text{ odd}.
 \end{cases}
\end{equation}
Equation \eqref{eq:subunit-high-green} means
$\mathcal E_m(h,\phi)=c\int\phi(x,0)\ud\rho(x)$ for smooth compactly
supported even tests. In particular, it does not divide a distribution
by $w$.

Fix $z$, write $r=|X-(z,0)|$, $f_z=h-h(z,0)$, and $E=r\partial_r$.
The two pairings we need are
\begin{equation}\label{eq:subunit-CQ-definition}
 C_z:=\mathcal E_m(h,r^{-s}f_z),\qquad
 Q_z:=-\mathcal E_m(h,r^{-s}Eh).
\end{equation}
Their domain and cutoff justifications are given below. Their source
traces are
\begin{align}\label{eq:subunit-CQ-traces}
 C_z&=c\int|x-z|^{-s}(h(x,0)-h(z,0))\ud\rho(x),\notag\\
 Q_z&=-c\int|x-z|^{1-s}\partial_rh(x,0)\ud\rho(x).
\end{align}
Antisymmetry in the first identity and pair symmetrization in the
second give
\begin{equation}\label{eq:subunit-CQ-average}
 \int C_z\ud\rho(z)=0,\qquad
 \int Q_z\ud\rho(z)=bcJ_b.
\end{equation}
In the second equality we used
$\nabla_xh=-b(x|x|^{-b-2})*\rho$ on the source plane.

\subsubsection{Angular decomposition and the paired form domain}

Let $L$ be the nonnegative angular part of $-\Delta_\gamma$ on
$\mathbb S^d$, in $L^2(|\omega_y|^\gamma\ud\omega)$ restricted to
functions even in $\omega_y$. Its eigenvalues are
\begin{equation}
 \lambda_\ell=\ell(\ell+N-2),\qquad \ell=0,1,\ldots.
\end{equation}
For completeness, this decomposition follows directly from weighted
harmonic polynomials. The operator $\Delta_\gamma$ preserves the
polynomials even in $y$, and for a homogeneous polynomial $P_\ell$ of
degree $\ell$,
\begin{equation}
 \Delta_\gamma(r^2P_\ell)
 =2(2\ell+N)P_\ell+r^2\Delta_\gamma P_\ell.
\end{equation}
Induction on the degree gives a decomposition into weighted harmonic
homogeneous polynomials multiplied by powers of $r^2$. Their
restrictions are angular eigenfunctions with the stated eigenvalues.
Weighted integration by parts gives orthogonality between different
eigenvalues; the normal flux of an even polynomial vanishes because
$\gamma>-1$. Even polynomial restrictions are dense in the even
continuous functions, and hence in the weighted $L^2$ space, by
Stone--Weierstrass and integrability of the weight. Choose a real
orthonormal basis $Y_{\ell,j}$ in these eigenspaces, with
$Y_0=\mathcal A_\gamma^{-1/2}$.

Expand $f_z$ in this basis and set
\begin{equation}
 f_z((z,0)+r\omega)=r^\kappa g_z(\log r,\omega),\qquad
 g_z(t,\omega)=\sum_{\ell,j}g_{z,\ell,j}(t)Y_{\ell,j}(\omega).
\end{equation}
We use the logarithmic Fourier convention specified above and the
spectral norms
\begin{equation}\label{eq:subunit-cylinder-norm}
 \|g\|_{\mathcal H^a}^2:=\sum_{\ell,j}\int_\R
 (1+\xi^2+\lambda_\ell)^a|\widehat g_{\ell,j}(\xi)|^2
 \frac{\ud\xi}{2\pi}.
\end{equation}
The actual function $g_z$ belongs to $\mathcal H^{m+1}$, uniformly for
$z$ in the compact source support. We give the estimates for this
assertion and for the weak tests, as both will be used in the spectral
calculation.

On bounded sets, tangential derivatives of $h$ can be transferred to
the smooth density. For a tangential multi-index $\beta$ and normal order $a$, we obtain for $0<|y|<1$ on any fixed bounded set
\begin{align}
 |\partial_y^a\partial_x^\beta h(x,y)|
 &\le C\int_{|u|\le R} (|u|^2+y^2)^{-(b+a)/2}\ud u\notag\\
 &\le C\left(|y|^{-b-a}\int_0^{|y|}r^{d-1}\ud r
 +\int_{|y|}^R r^{d-b-a-1}\ud r\right),
\end{align}
where $R>1$ is fixed using the compact support of $\rho$. Hence
\begin{equation}\label{eq:subunit-normal-regularity}
 |\partial_y^a\partial_x^\beta h(x,y)|
 \le
 \begin{cases}
 C_{a,\beta},&d-b-a>0,\\
 C_{a,\beta}(1+|y|^{d-b-a}),&d-b-a<0.
 \end{cases}
\end{equation}
There is no equality case since $1<b<2$. Derivatives through order
$m$ are bounded, since $b+m<d$. At order $m+1$ the possible normal
singularity is square integrable with the weight, because
\begin{equation}\label{eq:subunit-normal-integrability}
 \gamma+2(d-b-m-1)=d-b-3>-1.
\end{equation}
For $d=4$ the exponent is $1-b$, still strictly greater than $-1$.
In weighted derivatives one uses \eqref{eq:subunit-iterated-potential}
and the identities
\begin{equation}\label{eq:subunit-Euler-identities}
 A(af)=aAf-2a'\partial_rf-
 \left(a''+\frac{N-1}{r}a'\right)f,
 \qquad A^jE=(E+2j)A^j,
\end{equation}
for radial $a$. Thus the factors $y^{-1}$ in the differential
expression for $A$ do not introduce additional singularities.

For the angular estimates, the polar formula for $A$ reads
\begin{equation}
 L=r^2 A+E(E+N-2).
\end{equation}
For instance, since $L$ commutes with radial multipliers and $E$,
\begin{equation}
 L(r^{2j}A^j f_z)
 =r^{2j+2}A^{j+1}f_z
 +r^{2j} E(E+N-2)A^j f_z .
\end{equation}
Thus, by induction, $E^aL^k f_z$ is a sum of terms $r^{2j}P_j(E)A^jf_z$, $0\le j\le k$, with $\deg P_j\le a+2k-2j$. One angular gradient costs one more derivative and a factor $r$. For total order at most $m+1$, \eqref{eq:subunit-normal-regularity}--\eqref{eq:subunit-normal-integrability} apply to these terms. Indeed, by \eqref{eq:subunit-iterated-potential} the exponent $b$ is replaced by $b+2j$ when applying $A^j$, while the number of remaining derivatives is reduced by $2j$. In identifying the weak angular
derivatives, lower conormal fluxes vanish: a smooth even term has the
factor $|y|^{\gamma+1}$, and the first nonsmooth term of $A^jh$ has
conormal order $|y|^{2m-2j-2}$ for $j<m-1$. At the last odd order only
the first-order form of the last angular iterate is required. No next
normal flux is taken. Weighted integration by parts in the polynomial
basis therefore gives the corresponding powers of $\lambda_\ell$ in
\eqref{eq:subunit-cylinder-norm}; ordinary Plancherel gives the Euler
derivative factors.

These bounds are also integrable at both ends of the cylinder. Near
the center, $f_z=O(r)$, and all the required cylindrical derivatives
have angular weighted $L^2$ size $O(r^{1-\kappa})$. For terms containing
an iterated potential this follows by multiplying
\eqref{eq:subunit-iterated-potential} by its radial factor $r^{2j}$;
for the last normal derivative it follows from
\eqref{eq:subunit-normal-integrability}. At infinity the constant
subtraction contributes only to the zero harmonic, with size
$O(r^{-\kappa})$, while the potential and its cylindrical derivatives
are $O(r^{-b-\kappa})$. This proves $g_z\in\mathcal H^{m+1}$ and
justifies approximation by compact logarithmic cutoffs, finite angular
projections, and smooth functions of the logarithmic variable.

The continuity of the needed pairings can be seen explicitly. Put
$D=\partial_t$ and, for any real $a$, define
\begin{equation}
 T_r^a:=\prod_{j=0}^{r-1}
 \bigl[L-(D+a-2j)(D+a+N-2-2j)\bigr].
\end{equation}
For $m=2r$, the cylindrical form is
\begin{equation}
 \mathcal B(G,H)=\int_\R
 \langle T_r^\kappa G,T_r^{\kappa-s}H\rangle\ud t.
\end{equation}
For $m=2r+1$, with $a=\kappa-2r$, it is
\begin{align}
 \mathcal B(G,H)=\int_\R\bigl(&
 \langle(D+a)T_r^\kappa G,(D+a-s)T_r^{\kappa-s}H\rangle\notag\\
 &+\langle\nabla_{\mathbb S}T_r^\kappa G,
 \nabla_{\mathbb S}T_r^{\kappa-s}H\rangle\bigr)\ud t.
\end{align}
All inner products here use $|\omega_y|^\gamma\ud\omega$. The radial
powers cancel because $N+2\kappa-s-2m=0$. Each factor in the pairing
has differential order $m$, counting $L$ as order two. Cauchy--Schwarz
in the angular basis and logarithmic Fourier variable gives
\begin{equation}\label{eq:subunit-cylinder-form-continuity}
 |\mathcal B(G,H)|\le C\|G\|_{\mathcal H^m}\|H\|_{\mathcal H^m}.
\end{equation}
The desired pairings are
$C_z=\mathcal B(g_z,g_z)$ and
$Q_z=-\mathcal B(g_z,(D+\kappa)g_z)$. Thus
\eqref{eq:subunit-cylinder-form-continuity} and the verified
$\mathcal H^{m+1}$ membership suffice for their spectral expansion.

We next connect these forms to the weak source traces
\eqref{eq:subunit-CQ-traces}. Let $\chi_{\varepsilon,R}$ be a smooth
radial cutoff, equal to one on $2\varepsilon<r<R$ and zero on
$r<\varepsilon$ and $r>2R$, with the usual scaled derivative bounds,
and put $f_{\varepsilon,R}=\chi_{\varepsilon,R}f_z$. The second-slot
tests $r^{-s}f_{\varepsilon,R}$ and $r^{-s}Ef_{\varepsilon,R}$ converge
in the homogeneous form norm of \eqref{eq:subunit-high-form}. Their
squared errors are bounded by
\begin{equation}\label{eq:subunit-test-cutoff-error}
 C\varepsilon^{b+2-2s}+CR^{b-2s}.
\end{equation}
Indeed, denote by $\mathcal D_m$ the form derivative, i.e., $A^{m/2}$ for $m$ even and $\nabla A^{(m-1)/2}$ for $m$ odd. By $f_z=O(r)$, $Eh=O(r)$ and \eqref{eq:subunit-Euler-identities}, the weighted angular $L^2$ norm of $\mathcal D_m$ of either error is bounded by $Cr^{1-s-m}$ near zero and by $Cr^{-s-m}$ near infinity. These bounds include the terms where derivatives fall on the cutoff, since $|\partial_r^j\chi_{\varepsilon,R}|\le C_jr^{-j}$. Recalling $N=b+2m$, we obtain
\begin{align}
 \int_0^{2\varepsilon} r^{2(1-s-m)}r^{N-1}\ud r
 &=\frac{(2\varepsilon)^{b+2-2s}}{b+2-2s},&
 \int_R^\infty r^{-2(s+m)}r^{N-1}\ud r
 &=\frac{R^{b-2s}}{2s-b}.
\end{align}
Both tend to zero since $2s-2<b<s$. Similarly, $\mathcal D_m h$ is locally square integrable with weight $w$ by \eqref{eq:subunit-normal-regularity}, and
\begin{equation}
 \int_{r>R}|\mathcal D_m h|^2 w\ud X
 \le C\int_R^\infty r^{-2(b+m)}r^{N-1}\ud r
 =\frac Cb R^{-b}.
\end{equation}

In the first slot we remove the cutoff in the pairing itself. Denote either cutoff test in the second slot by $\varphi_{\varepsilon,R}$. On the set where $\chi_{\varepsilon,R}=1$, we have $\mathcal D_m(f_{\varepsilon,R}-h)=0$ since $f_z-h$ is constant. Where the cutoff vanishes identically, $\mathcal D_m\varphi_{\varepsilon,R}=0$. On the two transition annuli Cauchy--Schwarz in the angular variables gives
\begin{align}
 &\left|\int \mathcal D_m(f_{\varepsilon,R}-h)\cdot
             \mathcal D_m\varphi_{\varepsilon,R}\, w\ud X\right|\notag\\
 &\qquad\le C\varepsilon^{1-m}\varepsilon^{1-s-m}\varepsilon^N
      +C R^{-m} R^{-s-m} R^N
 = C\big(\varepsilon^{b+2-s}+R^{b-s}\big)\longrightarrow0 .
\end{align}
Here $\mathcal D_m(f_{\varepsilon,R}-h)$ is estimated by expanding
$(\chi_{\varepsilon,R}-1)f_z-h(z,0)$, with angular $L^2$ bounds $O(\varepsilon^{1-m})$ and $O(R^{-m})$, respectively. This pairing is essential, since the homogeneous energy of the cutoff constant alone can grow like $R^{N-2m}=R^b$.

On each fixed annulus the smooth spectral approximations converge locally in weighted $H^1$. To see the corresponding trace convergence, for $y>0$ write
\begin{align}
 |g(x,y)-g(x,0)|^2
 &\le\left(\int_0^y t^{-\gamma}\ud t\right)
       \left(\int_0^y |\partial_y g(x,t)|^2t^\gamma\ud t\right)\notag\\
 &=\frac{y^{1-\gamma}}{1-\gamma}
       \int_0^y |\partial_y g(x,t)|^2t^\gamma\ud t .
\end{align}
Using $|g(x,0)|^2\le2|g(x,y)|^2+2|g(x,y)-g(x,0)|^2$ and averaging over $0<y<\eta$ against $y^\gamma\ud y$, we obtain
\begin{equation}
 \int_K |g(x,0)|^2\ud x
 \le C_\gamma\int_{K\times(0,\eta)}
 \left(\eta^{-1-\gamma}|g|^2+\eta^{1-\gamma}|\partial_y g|^2\right)w\ud X
\end{equation}
whenever $K\times[0,\eta]$ lies in the annulus. Applying this to differences gives local convergence in $L^2$ on $y=0$. The weak equation therefore gives the stated ordinary
source traces for the annular tests. At the center the source
integrands are $O(|x-z|^{1-s})$, integrable against the smooth density.
At infinity the source is compactly supported. Passing first through
the smooth approximation and then removing the inner and outer
cutoffs proves \eqref{eq:subunit-CQ-traces}, with bounds uniform for
$z$ in the source support. It also proves the equalities between these
source pairings and the cylindrical forms.

\subsubsection{The Mellin multiplier and its sign}

For a finite angular expansion with compact logarithmic support,
repeated radial application of $A$ gives the polynomial
\begin{equation}\label{eq:subunit-Mellin-polynomial}
 P_{m,\ell}(D)=\prod_{j=0}^{m-1}
 \bigl[(\ell+2j-\kappa)(\ell+2j+s-\kappa)-D^2-sD\bigr].
\end{equation}
Indeed, before rearranging the linear factors it is
\begin{equation}
 (-1)^m\prod_{j=0}^{m-1}
 \bigl[(D+\kappa-2j)(D+\kappa+N-2-2j)
 -\ell(\ell+N-2)\bigr].
\end{equation}
To see the factorization, apply
\begin{equation}
 z(z+N-2)-\ell(\ell+N-2)=(z-\ell)(z+\ell+N-2)
\end{equation}
with $z=D+\kappa-2j$. Absorb the minus sign into the first factor and replace $j$ by $m-1-j$ in the product of the second factors. Since $N=b+2m$ and $b+2\kappa=s$, the result is
\begin{align}
 &\prod_{j=0}^{m-1}(\ell+2j-\kappa-D)(D+\kappa+\ell+N-2-2(m-1-j))\notag\\
 &\qquad=\prod_{j=0}^{m-1}(\ell+2j-\kappa-D)(\ell+2j+s-\kappa+D),
\end{align}
which gives \eqref{eq:subunit-Mellin-polynomial}. Set
\begin{equation}\label{eq:subunit-Mellin-symbol}
 p_{m,\ell}(\xi):=P_{m,\ell}(i\xi)
 =\prod_{j=0}^{m-1}(a_{\ell,j}-i\xi)(a_{\ell,j}+s+i\xi),
 \qquad a_{\ell,j}=\ell+2j-\kappa.
\end{equation}
Plancherel yields
\begin{align}
 C_z&=\sum_{\ell,j}\int_\R\operatorname{Re}p_{m,\ell}(\xi)
 |\widehat g_{z,\ell,j}(\xi)|^2\frac{\ud\xi}{2\pi},\\
 Q_z&=-\sum_{\ell,j}\int_\R
 \operatorname{Re}\bigl[(\kappa-i\xi)p_{m,\ell}(\xi)\bigr]
 |\widehat g_{z,\ell,j}(\xi)|^2\frac{\ud\xi}{2\pi}.
\end{align}
The preceding form-domain argument extends both identities to the actual potential. Writing $p_{m,\ell}=u+iv$ at a given frequency, the integrand for $Q_z+\kappa C_z$ has coefficient
\begin{equation}
 -\operatorname{Re}((\kappa-i\xi)(u+iv))+\kappa u
 =-(\kappa u+\xi v)+\kappa u=-\xi v.
\end{equation}
Consequently, by \eqref{eq:subunit-CQ-average},
\begin{equation}\label{eq:subunit-Mellin-identity}
 bcJ_b=\int\sum_{\ell,j}\int_\R
 [-\xi\operatorname{Im}p_{m,\ell}(\xi)]
 |\widehat g_{z,\ell,j}(\xi)|^2
 \frac{\ud\xi}{2\pi}\ud\rho(z).
\end{equation}

We claim that
\begin{equation}\label{eq:subunit-Mellin-positive}
 -\xi\operatorname{Im}p_{m,\ell}(\xi)>0
 \qquad\text{for every }\xi\ne0\text{ and }\ell\ge0.
\end{equation}
It suffices to consider $\xi>0$. For $\ell\ge1$, all $a_{\ell,j}$
are positive. The argument of the $j$th factor in
\eqref{eq:subunit-Mellin-symbol} is
\begin{equation}
 -\int_{a_{\ell,j}}^{a_{\ell,j}+s}
 \frac{\xi}{u^2+\xi^2}\ud u.
\end{equation}
These intervals are disjoint, since successive left endpoints differ
by $2>s$. Their total integral lies strictly between zero and
$\int_0^\infty\xi(u^2+\xi^2)^{-1}\ud u=\pi/2$. Hence the product
has argument in $(-\pi/2,0)$.

For $\ell=0$, the first factor has argument
\begin{equation}
 -\pi+\arctan(\xi/\kappa)+\arctan(\xi/k).
\end{equation}
The remaining factors subtract a positive quantity bounded above by
\begin{equation}
 \int_{2-\kappa}^\infty\frac{\xi}{u^2+\xi^2}\ud u
 =\arctan\frac{\xi}{2-\kappa}
 <\arctan\frac{\xi}{k},
\end{equation}
because $k=s-\kappa<2-\kappa$. The total argument is therefore in
$(-\pi,0)$. This proves \eqref{eq:subunit-Mellin-positive}; the case
$\xi<0$ follows by complex conjugation.

We also need the behavior of the zero mode at the origin. The value
$p_{m,0}(0)$ is negative, and the derivative at zero of the preceding
choice of argument is
\begin{equation}
 \frac1\kappa+\frac1k-
 \sum_{j=1}^{m-1}\left(\frac1{2j-\kappa}
 -\frac1{2j+s-\kappa}\right)>0.
\end{equation}
Indeed, by disjointness,
\begin{equation}
 \sum_{j=1}^{m-1}\int_{2j-\kappa}^{2j+s-\kappa}\frac{\ud u}{u^2}
 \le\int_{2-\kappa}^\infty\frac{\ud u}{u^2}
 =\frac1{2-\kappa}<\frac1k.
\end{equation}
Denote the displayed positive derivative of the argument by $A$. Since the argument equals $-\pi+A\xi+o(\xi)$ as $\xi\downarrow0$, we find
\begin{equation}
 -\xi\operatorname{Im}p_{m,0}(\xi)
 =-\xi|p_{m,0}(\xi)|\sin(-\pi+A\xi+o(\xi))
 =|p_{m,0}(0)|A\xi^2+o(\xi^2).
\end{equation}
Conjugation gives the same expansion from the left.

\subsubsection{The zero mode and the density-difference estimate}

Let $H_z$ again denote the normalized weighted spherical mean. In
terms of the normalized constant harmonic,
\begin{equation}
 H_z(r)=h(z,0)+\mathcal A_\gamma^{-1/2}r^\kappa g_{z,0}(\log r).
\end{equation}
Write $A_r=-\partial_r^2-(N-1)r^{-1}\partial_r$ for the restriction of $A$ to radial functions. The weighted spherical mean of $A^{m-1}h$ equals $A_r^{m-1}H_z$ in distributions on $(0,\infty)$. Indeed, for $\varphi\in C_c^\infty((0,\infty))$ and $0\le j<m-1$, the vanishing conormal fluxes in the proof of \eqref{eq:subunit-high-green} give
\begin{equation}
 \int w(A^{j+1}h)\varphi(r_z)\ud X
 =\int w(A^jh)(A_r\varphi)(r_z)\ud X .
\end{equation}
Apply weighted polar coordinates and iterate, using the symmetry of $A_r$ for $r^{N-1}\ud r$. By \eqref{eq:subunit-iterated-potential}, $A^{m-1}h$ is the convolution of a constant multiple of $|X|^{2-N}$ with the density on the plane. Its gradient is locally integrable against $w\ud X$ since $r^{1-N}r^{N-1}=1$. We may therefore apply \eqref{eq:weighted-radial-test} to $V=A^{m-1}h$ in \eqref{eq:subunit-high-green}, obtaining
\begin{equation}\label{eq:subunit-high-Gauss}
 cm_z(r)=-\mathcal A_\gamma r^{N-1}
 \partial_r(A_r^{m-1}H_z)(r).
\end{equation}

For $t=\log r$ and $D=\partial_t$, we have
\begin{equation}
 A_r(r^\alpha g(t))=-r^{\alpha-2}(D+\alpha)(D+\alpha+N-2)g(t).
\end{equation}
Since $m\ge2$, the constant $h(z,0)$ is killed by the first application of $A_r$. Restricting $T_{m-1}^{\kappa}$ to the constant harmonic, i.e., setting $L=0$ in the product defining it, we find
\begin{align}
 A_r^{m-1}H_z
 &=\mathcal A_\gamma^{-1/2}r^{\kappa-2m+2}T_{m-1}^{\kappa}g_{z,0},\\
 cm_z(r)
 &=-\sqrt{\mathcal A_\gamma}\,r^{N+\kappa-2m}
 (D+\kappa-2m+2)T_{m-1}^{\kappa}g_{z,0}.
\end{align}
In particular, we keep $N$ fixed in all $m-1$ applications of the radial operator. Since $N+\kappa-2m=b+\kappa=k$, the last two factors of the unrearranged product in \eqref{eq:subunit-Mellin-polynomial} give
\begin{equation}
 P_{m,0}(D)=-(D+\kappa-2m+2)(D+k)T_{m-1}^{\kappa}.
\end{equation}
Multiplying the flux identity by $r^{-k}$ and using \eqref{eq:subunit-ball-functions}, we conclude that
\begin{equation}\label{eq:subunit-zero-mode-mass}
 D_z=\frac{\sqrt{\mathcal A_\gamma}}c
 \frac{P_{m,0}(\partial_t)}{\partial_t+k}g_{z,0}.
\end{equation}
The quotient is a polynomial, so no inverse of a first-order operator is needed. For $m=1$ this formula reduces to
$D_z=-(b\sqrt{\mathcal A_\gamma})^{-1}(\partial_t+\kappa)g_{z,0}$,
as in the first-order flux calculation.

Discard the nonconstant angular modes in
\eqref{eq:subunit-Mellin-identity}, using
\eqref{eq:subunit-Mellin-positive}, and apply
\eqref{eq:subunit-zero-mode-mass}. This gives
\begin{equation}\label{eq:subunit-mass-multiplier-bound}
 J_b\ge\frac{c}{b\mathcal A_\gamma}\int\!\int_\R
 M_m(\xi)|\widehat D_z(\xi)|^2
 \frac{\ud\xi}{2\pi}\ud\rho(z),
\end{equation}
where
\begin{equation}\label{eq:subunit-mass-multiplier}
 M_m(\xi)=
 \frac{[-\xi\operatorname{Im}p_{m,0}(\xi)](k^2+\xi^2)}
 {|p_{m,0}(\xi)|^2}.
\end{equation}
The denominator has no real zeros. This multiplier is positive away
from zero and is a positive constant times $\xi^2+o(\xi^2)$ at zero.
Its behavior at infinity, obtained by expanding
\eqref{eq:subunit-Mellin-symbol}, is
$M_m(\xi)\sim ms|\xi|^{2-2m}$. For $m\ge2$, a compact-frequency
comparison will therefore be combined with a separate tail estimate.

Monotonicity of $m_z$ gives, for $h\ge0$,
\begin{equation}
 D_z(t+h)\ge e^{-kh}D_z(t).
\end{equation}
Since $D_z\ge0$ and translations preserve its $L^2$ norm,
\begin{equation}
 \|D_z(\cdot+h)-D_z\|_2^2
 \le2(1-e^{-kh})\|D_z\|_2^2\le2kh\|D_z\|_2^2.
\end{equation}
Average this inequality with measure $R\ud h$ on $0<h<1/R$.
The Fourier multiplier of the left-hand side is
$2-2\sin(\xi/R)/(\xi/R)$, which is at least
$c_0:=2(1-\sin1)>0$ for $|\xi|\ge R$. Hence
\begin{equation}\label{eq:subunit-high-frequency-tail}
 \int_{|\xi|\ge R}|\widehat D_z(\xi)|^2\frac{\ud\xi}{2\pi}
 \le\frac{k}{c_0R}\|D_z\|_2^2.
\end{equation}
Choose $R>8C_{d,k}k/c_0$. In \eqref{eq:subunit-CPT}, split the
Fourier integral at $R$. The contribution of $|\xi|\ge R$ is at most
$\mathcal W/2$, by \eqref{eq:subunit-high-frequency-tail} and
$|1-e^{i\xi\log2}|^2\le4$. On the remaining interval,
\begin{equation}
 L_R:=\sup_{|\xi|\le R}
 \frac{|1-e^{i\xi\log2}|^2}{M_m(\xi)}<\infty,
\end{equation}
where the ratio at zero is defined by its finite limit. Absorbing the
outer part and applying \eqref{eq:subunit-mass-multiplier-bound} gives
\begin{equation}
 \mathcal W\le2C_{d,k}L_R\frac{b\mathcal A_\gamma}{c}J_b.
\end{equation}
This proves \eqref{eq:subunit-W-lower} also for every $d\ge4$.

\subsubsection{Interpolation and approximation of the density}

To pass from \eqref{eq:subunit-W-lower} to the stated energies, put
$L(x,y,z)=\max\{|x-z|,|y-z|\}$. Layer cake and Tonelli's theorem give
\begin{equation}
 2k\mathcal W=\iiint L(x,y,z)^{-2k}
 \ud\rho(x)\ud\rho(y)\ud\rho(z).
\end{equation}
Since $L\le\operatorname{diam}\{x,y,z\}\le2L$,
\begin{equation}\label{eq:subunit-diameter-comparison}
 2^{-2k}(2k\mathcal W)\le W_{b+s}(\rho)\le2k\mathcal W.
\end{equation}
The first inequality in \eqref{eq:subunit-static-conclusion} follows.
For every $R>0$, layer cake and Cauchy--Schwarz yield
\begin{align}
 I_b(\rho)
 &=b\int\!\int_0^\infty m_z(r)r^{-b}\frac{\ud r}{r}\ud\rho(z)\notag\\
 &\le R^{-b}+\frac{b}{\sqrt{s-b}}
 \mathcal W^{1/2}R^{(s-b)/2}.
\end{align}
Indeed, the part $r\ge R$ is at most $b\int_R^\infty r^{-b-1}\ud r=R^{-b}$. Since $2k-2b=s-b>0$, Cauchy--Schwarz on the remaining region gives
\begin{align}
 b\int\int_0^R m_z(r)r^{-k}r^{k-b}\frac{\ud r}r\ud\rho(z)
 &\le b\left(\int\int_0^R m_z(r)^2r^{-2k}\frac{\ud r}r\ud\rho(z)\right)^{1/2}
 \left(\int_0^R r^{s-b}\frac{\ud r}r\right)^{1/2}\notag\\
 &\le \frac b{\sqrt{s-b}}\mathcal W^{1/2}R^{(s-b)/2}.
\end{align}
By \eqref{eq:subunit-diameter-comparison}, $\mathcal W\le 2^{2k}W_{b+s}(\rho)/(2k)$. Taking $R=W_{b+s}(\rho)^{-1/(2k)}$ makes $R^{-b}=W_{b+s}(\rho)^{b/(2k)}$ and $W_{b+s}(\rho)^{1/2}R^{(s-b)/2}=W_{b+s}(\rho)^{b/(2k)}$. We conclude that
\begin{equation}
 I_b(\rho)\le
 \left(1+\frac{b2^k}{\sqrt{2k(s-b)}}\right)
 W_{b+s}(\rho)^{b/(2k)}.
\end{equation}
The case of infinite $W_{b+s}$ is immediate; a probability has
$W_{b+s}>0$. Rearrangement proves the second inequality in
\eqref{eq:subunit-static-conclusion}, since $2k/b=1+s/b$.

Finally let $\rho$ be a probability density with
$M:=\||\cdot|^{-s}*\rho\|_\infty<\infty$. Smooth cutoff, normalization,
and convolution with nonnegative compactly supported probability
mollifiers give nonnegative $\rho_n\in C_c^\infty$ of mass one such
that
\begin{equation}
 \rho_n\to\rho\quad\text{in }L^1,\qquad
 \sup_n\||\cdot|^{-s}*\rho_n\|_\infty\le2M.
\end{equation}
Indeed, if $0\le\chi_n\le1$ are smooth compactly supported cutoffs increasing to one and $\varphi_n$ is a smooth compactly supported nonnegative approximate identity of mass one, we may take
\begin{equation}
 \rho_n=\frac{\varphi_n*(\chi_n\rho)}{\int\chi_n\ud\rho},
 \qquad |\cdot|^{-s}*\rho_n\le 2\varphi_n*(|\cdot|^{-s}*\rho)\le2M
\end{equation}
after discarding finitely many indices. The estimate $|DB_s(x)|\le C_s|x|^{-s}$ gives a common Lipschitz constant for the fields. For $\varepsilon>0$,
\begin{align}
 |B_s*(\rho_n-\rho)(x)|
 &\le\varepsilon\int_{|x-y|<\varepsilon}|x-y|^{-s}\ud(\rho_n+\rho)(y)
 +\varepsilon^{1-s}\|\rho_n-\rho\|_1\notag\\
 &\le3M\varepsilon+\varepsilon^{1-s}\|\rho_n-\rho\|_1 .
\end{align}
Letting $n\to\infty$ and then $\varepsilon\downarrow0$ proves uniform convergence.

The grouped integrands defining $J_b$ are bounded in absolute value
by $CM|x-y|^{-b}$. Moreover, uniformly in $n$,
\begin{equation}
 \iint_{|x-y|<\varepsilon}|x-y|^{-b}
 \ud\rho_n(x)\ud\rho_n(y)
 \le2M\varepsilon^{s-b},
\end{equation}
and the same bound holds for $\rho$ with $M$ in place of $2M$.
At a fixed smooth pair cutoff, the fields converge uniformly and the
product measures converge in total variation. Passing first to the
limit in $n$ and then removing the pair cutoff proves
\begin{equation}
 J_b(\rho_n)\to J_b(\rho),\qquad I_b(\rho_n)\to I_b(\rho).
\end{equation}
Lower semicontinuity of the nonnegative extended diameter kernel gives
\begin{equation}
 W_{b+s}(\rho)\le\liminf_{n\to\infty}W_{b+s}(\rho_n).
\end{equation}
Thus both inequalities
in \eqref{eq:subunit-static-conclusion} pass to $\rho$. Finally,
$p>d/(d-s)$ gives bounded $|\cdot|^{-s}*\rho$ by H\"older's inequality
on the unit ball and the mass bound outside it. This completes the
proof of \Cref{lem:subunit-static-coercivity}.

\section{Further estimates along the flow}
\subsection{Separation of quantiles on the line}
Let $d=1$, $1<q<2$, and let $\rho_0,\mu$ be probability densities with finite second moments belonging to $L^p(\R)$, $p>1/(q-1)$. We write $\Phi_t$ for the characteristic flow from time zero.
Put
\begin{equation}
 f(x):=-K'(x)=q\operatorname{sgn}(x)|x|^{q-1},
 \qquad A(x):=(f*\mu)(x).
\end{equation}
The function $f$ is increasing and satisfies
\begin{equation}\label{eq:oned-force-holder}
 |f(x)-f(y)|\le q2^{2-q}|x-y|^{q-1}.
\end{equation}
Moreover, the target force belongs to $C^1(\R)$, with
\begin{equation}\label{eq:oned-target-derivative}
 A'(x)=q(q-1)\int|x-y|^{q-2}\ud\mu(y),
 \qquad 0<L:=\|A'\|_{L^\infty}<\infty.
\end{equation}
Indeed, if $p_*$ is the conjugate exponent of $p$, then
$(2-q)p_*<1$. In particular
\begin{align}
 \int_{\R}|x-y|^{q-2}\ud\mu(y)
 &\le 1+\|\mu\|_p\left(2\int_0^1r^{-(2-q)p_*}\ud r\right)^{1/p_*}\notag\\
 &=1+\|\mu\|_p\left(\frac{2}{1-(2-q)p_*}\right)^{1/p_*}.
\end{align}
The kernel cut off smoothly near the origin belongs locally to $L^{p_*}$ and its part away from zero is bounded and uniformly continuous. H\"older's inequality and continuity of translations of the compactly supported part in $L^{p_*}$ show that the convolution is continuous,
also when $p=\infty$ and $p_*=1$. Since the distributional derivative of
the continuous function $f$ is $q(q-1)|x|^{q-2}$, this proves
\eqref{eq:oned-target-derivative} at every point.

Let $X(t,a)$, $0<a<1$, denote the quantile function of $\rho_t$.
The characteristic representation from \cite[Theorem~1.2]{SuppRSW} and the order
preservation of one-dimensional Lipschitz flows give
\begin{equation}
 X(t,a)=\Phi_t(X(0,a)),\qquad
 \partial_tX(t,a)=(f*\rho_t-A)(X(t,a)).
\end{equation}
Every finite-time density is atomless. Consequently, for $0<a<b<1$,
$X(t,a)<X(t,b)$ and
$\rho_t([X(t,a),X(t,b)])=b-a$. No strict positivity of the density is
needed for these identities.

For $x<y$ and $z\in[x,y]$, the inequality
$u^{q-1}+v^{q-1}\ge(u+v)^{q-1}$ gives
\begin{equation}
 f(y-z)-f(x-z)\ge q(y-x)^{q-1}.
\end{equation}
For $z\notin[x,y]$, this difference is nonnegative. Therefore
\begin{equation}
 (f*\rho_t)(y)-(f*\rho_t)(x)
 \ge q\rho_t([x,y])(y-x)^{q-1}.
\end{equation}
Writing $\Delta(t)=X(t,b)-X(t,a)$, we obtain, for almost every $t$,
\begin{equation}
 \Delta'(t)\ge q(b-a)\Delta(t)^{q-1}-L\Delta(t).
\end{equation}
On each finite interval $\Delta$ is absolutely continuous and bounded away from zero. Hence
\begin{align}
 \frac{\dd}{\dd t}\left(e^{(2-q)Lt}\Delta(t)^{2-q}\right)
 &=(2-q)e^{(2-q)Lt}\Delta(t)^{1-q}\big(\Delta'(t)+L\Delta(t)\big)\notag\\
 &\ge(2-q)q(b-a)e^{(2-q)Lt}.
\end{align}
Integrating and dividing by $e^{(2-q)Lt}$ gives
\begin{equation}\label{eq:oned-quantile-separation}
 \Delta(t)^{2-q}\ge e^{-(2-q)Lt}\Delta(0)^{2-q}
 +\frac{q(b-a)}L\bigl(1-e^{-(2-q)Lt}\bigr).
\end{equation}
In particular, for every $\tau>0$,
\begin{equation}\label{eq:oned-interval-mass}
 \rho_t([l,u])\le
 \frac{L}{q(1-e^{-(2-q)L\tau})}(u-l)^{2-q},
 \qquad t\ge\tau,\quad l\le u.
\end{equation}
To see this for an arbitrary interval, let $F_t$ be the distribution
function and choose $F_t(l)<a<b<F_t(u)$. Then
$l\le X(t,a)<X(t,b)\le u$. Dropping the first term on the right-hand side of \eqref{eq:oned-quantile-separation}, we have
\begin{equation}
 b-a\le\frac{L\Delta(t)^{2-q}}{q(1-e^{-(2-q)Lt})}
 \le\frac{L(u-l)^{2-q}}{q(1-e^{-(2-q)L\tau})}.
\end{equation}
Let $a\downarrow F_t(l)$ and $b\uparrow F_t(u)$. By continuity of $F_t$, $\rho_t([l,u])=F_t(u)-F_t(l)$, proving \eqref{eq:oned-interval-mass}. If $F_t(u)=F_t(l)$ the estimate is immediate. If $\rho_{t_n}\rightharpoonup\sigma$ with $t_n\to\infty$,
Portmanteau applied to open intervals, with $\tau=1$, now gives
\begin{equation}
 \sigma((x-r,x+r))\le
 \frac{L(2r)^{2-q}}{q(1-e^{-(2-q)L})}.
\end{equation}
Letting $r\downarrow0$, we conclude that every narrow accumulation point
is atomless.

\subsection{Waiting time for translated initial data}
We quantify the support estimate behind the obstruction to a rate uniform in the initial datum. Let $d+q\ge2$, $0<q<2$, $r\ge1$, and let $\mu\in\mathcal P_r(\R^d)\cap L^p(\R^d)$ with $p$ as in \cite[Theorem~1.2]{SuppRSW}. We take $K(x)=-|x|^q$.
For the proof, fix a nonnegative probability density $\theta\in C_c^\infty(B_1(0))$. For $R\ge 8$ choose a point $x_R\in\R^d$ with $|x_R|=R$ and set
	\begin{equation}\label{eq:noconv-translated-initial-datum}
	\rho_{0,R}(x)\coloneqq \theta(x-x_R).
	\end{equation}
	Then $\rho_{0,R}$ is a smooth compactly supported probability density, its $L^p$ norm is independent of $R$, and it has finite moments of every order.  Let $\rho_{t,R}$ be the solution of \cite[(1.2)]{SuppRSW} with initial datum $\rho_{0,R}$ and velocity $v_{t,R}=-\nabla K\ast(\rho_{t,R}-\mu)$.  Let $X_R(t,s,a)$ denote the characteristic flow generated by $v_{t,R}$.

We recall the estimate of \cite[Lemma~7.1]{SuppRSW}. Whenever $\supp\rho_{t,R}\subset B_{R/4}(x_R)$, the Fourier representation and Minkowski's inequality give
\begin{equation}
 \mmd_q(\rho_{t,R},\delta_{x_R})
 \le\int |x-x_R|^{q/2}\ud\rho_{t,R}(x)\le2^{-q}R^{q/2}.
\end{equation}
Since $\mmd_q(\delta_{x_R},\delta_0)=R^{q/2}$, the triangle inequality yields
\begin{equation}
 \big|\mmd_q(\rho_{t,R},\mu)-R^{q/2}\big|
 \le2^{-q}R^{q/2}+\mmd_q(\mu,\delta_0).
\end{equation}
The last term is finite by $\int |x|^{q/2}\ud\mu<\infty$. As $2^{-q}<1$, we obtain for sufficiently large $R$
\begin{equation}\label{eq:noconv-separated-mmd-dynamic}
cR^q\le\mmd_q^2(\rho_{t,R},\mu)\le CR^q.
\end{equation}

Next we prove that the translated bump cannot leave $B_{R/4}(x_R)$ before a time which diverges with $R$.
	\begin{lemma}[Support waiting time]\label[lemma]{lem:noconv-waiting-time}
		There are $R_1\ge8$ and times $T_R\to\infty$ as $R\to\infty$, depending on $\theta,\mu,d,q,p$ but not otherwise on $R$, such that for every $R\ge R_1$,
		\begin{equation}\label{eq:noconv-support-contained}
		\supp\rho_{t,R}\subset B_{R/4}(x_R)
		\qquad\text{for all }0\le t\le T_R.
		\end{equation}
	\end{lemma}
	\begin{proof}
Let
\begin{equation}\label{eq:noconv-first-exit}
\tau_R:=\inf\{t\ge0:\supp\rho_{t,R}\not\subset B_{R/4}(x_R)\}.
\end{equation}
For $t<\tau_R$ and $x\in B_{R/4}(x_R)$, the velocity satisfies one of two bounds.  If $0<q\le1$, translation invariance of the initial $L^p$ norm and the $L^p$ bounds established for \cite[Theorem~1.2]{SuppRSW} give $\|\rho_{t,R}\|_{L^p}\le Be^{At}$, uniformly in $R$: for $p=\infty$ this is \cite[(1.13)]{SuppRSW}, and for $p<\infty$ it is \cite[(3.39)]{SuppRSW}, whose constant depends only on $d,q,p$ and $\|\mu\|_{L^p}$ and which passes to the limit $\vep\to0$ in the proof of \cite[Theorem~1.2]{SuppRSW}.  Applying \cite[Lemma~3.2]{SuppRSW} with $a=1-q$ (and the mass bound when $q=1$) yields
\begin{equation}\label{eq:noconv-velocity-small-q}
\|v_{t,R}\|_{L^\infty}
\le C\left(1+\|\rho_{t,R}\|_{L^p}^{(1-q)p_*/d}\right)
\le Ce^{At},
\end{equation}
where $A$ and $C$ have been enlarged if necessary.
If $1<q<2$, the support assumption gives $|x-y|\le R/2$ for $y\in\supp\rho_{t,R}$.  Since $q-1<1\le r$, one also has $\mathcal M_{q-1}(\mu)<\infty$ and, for $x\in B_{R/4}(x_R)$,
\begin{equation}
\int_{\R^d}|x-z|^{q-1}\ud\mu(z)
\le |x|^{q-1}+\mathcal M_{q-1}(\mu)
\le C_\mu R^{q-1}.
\end{equation}
Consequently,
\begin{equation}\label{eq:noconv-velocity-large-q}
|v_{t,R}(x)|\le CR^{q-1}.
\end{equation}
Choose $T_R$ by
\begin{equation}\label{eq:noconv-waiting-time-choice}
\int_0^{T_R}Ce^{As}\ud s=\frac R{16}\quad(0<q\le1),
\qquad
T_R=\frac{R}{16CR^{q-1}}\quad(1<q<2),
\end{equation}
with $CT_R=R/16$ if $A=0$. Explicitly, for $A>0$,
\begin{equation}
 T_R=\begin{cases}
 A^{-1}\log(1+AR/(16C)),&0<q\le1,\\
 R^{2-q}/(16C),&1<q<2.
 \end{cases}
\end{equation}
Both expressions tend to infinity with $R$.

The same first-exit argument now applies in both regimes.  For $a\in\supp\rho_{0,R}\subset B_1(x_R)$, a characteristic remaining in $B_{R/4}(x_R)$ satisfies, for $t\le T_R$,
\begin{equation}\label{eq:noconv-characteristic-displacement}
|X_R(t,0,a)-x_R|
\le1+\int_0^t\|v_{s,R}\|_{L^\infty(B_{R/4}(x_R))}\ud s
\le1+\frac R{16}<\frac R4.
\end{equation}
Thus no characteristic can reach the boundary at a time $\tau_R\le T_R$, and \eqref{eq:noconv-support-contained} follows.
\end{proof}
\clearpage
\pdfbookmark[1]{Supplement references}{supp-references}

\endgroup

\end{document}